\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{8f90bcf960aacf9c895b70116956cbbce6d3a6fbef426949bc43139150205041}
\newcommand{\revlin}{3bac21b9a0442a06ae703918ad9b6930a1ef82e5e5af8ea0f8bcacda6cc394cc}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\Fun}[1]{\mathcal F_{#1}}
\newcommand{\upd}[3]{#1[#2\mapsto #3]}
\newcommand{\res}[2]{#1|_{#2}}
\newcommand{\blk}[2]{#1\langle #2\rangle}
\newcommand{\tcirc}[1]{\iota_{#1}}
\newcommand{\cdiv}[2]{\theta_{#1,#2}}
\newcommand{\cd}[1]{\Delta_{#1}}
\newcommand{\md}[2]{\Delta^{#1}_{#2}}
\newcommand{\pl}[2]{#1\cdot #2}
\newcommand{\optup}[3]{(#1\,|\,#2)_{#3}}

\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\pB}{pB}
\DeclareMathOperator{\pw}{pw}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\coef}{coef}
\DeclareMathOperator{\single}{single}
\DeclareMathOperator{\perm}{perm}
\DeclareMathOperator{\slice}{slice}
\DeclareMathOperator{\repl}{repl}
\DeclareMathOperator{\Dec}{Dec}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\cnt}{cnt}
\DeclareMathOperator{\lab}{lab}
\DeclareMathOperator{\lev}{lev}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\SP}{SP}
\DeclareMathOperator{\topf}{top}
\DeclareMathOperator{\MI}{MI}
\DeclareMathOperator{\db}{db}
\DeclareMathOperator{\bfac}{bf}
\DeclareMathOperator{\bev}{bev}
\DeclareMathOperator{\PL}{PL}
\DeclareMathOperator{\btop}{btop}
\DeclareMathOperator{\redc}{rc}
\DeclareMathOperator{\mi}{mi}
\DeclareMathOperator{\fc}{fc}
\DeclareMathOperator{\sgl}{sl}
\DeclareMathOperator{\toc}{term}
\DeclareMathOperator{\Struct}{Struct}
\DeclareMathOperator{\fr}{fr}
\DeclareMathOperator{\ps}{ps}
\DeclareMathOperator{\diag}{diag}

\title{Symmetric multilinear forms of bounded partition rank and non-classical polynomials:
polynomial bounds in every characteristic}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Symmetric forms of bounded partition rank and non-classical polynomials}

\hypersetup{
  pdftitle={Symmetric multilinear forms of bounded partition rank and non-classical polynomials: polynomial bounds in every characteristic},
  pdfauthor={Yifeng Li},
  pdfsubject={For every d there is C such that every symmetric d-linear form of partition rank at most r over any field is, on the common kernel of at most C(1+r)\textasciicircum C linear forms, a linear combination of concatenated symmetric products of at most C(1+r)\textasciicircum C symmetric forms of orders between 2 and d-1, classical if the field has positive characteristic and the form is classical; and for every d there is C such that, for every prime p, every non-classical polynomial from (Z/p)\textasciicircum n to R/Z of degree at most d+1 whose (d+1)-st iterated difference is T/p for a map T of partition rank at most R is a function of at most C(1+R)\textasciicircum C non-classical polynomials of degree at most d; in order four, a symmetric 4-linear form over any field that is a sum of l products of multilinear forms in complementary sets of variables splitting the variables one against three and m splitting them two against two is, on the common kernel of k linear forms with 3k <= 3l+10m, a combination of the three pairings of t symmetric bilinear forms with 3t <= m and an invertible symmetric coefficient matrix, and for every odd prime p a non-classical polynomial of degree at most 4 whose fourth iterated difference is T/p for a map T of partition rank at most R is a function of q non-classical polynomials of degree at most 3 with 3q <= 31R+3, which answers in this form Yang's question of a linear bound for p = 3; for every d and every prime p > d+1 a map from (Z/p)\textasciicircum n to R/Z whose (d+1)-st iterated difference is T/p for a map T of partition rank at most R is, with no assumption on its degree, a function of at most 2R+1 non-classical polynomials of degree at most d},
  pdfkeywords={partition rank, symmetric multilinear forms, non-classical polynomials, low characteristic, higher-order Fourier analysis, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For every $d\in\N$ there is a constant $C$, depending only on $d$, with the following
property. Let $K$ be a field, $V$ a vector space over $K$, and $T$ a symmetric $d$-linear form on
$V$ that is a sum of $r$ products of multilinear forms in complementary nonempty sets of
variables. Then there are at most $C(1+r)^C$ linear forms on $V$ and symmetric multilinear forms
$S_0,\dots,S_{M-1}$ on $V$ of orders between $2$ and $d-1$, with $M\le C(1+r)^C$, such that on the
common kernel of the linear forms $T$ is a linear combination of the concatenated symmetric
products $\Sym^{\mu_0}(S_0)\ast\dots\ast\Sym^{\mu_{M-1}}(S_{M-1})$; if $K$ has characteristic
$p>0$ and $T$ vanishes whenever $p$ of its arguments are equal, then so does every $S_i$.
Moreover, for every $d\in\N$ there is a constant $C$, depending only on $d$, with the following
property. Let $p$ be a prime and $P\colon\F_p^n\to\R/\Z$ a non-classical polynomial of degree at
most $d+1$ whose $(d+1)$-st iterated difference is $T/p$ for a map $T$ that is a sum of $R$ such
products. Then $P$ is a function of at most $C(1+R)^C$ non-classical polynomials of degree at most
$d$. In order four we prove linear bounds. A symmetric $4$-linear form over any field that is a sum
of $l$ such products that split the variables one against three and $m$ that split them two
against two is, on the common kernel of $k$ linear forms with $3k\le3l+10m$, equal to
$\sum_{i,j}c_{ij}\bigl(B_i(x_0,x_1)B_j(x_2,x_3)+B_i(x_0,x_2)B_j(x_1,x_3)+B_i(x_0,x_3)B_j(x_1,x_2)\bigr)$
for $t$ symmetric bilinear forms $B_0,\dots,B_{t-1}$ with $3t\le m$ and an invertible symmetric
matrix $(c_{ij})$.
For every odd prime $p$, a non-classical polynomial of degree at most $4$ on $\F_p^n$ whose fourth
iterated difference is $T/p$ for a map $T$ that is a sum of $R$ such products is a function of $q$
non-classical polynomials of degree at most $3$ with $3q\le31R+3$. For every $d\in\N$ and every prime
$p>d+1$, a map $P\colon\F_p^n\to\R/\Z$ whose $(d+1)$-st iterated difference is $T/p$ for a map $T$
that is a sum of $R$ such products, with no assumption on the degree of $P$, is a function of at
most $2R+1$ non-classical polynomials of degree at most $d$; for $d=3$ this covers every $p\ge5$.
Over a fixed prime field, Tao and
Ziegler proved statements of both kinds without bounds, for classical forms of order at least $3$
whose bias is bounded below and for polynomials with a large Gowers norm, with constants depending
on the field. Lampert proved a polynomial bound on the Schmidt rank of classical polynomials of
degree $p$ with a large Gowers norm. Yang proved linear bounds in small cases, over $\F_2$ and
$\F_3$ in low degree, among them order four over $\F_2$, and in Section~9 of his paper lists ``extending linear-cost
non-classical integration to $d = 4$, $p = 3$'', where his $d$ is the degree of the polynomial, among the problems that remain open; the theorem on
polynomials of degree at most $4$ answers this question in the form of the number of polynomials of
which $P$ is a function, with a bound linear in $R$. We do not claim as new the case of polynomials of degree equal to
the characteristic, nor the case of classical forms of order equal to the characteristic over
finite prime fields, nor order four over $\F_2$ on finite-dimensional spaces, nor the primes $p>d+1$, among them $p\ge5$
in degree four; the proofs treat every degree directly, and the first theorem holds over every
field. The four theorems and every numbered statement of the paper are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $p$ be a prime and $n\in\N$. A map $P\colon\F_p^n\to\T$ into the circle $\T=\R/\Z$ is a
non-classical polynomial of degree at most $D$ if all its $(D+1)$-st iterated differences vanish
(\cref{def:cubediff,def:ncpoly}). Tao and Ziegler work with these maps in the inverse conjecture
for the Gowers norms over a fixed prime field \cite[Definition~1.2, p.~2]{TaoZiegler2012}; the
polynomials with values in the image of $\tcirc p\colon\F_p\to\T$ are the classical ones
\cite[Remarks~1.3 and~1.4, p.~2]{TaoZiegler2012}. They record that for $D<p$ every polynomial of
degree at most $D$ into $\T$ is classical up to a constant, and that this statement is false in
the low characteristic case $p\le D$ \cite[Remark~1.8, p.~3]{TaoZiegler2012}. For a polynomial $P$ of degree at most $s+1$ they define
the rank $\operatorname{rank}_s(P)$ as the least $m$ such that $P=F(Q_1,\dots,Q_m)$ for
polynomials $Q_i\colon\F_p^n\to\T$ of degree at most $s$ and a map $F\colon\T^m\to\T$, with the
convention that $\operatorname{rank}_0(P)$ is infinite if the linear polynomial $P$ is not constant
\cite[Definition~1.15, p.~5]{TaoZiegler2012}. Their inverse conjecture $\mathrm{GIP}(s)$ asks,
for every $\delta>0$, for a number $K_{\delta,s,\F}$ such that every polynomial $Q$ of degree at
most $s+1$ on a finite-dimensional space over $\F=\F_p$ with $\lVert e(Q)\rVert_{U^{s+1}}\ge\delta$,
where $e(x)=\exp(2\pi ix)$, is a function of $K_{\delta,s,\F}$ polynomials of degree at most $s$
\cite[Conjecture~1.18, p.~7]{TaoZiegler2012}, and they prove it for every prime field and every
$s$ \cite[Theorem~1.20, p.~7]{TaoZiegler2012}. The field is fixed throughout their paper
\cite[Section~1.1, p.~1]{TaoZiegler2012}. They note that the case $s=0$ is trivial and that in the range $p>s+1$ the conjecture is
a result of Green and Tao \cite[Remark~1.19, p.~7]{TaoZiegler2012}.

Symmetric multilinear forms enter through the $(s+1)$-st iterated difference
$\mathrm d^{s+1}P(h_1,\dots,h_{s+1})=\Delta_{h_1}\cdots\Delta_{h_{s+1}}P(x)$, which for a polynomial of
degree at most $s+1$ does not depend on $x$, and Tao and Ziegler relate the Gowers norm of
$e(P)$ to the average of $e(\mathrm d^{s+1}P)$ \cite[Definition~1.15, (1.3) and (1.4),
p.~5]{TaoZiegler2012}. This iterated difference is multilinear, symmetric and takes values in $\tcirc p(\F_p)$ \cite[Section~4, p.~14]{TaoZiegler2012}. For classical
polynomials of degree at most $k$ it ranges exactly over the classical symmetric $k$-linear forms,
those that vanish whenever at least $p$ of their arguments agree
\cite[Definition~4.3, p.~13, and Lemma~4.5, p.~14]{TaoZiegler2012}; for polynomials into $\T$
Tidor identified the image with the non-classical symmetric multilinear forms, the symmetric
multilinear forms $T$ that satisfy $T(h_1,\dots,h_1,h_2,\dots,h_{k-p+1})=T(h_1,h_2,\dots,h_2,h_3,
\dots,h_{k-p+1})$, with $h_1$ repeated $p$ times on the left and $h_2$ repeated $p$ times on the
right, whenever these expressions are defined
\cite[Definition~3.1 and Propositions~3.4 and~3.5, pp.~6--7]{Tidor2022}. Products of classical
polynomials correspond to concatenations of these iterated differences, and Tao and Ziegler define the concatenation
$S\ast S'$ of classical symmetric forms over $\F_p$ and the symmetric powers
$\operatorname{Sym}^m(S)$, $m\ge1$, of classical symmetric forms over $\F_p$ of order $k\ge2$, by
sums over splittings of the index set and over its partitions into blocks of equal size
\cite[Definitions~6.1 and~6.3 and Lemmas~6.2 and~6.4, pp.~19--21]{TaoZiegler2012}.

The hypothesis of this paper is partition rank. For tensors it is defined by Naslund
\cite[Definitions~5 and~7, pp.~4--5]{Naslund2020}; for multilinear forms it asks for a sum of
products of multilinear forms in complementary nonempty sets of variables
\cite[Definition~2, pp.~1--2]{Milicevic2019}. The comparisons of partition rank with bias reported
in this paragraph concern multilinear forms on finite-dimensional spaces over a finite field, on
which the bias is an average \cite[Sections~1.1 and~1.2, pp.~2--3]{Lovett2019}, \cite[Definition~1.7,
p.~3]{Janzer2020}. A $d$-linear form on a finite-dimensional space over a finite field $\F$ of
partition rank at most $r$ has bias at least $\card\F^{-r}$, by a theorem of Lovett
\cite[Theorem~1.7(i), p.~5]{Lovett2019}. In their Section~2, Kazhdan and Ziegler fix a prime field
$k$ of order $p$ and a degree $d<p-1$ and suppress the dependence of all bounds on $k$ and $d$
\cite[Section~2, pp.~3--4]{KazhdanZiegler2018}; there they state that the bias of a multilinear
form on a finite vector space over $k$ of rank $L$ and order $d\ge2$ is at least a positive constant
$C_{L,d}$ \cite[Lemma~2.2, p.~4]{KazhdanZiegler2018}, and Lovett, who notes that this proves his
bound independently, remarks that the unspecified constant of their lemma equals $\card k^{-L}$
\cite[p.~5]{Lovett2019}. In the other
direction Mili\'cevi\'c bounded the partition rank by $C(\operatorname{arank}^D+1)$, where the analytic rank $\operatorname{arank}$ is
minus the logarithm of the bias to the base $\card\F$, with constants $C,D$ depending only on the
order \cite[Theorem~3, p.~2]{Milicevic2019}, and Janzer proved a bound polynomial in the analytic
rank and in $\log\card\F$ \cite[Theorem~1.10, p.~4]{Janzer2020}. Chen and Ye state that for every $d\ge2$ the
partition rank of a $d$-linear form on finite-dimensional spaces over a finite field is at most
$C_d\operatorname{arank}$, with $C_d$ depending only on $d$ \cite[Theorem~1.1, p.~2]{ChenYe2026}.

\subsection{Results}\label{sec:results}

We prove two statements with bounds polynomial in the partition rank and a constant that depends
on the order or degree only. In order four we prove two further statements with linear bounds,
\cref{thm:quartic-forms,thm:quartic-polynomial} in \cref{sec:results-linear}, proved in
\cref{sec:linear}. The objects in them are defined in \cref{sec:defs-main}: block values
and concatenated symmetric products $\Sym^\mu(S)$ (\cref{def:blockval,def:symprod}), partition
rank at most $r$ (\cref{def:prank}), $p$-classical forms (\cref{def:classical}), the map
$\tcirc p$ (\cref{def:circle}), iterated differences $\cd hP$ (\cref{def:cubediff}) and
non-classical polynomials (\cref{def:ncpoly}). Partition rank at most $r$ asks for exactly $r$
summands, each a product of multilinear forms in the variables indexed by a nonempty proper subset
$A_j$ of $\nset d$ and by its complement, and a summand may be zero. A $d$-linear form $T$ is
$p$-classical if $T(h)=0$ whenever $h_i=h_j$ for all $i,j$ in some set of $p$ indices. For a field
$K$ we write $\operatorname{char}K$ for its characteristic.

\begin{theorem}\label{thm:symmetric}
For every $d\in\N$ there is $C\in\N$ with the following property. Let $K$ be a field, $V$ a vector
space over $K$, $T\colon V^d\to K$ a $d$-linear form and $r\in\N$, and assume that
\begin{enumerate}[label=(\roman*)]
\item $T(h\circ\sigma)=T(h)$ for every permutation $\sigma$ of $\nset d$ and every $h\in V^d$;
\item $T$ has partition rank at most $r$.
\end{enumerate}
Then there are $m,M\in\N$, linear forms $\ell_0,\dots,\ell_{m-1}\colon V\to K$, numbers
$k_0,\dots,k_{M-1}\in\N$, a $k_i$-linear form $S_i\colon V^{k_i}\to K$ for every $i\in\nset M$ and
a map $c\colon\N^M\to K$ such that
\begin{enumerate}[label=(\alph*)]
\item $m\le C(1+r)^C$ and $M\le C(1+r)^C$;
\item for every $i\in\nset M$, $2\le k_i<d$ and $S_i$ is symmetric;
\item if $\operatorname{char}K\ne0$ and $T$ is $(\operatorname{char}K)$-classical, then $S_i$ is
  $(\operatorname{char}K)$-classical for every $i\in\nset M$;
\item for every $h\in V^d$ with $\ell_t(h_j)=0$ for all $j\in\nset d$ and $t\in\nset m$,
  \[
  T(h)=\sum_{\mu\in\{0,1,\dots,d\}^M}c(\mu)\,\Sym^\mu(S)(h).
  \]
\end{enumerate}
\end{theorem}

In (d), $\Sym^\mu(S)$ is the concatenation of the symmetric products
$\Sym^{\mu_0}(S_0),\dots,\Sym^{\mu_{M-1}}(S_{M-1})$ of \cref{def:symprod}, a sum over set partitions
of $\nset d$ whose blocks carry labels in $\nset M$, exactly $\mu_i$ of them the label $i$, with no
normalising factor; a label $i$ with $\mu_i=0$ occurs on no block. The constant $C$ is the same for
all fields, of characteristic $0$ or positive, finite or infinite, and for all vector spaces, of
any dimension, and $T$ is not assumed to be classical.

\needspace{16\baselineskip}
\begin{theorem}\label{thm:polynomial}
For every $d\in\N$ there is $C\in\N$ with the following property. Let $p$ be a prime, $n,R\in\N$,
$P\colon\F_p^n\to\T$ a map and $T\colon(\F_p^n)^{d+1}\to\F_p$ a map, and assume that
\begin{enumerate}[label=(\roman*)]
\item $\deg P\le d+1$;
\item $T$ has partition rank at most $R$, with $K=\F_p$ and $V=\F_p^n$ in \cref{def:prank};
\item $\cd hP(x)=\tcirc p\bigl(T(h)\bigr)$ for every $h\in(\F_p^n)^{d+1}$ and every
  $x\in\F_p^n$.
\end{enumerate}
Then there are $m\in\N$, maps $Q_0,\dots,Q_{m-1}\colon\F_p^n\to\T$ and a map $F\colon\T^m\to\T$
such that $m\le C(1+R)^C$, $\deg Q_i\le d$ for every $i\in\nset m$, and
\[
P(x)=F\bigl(Q_0(x),\dots,Q_{m-1}(x)\bigr)\qquad\text{for every }x\in\F_p^n.
\]
\end{theorem}

The map $T$ in \cref{thm:polynomial} is not assumed to be multilinear or symmetric; condition
(iii) forces both (\cref{lem:top-forms}(d)). The
polynomials $Q_i$ need not be classical, and $F$ is an arbitrary map.

\subsection{Two consequences}\label{sec:consequences}

\Cref{lem:prank-mono} concerns the convention that partition rank at most $r$ asks for exactly $r$
summands, and \cref{cor:codim,cor:symmetric-atmost,cor:polynomial-atmost} are reformulations of
\cref{thm:symmetric,thm:polynomial}.

\begin{lemma}\label{lem:prank-mono}
Let $K$ be a commutative ring, $V$ a $K$-module, $d\in\N$ with $d\ge2$, $T\colon V^d\to K$ a map
and $r,s\in\N$ with $r\le s$. If $T$ has partition rank at most $r$, then $T$ has partition rank at
most $s$.
\end{lemma}

\begin{proof}
Let $A_0,\dots,A_{r-1}$, $a_0,\dots,a_{r-1}$ and $b_0,\dots,b_{r-1}$ witness partition rank at
most $r$. Put the summand with the block $\{0\}$ and the zero forms $a=0$ on $V^{\{0\}}$ and $b=0$
on $V^{\nset d\setminus\{0\}}$ in front of them. The block $\{0\}$ is nonempty, and its complement
contains $1$ because $d\ge2$; the new summand vanishes, so the $r+1$ summands add up to $T(h)$ for
every $h\in V^d$, and $T$ has partition rank at most $r+1$. Induction on $s\ge r$ gives the claim.
\end{proof}

\begin{corollary}\label{cor:codim}
For every $d\in\N$ there is $C\in\N$ with the following property. Let $K$, $V$, $T$ and $r$ satisfy
the hypotheses of \cref{thm:symmetric}. Then there are a subspace $U$ of $V$, a number $M\in\N$,
numbers $k_0,\dots,k_{M-1}\in\N$, $k_i$-linear forms $S_i\colon V^{k_i}\to K$ and a map
$c\colon\N^M\to K$ such that the dimension of the quotient space $V/U$, a cardinal number, is at
most $C(1+r)^C$, $M\le C(1+r)^C$, the forms $S_i$ satisfy (b) and (c) of \cref{thm:symmetric}, and
\[
T(h)=\sum_{\mu\in\{0,1,\dots,d\}^M}c(\mu)\,\Sym^\mu(S)(h)\qquad\text{for every }h\in U^d.
\]
\end{corollary}

\begin{proof}
Let $C$ be the constant of \cref{thm:symmetric} for $d$, and take $m$, $M$, $\ell$, $k$, $S$ and
$c$ from that theorem. Let $\Phi\colon V\to K^m$ be the linear map
$v\mapsto(\ell_t(v))_{t\in\nset m}$ and $U$ its kernel. Then $V/U$ is isomorphic to the image of
$\Phi$, a subspace of $K^m$, so its dimension is at most $m\le C(1+r)^C$. If $h\in U^d$, then
$\ell_t(h_j)=0$ for all $j$ and $t$, and (d) of \cref{thm:symmetric} gives the identity.
\end{proof}

By \cref{lem:prank-mono}, for $d\ge2$ a map of partition rank at most $s$ has partition rank at
most $r$ for every $r\ge s$. The next two statements hold for every $d$.

\begin{corollary}\label{cor:symmetric-atmost}
For every $d\in\N$ there is $C\in\N$ with the following property. Let $K$ be a field, $V$ a vector
space over $K$, $T\colon V^d\to K$ a $d$-linear form and $r\in\N$, and assume that $T$ satisfies
(i) of \cref{thm:symmetric} and has partition rank at most $s$ for some $s\in\N$ with $s\le r$. Then
there are $m$, $M$, $\ell_0,\dots,\ell_{m-1}$, $k_0,\dots,k_{M-1}$, $S_0,\dots,S_{M-1}$ and $c$ as
in \cref{thm:symmetric} that satisfy (a) to (d) of \cref{thm:symmetric}.
\end{corollary}

\begin{corollary}\label{cor:polynomial-atmost}
For every $d\in\N$ there is $C\in\N$ with the following property. Let $p$ be a prime, $n,R\in\N$,
$P\colon\F_p^n\to\T$ and $T\colon(\F_p^n)^{d+1}\to\F_p$ maps that satisfy (i) and (iii) of
\cref{thm:polynomial}, and assume that $T$ has partition rank at most $s$ for some $s\in\N$ with
$s\le R$. Then there are $m\in\N$, maps $Q_0,\dots,Q_{m-1}\colon\F_p^n\to\T$ and a map
$F\colon\T^m\to\T$ with $m\le C(1+R)^C$, $\deg Q_i\le d$ for every $i\in\nset m$, and
$P(x)=F(Q_0(x),\dots,Q_{m-1}(x))$ for every $x\in\F_p^n$.
\end{corollary}

\begin{proof}[Proof of \cref{cor:symmetric-atmost,cor:polynomial-atmost}]
Let $C$ be the constant of \cref{thm:symmetric}, respectively \cref{thm:polynomial}, for $d$, and
apply the theorem with $s$ in place of $r$, respectively $R$. It gives the conclusion with the
bounds $C(1+s)^C$, and $C(1+s)^C\le C(1+r)^C$ whenever $s\le r$, since $1+s\le1+r$; the same
holds with $R$ in place of $r$.
\end{proof}

\subsection{Linear bounds in order four}\label{sec:results-linear}

In order four we prove bounds that are linear in the number of summands of a partition rank
decomposition. The objects in the next statements are those of \cref{sec:defs-main}.

\begin{theorem}\label{thm:quartic-forms}
Let $K$ be a field, $V$ a vector space over $K$, $T\colon V^4\to K$ a $4$-linear form and
$r\in\N$, let $A_0,\dots,A_{r-1}\subseteq\nset4$ be blocks, and for every $j\in\nset r$ let $a_j$
be a multilinear form on $V^{A_j}$ and $b_j$ a multilinear form on $V^{\nset4\setminus A_j}$.
Assume that
\begin{enumerate}[label=(\roman*)]
\item $T(h\circ\sigma)=T(h)$ for every permutation $\sigma$ of $\nset4$ and every $h\in V^4$;
\item $A_j\ne\emptyset$ and $\nset4\setminus A_j\ne\emptyset$ for every $j\in\nset r$;
\item $T(h)=\sum_{j\in\nset r}a_j\bigl(\res h{A_j}\bigr)\,b_j\bigl(\res h{\nset4\setminus A_j}\bigr)$
  for every $h\in V^4$.
\end{enumerate}
Let $l$ be the number of $j\in\nset r$ with $\card{A_j}\ne2$ and $m$ the number of $j\in\nset r$
with $\card{A_j}=2$. Then there are $k,t\in\N$, linear forms $\ell_0,\dots,\ell_{k-1}\colon V\to K$,
bilinear forms $B_0,\dots,B_{t-1}\colon V\times V\to K$ and a matrix $c=(c_{ij})_{i,j\in\nset t}$
with entries in $K$ such that
\begin{enumerate}[label=(\alph*)]
\item $3k\le3l+10m$ and $3t\le m$;
\item $B_i(x,y)=B_i(y,x)$ for every $i\in\nset t$ and all $x,y\in V$;
\item $c_{ij}=c_{ji}$ for all $i,j\in\nset t$, and $\det c\ne0$;
\item for every $h\in V^4$ with $\ell_s(h_j)=0$ for all $j\in\nset4$ and $s\in\nset k$,
  \[
  T(h)=\sum_{i\in\nset t}\sum_{j\in\nset t}c_{ij}\bigl(B_i(h_0,h_1)B_j(h_2,h_3)
  +B_i(h_0,h_2)B_j(h_1,h_3)+B_i(h_0,h_3)B_j(h_1,h_2)\bigr).
  \]
\end{enumerate}
\end{theorem}

Hypotheses (ii) and (iii) say that the blocks $A_j$ and the forms $a_j$ and $b_j$ witness that $T$
has partition rank at most $r$ in the sense of \cref{def:prank} with $d=4$. The statement keeps the
witness because the bound depends on the number of summands whose block has two elements. Since
every $A_j$ is a nonempty proper subset of $\nset4$, $\card{A_j}\ne2$ means $\card{A_j}\in\{1,3\}$,
and $l+m=r$. The forms $B_i$ are symmetric
on all of $V$. For $t=0$ the matrix $c$ is empty and its determinant is $1$, as for every empty
matrix, so that (c) holds; and (d) says that $T(h)=0$ for every $h\in V^4$
with $\ell_s(h_j)=0$ for all $j$ and $s$. The right side of (d) is an explicit expression in the
forms $B_i$, and its shape differs from that of (d) in \cref{thm:symmetric}. The theorem has no
condition on the forms $B_i$ corresponding to (c) of \cref{thm:symmetric}.

\begin{corollary}\label{cor:quartic-forms}
Let $K$ be a field, $V$ a vector space over $K$, $T\colon V^4\to K$ a $4$-linear form and
$r\in\N$, and assume that $T$ satisfies (i) of \cref{thm:quartic-forms} and has partition rank at
most $r$. Then there are $k,t\in\N$, linear forms $\ell_0,\dots,\ell_{k-1}$, bilinear forms
$B_0,\dots,B_{t-1}$ and a matrix $c$ as in \cref{thm:quartic-forms} with $3k\le10r$ and $3t\le r$
that satisfy (b), (c) and (d) of \cref{thm:quartic-forms}.
\end{corollary}

\begin{proof}
Take blocks $A_j$ and forms $a_j,b_j$, $j\in\nset r$, that witness partition rank at most $r$, and
apply \cref{thm:quartic-forms} to them. With $l$ and $m$ as there, every $j\in\nset r$ is counted
in exactly one of $l$ and $m$, so $l+m=r$. Hence $3k\le3l+10m\le10r$ and $3t\le m\le r$.
\end{proof}

\needspace{14\baselineskip}
\begin{theorem}\label{thm:quartic-polynomial}
Let $p$ be a prime with $p\ne2$, $n,R\in\N$, $P\colon\F_p^n\to\T$ a map and
$T\colon(\F_p^n)^4\to\F_p$ a map, and assume that
\begin{enumerate}[label=(\roman*)]
\item $\deg P\le4$;
\item $T$ has partition rank at most $R$, with $K=\F_p$ and $V=\F_p^n$ in \cref{def:prank};
\item $\cd hP(x)=\tcirc p\bigl(T(h)\bigr)$ for every $h\in(\F_p^n)^4$ and every $x\in\F_p^n$.
\end{enumerate}
Then there are $q\in\N$, maps $Q_0,\dots,Q_{q-1}\colon\F_p^n\to\T$ and a map $F\colon\T^q\to\T$
such that $3q\le31R+3$, $\deg Q_i\le3$ for every $i\in\nset q$, and
\[
P(x)=F\bigl(Q_0(x),\dots,Q_{q-1}(x)\bigr)\qquad\text{for every }x\in\F_p^n.
\]
\end{theorem}

Hypotheses (i) to (iii) are those of \cref{thm:polynomial} with $d=3$, and for odd $p$ the
conclusion replaces the bound $m\le C(1+R)^C$ on the number $m$ of polynomials by the bound
$3q\le31R+3$ on their number $q$. The bound is the same for every odd prime $p$. As in
\cref{thm:polynomial}, the map $T$ is not assumed to be multilinear or symmetric, and (iii) forces
both (\cref{lem:quartic-top-form}).

\begin{corollary}\label{cor:large-char}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $d,n,R\in\N$ and let $p$ be a prime with $d+1<p$. Let $P\colon\F_p^n\to\T$ and
$T\colon(\F_p^n)^{d+1}\to\F_p$ be maps such that $T$ has partition rank at most $R$, with $K=\F_p$
and $V=\F_p^n$ in \cref{def:prank}, and $\cd hP(x)=\tcirc p\bigl(T(h)\bigr)$ for every
$h\in(\F_p^n)^{d+1}$ and every $x\in\F_p^n$. Then there are $q\in\N$, maps
$Q_0,\dots,Q_{q-1}\colon\F_p^n\to\T$ and a map $F\colon\T^q\to\T$ such that $q\le2R+1$,
$\deg Q_i\le d$ for every $i\in\nset q$, and $P(x)=F\bigl(Q_0(x),\dots,Q_{q-1}(x)\bigr)$ for every
$x\in\F_p^n$.
\item Let $p$ be a prime with $p\ge5$, $n,R\in\N$, and let $P\colon\F_p^n\to\T$ and
$T\colon(\F_p^n)^4\to\F_p$ be maps that satisfy (ii) and (iii) of \cref{thm:quartic-polynomial}.
Then there are $q\in\N$, maps $Q_0,\dots,Q_{q-1}\colon\F_p^n\to\T$ and a map $F\colon\T^q\to\T$
such that $q\le2R+1$, $\deg Q_i\le3$ for every $i\in\nset q$, and
$P(x)=F\bigl(Q_0(x),\dots,Q_{q-1}(x)\bigr)$ for every $x\in\F_p^n$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The proof of \cref{prop:large-char} applies with $d+1$ in place of $4$, $(d+1)!$ in place of
$24$ and $d$ in place of $3$. By \cref{lem:quartic-top-form} with $k=d+1$, $T$ is a symmetric
$(d+1)$-linear form over $\F_p$. Every factor of $(d+1)!$ is at most $d+1<p$, so $(d+1)!$ is
invertible in $\F_p$, which takes the place of \cref{lem:twenty-four}. For
$F_0(y)=((d+1)!)^{-1}\diag T(y)$, \cref{cor:diagonal-permutations}(a) and the symmetry of $T$ take
the place of \cref{cor:diagonal-permutations}(b) and give $\cd hF_0(x)=T(h)$. Every block $A_j$
and its complement have at most $d$ elements, so every $Q_\theta$ has degree at most $d$, and
\cref{lem:function-of-factors} gives $q=\card\Theta=1+2R$.

(b) is (a) with $d=3$, since $3+1<p$ for $p\ge5$.
\end{proof}

\begin{corollary}\label{cor:quartic-real}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $K$, $V$, $T$, $r$, $A_0,\dots,A_{r-1}$, $a_0,\dots,a_{r-1}$ and $b_0,\dots,b_{r-1}$
satisfy the hypotheses of \cref{thm:quartic-forms}, and let $l$ and $m$ be as there. Then there are
$k,t\in\N$, linear forms $\ell_0,\dots,\ell_{k-1}$, bilinear forms $B_0,\dots,B_{t-1}$ and a matrix
$c$ as in \cref{thm:quartic-forms} that satisfy (b), (c) and (d) of \cref{thm:quartic-forms}, with
$k\le l+10m/3$ and $t\le m/3$ as inequalities between real numbers.
\item Let $p$, $n$, $R$, $P$ and $T$ satisfy the hypotheses of \cref{thm:quartic-polynomial}. Then
there are $q\in\N$, maps $Q_0,\dots,Q_{q-1}\colon\F_p^n\to\T$ and a map $F\colon\T^q\to\T$ such that
$q\le31R/3+1$ as an inequality between real numbers, $\deg Q_i\le3$ for every $i\in\nset q$, and
$P(x)=F\bigl(Q_0(x),\dots,Q_{q-1}(x)\bigr)$ for every $x\in\F_p^n$.
\end{enumerate}
\end{corollary}

\begin{proof}
Take the objects of \cref{thm:quartic-forms}, respectively \cref{thm:quartic-polynomial}. The
inequalities $3k\le3l+10m$, $3t\le m$ and $3q\le31R+3$ between natural numbers remain true in the
real numbers, and division by $3$ gives the claims.
\end{proof}

\begin{corollary}\label{cor:quartic-forms-pairings}
Let $K$, $V$, $T$, $r$, $A_0,\dots,A_{r-1}$, $a_0,\dots,a_{r-1}$ and $b_0,\dots,b_{r-1}$ satisfy the
hypotheses of \cref{thm:quartic-forms}, and let $l$ and $m$ be as there. Let $m_0$, $m_1$ and $m_2$
be the numbers of $j\in\nset r$ with $A_j\in\{\{0,1\},\{2,3\}\}$, with
$A_j\in\{\{0,2\},\{1,3\}\}$ and with $A_j\in\{\{0,3\},\{1,2\}\}$, respectively. Then
$m_0+m_1+m_2=m$, and there are $k,t\in\N$, linear forms $\ell_0,\dots,\ell_{k-1}$, bilinear forms
$B_0,\dots,B_{t-1}$ and a matrix $c$ as in \cref{thm:quartic-forms} that satisfy (b), (c) and (d)
of \cref{thm:quartic-forms}, with $k\le l+3m+\min\{m_0,m_1,m_2\}$ and $3t\le m$.
\end{corollary}

\begin{proof}
For $j\in\nset r$ with $\card{A_j}=2$ let $\kappa_j\in\nset3$ be $0$, $1$ or $2$ according as $A_j$
lies in $\{\{0,1\},\{2,3\}\}$, in $\{\{0,2\},\{1,3\}\}$ or in $\{\{0,3\},\{1,2\}\}$. By
\cref{lem:summands}(b) every such $j$ lies in exactly one of these sets, so $m_0+m_1+m_2=m$. The two
blocks of the pairing $\omega_{\kappa_j}$ of \cref{def:pairings} are $A_j$ and
$\nset4\setminus A_j$, so \cref{lem:summands}(c) with
$(s_1,s_2,s_3,s_4)=(\omega_{\kappa_j}(0),\omega_{\kappa_j}(1),\omega_{\kappa_j}(2),\omega_{\kappa_j}(3))$
gives bilinear forms $F_j,G_j$ with $a_j(\res h{A_j})\,b_j(\res h{\nset4\setminus A_j})=
F_j(h_{\omega_{\kappa_j}(0)},h_{\omega_{\kappa_j}(1)})\,G_j(h_{\omega_{\kappa_j}(2)},
h_{\omega_{\kappa_j}(3)})$ for every $h\in V^4$. We run the proof of \cref{thm:quartic-forms} in
\cref{sec:proof-quartic-forms} with these $\kappa_j$, $F_j$ and $G_j$; then $\card{S_q}=m_q$ for
$q\in\nset3$. In the proof of \cref{prop:equivariant-kernel} the hypothesis $2a\le b+c$ is used only
for the inequality $3s\le10m$; without it, that proof gives all other conclusions together with
$s\le(2a+b+c)+(2a+2b+2c)=3(a+b+c)+a$. In each of the three cases of the proof of
\cref{thm:quartic-forms} the number in the place of $a$ is $n_0=\min\{m_0,m_1,m_2\}$, and
$n_0+n_1+n_2=m$. Hence $s\le3m+\min\{m_0,m_1,m_2\}$, the tuple $\ell$ of that proof has length
$k=l+s\le l+3m+\min\{m_0,m_1,m_2\}$, and $3t\le m$.
\end{proof}

\subsection{Small orders, classicality and the number of products}\label{sec:small-cases}

\begin{corollary}\label{cor:small-orders}
Let $K$ be a field, $V$ a vector space over $K$, $d,r\in\N$ and $T\colon V^d\to K$ a map of
partition rank at most $r$.
\begin{enumerate}[label=(\alph*)]
\item If $d\le3$, then there are $k\in\N$ with $k\le r$ and linear forms
$\ell_0,\dots,\ell_{k-1}\colon V\to K$ such that $T(h)=0$ for every $h\in V^d$ with $\ell_s(h_j)=0$
for all $j\in\nset d$ and $s\in\nset k$.
\item If $d\le1$, then $T(h)=0$ for every $h\in V^d$.
\item If $d\le3$ and $T$ is a $d$-linear form, then there are $m\in\N$ with $m\le r$ and linear forms
$\ell_0,\dots,\ell_{m-1}\colon V\to K$ such that, with $M=0$ and $c=0$, the conclusions (b), (c)
and (d) of \cref{thm:symmetric} hold.
\end{enumerate}
\end{corollary}

\begin{proof}
Take blocks $A_j$ and multilinear forms $a_j$, $b_j$, $j\in\nset r$, that witness partition rank at
most $r$. (a) Let $j\in\nset r$. Since $A_j$ and $\nset d\setminus A_j$ are nonempty and
$\card{A_j}+\card{\nset d\setminus A_j}=d\le3$, one of them has exactly one element $i_j$. By
\cref{lem:closure}(f) and (e) the factor on that block is $h\mapsto\ell_j(h_{i_j})$ for a linear
form $\ell_j$, so the $j$-th summand vanishes at every $h$ with $\ell_j(h_{i_j})=0$. Take $k=r$
and these forms. (b) If $d\le1$, no subset of $\nset d$ is nonempty with nonempty complement, so
there is no $j\in\nset r$ and the sum in \cref{def:prank} is empty. (c) Take $m$ and $\ell$ from
(a). With $M=0$, (b) and (c) of \cref{thm:symmetric} concern no index $i$, and the sum in (d) has
the single term $\mu$ of the empty map, with coefficient $c(\mu)=0$; so (d) says $T(h)=0$, which is
(a).
\end{proof}

\begin{corollary}\label{cor:classical-trivial}
Let $K$ be a commutative ring with characteristic $\operatorname{char}K$, $V$ a $K$-module, $d\in\N$
and $T\colon V^d\to K$ a $d$-linear form.
\begin{enumerate}[label=(\alph*)]
\item $T$ is $0$-classical if and only if $T(h)=0$ for every $h\in V^d$.
\item If $p\in\N$ and $d<p$, then $T$ is $p$-classical.
\item Assume that $\operatorname{char}K=0$ or $d<\operatorname{char}K$. Let $M\in\N$, let
$k_0,\dots,k_{M-1}\in\N$ with $k_i<d$ for every $i\in\nset M$, and let $S_i$ be a $k_i$-linear form
on $V$ for every $i\in\nset M$. If $\operatorname{char}K\ne0$, then $T$ is
$(\operatorname{char}K)$-classical and $S_i$ is $(\operatorname{char}K)$-classical for every
$i\in\nset M$.
\end{enumerate}
\end{corollary}

Clause (c) of \cref{thm:symmetric} has content only when $0<\operatorname{char}K\le d$: for
$\operatorname{char}K=0$ its hypothesis $\operatorname{char}K\ne0$ fails, and for
$\operatorname{char}K>d$, by (c), its hypothesis and its conclusion hold for every $T$ and every
family of forms $S_i$ of orders $k_i<d$.

\begin{proof}
(a) The empty set has $0$ elements, and the condition $h_i=h_j$ for all $i,j$ in it holds for every
$h$; so a $0$-classical form vanishes at every $h$. The converse is clear. (b) A subset of $\nset d$
has at most $d<p$ elements, so the condition of \cref{def:classical} concerns no set $A$. (c) If
$\operatorname{char}K\ne0$, then $d<\operatorname{char}K$ and $k_i<d<\operatorname{char}K$, and (b)
with $p=\operatorname{char}K$ applies to $T$ and to every $S_i$.
\end{proof}

\begin{corollary}\label{cor:few-products}
For every $d\in\N$ there is $C\in\N$ with the following property. Let $K$, $V$, $T$ and $r$ satisfy
the hypotheses of \cref{thm:symmetric}. Then there are $m$, $M$, $\ell_0,\dots,\ell_{m-1}$,
$k_0,\dots,k_{M-1}$, $S_0,\dots,S_{M-1}$ and $c$ as in \cref{thm:symmetric} that satisfy (a) to
(d) of \cref{thm:symmetric}, and a finite set $\mathcal M$ of maps $\mu\colon\nset M\to\N$ such that
$\card{\mathcal M}\le(M+1)^{\fl{d/2}}\le\bigl(C(1+r)^C+1\bigr)^{\fl{d/2}}$,
$\sum_{i\in\nset M}\mu_ik_i=d$ for every $\mu\in\mathcal M$, $\mu\in\mathcal M$ for every $\mu$
with $c(\mu)\ne0$, and
\[
T(h)=\sum_{\mu\in\mathcal M}c(\mu)\,\Sym^\mu(S)(h)
\]
for every $h\in V^d$ with $\ell_t(h_j)=0$ for all $j\in\nset d$ and $t\in\nset m$.
\end{corollary}

Only concatenated products with $\sum_i\mu_ik_i=d$ occur, as in the condition
$m_1k_1+\dots+m_qk_q=s+1$ of the statement of Tao and Ziegler reported in \cref{sec:earlier}
\cite[Theorem~6.6 and (6.7), p.~24]{TaoZiegler2012}, and their number is polynomial in $r$.

\begin{proof}
Let $C$ be the constant of \cref{thm:symmetric} for $d$, and take $m$, $M$, $\ell$, $k$, $S$ and
$c$ from that theorem. Let $\mathcal M$ be the set of $\mu\in\{0,1,\dots,d\}^M$ with
$\sum_i\mu_ik_i=d$, and replace $c$ by the map that equals $c$ on $\mathcal M$ and $0$ elsewhere.
By \cref{lem:symprod}(c) and (f), $\Sym^\mu(S)(h)=0$ for every $\mu$ with $\sum_i\mu_ik_i\ne d$, so
this replacement changes no term of the sum in (d) of \cref{thm:symmetric}, and that sum equals the
sum over $\mathcal M$; (a) to (c) do not involve $c$. Since $k_i\ge2$, every $\mu\in\mathcal M$
satisfies $2\sum_i\mu_i\le\sum_i\mu_ik_i=d$, so $\sum_i\mu_i\le\fl{d/2}$, and
\cref{lem:count-bound} with $\Lambda=\nset M$, $D=\fl{d/2}$ and $E=d+1$ gives
$\card{\mathcal M}\le(M+1)^{\fl{d/2}}$. Finally $M\le C(1+r)^C$.
\end{proof}

\begin{corollary}\label{cor:tidor-identity}
Let $p$ be a prime, $n,r\in\N$, and let $P\colon\F_p^n\to\T$ and $T\colon(\F_p^n)^{p+r+1}\to\F_p$ be
maps with $\deg P\le p+r+1$ and $\cd hP(x)=\tcirc p\bigl(T(h)\bigr)$ for every
$h\in(\F_p^n)^{p+r+1}$ and every $x\in\F_p^n$. Let $v,y\in\F_p^n$ and $w\in(\F_p^n)^r$, and write
$v^{(p)}$ for the tuple of $p$ entries equal to $v$. Then
\begin{enumerate}[label=(\alph*)]
\item $T(v^{(p)},y,w)=T(y^{(p)},v,w)$;
\item $T(v^{(p)},y,w)=T(v,y^{(p)},w)$.
\end{enumerate}
\end{corollary}

With $k=p+r+1\ge p+1$, $h_1=v$, $h_2=y$ and $(h_3,\dots,h_{k-p+1})=w$, (b) is the identity in
Tidor's definition of non-classical symmetric multilinear forms reported in \cref{sec:intro}
\cite[Definition~3.1, p.~6]{Tidor2022}, and Tidor states that the iterated difference of every
non-classical polynomial of degree at most $k$ satisfies it \cite[Proposition~3.4, p.~7]{Tidor2022};
we do not claim \cref{cor:tidor-identity} as new. The map $T$ is multilinear and symmetric by
\cref{lem:top-forms}(d).

\begin{proof}
(a) Since $\deg P\le(r+1)+p$, \cref{lem:mult-p}(d) with $r+1$ in place of $r$ and the hypothesis
give, for all $u,z\in\F_p^n$, $\cd{(u,z,w)}(pP)(0)=-\cd{(u^{(p)},z,w)}P(0)=-\tcirc
p\bigl(T(u^{(p)},z,w)\bigr)$. The tuple $(y,v,w)$ is $(v,y,w)$ composed with the transposition of
the first two positions, so \cref{lem:differences}(c) gives $\cd{(y,v,w)}(pP)(0)=
\cd{(v,y,w)}(pP)(0)$. Hence $\tcirc p(T(y^{(p)},v,w))=\tcirc p(T(v^{(p)},y,w))$, and injectivity of
$\tcirc p$ (\cref{lem:top-forms}(b)) gives (a). (b) The tuple $(y^{(p)},v,w)$ is $(v,y^{(p)},w)$
composed with the cyclic permutation of the first $p+1$ positions that moves position $p$ to
position $0$, so $T(y^{(p)},v,w)=T(v,y^{(p)},w)$ by the symmetry of $T$ in \cref{lem:top-forms}(d),
and (a) gives (b).
\end{proof}

\subsection{Earlier work}\label{sec:earlier}

\paragraph{Tao and Ziegler.} For \cref{thm:symmetric} the earlier result is Theorem~6.6 of Tao and
Ziegler \cite[p.~24]{TaoZiegler2012} with their Theorem~1.20 \cite[p.~7]{TaoZiegler2012}, which
together are unconditional: for each fixed field $\F_p$, on finite-dimensional spaces, for orders
at least $3$ and without bounds, they treat classical forms whose bias is bounded below in place of
the partition rank. In the form of their Theorem~6.6 together with their Theorem~1.20, let $s\ge2$, let $V$ be a limit
finite-dimensional vector space over the fixed field $\F_p$, and let $T$ be a classical symmetric
$(s+1)$-linear form on $V$ whose bias $\lvert\mathbb E_{h}e(\tcirc p(T(h)))\rvert$ is bounded below.
Then there is a subspace $V'$ of bounded index such that on $(V')^{s+1}$ the form $T$ is an
$\F_p$-linear combination of a bounded number of expressions
$\operatorname{Sym}^{m_1}(S_1)\ast\dots\ast\operatorname{Sym}^{m_q}(S_q)$ with $m_i\ge1$,
$2\le k_i<s+1$, $m_1k_1+\dots+m_qk_q=s+1$ and classical symmetric $k_i$-linear forms $S_i$ on $V'$
\cite[Theorem~6.6 and (6.7), p.~24]{TaoZiegler2012}. The statement is formulated with ultralimits,
it gives no bounds, and its constants depend on the fixed field. For
\cref{thm:polynomial} the earlier result is their Theorem~1.20 with Conjecture~1.18
\cite[p.~7]{TaoZiegler2012}, stated above: for each fixed $p$ and without bounds, with a lower bound
on the Gowers norm of $e(P)$ in place of the partition rank. For \cref{thm:quartic-forms} the
earlier result is again their Theorem~6.6 with their Theorem~1.20 \cite[Theorem~6.6, p.~24, and
Theorem~1.20, p.~7]{TaoZiegler2012}: for each fixed field $\F_p$, on finite-dimensional spaces and
without bounds, for classical forms whose bias is bounded below in place of the partition rank.
For \cref{thm:quartic-polynomial} it is their Theorem~1.20 with Conjecture~1.18
\cite[p.~7]{TaoZiegler2012}: for each fixed $p$ and without bounds, with a lower bound on the
Gowers norm of $e(P)$ in place of the partition rank. The concatenated symmetric products
$\Sym^\mu(S)$ of \cref{def:symprod} are defined for arbitrary multilinear forms over a commutative
ring, as a sum over set partitions with labelled blocks.

\paragraph{Cases that we do not claim as new.} We do not claim as new the qualitative content of
\cref{thm:symmetric} for classical forms of order at least $3$, nor that of \cref{thm:quartic-forms}
for classical forms, over a fixed field $\F_p$ on finite-dimensional spaces, in view of the report
of Lovett's Theorem~1.7(i) in \cref{sec:intro} and of Theorem~6.6 of Tao and Ziegler with their
Theorem~1.20 above.

Over $\F_2$ on finite-dimensional spaces, we do not claim \cref{thm:quartic-forms} as new. This is
the case of Yang's Proposition~7.2 \cite[Proposition~7.2, p.~25]{Yang2026LowChar}, reported, together
with its proof, in the paragraph on Yang below. \Cref{thm:quartic-polynomial} excludes $p=2$: degree $4$ over $\F_2$
is the case of Yang's Theorem~7.4, with the bound $23R/3+1$ \cite[Theorem~7.4,
pp.~26--27]{Yang2026LowChar}, and \cref{thm:quartic-polynomial} does not cover it.

For the order $d=p$ over the fields $\F_p$, we do not claim this case of \cref{thm:symmetric} for
classical $T$ as new. Lampert's Corollary~2.1 states that for a form $f$ of degree $p$ over a
finite field of characteristic $p$ there are $C$ and $D$, depending on the
degree, such that if every partial derivative $\partial f/\partial x_i$ lies in the ideal generated
by forms $g_1,\dots,g_s$ of positive degree less than $p$, then the Schmidt rank of $f$ is at most
$Cs^D$ \cite[Corollary~2.1, p.~4]{Lampert2023}.

For polynomials of degree $d+1=p$ we do not claim this case of \cref{thm:polynomial} as new, for
classical or non-classical $P$. Lampert's Theorem~1.9 states that a polynomial $f$ of degree $p$
over a finite field $\F$ of characteristic $p$ with $\lVert\chi\circ f\rVert_{U^p}\ge\card\F^{-t}$,
for a non-trivial additive character $\chi$, has Schmidt rank at most $A(1+t)^B$, with $A$ and $B$
depending on $p$ \cite[Theorem~1.9, p.~3]{Lampert2023}. The Schmidt rank is defined for forms
\cite[Definition~1.1, p.~1]{Lampert2023}, and here it is that of the degree-$p$ part of $f$. His
hypothesis is a lower bound on the Gowers norm of $\chi\circ f$ in place of the partition rank, his
conclusion bounds the Schmidt rank of the degree-$p$ part in place of the number of polynomials,
and his bound is polynomial too. The step from the Schmidt rank to a representation of $f$ as a
function of polynomials of lower degree is not written in that paper. For degree below the
characteristic Lampert restates the corresponding polynomial bound as a theorem of
Mili\'cevi\'c \cite[Theorem~1.8, p.~3]{Lampert2023}. For non-classical polynomials on
$V=\F_p^n$, Tao and Ziegler give the normal form
$P(x)=\alpha+\sum c_{i_1,\dots,i_n,j}\lvert x_1\rvert^{i_1}\cdots\lvert x_n\rvert^{i_n}/p^{j+1}
\bmod 1$ of a polynomial into $\T$ of degree at most $D$, with $\alpha\in\T$, coefficients in
$\{0,1,\dots,p-1\}$, $\lvert\cdot\rvert$ the map from $\F_p$ to $\{0,1,\dots,p-1\}$, and the sum over
$0\le i_k<p$, $j\ge0$ and $0<i_1+\dots+i_n\le D-j(p-1)$ \cite[Lemma~1.7(iii), p.~3]{TaoZiegler2012},
and they state that multiplication by $p$ maps polynomials of degree at most $D$ to polynomials of
degree at most $\max(D-p+1,0)$ \cite[Lemma~1.7(v), p.~3]{TaoZiegler2012}. Berger, Sah, Sawhney and
Tidor state that for every non-classical polynomial $P$ of degree at most $p$ there are a hyperplane
$U$, a classical polynomial $Q$ of degree at most $p$ and $\alpha\in\T$ with
$P(x)=\alpha+\lvert Q(x)\rvert/p$ for every $x\in U$ \cite[Proposition~3.1, p.~3]{BergerSahSawhneyTidor2022}.

This paper does not derive the cases above from the cited works: the proofs of
\cref{thm:symmetric,thm:polynomial,thm:quartic-forms} treat them together with all other cases.

\paragraph{Uniformity in the prime.} For \cref{thm:polynomial} the uniformity of $C$ in $p$ is not
a separate contribution. Green and Tao prove the case $\card\F>d+1\ge2$ of the inverse conjecture for
polynomials of degree $d+1$ by writing $P(x)=\partial^{d+1}P(x,\dots,x)/(d+1)!+Q(x)$ with $Q$ of
lower degree and applying their bias theorem to $\partial^{d+1}P$
\cite[Proposition~6.1, p.~17]{GreenTao2009}. Janzer deduces his Theorem~1.5 from his
Theorem~1.10 in the same way: for a polynomial $P$ of degree $d<\operatorname{char}\F$ he writes
$P(x)=T(x,\dots,x)/d!+W(x)$, where $T$ is the $d$-th iterated derivative of $P$ and $W$ has degree
at most $d-1$, and evaluates a partition rank decomposition of $T$ on the diagonal, so that $P-W$
is a sum of products of two polynomials of degree at most $d-1$ \cite[pp.~4--5]{Janzer2020}. Chen
and Ye use the identity $(\mathcal PH)(x,\dots,x)=d!\,H(x)$ for the polarisation $\mathcal PH$ of a form $H$ of
degree $d$ to bound the strength of $H$ by the partition rank of $\mathcal PH$ whenever $d!$ is invertible
\cite[(22), p.~15]{ChenYe2026}. \Cref{cor:large-char} carries out the same route for maps into
$\T$, for every $p>d+1$, with at most $2R+1$ polynomials, and \cref{prop:large-char} is its case
$d=3$ with the bound of \cref{thm:quartic-polynomial}; we do not claim \cref{cor:large-char} as
new. For fixed $d$ the high-characteristic route leaves only the primes
$p\le d+1$, and what \cref{thm:polynomial} adds there is a bound polynomial in $R$
for every prime $p<d+1$, outside the small cases in which Yang's linear bounds are better; the case $p=d+1$ is one that we do not claim as new. In \cref{thm:quartic-polynomial}, where
$d=3$, the primes $p\ge5$ lie in the high-characteristic range above, where
\cref{cor:large-char}(b) gives the bound $2R+1$; what \cref{thm:quartic-polynomial} adds is a bound
linear in $R$ for $d=3$ and $p=3$. For \cref{thm:symmetric} the uniformity is content within each
characteristic: the constant is the same for all fields of a given characteristic, infinite fields
included, and for vector spaces of any dimension.

\paragraph{Yang.} Yang proved linear bounds in small cases of \cref{thm:symmetric,thm:polynomial}
\cite{Yang2026LowChar}. For \cref{thm:polynomial} his Theorems~6.2(i) and~6.3(ii) bound the number
of non-classical polynomials of degree at most $2$ needed to express a polynomial $P$ of degree at
most $3$ over $\F_2$ and over $\F_3$ by $2\tau(T_P)+1$, where $T_P$ is the trilinear form given by
the third iterated difference of $P$ and $\tau(T_P)$ the least codimension of a subspace on whose
cube $T_P$ vanishes, and $\tau\le\mathrm{sr}=\mathrm{pr}$ for trilinear forms, where $\mathrm{sr}$
and $\mathrm{pr}$ denote the slice rank and the partition rank
\cite[Theorems~6.2(i) and~6.3(ii), p.~23, and pp.~6--7]{Yang2026LowChar}; for $P$ of degree at
most $4$ over $\F_2$ his Theorem~7.4 gives the bound $23R/3+1$ in terms of the partition rank $R$
of $T_P$ \cite[Theorem~7.4, pp.~26--27]{Yang2026LowChar}. His three theorems are stated for
normalised $P$, with values in $2^{-3}\Z/\Z$, with $P(0)=0$ and with values in $2^{-4}\Z/\Z$
respectively, and his rank is the least number of non-classical polynomials of lower degree of
which $P$ is a function, with constants at no cost \cite[Definition~2.5, p.~7]{Yang2026LowChar}.
His cases are degree at most $3$ over $\F_2$ and $\F_3$ and degree at most $4$ over $\F_2$, that
is $d=2$ with $p\in\{2,3\}$ and $d=3$ with $p=2$ in \cref{thm:polynomial}, with the bounds $2R+1$
and $23R/3+1$. For \cref{thm:symmetric}, his
Proposition~7.2 treats $d=4$ over $\F_2$ on the spaces $\F_2^n$: a symmetric $4$-linear form with a
partition rank decomposition of length $r$ is, on a subspace of codimension at most $11r/3$ (the common kernel of at most $11r/3$ linear
forms), an
$\F_2$-linear combination of the forms
$B_i(x,y)B_i(z,w)+B_i(x,z)B_i(y,w)+B_i(x,w)B_i(y,z)$ and of the sums of $B_i(\cdot,\cdot)B_j(\cdot,
\cdot)$ over the six ordered pairings of $(x,y,z,w)$, for at most $r/3$ alternating bilinear forms
$B_i$ on that subspace \cite[Proposition~7.2, p.~25]{Yang2026LowChar}, with the bound on the
codimension in his Theorem~7.4 \cite[p.~26]{Yang2026LowChar}. In the form of his statement, the
decomposition of the symmetric $4$-linear form $T$ on $V$ consists of $l$ terms of type $1|3$ and
$m$ terms of type $2|2$, and the conclusion is a subspace $U$ of codimension $k\le l+10m/3+t$,
that is the common kernel of at most $l+10m/3+t$ linear forms on the finite-dimensional space $V$,
together with alternating bilinear forms $B_1,\dots,B_t$ on $U$ with $3t\le m$ and symmetric
coefficients $c_{ij}=c_{ji}\in\F_2$ such that $T$ is on $U^4$ the combination (7.2) of these forms
\cite[Proposition~7.2 and (7.2), p.~25]{Yang2026LowChar}. In his proof the terms of type $1|3$ cost
codimension at most $l$; the transposition $(12)$ and, by his Lemma~7.1, the cycle $(1234)$ then
cost codimension at most $10m/3$, so that on a subspace of codimension at most $l+10m/3$ a
component of $T$ is $\sum_{i,j}c_{ij}B_i(x,y)B_j(z,w)$ with $c_{ij}=c_{ji}$ and a basis
$B_1,\dots,B_t$ of symmetric bilinear forms with $3t\le m$; only then does he restrict to the common
kernel of the maps $x\mapsto B_i(x,x)$, at the cost of at most $t$ further codimensions
\cite[Lemma~7.1, p.~24, and proof of Proposition~7.2, pp.~25--26]{Yang2026LowChar}. The
elimination steps are his as well. His Lemma~7.1 states that if $4$-linear forms $A,B,C$ over $\F_2$
of flattening ranks $a$, $b$ and $c$ along the three pairings satisfy $A+B+C=0$, then they vanish
on a subspace of codimension at most $a+b+c$, and its proof contracts the first slot at a vector,
writes the three contracted forms with linearly independent linear factors and passes to the
common kernel of these factors, which lowers the sum of the flattening ranks by at least the
number of new linear forms \cite[Lemma~7.1 and its proof, pp.~24--25]{Yang2026LowChar}; for the
transposition $(12)$ his proof of Proposition~7.2 contracts the third slot, which $(12)$ fixes, in
the same way, at a total cost of at most $2a+b+c$ \cite[proof of Proposition~7.2,
p.~25]{Yang2026LowChar}. \Cref{prop:three-pairings,prop:transposition} carry out these two
eliminations over an arbitrary field and on an arbitrary vector space, and the proof of
\cref{prop:equivariant-kernel} uses the same two symmetries, a transposition and a cycle of length
four, and arrives at the same count. The linear bounds in these cases are
Yang's, and in these cases his bounds are better than those of
\cref{thm:symmetric,thm:polynomial}; the general degree, the general characteristic and the
polynomial bounds are those of the present theorems. In Section~9, item~(2), Yang lists among the problems that remain open
``extending linear-cost non-classical integration to $d = 4$, $p = 3$'', and the same for $d=5$,
$p=2$, where his $d$ is the degree of the polynomial \cite[Section~9, item~(2),
p.~32]{Yang2026LowChar}. For degree $4$ over $\F_3$, \cref{thm:quartic-polynomial} gives a bound
linear in $R$, $3q\le31R+3$, on the number of polynomials of degree at most $3$ of which $P$ is a
function, and so answers this question in that form. For degree $5$ over $\F_2$,
\cref{thm:polynomial} gives the bound $m\le C(1+R)^C$, polynomial in $R$.
Over $\F_2$, Yang's Theorem~7.4 also describes the representation of $P$, with at most one
non-classical divided-square term and at most $\lfloor t/2\rfloor$ classical quadratic products on
a subspace, with $3t\le r$ for a partition rank decomposition of length $r$, and bounds his algebraic-atom rank \cite[Theorem~7.4, pp.~26--27]{Yang2026LowChar},
and his Corollary~7.5 gives bounds in terms of the bias \cite[Corollary~7.5,
p.~27]{Yang2026LowChar}; \cref{thm:quartic-polynomial} states none of these and bounds only the number
of polynomials of which $P$ is a function. His Lemma~6.1 writes a polynomial $P$ on $\F_2^n$ as
$P(x)=P(\pi x)+\sum_{i=1}^k\lvert\ell_i(x)\rvert\,(\Delta_{v_i}P)(L_ix)$, where $\lvert\ell_i(x)\rvert\in\{0,1\}$, with a projection $\pi$
onto a subspace of codimension $k$, linear forms $\ell_i$ and vectors $v_i$ such that
$x=\pi x+\sum_i\ell_i(x)v_i$, and the partial sums $L_ix=\pi x+\sum_{j<i}\ell_j(x)v_j$
\cite[Lemma~6.1 and (6.1), pp.~21--22]{Yang2026LowChar}, and his Theorem~7.4 lifts its
representation from the subspace to $\F_2^n$ by this lemma \cite[proof of Theorem~7.4,
p.~27]{Yang2026LowChar}. Steps~3, 5 and~6 of the proof of \cref{prop:char-three} use the same
projection and partial sums over $\F_3$, where a linear form also takes the value $2$ and two
successive first differences are used for it.

\paragraph{Proof mechanisms.} Several steps of the proofs have precedents. In his quantitative
inverse theorem for $U^5$ and $U^6$ over $\F_2^n$, Mili\'cevi\'c shows that a multilinear form
$\varphi$ over $\F_2$ with a partition rank decomposition of length $r$ whose partitions lie in a
down-set has another such decomposition, with $O(r^{O(1)})$ terms, in which every factor is a
slice $x_I\mapsto\varphi(x_I,y_{[k]\setminus I})$ of $\varphi$ \cite[Proposition~28,
p.~16]{Milicevic2024U5U6}; the proof removes maximal sets one at a time
\cite[Claim~29, pp.~16--17]{Milicevic2024U5U6}, sorting the terms into those with the block $I$,
those with a block strictly containing $I$ and the others, and uses a change of basis for sums of
products $\beta_i(x_I)\gamma_i(x_J)$ \cite[Lemma~27, p.~15]{Milicevic2024U5U6}. His Lemma~26 concerns a vanishing linear
combination of two kinds of products: products of forms on the blocks of one partition, where every
nonzero linear combination of the forms on a block has partition rank large in terms of the number
of terms, and products each of which has a factor whose set of variables contains none of these
blocks; it states that the coefficients of the products of the first kind vanish
\cite[Lemma~26, pp.~14--15]{Milicevic2024U5U6}. The
proof of \cref{prop:symmetrise-block} also replaces factors by slices of $T$ and sorts the terms
into the same three kinds, and \cref{prop:cancellation} is formulated instead through linear
functionals that kill finitely many generators of bounded relative partition rank, with no
hypothesis of high rank. Karam proves, by a fragmentation technique, that a tensor of bounded
$\mathcal R_1$-rank and bounded $\mathcal R_2$-rank, for two families $\mathcal R_1,\mathcal R_2$
of partitions, has bounded rank with respect to the family of their least common refinements
\cite[Theorem~1.9, p.~7]{Karam2023}; under the hypothesis that the factors of the two
decompositions in the variables outside a maximal part $J$ are linearly independent, his
Proposition~2.5 places either side of an equality between an $\mathcal R_1$-rank decomposition and
an $\mathcal R_2$-rank decomposition in the span of explicitly described families of tensors
\cite[Proposition~2.5, pp.~13--14]{Karam2023}. In the proof of
their symmetric power rule Tao and Ziegler lift a classical polynomial to a polynomial into
$\Zm{p^{M+1}}$ and use a binomial coefficient of it in place of the quotient of a power by $m!$
\cite[Lemma~6.4 and its proof, pp.~21--23]{TaoZiegler2012}, and their identity (4.1) expresses the
iterated difference of a polynomial $P$ with one direction repeated $p$ times as minus an iterated
difference of $pP$ \cite[(4.1), p.~14]{TaoZiegler2012}, as in \cref{lem:mult-p}(d).

\paragraph{Inverse theorems in low characteristic.} Arisan's preprint \cite{Arisan2026Hexagon},
whose record is dated 17~December 2026 and whose text is dated 16~December 2026, states polynomial inverse theorems for the Gowers norms over $\F_p^n$ in every
characteristic, as correlation statements with constants depending on $p$ and $s$
\cite[Theorem~1.1, p.~1]{Arisan2026Hexagon}. It also states results on symmetric multilinear
forms with partition rank costs depending on $p$: its Corollary~13.2 concerns $d$-linear forms $M$
for which $\sigma M-M$ has bounded partition rank for every permutation $\sigma$
\cite[Corollary~13.2, p.~66]{Arisan2026Hexagon}, and its Proposition~14.2 lifts a form whose
compression, with one direction repeated $p$ times, is close in partition rank to a non-classical
symmetric form \cite[Proposition~14.2, p.~68]{Arisan2026Hexagon}. Its Lemma~14.1 states that if a
$p$-cycle supported on a set $A$ of $p$ slots of an $s$-linear form $F$ on $\F_p^n$, with $s>p$,
fixes $F$, then the form obtained by setting all arguments in $A$ equal to one variable is
multilinear, with partition rank at most a constant depending on $p$ and $s$ times that of $F$
\cite[Lemma~14.1, pp.~67--68]{Arisan2026Hexagon}. Its Proposition~9.1 describes the associated
graded pieces of a complex of equivariant cochains, filtered by products of forms on disjoint sets
of variables, as sums over orbits of patterns of tensor products of complexes attached to the
blocks \cite[Proposition~9.1, p.~36, with its proof on pp.~36--41]{Arisan2026Hexagon}, and its
abstract states that repeated factors give divided powers \cite[p.~1]{Arisan2026Hexagon}. An
earlier manuscript of Arisan \cite{Arisan2026U5U6}, dated 14~December 2026, states in its
Lemma~6 that if three tensors on $V^4$, each a sum of at most $r$ products across one of the three
matchings of the four slots, add up to $0$, then each of them vanishes on $W^4$ for a subspace $W$
of codimension $O(r)$ \cite[Lemma~6, p.~3]{Arisan2026U5U6}, and in its Proposition~11 that for $r$
bilinear forms on an $\F_p$-vector space $V$ there is a subspace $W$ of codimension $O(r)$ such that
bases of the span of the restricted forms and their transposes, placed on the ten pairs among five
copies of $W$, form a regular sequence \cite[Proposition~11, p.~19]{Arisan2026U5U6}. This paper
does not derive its theorems from these manuscripts and makes no statement about what follows from
them. We claim nothing for polynomial inverse bounds as such:
\cref{thm:symmetric,thm:quartic-forms} are structure statements for symmetric forms of bounded
partition rank, \cref{thm:polynomial,thm:quartic-polynomial} statements that a polynomial is a
function of few polynomials of lower degree, and none of them gives a correlation bound for bounded functions with a large Gowers norm. For small degrees there are
quantitative inverse theorems in low
characteristic: for $U^4$ over a fixed $\F_p$ by Tidor \cite[Theorem~1.3, p.~3]{Tidor2022}, and
for $U^4$ over $\F_p^n$ with constants that are fixed polynomials in $p$ by Green and Peluse
\cite[Theorem~1.1, p.~2]{GreenPeluse2026}. In the quantitative inverse theorem for $U^4$ of Gowers
and Mili\'cevi\'c the symmetrisation of trilinear forms divides by $6$ and is defined only for
$p\ge5$ \cite[pp.~92 and~103]{GowersMilicevic2017U4}, and Mili\'cevi\'c constructed $4$-linear
forms over $\F_2$ that are $3$-approximately symmetric and at partition rank distance at least of
order $n^{1/3}$ from every symmetric form \cite[Theorems~5 and~14, pp.~4 and~10]{Milicevic2023ApproxSym}.

\paragraph{What is new.} Outside the cases that we do not claim as new and the small cases in which Yang's linear bounds are better, the paper adds the following. \Cref{thm:symmetric} holds for every order $d$, over every field and on every vector
space, for forms $T$ that need not be classical, with a bound polynomial in the partition rank and
a constant that depends on $d$ only. \Cref{thm:polynomial} gives, for every degree $d+1$ and every
prime $p<d+1$, a bound polynomial in the partition rank. \Cref{thm:quartic-forms}
gives, over every field and on every vector space, for symmetric $4$-linear forms that need not be
classical, bounds linear in the numbers $l$ and $m$ of summands, $3k\le3l+10m$ and $3t\le m$, and
hence $3k\le10r$ and $3t\le r$ (\cref{cor:quartic-forms}), with symmetric bilinear forms defined on
$V$ and an invertible symmetric coefficient matrix; the case over $\F_2$ on finite-dimensional
spaces is Yang's, and his proof of Proposition~7.2 over $\F_2$, for symmetric forms that need not be
classical, already reaches the bound $3k\le3l+10m$ with symmetric bilinear forms and a symmetric
coefficient matrix before the final restriction to alternating forms, by the two symmetries and
the elimination steps used here \cite[Lemma~7.1 and proof of Proposition~7.2,
pp.~24--26]{Yang2026LowChar}, so that what is added is the extension of this argument to every
field and to every vector space. \Cref{thm:quartic-polynomial} gives, for $p=3$ and degree $4$, a
bound linear in $R$, which answers Yang's question of his Section~9, item~(2), in the form of the
number of polynomials. The four
theorems are proved directly from the partition rank decomposition, by the arguments outlined in \cref{sec:outline},
without bias, Gowers norms or the theorems cited in this section.

\subsection{Outline of the proofs}\label{sec:outline}

The proof of \cref{thm:symmetric} occupies \cref{sec:blocks,sec:symmetrise,sec:decomposition}. It
works over an arbitrary field and does not divide by any integer. Its objects are terms
$c\prod_{B\in P}f_B$, where $P$ is a partition of a set of indices and each factor $f_B$ is
multilinear on its block $B$ (\cref{def:term}), and expansions of $T$, finite families of terms
with at least two blocks whose values add up to $T$ on a set $W^d$ (\cref{def:expansion}); a
form of partition rank at most $r$ has relative partition rank at most $r$ on $\nset d$
(\cref{def:decomp,lem:decomp}), witnessed by an expansion with at most $r$ terms. The
weight $\wt(P)=\sum_{B\in P}(d+1)^{\card B}$ (\cref{def:weight}) decreases strictly when a block is
split into at least two blocks, and is bounded by $d(d+1)^d$ (\cref{lem:weight}). \Cref{sec:blocks}
develops these objects together with the span representative lemma (\cref{lem:span-reps}): a family
$u(y)$, $y\in Y$, in the span of $N$ vectors is recovered from at most $N$ of its members by linear
functionals. Every passage from the infinitely many values of a slicing point to finitely many uses
this lemma, and it keeps the counts polynomial.

\Cref{sec:symmetrise} studies the symmetrised products of forms indexed by a finite set
(\cref{def:symmetrised}), which give the concatenated symmetric products of \cref{def:symprod}
(\cref{lem:symprod}), and shows that in characteristic $p$ they are $p$-classical when the forms are symmetric,
$p$-classical and of order at least $2$ (\cref{lem:symprod-classical}), by counting the fixed points of a $p$-cycle acting on labelled
partitions (\cref{lem:fixed-points}). \Cref{prop:symmetrise-block} replaces the factor of every
term at a block $I$ by slices $x\mapsto T(\pw_I(x,y_l))$, corrected by the terms with a block
strictly containing $I$; these slices are symmetric on $I$ and inherit classicality from $T$, and
the remaining error terms are sliced into terms of smaller weight. Applied block by block from the
largest blocks down (\cref{prop:symmetrise-all}), and after the removal of singleton blocks at the
cost of linear forms (\cref{lem:singletons}), this gives an expansion all of whose factors are
symmetric and in the class of $T$, with polynomially many terms. The cancellation lemma
(\cref{prop:cancellation}) turns a vanishing sum of terms into polynomially many generators of
bounded relative partition rank (\cref{def:decomp}) such that every family of linear functionals on
the blocks that kills the generators kills the coefficient sum of the terms whose partition is a given partition of maximal weight.

\Cref{sec:decomposition} applies the cancellation lemma to the relations $T(h)-T(h\circ\sigma)=0$ for
all permutations $\sigma$ of $\nset d$ (\cref{prop:top-weight}). After the factors of top weight are
reduced modulo the span of the generators, the coefficients of the labelled partitions become
invariant under permutations; by \cref{lem:relabel,lem:coeff-collect} the part of top weight is
then a linear combination of symmetrised products of forms of lower order, and the rest is an
expansion of smaller weight. \Cref{thm:decomposition-weight} iterates this over the weight; the
number of steps depends on $d$ only and each step enlarges every count polynomially
(\cref{lem:bounds}). This gives the decomposition theorem (\cref{thm:decomposition}), of which
\cref{thm:symmetric} is the case of an empty initial set of linear forms and $N=r$
(\cref{sec:proof-A}).

The proof of \cref{thm:polynomial} occupies \cref{sec:differences,sec:binomial,sec:structure} and
is an induction on the degree that descends by $p-1$ at each step. \Cref{sec:differences} develops
the calculus of iterated and mixed differences (\cref{lem:differences}) and the top form
$\topf_p(P,k)$ of a map into $\T$ (\cref{def:topform,lem:top-forms}). For a prime $p$ and a map on an $\F_p$-vector
space, multiplication by $p$ sends a map of degree at most $D$ to a map of degree at most $D\tm(p-1)$, and for $\deg P\le r+p$ the iterated difference of $pP$ in the directions
$(v,w_0,\dots,w_{r-1})$ is minus the iterated difference of $P$ in the directions
$(v,\dots,v,w_0,\dots,w_{r-1})$ with $v$ repeated $p$ times (\cref{lem:mult-p}). The section ends with the $p$-adic degree of
integer-valued maps (\cref{def:padic,lem:padic,lem:padic-base}), an expansion of the mixed
differences of a product of binomial coefficients (\cref{lem:cube-expansion}) and a valuation
estimate (\cref{lem:val-choose,lem:val-product,cor:padic-product}). \Cref{sec:binomial} studies
binomial terms $Q(x)=\cdiv pe\bigl(\prod_i\binom{R_i(x)}{m_i}\bigr)$ (\cref{def:binterm}).
\Cref{prop:binomial-top} computes their iterated differences of order $\db(Q)=\sum_im_is_i+
(e\tm1)(p-1)$ exactly, as a sum over set partitions with labelled blocks; hence a valid binomial term
has degree at most $\db(Q)$, its top form has bounded relative partition rank, and dividing it by
$p$ raises the degree bound by $p-1$ (\cref{lem:binomial-terms}), while a valid binomial term
$Q=(M,R,s,m,e)$ is determined by the values of $M$ maps of degree at most $\db(Q)\tm1$
(\cref{prop:lower-factors}). A
multilinear, symmetric and $p$-classical form $g$ on $(\F_p^n)^k$ is integrated: there is a map
$R\colon\F_p^n\to\Z$ of $p$-adic degree at most $k$ with $\cd h(\cdiv p1\circ R)(x)=\tcirc p(g(h))$
(\cref{prop:integration}), and the classical case
(\cref{prop:classical}) combines this with the decomposition theorem: if the top form has bounded relative partition
rank and is classical on the kernel of a set of linear forms, then $P$ is, on the kernel of polynomially many linear
forms, the sum of a polynomial of lower degree and an integer combination of polynomially many
binomial terms. In \cref{sec:structure}, putting one vector into $p$ slots of a symmetric
multilinear form over $\F_p$ gives a multilinear form, and this contraction preserves bounded
relative partition rank on the kernel of polynomially many linear forms (\cref{prop:contraction}).
The structure theorem (\cref{thm:structure}) is proved by induction on the degree $E$: for $E<p$
the classical case applies; for $E=r+p$ the induction hypothesis applied to $pP$, whose top form is
minus the contraction of that of $P$, yields binomial terms that are divided by $p$ and subtracted
from $P$, and the remainder has a top form that is classical on a kernel, so that the classical
case applies to it. Finally \cref{prop:function-of-structure} passes from the kernel to the whole
space: with a projection onto the kernel and the iterated Newton formula, $P$ is a function of the
values of $\tcirc p\circ\ell$ for the linear forms $\ell$, of iterated differences of $P$ of
positive order composed with the projection, and of the polynomial of lower degree and the maps
of lower degree attached to the binomial terms, composed with the projection, with polynomially many inputs. This proves \cref{thm:polynomial} (\cref{sec:proof-B}).

The proofs of \cref{thm:quartic-forms,thm:quartic-polynomial} occupy \cref{sec:linear} and use from
the preceding sections only the definitions of \cref{sec:defs-main} and \cref{def:mixeddiff},
\cref{lem:differences} and \cref{lem:top-forms}(b). For \cref{thm:quartic-forms}, on the
common kernel $W$ of one linear form for each summand whose block has one or three elements
(\cref{lem:summands}) these summands vanish, and $T$ is a sum $A+B+C$ of three maps of flattening
rank at most $a$, $b$ and $c$ along the three pairings of $\nset4$
(\cref{def:pairings,def:flattening-rank}), with $a+b+c=m$. The transposition $\tau_s$ and the rotation $\tau_r$ of $\nset4$ give relations among these
maps, which turn, through the reduction lemma (\cref{lem:reduction}), into identities on a common
kernel: \cref{prop:transposition} treats the transposition at a cost of at most $2a+b+c$ linear
forms, and \cref{prop:three-pairings} then treats the rotation at a further cost of at most
$2a+2b+2c$. On that kernel the map $A$ is invariant under the exchange of its first
two arguments and under the exchange of the two pairs of arguments, and
\cref{prop:symmetric-flattening} writes it with symmetric bilinear forms and an invertible symmetric
matrix, with $t$ at most each of $a$, $b$ and $c$ by \cref{prop:symmetric-flattening}(d), so that $3t\le m$
(\cref{prop:equivariant-kernel}). Putting the
smallest of the three pairing classes first gives $2a\le b+c$, which is exactly
$3(4a+3b+3c)\le10m$. For \cref{thm:quartic-polynomial}, the map $T$ is a symmetric $4$-linear form
(\cref{lem:quartic-top-form}). For $p\ge5$ the number $24$ is invertible in $\F_p$
(\cref{lem:twenty-four}), the map $P-\tcirc p\circ F_0$ with $F_0(y)=24^{-1}T(y,y,y,y)$ has degree
at most $3$ (\cref{cor:diagonal-permutations}), and $P$ is a function of it and of the diagonals of
the factors of a partition rank decomposition (\cref{prop:large-char}). For $p=3$, where $24=0$ in
$\F_3$, \cref{thm:quartic-forms} gives the three-pairing expression on a common kernel,
\cref{lem:char-three-integral} integrates it there by $F_0(y)=2\sum_{i,j}c_{ij}B_i(y,y)B_j(y,y)$,
and with a projection onto the kernel (\cref{lem:projection-tuple}) three factors for each linear
form pass from the kernel to the whole space, since a linear form takes only the values $0,1,2$
(\cref{prop:char-three}).

\paragraph{Formal verification.}
The definitions and numbered statements of
\cref{sec:defs,sec:blocks,sec:symmetrise,sec:decomposition,sec:differences,sec:binomial,sec:structure},
apart from \cref{cor:singletons-one}, and \cref{thm:symmetric,thm:polynomial} are formalised in
Lean~4 with Mathlib in batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0055}{\texttt{B0055}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, where
\cref{thm:symmetric,thm:polynomial} are the results \texttt{R0116} and \texttt{R0117}, with
statements \texttt{Statements.SymmetrisedProducts} and
\texttt{Statements.NonclassicalPolynomialRank}. The numbered statements of \cref{sec:linear} and
\cref{thm:quartic-forms,thm:quartic-polynomial} are formalised in batch
\href{https://github.com/clareLab/math/tree/\revlin/batches/B0066}{\texttt{B0066}} of the same
repository at commit
\href{https://github.com/clareLab/math/tree/\revlin}{\texttt{\StrLeft{\revlin}{8}}}, where
\cref{thm:quartic-forms,thm:quartic-polynomial} are the results \texttt{R0141} and \texttt{R0142},
with statements \texttt{Statements.QuarticSymmetricDecomposition} and
\texttt{Statements.QuarticRankBound}. The other numbered statements are proved in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0013/lean}{\texttt{papers/P0013/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0013/lean-linear}{\texttt{papers/P0013/lean-linear}}
of the repository of this paper \cite{li2026math}, which import these batches. \Cref{app:lean}
lists the declarations and files of every numbered statement.

\section{Notation and definitions}\label{sec:defs}

This section fixes the conventions of the paper and defines the objects in the statements of
\cref{thm:symmetric,thm:polynomial,thm:quartic-forms,thm:quartic-polynomial} and the objects on which their proofs are built. Further
auxiliary objects are defined where they are used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$; tuples
and coordinates are indexed from $0$. For $a,b\in\N$ we write $a\tm b=\max(a-b,0)$ for truncated
subtraction and $\fl{a/b}$ for the quotient of $a$ by $b$ in $\N$, with $\fl{a/0}=0$; where
$b\le a$ is evident we write $a-b$. The cardinality of a finite set $A$ is $\card A$. For
$p\in\N$ we write $\Zm p$ for the ring of integers modulo $p$, so that $\Zm0=\Z$, and
$\F_p=\Zm p$ when $p$ is prime. For $a\in\Zm p$, $\val(a)\in\N$ is the representative of $a$ in
$\{0,1,\dots,p-1\}$ if $p\ge1$, and $\val(a)=\abs a$ if $p=0$. For an integer $q$,
$q\bmod p\in\Zm p$ is its image; where a natural number is required, as an index or an exponent,
$q\bmod p$ stands for $\val(q\bmod p)$. For a real number $y$ we put $y/0=0$. An empty sum is $0$
and an empty product is $1$.

For a set $X$ and $d\in\N$, $X^d$ is the set of maps $\nset d\to X$, and we write
$h=(h_0,\dots,h_{d-1})$ for its elements. More generally, for a set $A$, $X^A$ is the set of
maps $A\to X$, and for $h\in X^d$ and $A\subseteq\nset d$ we write $\res hA\in X^A$ for the
restriction of $h$ to $A$. For a subset $W\subseteq X$, $h\in W^d$ means $h_i\in W$ for every
$i\in\nset d$. For $h\in X^d$, $i\in\nset d$ and $v\in X$, $\upd hiv$ is the tuple equal to $h$
except at $i$, where it is $v$. For $I\subseteq\nset d$ and $x,y\in X^d$, $\pw_I(x,y)$ is the tuple
with $\pw_I(x,y)_i=x_i$ for $i\in I$ and $\pw_I(x,y)_i=y_i$ for $i\notin I$. For $v\in X$ we also
write $\pw_I(v,y)$ for $\pw_I(x,y)$ with $x$ the constant tuple with all entries $v$. For $d'\in\N$, a map
$\kappa\colon\nset d\to\nset{d'}$ and $h\in X^{d'}$ we write $h\circ\kappa\in X^d$ for the tuple
with $(h\circ\kappa)_i=h_{\kappa(i)}$; in particular a permutation $\sigma$ of $\nset d$ acts on
tuples by $(h\circ\sigma)_i=h_{\sigma(i)}$. A permutation $\sigma$ acts on subsets by
$\sigma(B)=\{\sigma(i):i\in B\}$, so that $\sigma^{-1}(B)=\{\sigma^{-1}(i):i\in B\}$. For a map
$\varphi\colon X\to Y$ and $h\in X^d$ we write $\varphi\circ h=(\varphi(h_0),\dots,\varphi(h_{d-1}))
\in Y^d$. For a finite set $B\subseteq\nset d$ with $\card B=s$,
$e_B\colon\nset s\to\nset d$ is the increasing enumeration of $B$, so that
$B=\{e_B(0)<e_B(1)<\dots<e_B(s-1)\}$.

Subsets of the index set $\nset d$ are called \emph{blocks}, and a \emph{partition} of a set
$J\subseteq\nset d$ is a finite set of nonempty, pairwise disjoint blocks with union $J$
(\cref{def:partition}). A \emph{labelling} attaches to each block a label or no label
(\cref{def:labelling}); a set partition of $\nset d$ with labelled blocks is a labelling whose
labelled blocks form a partition of $\nset d$.

We write $\T=\R/\Z$ for the circle group, and for $p\in\N$, $\tcirc p\colon\Zm p\to\T$ is the map
sending $a$ to the class of $\val(a)/p$ modulo $\Z$, the zero map for $p=0$ (\cref{def:circle}). For abelian groups $G,H$, a map $P\colon G\to H$,
a tuple $h\in G^k$ and $x\in G$, $\cd hP(x)$ is the iterated difference of
\cref{def:cubediff}; for $v\in G$, $\cd vP(x)=P(x+v)-P(x)$ is the difference in the direction $v$
and $\cd v^nP$ its $n$-th iterate; for $k=1$ and $h=(v)$ the two notations agree by
\cref{lem:differences}(a) and (c). Two further difference notations occur: $\md hAP$, with a block
$A\subseteq\nset k$ as subscript and the tuple $h$ as superscript, is the mixed difference of
\cref{def:mixeddiff}, and $\cd u^bP$, with a tuple $u\in G^m$ as subscript and a tuple $b\in\N^m$ of
exponents as superscript, is the iterated difference along a tuple of \cref{def:iterated-diff}.
Thus a subscript tuple without superscript always denotes \cref{def:cubediff}, a subscript element
of $G$ with a superscript $n\in\N$ an iterate in one direction, and a superscript tuple of exponents
\cref{def:iterated-diff}.

\subsection{The objects of the main theorems}\label{sec:defs-main}

In this subsection $K$ is a commutative ring and $V$ a $K$-module. A \emph{$k$-linear form} on
$V$ is a $K$-multilinear map $S\colon V^k\to K$, and for a finite set $A$ a multilinear form on
$V^A$ is a $K$-multilinear map $V^A\to K$. A $k$-linear form $S$ is \emph{symmetric} if
$S(z\circ\tau)=S(z)$ for every permutation $\tau$ of $\nset k$ and every $z\in V^k$.

\begin{definition}[block value]\label{def:blockval}
Let $d,k\in\N$, $S\colon V^k\to K$ a $k$-linear form, $B\subseteq\nset d$ and $h\in V^d$. If
$\card B=k$, then
\[
\blk SB(h)=S\bigl(h_{e_B(0)},h_{e_B(1)},\dots,h_{e_B(k-1)}\bigr),
\]
and if $\card B\ne k$, then $\blk SB(h)=0$.
\end{definition}

\begin{definition}[concatenated symmetric products]\label{def:symprod}
Let $d,M\in\N$, $k\colon\nset M\to\N$, and for every $i\in\nset M$ let $S_i\colon V^{k_i}\to K$ be
a $k_i$-linear form. For $\mu\colon\nset M\to\N$ and $h\in V^d$,
\[
\Sym^{\mu}(S)(h)=\sum_{\pi}\ \sum_{l}\ \prod_{B\in\pi}\blk{S_{l(B)}}{B}(h),
\]
where $\pi$ runs over the set partitions of $\nset d$ into nonempty blocks and $l\colon\pi\to\nset
M$ runs over the maps with $\card{\{B\in\pi : l(B)=i\}}=\mu_i$ for every $i\in\nset M$. We call
$\Sym^\mu(S)$ the \emph{concatenation} of the symmetric products $\Sym^{\mu_0}(S_0),\dots,
\Sym^{\mu_{M-1}}(S_{M-1})$; this is a name for the sum $\Sym^\mu(S)$ only, and no separate
meaning is given to a single symbol $\Sym^{\mu_i}(S_i)$, in particular for $\mu_i=0$ or for
$k_i=0$.
\end{definition}

There is no normalising factor in \cref{def:symprod}.

\begin{definition}[partition rank at most $r$]\label{def:prank}
Let $d,r\in\N$ and let $T\colon V^d\to K$ be a map. Then $T$ has \emph{partition rank at most $r$}
if there are blocks $A_0,\dots,A_{r-1}\subseteq\nset d$ with $A_j\ne\emptyset$ and
$\nset d\setminus A_j\ne\emptyset$ for every $j\in\nset r$, multilinear forms $a_j$ on $V^{A_j}$
and multilinear forms $b_j$ on $V^{\nset d\setminus A_j}$, such that
\[
T(h)=\sum_{j\in\nset r}a_j\bigl(\res h{A_j}\bigr)\,b_j\bigl(\res h{\nset d\setminus A_j}\bigr)
\qquad\text{for every }h\in V^d.
\]
\end{definition}

The map $T$ in \cref{def:prank} is not assumed to be multilinear, and the definition asks for
exactly $r$ summands.

\begin{definition}[classical forms]\label{def:classical}
Let $d,p\in\N$ and let $T\colon V^d\to K$ be a $d$-linear form. Then $T$ is
\emph{$p$-classical} if $T(h)=0$ for every $h\in V^d$ and every $A\subseteq\nset d$ with
$\card A=p$ such that $h_i=h_j$ for all $i,j\in A$.
\end{definition}

In \cref{def:classical} the value $p=0$ is not used to express the absence of a classicality
condition; that absence is expressed by the class parameter $\bot$ of \cref{def:blockfns}(d).

\begin{definition}[the circle map]\label{def:circle}
Let $p\in\N$. The map $\tcirc p\colon\Zm p\to\T$ sends $a$ to the class of the real number
$\val(a)/p$ modulo $\Z$; for $p=0$ it is the zero map, by the convention $y/0=0$. For $p\ge1$ it
is injective (\cref{lem:top-forms}(b)).
\end{definition}

\begin{definition}[iterated differences]\label{def:cubediff}
Let $G$ and $H$ be abelian groups, $P\colon G\to H$, $k\in\N$, $h\in G^k$ and $x\in G$. Then
\[
\cd hP(x)=\sum_{S\subseteq\nset k}(-1)^{k-\card S}\,P\Bigl(x+\sum_{i\in S}h_i\Bigr).
\]
\end{definition}

\begin{definition}[non-classical polynomials]\label{def:ncpoly}
Let $G$ and $H$ be abelian groups and $D\in\N$. A map $P\colon G\to H$ is a \emph{non-classical
polynomial of degree at most $D$}, written $\deg P\le D$, if $\cd hP(x)=0$ for every $h\in
G^{D+1}$ and every $x\in G$.
\end{definition}

\subsection{Partitions, weight, kernels and bounds}\label{sec:defs-partitions}

\begin{definition}[partitions]\label{def:partition}
Let $d\in\N$ and $J\subseteq\nset d$. A finite set $P$ of subsets of $\nset d$ is a
\emph{partition of $J$} if every $B\in P$ is nonempty, any two distinct $B,B'\in P$ are disjoint,
and for every $i\in\nset d$ we have $i\in J$ if and only if $i\in B$ for some $B\in P$. The members
of $P$ are its \emph{blocks}.
\end{definition}

\begin{definition}[weight]\label{def:weight}
Let $d\in\N$. The \emph{weight} of a finite set $P$ of subsets of $\nset d$ is
\[
\wt(P)=\sum_{B\in P}(d+1)^{\card B}.
\]
\end{definition}

\begin{definition}[kernels]\label{def:kernel}
Let $K$ be a field, $V$ a $K$-vector space and $L$ a finite set of linear forms on $V$. Then
$\ker L=\{v\in V : \ell(v)=0\text{ for every }\ell\in L\}$.
\end{definition}

\begin{definition}[polynomial bounds]\label{def:polybound}
For $C,r\in\N$ we put $\pB(C,r)=C(1+r)^C$.
\end{definition}

\subsection{Functions on blocks}\label{sec:defs-blocks}

From now on until the end of \cref{sec:defs-labellings}, $K$ is a field, $V$ a $K$-vector space and
$d\in\N$. A \emph{function on $V^d$} is an arbitrary map $f\colon V^d\to K$. These functions form
the $K$-vector space $\Fun d=K^{V^d}$ under pointwise operations, and $\Fun d^\ast$ is its algebraic
dual.

\begin{definition}[functions on a block]\label{def:blockfns}
Let $B\subseteq\nset d$ and $f\in\Fun d$.
\begin{enumerate}[label=(\alph*)]
\item $f$ is \emph{multilinear on $B$} if $f(h)=f(h')$ for all $h,h'\in V^d$ with $h_i=h'_i$ for
every $i\in B$, and if for every $h\in V^d$, every $i\in B$, all $a,b\in V$ and every $c\in K$,
\[
f(\upd hi{a+b})=f(\upd hia)+f(\upd hib),\qquad f(\upd hi{ca})=c\,f(\upd hia).
\]
\item $f$ is \emph{symmetric on $B$} if $f(h\circ\sigma)=f(h)$ for every $h\in V^d$ and every
permutation $\sigma$ of $\nset d$ with $\sigma(i)=i$ for every $i\notin B$.
\item For $p\in\N$, $f$ is \emph{$p$-classical on $B$} if $f(h)=0$ for every $A\subseteq B$ with
$\card A=p$ and every $h\in V^d$ with $h_i=h_j$ for all $i,j\in A$.
\item A \emph{class parameter} is either $\bot$ or a natural number $p$. For a class parameter $o$,
$f$ is \emph{in class $o$ on $B$} if $o=\bot$, or $o=p\in\N$ and $f$ is $p$-classical on $B$.
\end{enumerate}
\end{definition}

\begin{definition}[forms and their evaluation on blocks]\label{def:form}
A \emph{form} is a pair $g=(s,S)$ of a number $s\in\N$, its \emph{order}, and a function
$S\in\Fun s$. For $s\in\N$, $S\in\Fun s$, $B\subseteq\nset d$ and $h\in V^d$ we put
$\blk SB(h)=S(h_{e_B(0)},\dots,h_{e_B(s-1)})$ if $\card B=s$, and $\blk SB(h)=0$ if $\card B\ne s$.
\end{definition}

For a $k$-linear form $S$, $\blk SB$ is given by the formula of \cref{def:blockval} applied to the
underlying function of $S$, which is why the two definitions share the notation.

\begin{definition}[transport]\label{def:transport}
Let $s\in\N$, $e\colon\nset s\to\nset d$ and $f\in\Fun d$. For $z\in V^s$ let $\hat z\in V^d$ be the
tuple with $\hat z_i=z_{j(i)}$ for $i\in e(\nset s)$, where $j(i)\in\nset s$ is an element with
$e(j(i))=i$ chosen once and for all, and $\hat z_i=0$ for
$i\notin e(\nset s)$. Then $\tr(e,f)\in\Fun s$ is the function $\tr(e,f)(z)=f(\hat z)$. For
$B\subseteq\nset d$, the $K$-linear map $\Tr_{s,B}\colon\Fun d\to\Fun s$ is
$\Tr_{s,B}(f)=\tr(e_B,f)$ if $\card B=s$, and $\Tr_{s,B}=0$ if $\card B\ne s$.
\end{definition}

\subsection{Terms, relative partition rank and expansions}\label{sec:defs-terms}

\begin{definition}[terms]\label{def:term}
A \emph{term} is a triple $t=(P,f,c)$ of a finite set $P$ of subsets of $\nset d$, its
\emph{blocks}, a function $f_B\in\Fun d$ for every $B\subseteq\nset d$, its \emph{factors}, and a
coefficient $c\in K$. Its \emph{value} is the function
\[
\ev(t)(h)=c\prod_{B\in P}f_B(h)\qquad(h\in V^d).
\]
For $J\subseteq\nset d$, $t$ is \emph{valid on $J$} if $P$ is a partition of $J$ and $f_B$ is
multilinear on $B$ for every $B\in P$. The weight of $t$ is $\wt(P)$.
\end{definition}

\begin{definition}[operations on terms]\label{def:term-ops}
Let $t=(P,f,c)$ and $t'=(P',f',c')$ be terms, $a\in K$, $I\subseteq\nset d$, $g\in\Fun d$,
$\sigma$ a permutation of $\nset d$ and $y\in V^d$.
\begin{enumerate}[label=(\alph*)]
\item $\coef(a,t)=(P,f,a)$.
\item $\single(I,g,a)=(\{I\},B\mapsto g,a)$.
\item $\perm(\sigma,t)$ has the blocks $\sigma(B)$, $B\in P$, the factor
$h\mapsto f_{\sigma^{-1}(B)}(h\circ\sigma)$ at every $B\subseteq\nset d$, and the coefficient $c$.
\item $\slice(I,y,t)$ has the blocks $B\cap I$ for $B\in P$ with $B\cap I\ne\emptyset$, the factor
\[
h\mapsto\prod_{B\in P,\ B\cap I\ne\emptyset,\ B\cap I=B'}f_B\bigl(\pw_I(h,y)\bigr)
\]
at every $B'\subseteq\nset d$, and the coefficient $c\prod_{B\in P,\ B\cap I=\emptyset}f_B(y)$.
\item $\repl(t,I,t')$ has the blocks $(P\setminus\{I\})\cup P'$, the factor $f_B$ at every
$B\in P\setminus\{I\}$ and $f'_B$ at every other $B\subseteq\nset d$, and the coefficient $cc'$.
\end{enumerate}
\end{definition}

\begin{definition}[relative partition rank]\label{def:decomp}
Let $W\subseteq V$, $B\subseteq\nset d$, $u\in\Fun d$ and $N\in\N$. Then $\Dec(W,B,u,N)$ holds if
there are a finite set $\iota$ with $\card\iota\le N$ and terms $t_a=(P_a,f_a,c_a)$, $a\in\iota$,
each valid on $B$ and with $\card{P_a}\ge2$, such that $u(h)=\sum_{a\in\iota}\ev(t_a)(h)$ for every
$h\in W^d$.
\end{definition}

\begin{definition}[expansions and symmetric factors]\label{def:expansion}
Let $W\subseteq V$, $T\in\Fun d$, $w\in\N$, and let $(t_a)_{a\in\iota}$ be a family of terms
$t_a=(P_a,f_a,c_a)$ indexed by a set $\iota$.
\begin{enumerate}[label=(\alph*)]
\item For finite $\iota$, $(t_a)_{a\in\iota}$ is an \emph{expansion of $T$ on $W$ of weight at
most $w$} if every $t_a$ is valid on $\nset d$ and satisfies $\card{P_a}\ge2$ and $\wt(P_a)\le w$,
and $T(h)=\sum_{a\in\iota}\ev(t_a)(h)$ for every $h\in W^d$.
\item For a class parameter $o$ and $J\subseteq\nset d$, the family has a \emph{symmetric factor
in class $o$ at $J$} if for every $a\in\iota$ with $J\in P_a$ the factor $f_{a,J}$ is symmetric
on $J$ and in class $o$ on $J$.
\end{enumerate}
\end{definition}

\subsection{Labellings and symmetrised products}\label{sec:defs-labellings}

\begin{definition}[labellings]\label{def:labelling}
Let $\Lambda$ be a set. A \emph{labelling} of $\nset d$ by $\Lambda$ is a map $L$ from the set of
subsets of $\nset d$ to $\Lambda\cup\{\bot\}$, where $\bot\notin\Lambda$ means \enquote{no label}.
\begin{enumerate}[label=(\alph*)]
\item The \emph{support} of $L$ is $\supp L=\{B\subseteq\nset d : L(B)\ne\bot\}$.
\item For $x\in\Lambda$, $\cnt_L(x)=\card{\{B\subseteq\nset d : L(B)=x\}}$.
\item For a permutation $\sigma$ of $\nset d$, $\pl\sigma L$ is the labelling
$(\pl\sigma L)(B)=L(\sigma^{-1}(B))$.
\item For a finite set $P$ of subsets of $\nset d$ and a map $\alpha\colon P\to\Lambda$,
$\lab(P,\alpha)$ is the labelling with $\lab(P,\alpha)(B)=\alpha(B)$ for $B\in P$ and
$\lab(P,\alpha)(B)=\bot$ for $B\notin P$.
\end{enumerate}
\end{definition}

\begin{definition}[symmetrised products]\label{def:symmetrised}
Let $\Lambda$ be a set and $g=(g_x)_{x\in\Lambda}$ a family of forms, $g_x=(s_x,S_x)$. For a labelling $L$
of $\nset d$ by $\Lambda$ and $h\in V^d$,
\[
\lev(g,L,h)=\prod_{B\subseteq\nset d}\lambda_B,\qquad\lambda_B=\begin{cases}1&\text{if }L(B)=\bot,\\
\blk{S_{L(B)}}{B}(h)&\text{otherwise,}\end{cases}
\]
so that $\lev(g,L,h)=\prod_{B\in\supp L}\blk{S_{L(B)}}{B}(h)$. If $\Lambda$ is finite, then for
$\mu\colon\Lambda\to\N$,
\[
\SP_g(\mu)(h)=\sum_{L}\lev(g,L,h),
\]
where $L$ runs over the labellings of $\nset d$ by $\Lambda$ such that $\supp L$ is a partition of
$\nset d$ and $\cnt_L=\mu$.
\end{definition}

If $K$ is a field, then $\Sym^\mu(S)=\SP_g(\mu)$ for $g_i=(k_i,S_i)$, with $S_i$ standing for its
underlying function, by \cref{lem:symprod}(c); hence, by \cref{lem:symprod}(f), $\Sym^\mu(S)(h)=0$
for every $h\in V^d$ unless $\sum_{i\in\nset M}\mu_ik_i=d$.

\subsection{Differences, top forms and binomial terms}\label{sec:defs-binomial}

In this subsection $G$ and $H$ are abelian groups.

\begin{definition}[mixed differences]\label{def:mixeddiff}
Let $P\colon G\to H$, $k\in\N$, $h\in G^k$, $A\subseteq\nset k$ and $x\in G$. Then
\[
\md hAP(x)=\sum_{S\subseteq A}(-1)^{\card A-\card S}\,P\bigl(x+h_S\bigr),\qquad
h_S=\sum_{i\in S}h_i.
\]
\end{definition}

\begin{definition}[division in the circle]\label{def:circlediv}
Let $p,k\in\N$. The additive map $\cdiv pk\colon\Z\to\T$ sends $n$ to the class of the
real number $n/p^k$ modulo $\Z$, with $p^0=1$ and $y/0=0$.
\end{definition}

\begin{definition}[top forms]\label{def:topform}
Let $p\in\N$. Fix once and for all a map $\upsilon_p\colon\T\to\Zm p$ such that
$\tcirc p(\upsilon_p(y))=y$ for every $y$ in the image of $\tcirc p$; on a $y$ with several preimages
$\upsilon_p(y)$ is one of them, and on a $y$ outside the image $\upsilon_p(y)$ is an arbitrary fixed element of
$\Zm p$. For $k\in\N$, $P\colon G\to\T$ and $h\in G^k$ we put
$\topf_p(P,k)(h)=\upsilon_p\bigl(\cd hP(0)\bigr)$.
\end{definition}

For $p\ge1$ the map $\tcirc p$ is injective by \cref{lem:top-forms}(b), so for $y$ in the image of
$\tcirc p$ the element $\upsilon_p(y)$ of \cref{def:topform} is the unique preimage of $y$.

\begin{definition}[$p$-adic degree]\label{def:padic}
Let $p,s\in\N$. A map $R\colon G\to\Z$ has \emph{$p$-adic degree at most $s$} if
$p^{j+1}$ divides $\cd hR(x)$ for all $j,t\in\N$ with $t>s+j(p\tm1)$, every $h\in G^t$ and every
$x\in G$.
\end{definition}

For $n\in\Z$ and $m\in\N$ we write
$\binom nm=n(n-1)\cdots(n-m+1)/m!$ for the generalised binomial coefficient, an integer.

\begin{definition}[multi-indices and binomial products]\label{def:multiindex}
Let $L,D\in\N$ and $m\colon\nset L\to\N$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{multi-index} for $m$ is a family $l=(l_i(A))_{i\in\nset L,\,A\subseteq\nset D}$ of
natural numbers with $\sum_{A\subseteq\nset D}l_i(A)=m_i$ for every $i\in\nset L$. The set of
multi-indices for $m$ is $\MI(L,D,m)$.
\item The \emph{support} of a family $l=(l_i(A))$ of natural numbers is the set $\supp l$ of the
$j\in\nset D$ such that $j\in A$ and $l_i(A)\ne0$ for some $i\in\nset L$ and some
$A\subseteq\nset D$.
\item For $R\colon\nset L\to\Z^G$, $h\in G^D$, $x\in G$ and a family $l$ as in (b),
\[
\beta(R,h,x,l)=\prod_{i\in\nset L}\ \prod_{A\subseteq\nset D}\binom{\md hA{R_i}(x)}{l_i(A)}.
\]
\end{enumerate}
\end{definition}

\begin{definition}[binomial terms]\label{def:binterm}
Let $X$ be a set. A \emph{binomial term} on $X$ is a quintuple $Q=(M,R,s,m,e)$ of $M\in\N$, maps
$R_i\colon X\to\Z$ and numbers $s_i,m_i\in\N$ for $i\in\nset M$, and $e\in\N$. Let $p\in\N$.
\begin{enumerate}[label=(\alph*)]
\item The function of $Q$ is $Q\colon X\to\T$,
$Q(x)=\cdiv pe\bigl(\prod_{i\in\nset M}\binom{R_i(x)}{m_i}\bigr)$.
\item The \emph{degree bound} of $Q$ is $\db(Q)=\sum_{i\in\nset M}m_is_i+(e\tm1)(p\tm1)$.
\item $Q/p=(M,R,s,m,e+1)$.
\item If $X$ is an abelian group, then $Q$ is \emph{valid} if $R_i$ has $p$-adic degree at most $s_i$, $s_i\ge2$ and $m_i\ge1$ for every
$i\in\nset M$, $\sum_{i\in\nset M}m_i\ge2$, and $e\ge1$.
\end{enumerate}
\end{definition}

\begin{definition}[the binomial top form]\label{def:bintopform}
Let $p$ be a prime, $V$ an $\F_p$-vector space, $M,D\in\N$, $R\colon\nset M\to\Z^V$ and
$s,m\colon\nset M\to\N$.
\begin{enumerate}[label=(\alph*)]
\item For $R'\colon V\to\Z$, $s'\in\N$, $B\subseteq\nset D$ and $h\in V^D$ let
$v_B=\fl{(\card B\tm s')/(p-1)}$ and $k_B=s'+v_B(p-1)$, and
\[
\bfac(R',s',B)(h)=\blk{\topf_p\bigl(\cdiv p{v_B+1}\circ R',\ k_B\bigr)}{B}(h)\in\F_p.
\]
\item For a labelling $L$ of $\nset D$ by $\nset M$ and $h\in V^D$,
$\bev(L)(h)=\prod_{B\subseteq\nset D}\varphi_B$, where $\varphi_B=1$ if $L(B)=\bot$ and
$\varphi_B=\bfac(R_{L(B)},s_{L(B)},B)(h)$ otherwise.
\item $\PL(M,D,m)$ is the set of labellings $L$ of $\nset D$ by $\nset M$ such that $\supp L$ is a
partition of $\nset D$ and $\cnt_L=m$.
\item $\btop(R,s,m)(h)=\sum_{L\in\PL(M,D,m)}\bev(L)(h)$ for $h\in V^D$.
\end{enumerate}
\end{definition}

\section{Partitions, functions on blocks and relative partition rank}\label{sec:blocks}


This section collects the elementary facts on which the proof of \cref{thm:symmetric} is built:
the weight of a partition, which decreases whenever a block is refined (\cref{sec:weight}); the
closure properties of functions that are multilinear, symmetric or classical on a block, and the
passage between functions on $V^d$ and functions on $V^s$ given by block evaluation and transport
(\cref{sec:blockfns}); the calculus of terms and of relative partition rank $\Dec$
(\cref{sec:terms}); and a lemma that replaces an arbitrary family of vectors lying in a
finite-dimensional span by boundedly many of its members (\cref{sec:spanreps}). Throughout,
$d\in\N$, and from \cref{sec:blockfns} on, $K$ is a field and $V$ a $K$-vector space, as in
\cref{sec:defs-blocks}.

\subsection{The weight of a partition}\label{sec:weight}

The weight of \cref{def:weight} is the quantity on which the induction of
\cref{thm:decomposition-weight} runs: replacing a block of a partition by a partition of that
block into at least two pieces lowers the weight (part (c) below), and the weight of a partition
of a subset of $\nset d$ is at most $d(d+1)^d$ (part (e)).

\begin{lemma}\label{lem:weight}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $P$ be a partition of $J\subseteq\nset d$. Every block of $P$ is contained in $J$; if
$B,B'\in P$ and $i\in B\cap B'$, then $B=B'$; $\emptyset\notin P$;
$\sum_{B\in P}\card B=\card J$; $\card P\le\card J$; and $\card P\le d$. For $I\in P$, the set
$P\setminus\{I\}$ is a partition of $J\setminus I$, every $B\in P\setminus\{I\}$ is disjoint from
$I$, and $P\setminus\{I\}$ is disjoint from every finite set $\rho$ of nonempty subsets of $I$; if
$\rho$ is a partition of $I$, then $(P\setminus\{I\})\cup\rho$ is a partition of $J$. If
$\card P\ge2$, then every block of $P$ is a proper subset of $J$. For every permutation $\sigma$
of $\nset d$, the set $\{\sigma(B):B\in P\}$ is a partition of $\sigma(J)$. Moreover, $\{I\}$ is a
partition of $I$ for every nonempty $I\subseteq\nset d$, and every partition of $\emptyset$ is
the empty set.
\item Let $P$ and $Q$ be finite sets of subsets of $\nset d$. For every permutation $\sigma$ of
$\nset d$, $\wt(\{\sigma(B):B\in P\})=\wt(P)$. If $I\in P$, then
$\wt(P\setminus\{I\})+(d+1)^{\card I}=\wt(P)$. If $P\cap Q=\emptyset$, then
$\wt(P\cup Q)=\wt(P)+\wt(Q)$. Further, $\card P\le\wt(P)$; every $B\subseteq\nset d$ satisfies
$\card B\le d$; and if $s\in\N$ and $\card B\le s$ for every $B\in P$, then
$\wt(P)\le\card P\,(d+1)^s$.
\item Let $I\subseteq\nset d$ and let $\rho$ be a partition of $I$ with $\card\rho\ge2$. Then
$\wt(\rho)<(d+1)^{\card I}$. If moreover $P$ is a partition of $J\subseteq\nset d$ with $I\in P$,
then $\wt((P\setminus\{I\})\cup\rho)<\wt(P)$.
\item Let $P$ be a partition of $J\subseteq\nset d$, let $s\in\N$ with $\card B\le s$ for every
$B\in P$, and let $Q$ be a finite set of subsets of $\nset d$ that contains a block $B$ with
$\card B>s$. Then $\wt(P)<\wt(Q)$.
\item If $P$ is a partition of $J\subseteq\nset d$, then $\wt(P)\le d(d+1)^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $B\in P$ and $i\in B$, then $i\in J$ by the covering condition of \cref{def:partition},
so $B\subseteq J$. If $B\ne B'$ are blocks, they are disjoint, so a common point forces $B=B'$.
Blocks are nonempty, so $\emptyset\notin P$. Since the blocks are pairwise disjoint and their
union is $J$, the cardinality of $J$ is the sum of their cardinalities. As $\card B\ge1$ for
every block, $\card P=\sum_{B\in P}1\le\sum_{B\in P}\card B=\card J$, and $\card J\le d$.

Let $I\in P$. The members of $P\setminus\{I\}$ are nonempty and pairwise disjoint. If $i\in
J\setminus I$, then $i$ lies in a block $B$ of $P$, and $B\ne I$ because $i\notin I$. Conversely,
if $i\in B\in P\setminus\{I\}$, then $i\in J$, and $i\in I$ would give $B=I$ by the second
assertion; so $i\in J\setminus I$. A block $B\in P\setminus\{I\}$ is distinct from $I$, hence
disjoint from it. If $\rho$ is a finite set of nonempty subsets of $I$ and $B\in
(P\setminus\{I\})\cap\rho$, then $B$ contains a point $i$, which lies in $I$ because $B\subseteq
I$, contradicting the disjointness of $B$ and $I$. Now let $\rho$ be a partition of $I$. The
members of $(P\setminus\{I\})\cup\rho$ are nonempty. Two distinct members are disjoint: if both
lie in $P\setminus\{I\}$ or both in $\rho$ this is the disjointness in $P$ or in $\rho$, and a
member of $P\setminus\{I\}$ is disjoint from $I$, hence from every block of $\rho$, which is
contained in $I$. For the covering condition, if $i\in J$, then $i\in B$ for some $B\in P$; if
$B\ne I$, then $B\in P\setminus\{I\}$, and if $B=I$, then $i$ lies in a block of $\rho$.
Conversely a point of a member of $P\setminus\{I\}$ lies in $J$, and a point of a block of $\rho$
lies in $I\subseteq J$.

If $\card P\ge2$ and $B\in P$, then $B\subseteq J$. If $B=J$, choose $B'\in P$ with $B'\ne B$ and
a point $i\in B'$; then $i\in J=B$, so $B'=B$ by the second assertion, a contradiction. For a
permutation $\sigma$, the sets $\sigma(B)$ are nonempty; if $\sigma(B)\ne\sigma(B')$, then
$B\ne B'$, so $B$ and $B'$ are disjoint and so are their images, $\sigma$ being injective; and
$i\in\sigma(J)$ if and only if $\sigma^{-1}(i)\in J$, if and only if $\sigma^{-1}(i)\in B$ for
some $B\in P$, if and only if $i\in\sigma(B)$ for some $B\in P$. For nonempty $I$ the three
conditions for $\{I\}$ are immediate. Finally, if $P$ is a partition of $\emptyset$ and $B\in P$,
then $B$ has a point, which lies in $\emptyset$ by the first assertion; so $P=\emptyset$.

(b) The map $B\mapsto\sigma(B)$ is injective on subsets of $\nset d$ and preserves cardinality,
so the sum defining the weight is unchanged. The second and third identities split the sum
defining $\wt(P)$ at the term $B=I$, and along the disjoint union $P\cup Q$. Each term of the sum
satisfies $(d+1)^{\card B}\ge1$, whence $\card P\le\wt(P)$. A subset of $\nset d$ has at most $d$
elements. If $\card B\le s$ for all $B\in P$, then every term is at most $(d+1)^s$, and the sum is
at most $\card P\,(d+1)^s$.

(c) Since $\card\rho\ge2$, $\rho$ has a block, which is nonempty and contained in $I$; hence
$\card I\ge1$. By (a) every block of $\rho$ is a proper subset of $I$, so it has at most $\card
I-1$ elements. By (b) and by $\card\rho\le\card I$ from (a),
\[
\wt(\rho)\le\card\rho\,(d+1)^{\card I-1}\le\card I\,(d+1)^{\card I-1}
<(d+1)\,(d+1)^{\card I-1}=(d+1)^{\card I},
\]
where the strict inequality uses $\card I\le d$ from (b) and $(d+1)^{\card I-1}>0$. For the second
assertion, the blocks of $\rho$ are nonempty subsets of $I$, so $P\setminus\{I\}$ and $\rho$ are
disjoint by (a). By (b),
\[
\wt((P\setminus\{I\})\cup\rho)=\wt(P\setminus\{I\})+\wt(\rho)
<\wt(P\setminus\{I\})+(d+1)^{\card I}=\wt(P).
\]

(d) By (b) and (a),
\[
\wt(P)\le\card P\,(d+1)^s\le d\,(d+1)^s<(d+1)\,(d+1)^s=(d+1)^{s+1}\le(d+1)^{\card B}\le\wt(Q),
\]
where the last inequality holds because $(d+1)^{\card B}$ is one of the nonnegative terms of the
sum defining $\wt(Q)$.

(e) Every block has at most $d$ elements by (b), so $\wt(P)\le\card P\,(d+1)^d\le d(d+1)^d$ by (b)
and (a).
\end{proof}

\subsection{Functions on blocks}\label{sec:blockfns}

The factors of a term that is valid in the sense of \cref{def:term} are functions on $V^d$ that are
multilinear on their blocks, in the sense of \cref{def:blockfns}. The next lemma records that these properties are stable under
the operations used later: linear combinations, products over a partition, slicing, permutation of
the coordinates and composition with a linear map of $V$.

\begin{lemma}\label{lem:closure}
Let $B,I,J\subseteq\nset d$, let $f,g\in\Fun d$, let $p\in\N$ and let $o$ be a class parameter.
\begin{enumerate}[label=(\alph*)]
\item If $f$ is multilinear on $B$ and $f(h)=g(h)$ for every $h\in V^d$, then $g$ is multilinear
on $B$. If $f$ and $g$ are multilinear on $B$ and $c\in K$, then $h\mapsto f(h)+g(h)$,
$h\mapsto c\,f(h)$ and $h\mapsto f(h)-g(h)$ are multilinear on $B$; the zero function is
multilinear on $B$; and if $s$ is a finite set and $F_a\in\Fun d$ is multilinear on $B$ for every
$a\in s$, then $h\mapsto\sum_{a\in s}F_a(h)$ is multilinear on $B$. Each of the properties
symmetric on $B$, $p$-classical on $B$ and in class $o$ on $B$ is
transferred in the same way from $f$ to $g$ when $f(h)=g(h)$ for every $h$, and holds for
$h\mapsto c\,f(h)$ if it holds for $f$, for $h\mapsto f(h)-g(h)$ if it holds for $f$ and $g$, and
for $h\mapsto\sum_{a\in s}F_a(h)$ if it holds for every $F_a$, $a\in s$.
\item Let $P$ be a partition of $J$ and, for every $B'\in P$, let $F_{B'}\in\Fun d$ be multilinear
on $B'$. Then $h\mapsto\prod_{B'\in P}F_{B'}(h)$ is multilinear on $J$.
\item Let $X$ be a set and $h,y\in X^d$. If $i\in I$ and $v\in X$, then
$\pw_I(\upd hiv,y)=\upd{\pw_I(h,y)}iv$. If $\sigma$ is a permutation of $\nset d$ with
$\sigma(i)=i$ for every $i\notin I$, then $\pw_I(h\circ\sigma,y)=\pw_I(h,y)\circ\sigma$. Now let
$y\in V^d$. If $f$ is multilinear on $J$, then $h\mapsto f(\pw_I(h,y))$ is multilinear on $I\cap
J$; the same holds with multilinear replaced by symmetric, by $p$-classical and by in class
$o$.
\item If $f$ is multilinear on $B$ and $\sigma$ is a permutation of $\nset d$, then $h\mapsto
f(h\circ\sigma)$ is multilinear on $\sigma(B)$.
\item If $i\in\nset d$ and $f$ is multilinear on $\{i\}$, then there is a linear form $\ell$ on
$V$ with $f(h)=\ell(h_i)$ for every $h\in V^d$.
\item If $a$ is a multilinear form on $V^B$, then $h\mapsto a(\res hB)$ is multilinear on $B$. If
$s\in\N$, $S\in\Fun s$ is multilinear on $\nset s$, and $e\colon\nset s\to\nset d$ is injective
with $e(\nset s)=B$, then $h\mapsto S(h\circ e)$ is multilinear on $B$. Every $d$-linear form
$V^d\to K$ is multilinear on $\nset d$. If $S\in\Fun s$ is multilinear on $\nset s$, then $S$ is
an $s$-linear form.
\item If $\pi\colon V\to V$ is $K$-linear and $f$ is multilinear on $B$, then $h\mapsto
f(\pi\circ h)$ is multilinear on $B$; if $f$ is symmetric on $B$, then $h\mapsto f(\pi\circ h)$ is
symmetric on $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first assertion holds because $f=g$. The three conditions of \cref{def:blockfns}(a) are
equalities that are additive in $f$ and compatible with multiplication by a scalar: if $f$ and $g$
satisfy $f(\upd hi{a+b})=f(\upd hia)+f(\upd hib)$ and the same for $g$, then so does $f+g$, and
$f(\upd hi{c'a})=c'f(\upd hia)$ for $f$ and $g$ gives it for $f+g$ and for $c\,f$; the condition
that $f(h)=f(h')$ when $h$ and $h'$ agree on $B$ passes to $f+g$ and $c\,f$. The zero function
satisfies the three conditions trivially. The difference is $f+(-1)g$. For a finite sum, each
condition holds term by term and the sum of the identities is the identity for the sum. For
symmetry, $c\,f(h\circ\sigma)=c\,f(h)$, $f(h\circ\sigma)-g(h\circ\sigma)=f(h)-g(h)$ and
$\sum_aF_a(h\circ\sigma)=\sum_aF_a(h)$ for every permutation $\sigma$ fixing every point outside
$B$. For $p$-classicality, if $A\subseteq B$, $\card A=p$ and $h$ is constant on $A$, then
$f(h)=g(h)=F_a(h)=0$, so $c\,f(h)$, $f(h)-g(h)$ and $\sum_aF_a(h)$ vanish. Being in class $o$ on
$B$ means $p$-classicality on $B$ when $o=p$, and holds for every function when $o=\bot$, so it follows from the
case of $p$-classicality.

(b) Let $h\in V^d$, $i\in J$ and $x\in V$, and let $B_0\in P$ be the block with $i\in B_0$. For
$B'\in P\setminus\{B_0\}$ no $j\in B'$ equals $i$, since otherwise $B'=B_0$ by
\cref{lem:weight}(a); so $\upd hix$ and $h$ agree on $B'$, and $F_{B'}(\upd hix)=F_{B'}(h)$.
Hence
\[
\prod_{B'\in P}F_{B'}(\upd hix)=F_{B_0}(\upd hix)\prod_{B'\in P\setminus\{B_0\}}F_{B'}(h).
\]
Applying this identity to $x=a+b$, $x=a$, $x=b$ and using additivity of $F_{B_0}$ at $i\in B_0$
gives additivity of the product at $i$; applying it to $x=ca$ and $x=a$ and using homogeneity of
$F_{B_0}$ gives homogeneity. If $h$ and $h'$ agree on $J$, they agree on every block of $P$, which
is contained in $J$ by \cref{lem:weight}(a), so the factors and the products agree.

(c) For the first identity, both sides take the value $v$ at $i$ (because $i\in I$), and at $j\ne
i$ both equal $h_j$ if $j\in I$ and $y_j$ if $j\notin I$. For the second, $\sigma$ fixes every
point outside $I$ and is a bijection, so $\sigma(I)=I$. If $i\in I$, then $\sigma(i)\in I$, and
both sides equal $h_{\sigma(i)}$ at $i$; if $i\notin I$, then $\sigma(i)=i$ and both sides equal
$y_i$.

Let $F(h)=f(\pw_I(h,y))$. If $f$ is multilinear on $J$ and $h,h'$ agree on $I\cap J$, then
$\pw_I(h,y)$ and $\pw_I(h',y)$ agree on $J$: at $i\in I\cap J$ they are $h_i=h'_i$, and at $i\in
J\setminus I$ both are $y_i$; so $F(h)=F(h')$. For $i\in I\cap J$ the first identity gives
$F(\upd hiv)=f(\upd{\pw_I(h,y)}iv)$, and additivity and homogeneity of $F$ at $i$ follow from those
of $f$ at $i\in J$. If $f$ is symmetric on $J$ and $\sigma$ fixes every point outside $I\cap J$,
then $\sigma$ fixes every point outside $I$ and every point outside $J$, so by the second identity
$F(h\circ\sigma)=f(\pw_I(h,y)\circ\sigma)=f(\pw_I(h,y))=F(h)$. If $f$ is $p$-classical on $J$,
$A\subseteq I\cap J$, $\card A=p$ and $h$ is constant on $A$, then $A\subseteq J$ and
$\pw_I(h,y)$ agrees with $h$ on $A\subseteq I$, so it is constant on $A$ and $F(h)=0$. The
statement for class $o$ follows from the one for $p$-classicality.

(d) If $h$ and $h'$ agree on $\sigma(B)$, then $h\circ\sigma$ and $h'\circ\sigma$ agree on $B$. For
$i\in\sigma(B)$ we have $\sigma^{-1}(i)\in B$ and $(\upd hiv)\circ\sigma=\upd{(h\circ\sigma)}
{\sigma^{-1}(i)}v$, so additivity and homogeneity at $i$ follow from those of $f$ at
$\sigma^{-1}(i)$.

(e) Let $\ell(v)=f(\upd0iv)$, where $0\in V^d$ is the zero tuple. Additivity and homogeneity of
$f$ at $i$, applied to the tuple $0$, say that $\ell$ is linear. For $h\in V^d$ the tuples $h$ and
$\upd0i{h_i}$ agree on $\{i\}$, so $f(h)=f(\upd0i{h_i})=\ell(h_i)$.

(f) For $i\in B$ the restriction of $\upd hix$ to $B$ is $\res hB$ updated at $i$ to $x$, so
additivity and homogeneity at $i$ are those of the multilinear form $a$; and $\res hB$ depends only
on the coordinates in $B$. For the second assertion, injectivity of $e$ gives $(\upd h{e(j)}x)\circ
e=\upd{(h\circ e)}jx$ for every $j\in\nset s$, and every $i\in B$ is of the form $e(j)$; so
additivity and homogeneity at $i$ are those of $S$ at $j$, and $h\circ e$ depends only on the
coordinates in $B$. A $d$-linear form satisfies the update identities at every coordinate, and two
tuples that agree on $\nset d$ are equal. Conversely, if $S$ is multilinear on $\nset s$, then $S$
is additive and homogeneous in each coordinate, that is, $S$ is $s$-linear.

(g) For $h\in V^d$, $i\in\nset d$ and $v\in V$ we have $\pi\circ(\upd hiv)=\upd{(\pi\circ
h)}i{\pi(v)}$. With $\pi(a+b)=\pi(a)+\pi(b)$ and $\pi(ca)=c\,\pi(a)$, additivity and homogeneity
of $h\mapsto f(\pi\circ h)$ at $i\in B$ follow from those of $f$; and if $h,h'$ agree on $B$, so
do $\pi\circ h$ and $\pi\circ h'$. For symmetry, $\pi\circ(h\circ\sigma)=(\pi\circ h)\circ\sigma$.
\end{proof}

The next lemma concerns the passage between a function on $V^d$ that is multilinear on a block $B$
with $\card B=s$ and a function on $V^s$. For $s\in\N$, an injective map
$e\colon\nset s\to\nset d$ and $z\in V^s$ we write $z^e\in V^d$ for the tuple $\hat z$ of
\cref{def:transport} formed with $e$; thus $z^e_{e(j)}=z_j$ for $j\in\nset s$ and $z^e_i=0$ for
$i\notin e(\nset s)$, and $\tr(e,f)(z)=f(z^e)$.

\begin{lemma}\label{lem:block-forms}
Let $s\in\N$, $B\subseteq\nset d$ and $f\in\Fun d$.
\begin{enumerate}[label=(\alph*)]
\item Let $e\colon\nset s\to\nset d$ be injective. For $z\in V^s$, $j\in\nset s$ and $x\in V$,
$(\upd zjx)^e=\upd{z^e}{e(j)}x$. If $e(\nset s)=B$ and $f$ is multilinear (respectively
symmetric, $p$-classical for some $p\in\N$) on $B$, then $\tr(e,f)$ is multilinear (respectively
symmetric, $p$-classical) on $\nset s$.
\item Let $e,e'\colon\nset s\to\nset d$ be maps with $e(\nset s)=e'(\nset s)$, and let $e'$ be
injective. Then there is a permutation $\tau$ of $\nset s$ with $e'(j)=e(\tau(j))$ for every
$j\in\nset s$. If $e$ and $e'$ are injective with $e(\nset s)=e'(\nset s)=B$ and $f$ is symmetric
on $B$, then $\tr(e',f)=\tr(e,f)$.
\item Let $\card B=s$. Then $i\in B$ if and only if $i=e_B(j)$ for some $j\in\nset s$. If $f$ is
multilinear on $B$, then $\blk{\tr(e_B,f)}B(h)=f(h)$ for every $h\in V^d$.
\item If $S\in\Fun s$ is multilinear on $\nset s$, then $h\mapsto\blk SB(h)$ is multilinear on $B$.
\item Let $S\in\Fun s$ be symmetric on $\nset s$. Then $\blk S{\sigma(B)}(h)=\blk SB(h\circ\sigma)$
for every permutation $\sigma$ of $\nset d$ and every $h\in V^d$, and $h\mapsto\blk SB(h)$ is
symmetric on $B$.
\item If $e,e'\colon\nset s\to\nset d$ are injective, then there is a permutation $\sigma$ of
$\nset d$ with $\sigma(e(j))=e'(j)$ for every $j\in\nset s$.
\item Let $e\colon\nset s\to\nset d$ be injective and $\sigma$ a permutation of $\nset d$. Then
$\tr(e,h\mapsto f(h\circ\sigma))=\tr(\sigma^{-1}\circ e,f)$. If $\card B=s$, then
$\Tr_{s,B}(f)=\tr(e_B,f)$, and if $\card B\ne s$, then $\Tr_{s,B}(f)=0$. If $f$ is symmetric on
$B$, then $\Tr_{s,\sigma(B)}(h\mapsto f(h\circ\sigma))=\Tr_{s,B}(f)$.
\item Let $u$ be a finite set, $c\colon u\to K$, $S_\ast\in\Fun s$ and a family $(S_l)_{l\in u}$ in $\Fun s$. Then for
every $h\in V^d$,
\[
\Bigl\langle S_\ast-\sum_{l\in u}c_lS_l\Bigr\rangle_B(h)=\blk{S_\ast}B(h)-\sum_{l\in u}c_l\blk{S_l}B(h),
\qquad
\Bigl\langle\sum_{l\in u}c_lS_l\Bigr\rangle_B(h)=\sum_{l\in u}c_l\blk{S_l}B(h).
\]
\end{enumerate}
\end{lemma}

In (h), the angle brackets denote the block evaluation of \cref{def:form} applied to the function
$S_\ast-\sum_lc_lS_l\in\Fun s$, respectively $\sum_lc_lS_l$.

\begin{proof}
(a) Both tuples take the value $x$ at $e(j)$. At $e(j')$ with $j'\ne j$ both are $z_{j'}$, since
$e(j')\ne e(j)$; at $i\notin e(\nset s)$ both are $0$. Let $e(\nset s)=B$. If $f$ is multilinear
on $B$, then the first condition of \cref{def:blockfns}(a) for $\tr(e,f)$ on $\nset s$ is
trivial, since two tuples in $V^s$ that agree on $\nset s$ are equal, and by the identity just proved
$\tr(e,f)(\upd zjx)=f(\upd{z^e}{e(j)}x)$, so additivity and homogeneity at $j$ follow from those of
$f$ at $e(j)\in B$.

Let $f$ be symmetric on $B$ and $\tau$ a permutation of $\nset s$. Let $\sigma$ be the permutation
of $\nset d$ with $\sigma(e(j))=e(\tau(j))$ for $j\in\nset s$ and $\sigma(i)=i$ for $i\notin
e(\nset s)$; it fixes every point outside $B$. Then $(z\circ\tau)^e=z^e\circ\sigma$: at $e(j)$ the
left side is $z_{\tau(j)}$ and the right side is $z^e_{e(\tau(j))}=z_{\tau(j)}$, and at $i\notin
e(\nset s)$ both sides are $0$, since $\sigma(i)=i$. Hence
$\tr(e,f)(z\circ\tau)=f(z^e\circ\sigma)=f(z^e)=\tr(e,f)(z)$.

Let $f$ be $p$-classical on $B$, let $A\subseteq\nset s$ with $\card A=p$, and let $z$ be constant
on $A$. Then $e(A)\subseteq B$ and $\card{e(A)}=p$ because $e$ is injective, and $z^e$ is constant
on $e(A)$ because $z^e_{e(j)}=z_j$. Hence $\tr(e,f)(z)=f(z^e)=0$.

(b) For every $j$, $e'(j)\in e(\nset s)$, so there is $\tau(j)\in\nset s$ with $e(\tau(j))=e'(j)$.
If $\tau(j)=\tau(j')$, then $e'(j)=e'(j')$ and $j=j'$; so $\tau$ is an injective self-map of the
finite set $\nset s$, hence a permutation. For the second assertion let $\tau$ be as in the first.
Then $z^{e'}=(z\circ\tau^{-1})^e$ for every $z\in V^s$: at $e(j)=e'(\tau^{-1}(j))$ both sides are
$z_{\tau^{-1}(j)}$, and at a point outside $e(\nset s)=e'(\nset s)$ both are $0$. Hence
$\tr(e',f)(z)=\tr(e,f)(z\circ\tau^{-1})=\tr(e,f)(z)$, the last equality by the symmetry of
$\tr(e,f)$ on $\nset s$ from (a).

(c) The image of the increasing enumeration $e_B$ is $B$. If $f$ is multilinear on $B$, then by
\cref{def:form} and \cref{def:transport}, $\blk{\tr(e_B,f)}B(h)=f\bigl((h\circ e_B)^{e_B}\bigr)$.
The tuples $(h\circ e_B)^{e_B}$ and $h$ agree on $B$, since every $i\in B$ is $e_B(j)$ for some $j$
and $(h\circ e_B)^{e_B}_{e_B(j)}=h_{e_B(j)}$. So the two values of $f$ coincide.

(d) If $\card B=s$, then $\blk SB(h)=S(h\circ e_B)$, which is multilinear on $B$ by
\cref{lem:closure}(f) applied to the injection $e_B$, whose image is $B$ by (c). If $\card B\ne
s$, then $\blk SB$ is the zero function, which is multilinear on $B$ by \cref{lem:closure}(a).

(e) Suppose $\card B=s$. Then $\card{\sigma(B)}=s$. The maps $j\mapsto\sigma(e_B(j))$ and
$e_{\sigma(B)}$ from $\nset s$ to $\nset d$ both have image $\sigma(B)$, and the second is
injective; by (b) there is a permutation $\tau$ of $\nset s$ with
$e_{\sigma(B)}(j)=\sigma(e_B(\tau(j)))$ for every $j$. Hence, with $z=(h_{\sigma(e_B(j))})_{j\in
\nset s}=(h\circ\sigma)\circ e_B$,
\[
\blk S{\sigma(B)}(h)=S\bigl((h_{e_{\sigma(B)}(j)})_j\bigr)=S(z\circ\tau)=S(z)
=\blk SB(h\circ\sigma),
\]
using the symmetry of $S$ on $\nset s$. If $\card B\ne s$, then $\card{\sigma(B)}\ne s$ and both
sides are $0$. For the second assertion let $\sigma$ fix every point outside $B$. Then
$\sigma(B)=B$, so $\blk SB(h\circ\sigma)=\blk S{\sigma(B)}(h)=\blk SB(h)$.

(f) The map $e'\circ e^{-1}$ is a bijection from $e(\nset s)$ onto $e'(\nset s)$. These two
subsets of $\nset d$ have $s$ elements each, so their complements have the same number of
elements, and the bijection extends to a permutation $\sigma$ of $\nset d$ by any bijection
between the complements. Then $\sigma(e(j))=e'(j)$.

(g) Write $e''=\sigma^{-1}\circ e$, which is injective. For $z\in V^s$,
$\tr(e,h\mapsto f(h\circ\sigma))(z)=f(z^e\circ\sigma)$, and $z^e\circ\sigma=z^{e''}$: at
$i=e''(j)$ we have $\sigma(i)=e(j)$, so both sides are $z_j$; at $i\notin e''(\nset s)$ we have
$\sigma(i)\notin e(\nset s)$, so both sides are $0$. This proves the first identity. The values of
$\Tr_{s,B}$ are those of \cref{def:transport}. Let $f$ be symmetric on $B$. If $\card B=s$, then
$\card{\sigma(B)}=s$, and by the first identity
\[
\Tr_{s,\sigma(B)}(h\mapsto f(h\circ\sigma))=\tr(e_{\sigma(B)},h\mapsto f(h\circ\sigma))
=\tr(\sigma^{-1}\circ e_{\sigma(B)},f).
\]
The map $\sigma^{-1}\circ e_{\sigma(B)}$ is injective with image $\sigma^{-1}(\sigma(B))=B$, so by
(b) the right side equals $\tr(e_B,f)=\Tr_{s,B}(f)$. If $\card B\ne s$, then $\card{\sigma(B)}\ne
s$ and both sides are $0$.

(h) If $\card B=s$, both identities are the evaluation of a linear combination of functions on
$V^s$ at the point $h\circ e_B$. If $\card B\ne s$, every block evaluation in them is $0$.
\end{proof}

\subsection{Terms, slicing and relative partition rank}\label{sec:terms}

The proof of \cref{thm:symmetric} manipulates finite sums of terms (\cref{def:term}). The first
lemma below gives the values and the validity of the terms produced by the operations of
\cref{def:term-ops}; the second is the calculus of relative partition rank (\cref{def:decomp}),
including the passage from the partition rank of \cref{def:prank} to $\Dec$, which is the starting
point of the proofs of \cref{thm:symmetric,thm:polynomial}.

\begin{lemma}\label{lem:terms}
Let $t=(P,f,c)$ be a term.
\begin{enumerate}[label=(\alph*)]
\item If $t$ is valid on $J\subseteq\nset d$, then $\ev(t)$ is multilinear on $J$. If $I\in P$,
then $\ev(t)(h)=c\,f_I(h)\prod_{B\in P\setminus\{I\}}f_B(h)$ for every $h\in V^d$. If $t$ is
valid on some $J_0\subseteq\nset d$, $J\in P$, $I\subseteq J$ and $x,y\in V^d$, then
\[
\ev(t)(\pw_I(x,y))=\Bigl(c\prod_{B\in P\setminus\{J\}}f_B(y)\Bigr)\,f_J(\pw_I(x,y)).
\]
\item For $a\in K$ and $h\in V^d$, $\ev(\coef(a,t))(h)=a\prod_{B\in P}f_B(h)$; if $t$ is valid on
$J$, then so is $\coef(a,t)$. For $I\subseteq\nset d$, $g\in\Fun d$, $a\in K$ and $h\in V^d$,
$\ev(\single(I,g,a))(h)=a\,g(h)$; if $I\ne\emptyset$ and $g$ is multilinear on $I$, then
$\single(I,g,a)$ is valid on $I$. Let $\sigma$ be a permutation of $\nset d$. For every
$B\subseteq\nset d$, $\sigma^{-1}(\sigma(B))=B$. For every $h\in V^d$,
$\ev(\perm(\sigma,t))(h)=\ev(t)(h\circ\sigma)$. If $t$ is valid on $J$, then $\perm(\sigma,t)$ is
valid on $\sigma(J)$; if $t$ is valid on $\nset d$, then $\perm(\sigma,t)$ is valid on $\nset d$.
The term $\perm(\sigma,t)$ has $\card P$ blocks and weight $\wt(P)$.
\item Let $t$ be valid on $J\subseteq\nset d$, let $I\subseteq\nset d$ and $y\in V^d$. Then
$\ev(\slice(I,y,t))(h)=\ev(t)(\pw_I(h,y))$ for every $h\in V^d$. If $I\subseteq J$, then
$\slice(I,y,t)$ is valid on $I$. If $I\subseteq J$, $I\ne\emptyset$ and $I\not\subseteq B$ for
every $B\in P$, then $\slice(I,y,t)$ has at least two blocks.
\item Let $t$ be valid on $J\subseteq\nset d$, let $I\in P$, and let $t'=(P',f',c')$ be a term
valid on $I$. Then $P\setminus\{I\}$ and $P'$ are disjoint; $\repl(t,I,t')$ is valid on $J$; and
\[
\ev(\repl(t,I,t'))(h)=c\Bigl(\prod_{B\in P\setminus\{I\}}f_B(h)\Bigr)\ev(t')(h)\qquad(h\in V^d).
\]
If $\card{P'}\ge2$, then $\repl(t,I,t')$ has at least two blocks and its weight is smaller than
$\wt(P)$. Finally, for every term $t$ with $I\in P$, every $g\in\Fun d$ and every $a\in K$, the
set of blocks of $\repl(t,I,\single(I,g,a))$ is $P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:closure}(b) the product $\prod_{B\in P}f_B$ is multilinear on $J$, and by
\cref{lem:closure}(a) so is its multiple by $c$. The second identity splits off the factor at $I$.
For the third, apply the second with $J$ in place of $I$. A block $B\in P\setminus\{J\}$ is
disjoint from $J$ by \cref{lem:weight}(a), hence from $I$, so $\pw_I(x,y)$ agrees with $y$ on $B$,
and $f_B(\pw_I(x,y))=f_B(y)$ because $f_B$ is multilinear on $B$.

(b) The values of $\coef(a,t)$ and $\single(I,g,a)$ are immediate from \cref{def:term-ops}; the
blocks and factors of $\coef(a,t)$ are those of $t$, so validity is unchanged. For
$\single(I,g,a)$, $\{I\}$ is a partition of $I$ by \cref{lem:weight}(a), and its only factor is
$g$. The identity $\sigma^{-1}(\sigma(B))=B$ is clear. The map $B\mapsto\sigma(B)$ is injective,
so
\[
\ev(\perm(\sigma,t))(h)=c\prod_{B\in P}f_{\sigma^{-1}(\sigma(B))}(h\circ\sigma)
=c\prod_{B\in P}f_B(h\circ\sigma)=\ev(t)(h\circ\sigma).
\]
If $t$ is valid on $J$, then $\{\sigma(B):B\in P\}$ is a partition of $\sigma(J)$ by
\cref{lem:weight}(a), and the factor of $\perm(\sigma,t)$ at $\sigma(B_0)$, $B_0\in P$, is
$h\mapsto f_{B_0}(h\circ\sigma)$, which is multilinear on $\sigma(B_0)$ by \cref{lem:closure}(d).
Since $\sigma(\nset d)=\nset d$, validity on $\nset d$ is the case $J=\nset d$. The number of
blocks is preserved because $B\mapsto\sigma(B)$ is injective, and the weight by
\cref{lem:weight}(b).

(c) Write $P_I=\{B\in P:B\cap I\ne\emptyset\}$. Every $B\in P_I$ has its trace $B\cap I$ among the
blocks of $\slice(I,y,t)$, so grouping the factors of $\prod_{B\in P_I}f_B(\pw_I(h,y))$ according to
the trace gives
\[
\prod_{B'}\ \prod_{B\in P_I,\ B\cap I=B'}f_B(\pw_I(h,y))=\prod_{B\in P_I}f_B(\pw_I(h,y)),
\]
where $B'$ runs over the blocks of $\slice(I,y,t)$. For $B\in P\setminus P_I$ the tuple
$\pw_I(h,y)$ agrees with $y$ on $B$, so $f_B(y)=f_B(\pw_I(h,y))$ by multilinearity of $f_B$ on $B$.
Multiplying, $\ev(\slice(I,y,t))(h)=c\prod_{B\in P\setminus P_I}f_B(y)\prod_{B\in
P_I}f_B(\pw_I(h,y))=\ev(t)(\pw_I(h,y))$.

Let $I\subseteq J$. For $B_0\in P_I$, the only $B\in P_I$ with $B\cap I=B_0\cap I$ is $B_0$: a
point $i\in B_0\cap I$ lies in $B$, so $B=B_0$ by \cref{lem:weight}(a). The blocks of the slice are
nonempty by definition. If $B_0\cap I\ne B_1\cap I$ for $B_0,B_1\in P$, then $B_0\ne B_1$, so $B_0$
and $B_1$ are disjoint, and so are their traces. If $i\in I$, then $i\in J$, so $i\in B$ for some
$B\in P$, and $i\in B\cap I$, which is nonempty; conversely every trace is contained in $I$. So the
blocks of the slice form a partition of $I$. Since $B_0$ is the only block of $P_I$ with trace $B_0\cap I$, the factor at the block
$B_0\cap I$ is $h\mapsto f_{B_0}(\pw_I(h,y))$, which is multilinear on $I\cap B_0$ by
\cref{lem:closure}(c).

Suppose in addition that $I\ne\emptyset$ and that no block of $P$ contains $I$. A point of $I$
lies in a block of the slice, so the slice has at least one block. If it had exactly one block
$B'$, then $I\subseteq B'$ by the covering condition, and $B'=B_0\cap I\subseteq B_0$ for some
$B_0\in P$, so $I\subseteq B_0$, a contradiction.

(d) The blocks of $t'$ are nonempty subsets of $I$, so $P\setminus\{I\}$ and $P'$ are disjoint by
\cref{lem:weight}(a), and $(P\setminus\{I\})\cup P'$ is a partition of $J$ by the same lemma. The
factor of $\repl(t,I,t')$ at $B\in P\setminus\{I\}$ is $f_B$, multilinear on $B$; at $B\in P'$,
which is not in $P\setminus\{I\}$, it is $f'_B$, multilinear on $B$. By disjointness the product
over $(P\setminus\{I\})\cup P'$ splits into the product over $P\setminus\{I\}$ of the $f_B$ and
the product over $P'$ of the $f'_B$; with the coefficient $cc'$ this is the stated value. If
$\card{P'}\ge2$, then by disjointness $\repl(t,I,t')$ has $\card{P\setminus\{I\}}+\card{P'}\ge2$
blocks, and its weight is smaller than $\wt(P)$ by \cref{lem:weight}(c). Finally, the blocks of
$\repl(t,I,\single(I,g,a))$ are $(P\setminus\{I\})\cup\{I\}=P$, since $I\in P$.
\end{proof}

\begin{lemma}\label{lem:decomp}
Let $W\subseteq V$, $B\subseteq\nset d$, $u,v\in\Fun d$ and $N,M\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $\Dec(W,B,u,N)$ and $N\le M$, then $\Dec(W,B,u,M)$. If $\Dec(W,B,u,N)$ and $W'\subseteq
W$, then $\Dec(W',B,u,N)$. If $\Dec(W,B,u,N)$ and $u(h)=v(h)$ for every $h\in W^d$, then
$\Dec(W,B,v,N)$. The zero function satisfies $\Dec(W,B,0,0)$. If $\Dec(W,B,u,N)$ and
$\Dec(W,B,v,M)$, then $\Dec(W,B,u+v,N+M)$. If $\Dec(W,B,u,N)$ and $c\in K$, then
$\Dec(W,B,h\mapsto c\,u(h),N)$. If $s$ is a finite set and $F_a\in\Fun d$ satisfies
$\Dec(W,B,F_a,N)$ for every $a\in s$, then $\Dec(W,B,h\mapsto\sum_{a\in s}F_a(h),\card s\,N)$. If
$\Dec(W,B,u,N)$ and $\sigma$ is a permutation of $\nset d$, then
$\Dec(W,\sigma(B),h\mapsto u(h\circ\sigma),N)$.
\item Let $W,W'\subseteq V$, $T\in\Fun d$, and let $\pi\colon V\to V$ be $K$-linear with
$\pi(x)\in W$ for every $x\in W'$. If $\Dec(W,\nset d,T,N)$, then $\Dec(W',\nset d,h\mapsto
T(\pi\circ h),N)$.
\item Let $A\subseteq\nset d$. If $A\ne\emptyset$, then $A\ne\nset d\setminus A$; if moreover
$\nset d\setminus A\ne\emptyset$, then $\{A,\nset d\setminus A\}$ is a partition of $\nset d$. If
$T\colon V^d\to K$ has partition rank at most $r$, then $\Dec(W,\nset d,T,r)$ for every
$W\subseteq V$.
\item Let $B'\subseteq\nset d$ and $s\in\N$, let $u$ be multilinear on $B'$ with $\Dec(W,B',u,M)$,
and let $\card B=s$. Then $\Dec(W,B,h\mapsto\blk{\Tr_{s,B'}(u)}B(h),M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first three assertions keep the family of terms of \cref{def:decomp}: its size is at most
$N\le M$; an identity on $W^d$ holds on $W'^d$; and $v(h)=u(h)=\sum_a\ev(t_a)(h)$ for $h\in W^d$.
For the zero function take the empty family. For $u+v$, take the disjoint union of the two
families: it has at most $N+M$ members, each valid on $B$ with at least two blocks, and the sum of
their values is $u+v$ on $W^d$. For $c\,u$, replace each $t_a=(P_a,f_a,c_a)$ by
$\coef(c\,c_a,t_a)$, which is valid on $B$ with the same blocks by \cref{lem:terms}(b); its value
is $c\,c_a\prod_{B'\in P_a}f_{a,B'}=c\,\ev(t_a)$, so the values sum to $c\,u$ on $W^d$. The
assertion on finite sums follows by induction on $s$: for $s=\emptyset$ the sum is the zero
function, and $\Dec(W,B,0,0)$; if $a\notin s$, then the cases $F_a$ and $s$ give, by the assertion
on sums, $\Dec(W,B,F_a+\sum_{b\in s}F_b,N+\card s\,N)$, and $N+\card s\,N=\card{s\cup\{a\}}\,N$.
For the permutation, replace each $t_a$ by $\perm(\sigma,t_a)$, which is valid on $\sigma(B)$ with
the same number of blocks by \cref{lem:terms}(b). If $h\in W^d$, then $h\circ\sigma\in W^d$, and
\[
u(h\circ\sigma)=\sum_a\ev(t_a)(h\circ\sigma)=\sum_a\ev(\perm(\sigma,t_a))(h).
\]

(b) Let $(t_a)_{a\in\iota}$ witness $\Dec(W,\nset d,T,N)$, $t_a=(P_a,f_a,c_a)$. Let $t'_a$ have the
blocks $P_a$, the factors $h\mapsto f_{a,B}(\pi\circ h)$ and the coefficient $c_a$. Each $t'_a$ is
valid on $\nset d$ by \cref{lem:closure}(g) and has $\card{P_a}\ge2$ blocks. If $h\in W'^d$, then
$\pi\circ h\in W^d$, so $T(\pi\circ h)=\sum_a\ev(t_a)(\pi\circ h)=\sum_a\ev(t'_a)(h)$.

(c) If $i\in A$, then $i\notin\nset d\setminus A$, so $A\ne\nset d\setminus A$. If both sets are
nonempty, they are disjoint and their union is $\nset d$, so they form a partition of $\nset d$.
Now let $A_j$, $a_j$, $b_j$ for $j\in\nset r$ be as in \cref{def:prank}. For $j\in\nset r$ let
$t_j$ be the term with the blocks $\{A_j,\nset d\setminus A_j\}$, the factor
$h\mapsto a_j(\res h{A_j})$ at $A_j$ and $h\mapsto b_j(\res h{\nset d\setminus A_j})$ at every
other block, and the coefficient $1$. Its blocks form a partition of $\nset d$ by the first part,
its two factors are multilinear on $A_j$ and on $\nset d\setminus A_j$ by \cref{lem:closure}(f),
and it has exactly two blocks because $A_j\ne\nset d\setminus A_j$. Its value is
$a_j(\res h{A_j})\,b_j(\res h{\nset d\setminus A_j})$, so $T(h)=\sum_{j\in\nset r}\ev(t_j)(h)$ for
every $h\in V^d$, in particular for $h\in W^d$. The family has $r$ members.

(d) Suppose $\card{B'}=s$. By \cref{lem:block-forms}(f) there is a permutation $\sigma$ of $\nset
d$ with $\sigma(e_{B'}(j))=e_B(j)$ for every $j\in\nset s$; by \cref{lem:block-forms}(c),
$\sigma(B')=B$. By (a), $\Dec(W,B,h\mapsto u(h\circ\sigma),M)$. For every $h\in V^d$, by
\cref{lem:block-forms}(g) and the definitions,
\[
\blk{\Tr_{s,B'}(u)}B(h)=\tr(e_{B'},u)(h\circ e_B)=u\bigl((h\circ e_B)^{e_{B'}}\bigr),
\]
and the tuples $(h\circ e_B)^{e_{B'}}$ and $h\circ\sigma$ agree on $B'$: at $e_{B'}(j)$ the first
is $h_{e_B(j)}$ and the second is $h_{\sigma(e_{B'}(j))}=h_{e_B(j)}$. Since $u$ is multilinear on
$B'$, $\blk{\Tr_{s,B'}(u)}B(h)=u(h\circ\sigma)$, and the claim follows from (a). If $\card{B'}\ne s$,
then $\Tr_{s,B'}(u)=0$ by \cref{lem:block-forms}(g), the function $h\mapsto\blk0B(h)$ is zero, and
$\Dec(W,B,0,0)$ gives $\Dec(W,B,0,M)$ by (a).
\end{proof}

\subsection{Span representatives}\label{sec:spanreps}

The following lemma is applied in \cref{prop:symmetrise-block} and \cref{prop:cancellation}
with $E=\Fun d$ and $Y=W^d$, which is in general infinite, and in
\cref{prop:top-weight} with $E$ a quotient of $\Fun s$. It writes every member of a family lying
in the span of $\card\iota$ vectors as a combination of at most $\card\iota$ members of the same
family, with coefficients given by linear forms.

\begin{lemma}\label{lem:span-reps}
Let $E$ be a $K$-vector space, $\iota$ a finite set, $A\colon\iota\to E$, $Y$ a set, and
$u\colon Y\to E$ a map with $u(y)\in\operatorname{span}_K\{A_a:a\in\iota\}$ for every $y\in Y$.
Then there are $q\in\N$ with $q\le\card\iota$, points $y_0,\dots,y_{q-1}\in Y$ and linear forms
$\varphi_0,\dots,\varphi_{q-1}$ on $E$ such that
\[
u(y')=\sum_{l\in\nset q}\varphi_l(u(y'))\,u(y_l)\qquad\text{for every }y'\in Y.
\]
\end{lemma}

\begin{proof}
Choose a linearly independent subset $b\subseteq u(Y)$ with
$\operatorname{span}b=\operatorname{span}u(Y)$. Let $M=\operatorname{span}\{A_a:a\in\iota\}$;
every element of $b$ is of the form $u(y)$ and lies in $M$. The space $M$ is spanned by
$\card\iota$ vectors, so it is finite-dimensional of dimension at most $\card\iota$. As a linearly
independent subset of $M$, the set $b$ is finite and $q=\card b\le\dim M\le\card\iota$. Enumerate
$b=\{b_0,\dots,b_{q-1}\}$ and choose $y_l\in Y$ with $u(y_l)=b_l$. The set $b$ is a basis of
$\operatorname{span}b$; for $l\in\nset q$ the coordinate functional of $b_l$ with respect to this
basis is a linear form on $\operatorname{span}b$, which extends to a linear form $\varphi_l$ on
$E$. For $y'\in Y$, $u(y')\in\operatorname{span}u(Y)=\operatorname{span}b$, and the expansion of
$u(y')$ in the basis $b$ is $u(y')=\sum_{l\in\nset q}\varphi_l(u(y'))\,b_l$, which is the claim.
\end{proof}

\section{Symmetrised products and the symmetrisation of block factors}\label{sec:symmetrise}

Throughout this section $K$ is a field, $V$ a $K$-vector space and $d\in\N$. The section has three
parts. \Cref{sec:symprod-props} collects the properties of the symmetrised products of
\cref{def:symmetrised}: multilinearity, symmetry, their identification with the concatenated
symmetric products of \cref{def:symprod}, a normal form for permutation invariant combinations of
labelled products (\cref{lem:coeff-collect}), and the fact that in characteristic $p$ symmetrised
products of symmetric $p$-classical forms of orders at least $2$ are $p$-classical (\cref{lem:symprod-classical}).
\Cref{sec:symmetrise-factors} rewrites an expansion of a symmetric form $T$ so that the factor at
every block is symmetric, and in class $o$ when $T$ is, and removes singleton blocks.
\Cref{sec:cancellation} proves the cancellation lemma, which describes the linear relations
among the terms of top weight of a vanishing combination. These results are the input of the
top-weight reduction (\cref{prop:top-weight}) and of the induction on the weight
(\cref{thm:decomposition-weight}); \cref{lem:fixed-points} is used again in \cref{sec:structure}.

For maps $g\colon\Lambda\to X$ and $g'\colon\Lambda'\to X$ we write $g\sqcup g'$ for the map on the
disjoint union $\Lambda\sqcup\Lambda'$ that equals $g$ on $\Lambda$ and $g'$ on $\Lambda'$, and $0$
for a map with constant value $0$. For a set $\Lambda$ we write $\N^\Lambda$ for the set of maps
$\Lambda\to\N$ and $\nset{d+1}^\Lambda=\{0,1,\dots,d\}^\Lambda$ for its subset of maps with values at most $d$. For a
map $e$ of a set to itself, $e^{\circ n}$ is its $n$-th iterate.

\subsection{Symmetrised products}\label{sec:symprod-props}

\begin{lemma}\label{lem:symprod}
Let $\Lambda$ be a set and $g=(g_x)_{x\in\Lambda}$ a family of forms, $g_x=(s_x,S_x)$. In every claim on $\SP_g$, in the sums over maps $P\to\Lambda$ and over labellings in (c) and (e), and in (d) and (g), $\Lambda$ is finite.
\begin{enumerate}[label=(\alph*)]
\item If $S_x$ is multilinear on $\nset{s_x}$ for every $x\in\Lambda$, then $\lev(g,L,\cdot)$ is
multilinear on $\nset d$ for every labelling $L$ of $\nset d$ by $\Lambda$ such that $\supp L$ is a
partition of $\nset d$, and $\SP_g(\mu)$ is multilinear on $\nset d$ for every $\mu\in\N^\Lambda$.
\item Let $\Theta$ be a set, $L$ a labelling of $\nset d$ by $\Theta$ and $\sigma$ a permutation of
$\nset d$. Then $\cnt_{\pl\sigma L}=\cnt_L$, $\supp(\pl\sigma L)=\{\sigma(B):B\in\supp L\}$ and
$\pl{\sigma^{-1}}{(\pl\sigma L)}=L$, and if $\supp L$ is a partition of $\nset d$, then so is
$\supp(\pl\sigma L)$. If $S_x$ is symmetric on $\nset{s_x}$ for every $x\in\Lambda$, then
$\lev(g,\pl\sigma L,h)=\lev(g,L,h\circ\sigma)$ for every labelling $L$ of $\nset d$ by $\Lambda$,
every permutation $\sigma$ of $\nset d$ and every $h\in V^d$, and
$\SP_g(\mu)(h\circ\sigma)=\SP_g(\mu)(h)$ for every $\mu\in\N^\Lambda$, every permutation $\sigma$
of $\nset d$ and every $h\in V^d$.
\item Let $\Theta$ be a set, $P$ a finite set of subsets of $\nset d$ and $\alpha\colon P\to\Theta$.
Then $\supp\lab(P,\alpha)=P$, and $\cnt_{\lab(P,\alpha)}(x)=\card{\{B\in P:\alpha(B)=x\}}$ for every
$x\in\Theta$. For $\alpha\colon P\to\Lambda$ and $h\in V^d$,
$\lev(g,\lab(P,\alpha),h)=\prod_{B\in P}\blk{S_{\alpha(B)}}{B}(h)$, and for every map $F$ from the
labellings of $\nset d$ by $\Lambda$ to an additive commutative monoid,
\[
\sum_{\alpha\colon P\to\Lambda}F\bigl(\lab(P,\alpha)\bigr)=\sum_{L\,:\,\supp L=P}F(L),
\]
the sum on the right over the labellings $L$ of $\nset d$ by $\Lambda$ with $\supp L=P$. The set of
parts of a set partition of $\nset d$ is a partition of $\nset d$. Finally, let $M\in\N$,
$k\colon\nset M\to\N$, let $S_i\colon V^{k_i}\to K$ be a $k_i$-linear form for every $i\in\nset M$,
and let $g^S_i=(k_i,S_i)$. Then $\Sym^\mu(S)(h)=\SP_{g^S}(\mu)(h)$ for every $\mu\colon\nset M\to\N$
and every $h\in V^d$.
\item Let $\Lambda'$ be a finite set, $e\colon\Lambda\to\Lambda'$ injective, $g'\colon\Lambda'\to$
forms and $\mu'\in\N^{\Lambda'}$ with $\mu'(y)=0$ for every $y\in\Lambda'\setminus e(\Lambda)$.
Then $\SP_{g'}(\mu')=\SP_{g'\circ e}(\mu'\circ e)$. In particular, for every finite set $\Lambda'$,
every $g'\colon\Lambda'\to$ forms, every $\mu\in\N^\Lambda$ and every $\nu\in\N^{\Lambda'}$,
$\SP_{g\sqcup g'}(\mu\sqcup0)=\SP_g(\mu)$ and $\SP_{g\sqcup g'}(0\sqcup\nu)=\SP_{g'}(\nu)$.
\item For every finite set $P$ of subsets of $\nset d$ and every map $a$ from (subsets of
$\nset d$)${}\times\Lambda$ to $K$,
\[
\prod_{B\in P}\ \sum_{x\in\Lambda}a(B,x)=\sum_{L\,:\,\supp L=P}\ \prod_{B\in P}a\bigl(B,L(B)\bigr),
\]
the sum over the labellings $L$ of $\nset d$ by $\Lambda$ with $\supp L=P$.
\item If $L$ is a labelling of $\nset d$ by $\Lambda$, $B\subseteq\nset d$ and $x\in\Lambda$ with
$L(B)=x$ and $\card B\ne s_x$, then $\lev(g,L,h)=0$ for every $h\in V^d$. If $\Theta$ is a set and
$L$ a labelling of $\nset d$ by $\Theta$ such that $\supp L$ is a partition of $\nset d$, then
$\cnt_L(x)\le d$ for every $x\in\Theta$. If $\mu\in\N^\Lambda$ satisfies
$\sum_{x\in\Lambda}\mu(x)s_x\ne d$, then $\SP_g(\mu)(h)=0$ for every $h\in V^d$.
\item For every finite set $\Lambda'$, every $g'\colon\Lambda'\to$ forms and all maps
$c\colon\N^\Lambda\to K$ and $c'\colon\N^{\Lambda'}\to K$ there is
$c''\colon\N^{\Lambda\sqcup\Lambda'}\to K$ such that for every $h\in V^d$
\[
\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\SP_g(\mu)(h)+\sum_{\nu\in\nset{d+1}^{\Lambda'}}c'(\nu)\SP_{g'}(\nu)(h)
=\sum_{\xi\in\nset{d+1}^{\Lambda\sqcup\Lambda'}}c''(\xi)\SP_{g\sqcup g'}(\xi)(h).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\supp L$ be a partition of $\nset d$. By \cref{def:symmetrised},
$\lev(g,L,h)=\prod_{B\in\supp L}\blk{S_{L(B)}}{B}(h)$. For $B\in\supp L$ with $L(B)=x$, the function
$\blk{S_x}{B}$ is multilinear on $B$ by \cref{lem:block-forms}(d), since $S_x$ is multilinear on
$\nset{s_x}$. A product over the blocks of a partition of $\nset d$ of functions multilinear on the
respective blocks is multilinear on $\nset d$ (\cref{lem:closure}(b)). Hence $\lev(g,L,\cdot)$ is
multilinear on $\nset d$, and $\SP_g(\mu)$, a finite sum of such functions, is multilinear on
$\nset d$ by \cref{lem:closure}(a).

(b) The map $B\mapsto\sigma^{-1}(B)$ is a bijection from $\{B:(\pl\sigma L)(B)=x\}$ onto
$\{B:L(B)=x\}$, with inverse $B\mapsto\sigma(B)$, because $(\pl\sigma L)(B)=L(\sigma^{-1}(B))$ and
$\sigma^{-1}(\sigma(B))=B$; hence $\cnt_{\pl\sigma L}=\cnt_L$. A set $B$ lies in
$\supp(\pl\sigma L)$ if and only if $\sigma^{-1}(B)\in\supp L$, that is, if and only if
$B=\sigma(B_0)$ for some $B_0\in\supp L$ (namely $B_0=\sigma^{-1}(B)$). Next,
$(\pl{\sigma^{-1}}{(\pl\sigma L)})(B)=(\pl\sigma L)(\sigma(B))=L(\sigma^{-1}(\sigma(B)))=L(B)$. If
$\supp L$ is a partition of $\nset d$, then $\{\sigma(B):B\in\supp L\}$ is a partition of
$\sigma(\nset d)=\nset d$ by \cref{lem:weight}(a), and this set is $\supp(\pl\sigma L)$.

Now let every $S_x$ be symmetric on $\nset{s_x}$. In the product
$\lev(g,\pl\sigma L,h)=\prod_{B\subseteq\nset d}\lambda'_B$ of \cref{def:symmetrised} we substitute
$B=\sigma(B_0)$, which runs over all subsets of $\nset d$ as $B_0$ does. Since
$(\pl\sigma L)(\sigma(B_0))=L(B_0)$, the factor $\lambda'_{\sigma(B_0)}$ is $1$ if $L(B_0)=\bot$
and $\blk{S_x}{\sigma(B_0)}(h)$ if $L(B_0)=x$; by \cref{lem:block-forms}(e),
$\blk{S_x}{\sigma(B_0)}(h)=\blk{S_x}{B_0}(h\circ\sigma)$. Hence the factor equals the factor of
$\lev(g,L,h\circ\sigma)$ at $B_0$, and $\lev(g,\pl\sigma L,h)=\lev(g,L,h\circ\sigma)$. For the last
claim, the map $L\mapsto\pl\sigma L$ sends the index set $\{L:\supp L\text{ is a partition of
}\nset d,\ \cnt_L=\mu\}$ of $\SP_g(\mu)$ into itself by the first part, and so does
$L\mapsto\pl{\sigma^{-1}}L$; the two maps are inverse to each other since
$\pl{\sigma^{-1}}{(\pl\sigma L)}=L$ and $\pl\sigma{(\pl{\sigma^{-1}}L)}=L$. Reindexing the sum by
$L\mapsto\pl\sigma L$,
\[
\SP_g(\mu)(h\circ\sigma)=\sum_L\lev(g,L,h\circ\sigma)=\sum_L\lev(g,\pl\sigma L,h)=\SP_g(\mu)(h).
\]

(c) By \cref{def:labelling}(d), $\lab(P,\alpha)(B)\ne\bot$ if and only if $B\in P$, so
$\supp\lab(P,\alpha)=P$. The sets $B$ with $\lab(P,\alpha)(B)=x$ are exactly the $B\in P$ with
$\alpha(B)=x$, which gives the formula for the count. The formula for $\lev$ is the product formula
of \cref{def:symmetrised} with $\supp\lab(P,\alpha)=P$ and $\lab(P,\alpha)(B)=\alpha(B)$ for
$B\in P$. For the sum, the map $\alpha\mapsto\lab(P,\alpha)$ is a bijection from the set of maps
$P\to\Lambda$ onto the set of labellings $L$ with $\supp L=P$; its inverse sends $L$ to the map
$B\mapsto L(B)$ on $P$, which takes values in $\Lambda$ because $P=\supp L$. Indeed
$\lab(P,\alpha)(B)=\alpha(B)$ for $B\in P$; and if $\supp L=P$, then $\lab(P,B\mapsto L(B))$ agrees
with $L$ on $P$ and takes the value $\bot=L(B)$ at every $B\notin P$. The parts of a set partition of $\nset d$ are nonempty, pairwise disjoint and cover
$\nset d$, which is \cref{def:partition} with $J=\nset d$; conversely, a partition $Q$ of $\nset d$ in the
sense of \cref{def:partition} consists of nonempty, pairwise disjoint sets with union $\nset d$, so it is
the set of parts of a set partition of $\nset d$.

For the identity $\Sym^\mu(S)=\SP_{g^S}(\mu)$, fix $h$ and put $G(L)=\lev(g^S,L,h)$ if
$\cnt_L=\mu$ and $G(L)=0$ otherwise. For $g^S$ the block value of \cref{def:blockval} and the block
evaluation of \cref{def:form} agree. First let $\pi$ be a set partition of $\nset d$, with set of
parts $P$. For $l\colon P\to\nset M$, the condition of \cref{def:symprod},
$\card{\{B\in P:l(B)=i\}}=\mu_i$ for every $i$, says $\cnt_{\lab(P,l)}=\mu$ by the formula for the
count, and $\prod_{B\in P}\blk{S_{l(B)}}{B}(h)=\lev(g^S,\lab(P,l),h)$. Hence the inner sum of
\cref{def:symprod} for $\pi$ equals $\sum_{l\colon P\to\nset M}G(\lab(P,l))$, which equals
$\sum_{L:\supp L=P}G(L)$ by the bijection above. Second, for distinct set partitions the sets
$\{L:\supp L=P\}$ are disjoint, since a set partition is determined by its set of parts, and the
union of these sets over all set partitions of $\nset d$ is the set of labellings $L$ with $\supp L$
a partition of $\nset d$, by the two facts on parts just proved. Summing over all set partitions,
\[
\Sym^\mu(S)(h)=\sum_{L\,:\,\supp L\text{ partition of }\nset d}G(L)=
\sum_{L\,:\,\supp L\text{ partition of }\nset d,\ \cnt_L=\mu}\lev(g^S,L,h)=\SP_{g^S}(\mu)(h).
\]

(d) For a labelling $L$ of $\nset d$ by $\Lambda$ let $\operatorname{fw}(L)$ be the labelling by
$\Lambda'$ with $\operatorname{fw}(L)(B)=e(L(B))$ if $L(B)\ne\bot$ and $\operatorname{fw}(L)(B)=\bot$
otherwise. For a labelling $L'$ by $\Lambda'$ let $\operatorname{bw}(L')(B)=x$ if $L'(B)=e(x)$ for
some (unique, as $e$ is injective) $x\in\Lambda$, and $\operatorname{bw}(L')(B)=\bot$ otherwise.
Then $\operatorname{bw}(\operatorname{fw}(L))=L$ for every $L$. If $\cnt_{L'}=\mu'$, then no label
outside $e(\Lambda)$ occurs in $L'$, since such a label $y$ would have $\cnt_{L'}(y)\ge1$ while
$\mu'(y)=0$; hence $\operatorname{fw}(\operatorname{bw}(L'))=L'$ for such $L'$. Moreover
$\supp\operatorname{fw}(L)=\supp L$, $\cnt_{\operatorname{fw}(L)}(e(x))=\cnt_L(x)$ for $x\in\Lambda$
(by injectivity of $e$), $\cnt_{\operatorname{fw}(L)}(y)=0$ for $y\notin e(\Lambda)$, and
$\lev(g',\operatorname{fw}(L),h)=\lev(g'\circ e,L,h)$ factor by factor. Consequently
$\operatorname{bw}$ maps the index set $\{L':\supp L'\text{ partition of }\nset d,\ \cnt_{L'}=\mu'\}$
of $\SP_{g'}(\mu')$ into the index set $\{L:\supp L\text{ partition of }\nset d,\
\cnt_L=\mu'\circ e\}$ of $\SP_{g'\circ e}(\mu'\circ e)$, $\operatorname{fw}$ maps the second into the
first (the count of $\operatorname{fw}(L)$ is $\mu'(e(x))$ at $e(x)$ and $0=\mu'(y)$ at
$y\notin e(\Lambda)$), the two maps are mutually inverse on these sets, and the summands correspond.
This proves $\SP_{g'}(\mu')=\SP_{g'\circ e}(\mu'\circ e)$. The two special cases are the inclusions
$e$ of $\Lambda$ and of $\Lambda'$ into $\Lambda\sqcup\Lambda'$: for $\mu\sqcup0$ the values off
$\Lambda$ are $0$, $(g\sqcup g')\circ e=g$ and $(\mu\sqcup0)\circ e=\mu$, and symmetrically for
$0\sqcup\nu$.

(e) Distributivity of the finite product over the finite sums gives
$\prod_{B\in P}\sum_{x}a(B,x)=\sum_{\alpha\colon P\to\Lambda}\prod_{B\in P}a(B,\alpha(B))$. Put
$F(L)=\prod_{B\in P}a(B,L(B))$ for labellings $L$ with $L(B)\ne\bot$ for $B\in P$ (and $F(L)=0$
otherwise); since $\lab(P,\alpha)(B)=\alpha(B)$ for $B\in P$, the right side is
$\sum_\alpha F(\lab(P,\alpha))$, which equals $\sum_{L:\supp L=P}F(L)$ by (c).

(f) If $L(B)=x$ and $\card B\ne s_x$, the factor of $\lev(g,L,h)$ at $B$ is $\blk{S_x}{B}(h)=0$ by
\cref{def:form}. If $\supp L$ is a partition of $\nset d$, the set $\{B:L(B)=x\}$ is contained in
$\supp L$, which has at most $d$ elements by \cref{lem:weight}(a); hence $\cnt_L(x)\le d$. For the
last claim let $L$ be in the index set of $\SP_g(\mu)$ and suppose $\lev(g,L,h)\ne0$. By the first
claim, $\card B=s_x$ whenever $L(B)=x$. Since $\supp L$ is a partition of $\nset d$,
\cref{lem:weight}(a) gives
\[
d=\sum_{B\in\supp L}\card B=\sum_{B\subseteq\nset d,\ L(B)\ne\bot}s_{L(B)}
=\sum_{x\in\Lambda}\cnt_L(x)\,s_x=\sum_{x\in\Lambda}\mu(x)s_x,
\]
where the third equality groups the subsets $B$ by their label. This contradicts the hypothesis, so
every summand of $\SP_g(\mu)(h)$ vanishes.

(g) For $\xi\in\N^{\Lambda\sqcup\Lambda'}$ let $\xi_\Lambda$ and $\xi_{\Lambda'}$ be its
restrictions to $\Lambda$ and $\Lambda'$, and put
\[
c''(\xi)=[\xi_{\Lambda'}=0]\,c(\xi_\Lambda)+[\xi_\Lambda=0]\,c'(\xi_{\Lambda'}),
\]
where $[\cdot]$ is $1$ if the condition holds and $0$ otherwise. The right side of the claimed
identity splits into two sums. In the first, only $\xi$ with $\xi_{\Lambda'}=0$ contribute; the map
$\xi\mapsto\xi_\Lambda$ is a bijection from these $\xi\in\nset{d+1}^{\Lambda\sqcup\Lambda'}$ onto
$\nset{d+1}^\Lambda$, with inverse $\mu\mapsto\mu\sqcup0$, and
$\SP_{g\sqcup g'}(\xi)=\SP_{g\sqcup g'}(\xi_\Lambda\sqcup0)=\SP_g(\xi_\Lambda)$ by (d). So the first
sum is $\sum_\mu c(\mu)\SP_g(\mu)(h)$. In the same way, with $\xi\mapsto\xi_{\Lambda'}$ and
$\nu\mapsto0\sqcup\nu$, the second sum is $\sum_\nu c'(\nu)\SP_{g'}(\nu)(h)$.
\end{proof}

Two labellings whose supports are partitions of $\nset d$, with the same counts and with the size
of every block determined by its label, differ by a permutation of $\nset d$.

\begin{lemma}\label{lem:relabel}
Let $\Lambda$ be a finite set, $k\colon\Lambda\to\N$, and let $L$ and $L'$ be labellings of
$\nset d$ by $\Lambda$ such that $\supp L$ and $\supp L'$ are partitions of $\nset d$,
$\card B=k(x)$ for all $B\subseteq\nset d$ and $x\in\Lambda$ with $L(B)=x$, $\card B=k(x)$ for all
$B\subseteq\nset d$ and $x\in\Lambda$ with $L'(B)=x$, and $\cnt_L=\cnt_{L'}$. Then there is a
permutation $\sigma$ of $\nset d$ with $\pl\sigma L=L'$. Moreover, for every set $\Theta$, every
labelling $L$ of $\nset d$ by $\Theta$ and every permutation $\sigma$ of $\nset d$,
$\wt(\supp(\pl\sigma L))=\wt(\supp L)$.
\end{lemma}

\begin{proof}
For every labelling $L$ and every $x$, the number of blocks $B\in\supp L$ with $L(B)=x$ is
$\cnt_L(x)$, since every $B$ with $L(B)=x$ lies in $\supp L$. Since $\cnt_L=\cnt_{L'}$, for every
$x\in\Lambda$ the sets $\{B\in\supp L:L(B)=x\}$ and $\{B'\in\supp L':L'(B')=x\}$ have the same number
of elements; choosing a bijection between them for each $x$ gives a bijection
$\varphi\colon\supp L\to\supp L'$ with $L'(\varphi(B))=L(B)$ for every $B\in\supp L$. For
$B\in\supp L$ with $L(B)=x$ we get $\card{\varphi(B)}=k(x)=\card B$, so we may choose bijections
$\psi_B\colon B\to\varphi(B)$. Every $i\in\nset d$ lies in exactly one block $B(i)\in\supp L$, and we
define $\sigma(i)=\psi_{B(i)}(i)$. This $\sigma$ is the composite of the bijections
$\nset d\cong\bigsqcup_{B\in\supp L}B\cong\bigsqcup_{B'\in\supp L'}B'\cong\nset d$, the outer two
given by the partitions $\supp L$ and $\supp L'$ of $\nset d$ and the middle one by $\varphi$ and the
$\psi_B$; hence $\sigma$ is a permutation of $\nset d$. For $B\in\supp L$ we have
$\sigma(B)\subseteq\varphi(B)$ and $\card{\sigma(B)}=\card B=\card{\varphi(B)}$, so
$\sigma(B)=\varphi(B)$.

Now let $B'\subseteq\nset d$. If $B'\in\supp L'$, put $B=\varphi^{-1}(B')$; then $\sigma(B)=B'$, so
$\sigma^{-1}(B')=B$ and $(\pl\sigma L)(B')=L(B)=L'(\varphi(B))=L'(B')$. If $B'\notin\supp L'$ and
$\sigma^{-1}(B')\in\supp L$, then $B'=\sigma(\sigma^{-1}(B'))=\varphi(\sigma^{-1}(B'))\in\supp L'$,
which is impossible; hence $(\pl\sigma L)(B')=L(\sigma^{-1}(B'))=\bot=L'(B')$. Thus
$\pl\sigma L=L'$.

For the last claim, $\supp(\pl\sigma L)=\{\sigma(B):B\in\supp L\}$ by \cref{lem:symprod}(b), and the
weight is invariant under $\sigma$ by \cref{lem:weight}(b).
\end{proof}

The next lemma turns a permutation invariant combination of labelled products of a fixed weight
into a combination of symmetrised products. It is applied in the top-weight reduction.

\begin{lemma}\label{lem:coeff-collect}
Let $\Lambda$ be a finite set, $g\colon\Lambda\to$ forms, $w\in\N$, and let $C$ be a map from the
labellings of $\nset d$ by $\Lambda$ to $K$ such that
\begin{enumerate}[label=(\roman*)]
\item $C(\pl\sigma L)=C(L)$ for every labelling $L$ such that $\supp L$ is a partition of $\nset d$
and every permutation $\sigma$ of $\nset d$, and
\item $C(L)=0$ for every labelling $L$ such that $\supp L$ is not a partition of $\nset d$ or
$\wt(\supp L)\ne w$.
\end{enumerate}
Then there is $c\colon\N^\Lambda\to K$ such that for every $h\in V^d$
\[
\sum_L C(L)\lev(g,L,h)=\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\SP_g(\mu)(h),
\]
the sum on the left over all labellings $L$ of $\nset d$ by $\Lambda$.
\end{lemma}

\begin{proof}
Write $g_x=(s_x,S_x)$, and call a labelling $L$ \emph{sized} if $\card B=s_x$ for all $B$ and $x$
with $L(B)=x$. For $\mu\in\N^\Lambda$, if there is a sized labelling $L_0$ with $\supp L_0$ a
partition of $\nset d$, $\cnt_{L_0}=\mu$ and $\wt(\supp L_0)=w$, choose one and put
$c(\mu)=C(L_0)$; otherwise put $c(\mu)=0$.

We claim that $C(L)=c(\cnt_L)$ for every sized labelling $L$ such that $\supp L$ is a partition of
$\nset d$. Let $\mu=\cnt_L$. If the labelling $L_0$ for $\mu$ exists, \cref{lem:relabel} with
$k(x)=s_x$, applied to $L_0$ and $L$, gives a permutation $\sigma$ with $\pl\sigma{L_0}=L$, and by (i)
$C(L)=C(\pl\sigma{L_0})=C(L_0)=c(\mu)$. If it does not exist, then $\wt(\supp L)\ne w$, since
otherwise $L$ itself would qualify, and $C(L)=0=c(\mu)$ by (ii).

Next, for every labelling $L$ and every $h$,
$C(L)\lev(g,L,h)$ equals $c(\cnt_L)\lev(g,L,h)$ if $\supp L$ is a partition of $\nset d$, and $0$
otherwise. Indeed, if $\supp L$ is not a partition, then $C(L)=0$ by (ii). If it is a partition and
$L$ is sized, this is the claim. If it is a partition and $L$ is not sized, then
$\lev(g,L,h)=0$ by \cref{lem:symprod}(f), and both sides vanish. Hence
\[
\sum_L C(L)\lev(g,L,h)=\sum_{L\,:\,\supp L\text{ partition of }\nset d}c(\cnt_L)\lev(g,L,h).
\]
For $L$ in this sum, $\cnt_L\in\nset{d+1}^\Lambda$ by \cref{lem:symprod}(f). Grouping the sum by
the value $\mu=\cnt_L\in\nset{d+1}^\Lambda$, the group of $\mu$ is
$c(\mu)\sum_{L:\supp L\text{ partition},\ \cnt_L=\mu}\lev(g,L,h)=c(\mu)\SP_g(\mu)(h)$.
\end{proof}

The classicality of symmetrised products rests on counting fixed points of an action of order $p$.

\begin{lemma}\label{lem:fixed-points}
\begin{enumerate}[label=(\alph*)]
\item Let $\alpha$ be a finite set, $p$ a prime, $R$ a commutative ring of characteristic $p$,
$e\colon\alpha\to\alpha$ a map with $e^{\circ p}=\mathrm{id}$, $X\subseteq\alpha$ with $e(x)\in X$
for every $x\in X$, and $f\colon\alpha\to R$ with $f(e(x))=f(x)$ for every $x\in X$. Then
\[
\sum_{x\in X}f(x)=\sum_{x\in X,\ e(x)=x}f(x).
\]
\item Let $A\subseteq\nset d$ and $p\in\N$ with $\card A=p$ and $p\ge2$. Then there is a permutation
$c$ of $\nset d$ with $c^p=1$, $c(i)=i$ for every $i\notin A$, and such that for all $i,j\in A$ there
is $m\in\N$ with $c^m(i)=j$.
\item Let $\Theta$ be a set and $L$ a labelling of $\nset d$ by $\Theta$ such that $\supp L$ is a
partition of $\nset d$ and $\card B\ge2$ for every $B\in\supp L$. Let $p$ be a prime,
$A\subseteq\nset d$ with $\card A=p$, and $c$ a permutation of $\nset d$ with $c^p=1$, $c(i)=i$ for
every $i\notin A$, such that for all $i,j\in A$ there is $m\in\N$ with $c^m(i)=j$, and with
$\pl cL=L$. Then $A\subseteq B$ for some $B\in\supp L$.
\item Let $c$ and $\sigma,\tau$ be permutations of $\nset d$, $B\subseteq\nset d$, $m,n\in\N$, and
$L$ a labelling of $\nset d$ by a set $\Theta$. Then $c^0(B)=B$, $c^{m+1}(B)=c(c^m(B))$,
$\pl1L=L$, $\pl\sigma{(\pl\tau L)}=\pl{(\sigma\tau)}L$, the $n$-th iterate of the map
$L\mapsto\pl\sigma L$ is $L\mapsto\pl{\sigma^n}L$, and the $n$-th iterate of the map
$B\mapsto c(B)$ on subsets of $\nset d$ is $B\mapsto c^n(B)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $v\in R$ let $X_v=\{x\in X:f(x)=v\}$. If $x\in X_v$, then $e(x)\in X$ and
$f(e(x))=f(x)=v$, so $e$ maps $X_v$ into itself; its restriction $e_v$ to $X_v$ satisfies
$e_v^{\circ p}=\mathrm{id}$, so it is a permutation of $X_v$ whose order divides $p$. Every orbit of
$e_v$ therefore has $1$ or $p$ elements, and the orbits with one element are the fixed points.
Hence $\card{X_v}\equiv\card{\{x\in X_v:e(x)=x\}}\pmod p$, and since $R$ has characteristic $p$, the
images of these two natural numbers in $R$ coincide. Grouping both sums of the claim by the value
$v$ of $f$, which ranges over the finite set $f(X)$,
\[
\sum_{x\in X}f(x)=\sum_{v\in f(X)}\card{X_v}\,v=\sum_{v\in f(X)}\card{\{x\in X_v:e(x)=x\}}\,v
=\sum_{x\in X,\ e(x)=x}f(x).
\]

(b) Let $\phi\colon\nset p\to A$ be the increasing bijection and $\rho$ the permutation
$j\mapsto j+1\bmod p$ of $\nset p$. Let $c$ be $\phi\rho\phi^{-1}$ on $A$ and the identity off $A$.
Since $\rho$ is a cycle of length $p$ through every point of $\nset p$, $c$ is a cycle of length
$p$ that moves every point of $A$ and fixes every point outside $A$. Its order is $p$, so $c^p=1$,
and as a cycle it acts transitively on the points it moves: for $i=\phi(a)$ and $j=\phi(b)$ in $A$
we have $c^m(i)=j$ with $m=b-a\bmod p$.

(c) First, $c(A)\subseteq A$: if $i\in A$ and $c(i)\notin A$, then $c(c(i))=c(i)$, so $c(i)=i\in A$
by injectivity, a contradiction. By induction $c^m(i)\in A$ for $i\in A$ and every $m$. Since
$\pl cL=L$, we have $L(c(B))=(\pl cL)(c(B))=L(B)$ for every $B$, and by induction (using (d))
$L(c^m(B))=L(B)$ for every $m$ and $B$. As $p\ge2$, $A$ is nonempty; choose $i_0\in A$, and let
$B_0\in\supp L$ be the block containing $i_0$. Then $c^m(B_0)\in\supp L$ for every $m$. Since
$c^p=1$, $c^m=c^{m\bmod p}$ for every $m$.

If $c(B_0)=B_0$, then $c^m(B_0)=B_0$ for every $m$. Every $j\in A$ is $c^m(i_0)$ for some $m$, and
$c^m(i_0)\in c^m(B_0)=B_0$; hence $A\subseteq B_0$, and we are done.

Suppose $c(B_0)\ne B_0$. Then $B_0\subseteq A$: if $j\in B_0\setminus A$, then $c^{-1}(j)=j$, so
$j\in c(B_0)$; the blocks $c(B_0)$ and $B_0$ of the partition $\supp L$ share $j$ and are therefore
equal (\cref{lem:weight}(a)), a contradiction. Let $O=\{c^m(B_0):m<p\}$. Every member of $O$ is
contained in $A$, as $c^m$ maps $A$ into $A$, and has $\card{B_0}$ elements. The members of $O$ are
blocks of $\supp L$, so two distinct members are disjoint. Their union is $A$: every $j\in A$ is
$c^m(i_0)=c^{m\bmod p}(i_0)\in c^{m\bmod p}(B_0)$ for some $m$. Hence
$p=\card A=\card O\cdot\card{B_0}$, so $\card{B_0}$ divides $p$. Since $\card{B_0}\ge2$ and $p$ is
prime, $\card{B_0}=p$. Then $B_0\subseteq A$ and $\card{B_0}=\card A$ give $B_0=A$, and
$c(A)\subseteq A$ with $\card{c(A)}=\card A$ gives $c(B_0)=c(A)=A=B_0$, a contradiction.

(d) $c^0=1$ fixes $B$, and $c^{m+1}(B)=c(c^m(B))$ since $c^{m+1}=c\,c^m$. Next,
$(\pl1L)(B)=L(B)$, and
$(\pl\sigma{(\pl\tau L)})(B)=(\pl\tau L)(\sigma^{-1}(B))=L(\tau^{-1}(\sigma^{-1}(B)))
=L((\sigma\tau)^{-1}(B))=(\pl{(\sigma\tau)}L)(B)$. The statements on iterates follow by induction on
$n$ from these identities: $\pl\sigma{(\pl{\sigma^n}L)}=\pl{\sigma^{n+1}}L$, and
$c(c^n(B))=c^{n+1}(B)$.
\end{proof}

\begin{lemma}\label{lem:symprod-classical}
Let $p$ be a prime, let $K$ have characteristic $p$, let $\Lambda$ be a finite set and
$g\colon\Lambda\to$ forms, $g_x=(s_x,S_x)$, such that for every $x\in\Lambda$ the function $S_x$ is
symmetric on $\nset{s_x}$ and $p$-classical on $\nset{s_x}$, and $s_x\ge2$. Then $\SP_g(\mu)$ is
$p$-classical on $\nset d$ for every $\mu\in\N^\Lambda$.
\end{lemma}

\begin{proof}
Let $A\subseteq\nset d$ with $\card A=p$ and $h\in V^d$ with $h_i=h_j$ for all $i,j\in A$. Let $c$
be the permutation of \cref{lem:fixed-points}(b) for $A$ (note $p\ge2$). As in the proof of
\cref{lem:fixed-points}(c), $c(i)\in A$ for $i\in A$, so $h_{c(i)}=h_i$ for $i\in A$; for
$i\notin A$, $c(i)=i$. Hence $h\circ c=h$.

We apply \cref{lem:fixed-points}(a) with $\alpha$ the finite set of labellings of $\nset d$ by
$\Lambda$, $R=K$, $e(L)=\pl cL$, $X$ the index set $\{L:\supp L\text{ partition of }\nset d,\
\cnt_L=\mu\}$ of $\SP_g(\mu)$, and $f(L)=\lev(g,L,h)$. By \cref{lem:fixed-points}(d),
$e^{\circ p}(L)=\pl{c^p}L=\pl1L=L$. By \cref{lem:symprod}(b), $e$ maps $X$ into $X$, and, since
every $S_x$ is symmetric, $f(\pl cL)=\lev(g,L,h\circ c)=\lev(g,L,h)=f(L)$. Hence
\[
\SP_g(\mu)(h)=\sum_{L\in X,\ \pl cL=L}\lev(g,L,h).
\]
Let $L\in X$ with $\pl cL=L$, and suppose that $\lev(g,L,h)=\prod_{B\in\supp L}\blk{S_{L(B)}}{B}(h)$
is nonzero. Then every factor is nonzero, so $\card B=s_x\ge2$ for every $B\in\supp L$ with
$L(B)=x$, by \cref{def:form}. By \cref{lem:fixed-points}(c) there is $B\in\supp L$ with $A\subseteq
B$; let $x=L(B)$. Its factor is $\blk{S_x}{B}(h)=S_x(h\circ e_B)$, since $\card B=s_x$. Let
$A'=\{j\in\nset{s_x}:e_B(j)\in A\}$. As $A\subseteq B$, $e_B$ maps $A'$ bijectively onto $A$, so
$\card{A'}=p$, and $(h\circ e_B)_j=(h\circ e_B)_{j'}$ for all $j,j'\in A'$, because $h$ is constant
on $A$. Since $S_x$ is $p$-classical on $\nset{s_x}$, $S_x(h\circ e_B)=0$, a contradiction. Hence
every summand vanishes and $\SP_g(\mu)(h)=0$.
\end{proof}

\subsection{Symmetrising the block factors}\label{sec:symmetrise-factors}

Starting from an expansion of a symmetric multilinear form $T$ (\cref{def:expansion}), we replace,
for one block $I$ at a time and from the largest blocks down, the factors at $I$ by finitely many
slices of $T$ corrected by terms whose block at $I$ is larger. The slices inherit symmetry and
classicality from $T$ and from the larger blocks treated before. The terms that arise as errors
have a finer partition and hence a smaller weight, so the weight bound is preserved, and each step
turns a family of $N$ terms into a family of at most $(N+1)^3-1$ terms.

\begin{proposition}\label{prop:symmetrise-block}
Let $o$ be a class parameter, $W\subseteq V$, and $T\in\Fun d$ multilinear on $\nset d$, symmetric
on $\nset d$ and in class $o$ on $\nset d$. Let $w\in\N$, let $I\subseteq\nset d$ be nonempty, and
let $(t_a)_{a\in\iota}$ be a family of terms indexed by a finite set $\iota$ that is an expansion of
$T$ on $W$ of weight at most $w$ and has a symmetric factor in class $o$ at every $J$ with
$I\subsetneq J$. Then there are a finite set $\kappa$ and a family $(t'_b)_{b\in\kappa}$ of terms
such that
\begin{enumerate}[label=(\arabic*)]
\item $\card\kappa+1\le(\card\iota+1)^3$;
\item $(t'_b)_{b\in\kappa}$ is an expansion of $T$ on $W$ of weight at most $w$;
\item $(t'_b)_{b\in\kappa}$ has a symmetric factor in class $o$ at $I$;
\item for every $J\subseteq\nset d$ with $\card I\le\card J$ and $J\ne I$: if $(t_a)_{a\in\iota}$ has
a symmetric factor in class $o$ at $J$, then so has $(t'_b)_{b\in\kappa}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $t_a=(P_a,f_a,c_a)$ and $f_{a,B}$ for the factor of $t_a$ at $B$. Split $\iota$ into
\[
G=\{a:I\in P_a\},\quad S_1=\{a:I\notin P_a,\ I\subseteq J\text{ for some }J\in P_a\},\quad
S_2=\{a:I\not\subseteq J\text{ for every }J\in P_a\},
\]
and put $R=\iota\setminus G$, the disjoint union of $S_1$ and $S_2$. For $a\in S_1$ a block of $t_a$
containing $I$ is different from $I$, hence contains $I$ strictly.

Step 1: the factors at $I$. For $a\in G$ put $A_a=f_{a,I}\in\Fun d$ and
$B_a(y)=c_a\prod_{B\in P_a\setminus\{I\}}f_{a,B}(y)$ for $y\in V^d$. By \cref{lem:terms}(a), applied
with the block $I$ of $t_a$ and $I\subseteq I$,
$\ev(t_a)(\pw_I(x,y))=B_a(y)\,f_{a,I}(\pw_I(x,y))=B_a(y)A_a(x)$, where the last step holds because
$f_{a,I}$ is multilinear on $I$ and $\pw_I(x,y)$ agrees with $x$ on $I$. Taking $y=x$,
$\ev(t_a)(x)=B_a(x)A_a(x)$.

Step 2: span representatives. For $y\in W^d$ let
$u(y)=\sum_{a\in G}B_a(y)A_a\in\Fun d$. Every $u(y)$ lies in the span of $\{A_a:a\in G\}$.
\Cref{lem:span-reps}, applied with $E=\Fun d$, the family $(A_a)_{a\in G}$ and $Y=W^d$, gives
$q\le\card G$, points $y_0,\dots,y_{q-1}\in W^d$ and $\varphi_0,\dots,\varphi_{q-1}\in\Fun d^\ast$
with
\[
u(y')=\sum_{l\in\nset q}\varphi_l\bigl(u(y')\bigr)\,u(y_l)\qquad\text{for every }y'\in W^d.
\]

Step 3: the slices. For $l\in\nset q$ and $x\in V^d$ put
\[
\zeta_l(x)=T\bigl(\pw_I(x,y_l)\bigr)-\sum_{a\in S_1}\ev(t_a)\bigl(\pw_I(x,y_l)\bigr).
\]
Let $x\in W^d$. Then $\pw_I(x,y_l)\in W^d$, so the expansion gives
$T(\pw_I(x,y_l))=\sum_{a\in G}\ev(t_a)(\pw_I(x,y_l))+\sum_{a\in S_1}\ev(t_a)(\pw_I(x,y_l))
+\sum_{a\in S_2}\ev(t_a)(\pw_I(x,y_l))$, and the first sum is
$\sum_{a\in G}B_a(y_l)A_a(x)=u(y_l)(x)$ by Step 1. Hence
\[
u(y_l)(x)=\zeta_l(x)-\sum_{\rho\in S_2}\ev(t_\rho)\bigl(\pw_I(x,y_l)\bigr)\qquad(x\in W^d).
\tag{$\ast$}
\]

Step 4: the main identity. Let $x\in W^d$. By Step 1, then the representation of Step 2 at
$y'=x$ evaluated at $x$, then $\varphi_l(u(x))=\sum_{a\in G}B_a(x)\varphi_l(A_a)$ (linearity of
$\varphi_l$) and $(\ast)$,
\[
\begin{aligned}
\sum_{a\in G}\ev(t_a)(x)&=u(x)(x)=\sum_{l}\varphi_l\bigl(u(x)\bigr)u(y_l)(x)\\
&=\sum_{l}\sum_{a\in G}B_a(x)\varphi_l(A_a)\zeta_l(x)
-\sum_{l}\sum_{a\in G}\sum_{\rho\in S_2}B_a(x)\varphi_l(A_a)\,\ev(t_\rho)\bigl(\pw_I(x,y_l)\bigr).
\end{aligned}
\tag{$\ast\ast$}
\]

Step 5: properties of $\zeta_l$. The function $x\mapsto T(\pw_I(x,y_l))$ is multilinear,
symmetric and in class $o$ on $I\cap\nset d=I$ by \cref{lem:closure}(c). For $a\in S_1$,
$x\mapsto\ev(t_a)(\pw_I(x,y_l))$ is the value of $\slice(I,y_l,t_a)$ (\cref{lem:terms}(c)), a term
valid on $I$, so it is multilinear on $I$ by \cref{lem:terms}(a). Moreover, choose $J\in P_a$ with
$I\subseteq J$; then $I\subsetneq J$, so $f_{a,J}$ is symmetric and in class $o$ on $J$ by
hypothesis. By \cref{lem:terms}(a),
$\ev(t_a)(\pw_I(x,y_l))=\bigl(c_a\prod_{B\in P_a\setminus\{J\}}f_{a,B}(y_l)\bigr)
f_{a,J}(\pw_I(x,y_l))$, a constant times the slice of $f_{a,J}$, which is symmetric and in class $o$
on $I\cap J=I$ by \cref{lem:closure}(c). By the closure properties of \cref{lem:closure}(a),
$\zeta_l$ is multilinear on $I$, symmetric on $I$ and in class $o$ on $I$.

Step 6: the new family. It is indexed by the disjoint union
$\kappa=R\sqcup(\nset q\times G)\sqcup(\nset q\times G\times S_2)$:
\begin{itemize}
\item for $a\in R$ the old term $t_a$;
\item for $(l,a)\in\nset q\times G$ the term $t^1_{l,a}=\repl\bigl(t_a,I,\single(I,\zeta_l,
\varphi_l(A_a))\bigr)$;
\item for $(l,a,\rho)\in\nset q\times G\times S_2$ the term
$t^2_{l,a,\rho}=\repl\bigl(t_a,I,\coef(-\varphi_l(A_a)c',\slice(I,y_l,t_\rho))\bigr)$, where $c'$
is the coefficient of $\slice(I,y_l,t_\rho)$.
\end{itemize}
Validity. The term $\single(I,\zeta_l,\varphi_l(A_a))$ is valid on $I$, as $I\ne\emptyset$ and
$\zeta_l$ is multilinear on $I$ (\cref{lem:terms}(b)). So $t^1_{l,a}$ is valid on $\nset d$ by
\cref{lem:terms}(d), and its set of blocks is $P_a$ (\cref{lem:terms}(d)); it has at least two
blocks and weight at most $w$, as $t_a$ has. The term
$r'=\coef(-\varphi_l(A_a)c',\slice(I,y_l,t_\rho))$ is valid on $I$ by \cref{lem:terms}(c), (b), and it
has at least two blocks by \cref{lem:terms}(c), since $I\subseteq\nset d$ is nonempty and no block of
$t_\rho$ contains $I$. By \cref{lem:terms}(d), $t^2_{l,a,\rho}$ is valid on $\nset d$, has at least
two blocks and weight less than $\wt(P_a)\le w$.

Values. By \cref{lem:terms}(d), (b),
$\ev(t^1_{l,a})(x)=c_a\bigl(\prod_{B\in P_a\setminus\{I\}}f_{a,B}(x)\bigr)\varphi_l(A_a)\zeta_l(x)
=B_a(x)\varphi_l(A_a)\zeta_l(x)$. By \cref{lem:terms}(d), (b), (c),
$\ev(t^2_{l,a,\rho})(x)=c_a\bigl(\prod_{B\in P_a\setminus\{I\}}f_{a,B}(x)\bigr)\cdot
(-\varphi_l(A_a))\,\ev(\slice(I,y_l,t_\rho))(x)=-B_a(x)\varphi_l(A_a)\,\ev(t_\rho)(\pw_I(x,y_l))$,
using that $c'$ times the product of the factors of the slice is the value of the slice. For
$x\in W^d$ the expansion gives $T(x)=\sum_{a\in G}\ev(t_a)(x)+\sum_{a\in R}\ev(t_a)(x)$, and
$(\ast\ast)$ together with these two formulas shows that $T(x)$ is the sum of the values of all
terms of the new family. Hence the new family is an expansion of $T$ on $W$ of weight at most $w$,
which is (2).

(1) Let $N=\card\iota$. Then $\card R\le N$, $q\le\card G\le N$ and $\card{S_2}\le N$, so
$\card\kappa+1=\card R+q\card G+q\card G\card{S_2}+1\le N+N^2+N^3+1\le(N+1)^3$.

(3) For $a\in R$, $I$ is not a block of $t_a$. The factor of $t^1_{l,a}$ at $I$ is the factor of the
single term, $\zeta_l$, because $I\notin P_a\setminus\{I\}$ (\cref{def:term-ops}(e)); by Step 5 it
is symmetric and in class $o$ on $I$. The blocks of $t^2_{l,a,\rho}$ are those of
$P_a\setminus\{I\}$ and those of $r'$; the latter form a partition of $I$ with at least two blocks,
so each is a proper subset of $I$ (\cref{lem:weight}(a)). Hence $I$ is not a block of
$t^2_{l,a,\rho}$.

(4) Let $\card J\ge\card I$, $J\ne I$, and let $(t_a)$ have a symmetric factor in class $o$ at $J$.
For $a\in R$ there is nothing new. If $J$ is a block of $t^1_{l,a}$, then $J\in P_a$ and $J\ne I$,
so $J\in P_a\setminus\{I\}$ and the factor at $J$ is $f_{a,J}$, which has the property. If $J$ is a
block of $t^2_{l,a,\rho}$, then $J$ is not a block of $r'$, since those have fewer than $\card I$
elements; so $J\in P_a\setminus\{I\}$ and the factor at $J$ is again $f_{a,J}$.
\end{proof}

Applying \cref{prop:symmetrise-block} to all blocks of one size and then to all sizes from the top
gives a family in which every factor is symmetric and in class $o$.

\begin{proposition}\label{prop:symmetrise-all}
Let $o$ be a class parameter, $W\subseteq V$, $T\in\Fun d$ multilinear on $\nset d$, symmetric on
$\nset d$ and in class $o$ on $\nset d$, and $w\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $s\in\N$ and let $F$ be a finite set of subsets of $\nset d$ with $\card I=s$ for every
$I\in F$. For every family $(t_a)_{a\in\iota}$ of terms indexed by a finite set $\iota$ that is an
expansion of $T$ on $W$ of weight at most $w$ and has a symmetric factor in class $o$ at every
$J\subseteq\nset d$ with $\card J>s$, there are a finite set $\kappa$ and a family
$(t'_b)_{b\in\kappa}$ with $\card\kappa+1\le(\card\iota+1)^{3^{\card F}}$ that is an expansion of
$T$ on $W$ of weight at most $w$ and has a symmetric factor in class $o$ at every $J$ with
$\card J>s$ and at every $J\in F$.
\item For every $n\in\N$ and every family $(t_a)_{a\in\iota}$ of terms indexed by a finite set
$\iota$ that is an expansion of $T$ on $W$ of weight at most $w$, there are a finite set $\kappa$
and a family $(t'_b)_{b\in\kappa}$ with
\[
\card\kappa+1\le(\card\iota+1)^{(3^{2^d})^n}
\]
that is an expansion of $T$ on $W$ of weight at most $w$ and has a symmetric factor in class $o$ at
every $J\subseteq\nset d$ with $\card J\ge(d+1)\tm n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Induction on $F$, adding one set at a time. For $F=\emptyset$ take $t'=t$; then
$\card\iota+1=(\card\iota+1)^{3^0}$. Let $F$ satisfy the claim, $I\notin F$, $\card I=s$ and
$\card J=s$ for $J\in F$, and let $(t_a)_{a\in\iota}$ be as in the hypothesis. The claim for $F$
gives a family $(t^1_b)_{b\in\kappa_1}$ with $\card{\kappa_1}+1\le(\card\iota+1)^{3^{\card F}}$, an
expansion of $T$ on $W$ of weight at most $w$, with a symmetric factor in class $o$ at every $J$
with $\card J>s$ and at every $J\in F$. Any $m$ with $m+1\le(\card{\kappa_1}+1)^3$ satisfies
\[
m+1\le\bigl((\card\iota+1)^{3^{\card F}}\bigr)^3=(\card\iota+1)^{3^{\card F+1}}
=(\card\iota+1)^{3^{\card{F\cup\{I\}}}}.
\]
If $I\ne\emptyset$, apply \cref{prop:symmetrise-block} to $(t^1_b)$ and $I$; its hypothesis holds,
since $I\subsetneq J$ implies $\card J>\card I=s$. It gives $(t^2_c)_{c\in\kappa_2}$ with
$\card{\kappa_2}+1\le(\card{\kappa_1}+1)^3$, an expansion of $T$ on $W$ of weight at most $w$, with a
symmetric factor in class $o$ at $I$ by clause (3). By clause (4) it keeps this property at every
$J$ with $\card J>s$, since then $\card J\ge\card I$ and $J\ne I$, and at every $J\in F$, since then
$\card J=s=\card I$ and $J\ne I$ as $I\notin F$. If $I=\emptyset$, keep $(t^1_b)$: its terms are
valid on $\nset d$, and $\emptyset$ is not a block of a partition (\cref{lem:weight}(a)), so the
family has a symmetric factor in class $o$ at $\emptyset$; and
$\card{\kappa_1}+1\le(\card{\kappa_1}+1)^3$.

(b) Induction on $n$. For $n=0$ take $t'=t$; then $\card\iota+1=(\card\iota+1)^{1}$, and there is
no $J\subseteq\nset d$ with $\card J\ge d+1$, since $\card J\le d$ (\cref{lem:weight}(b)). For the
step from $n$ to $n+1$, the induction hypothesis gives $(t^1_b)_{b\in\kappa_1}$ with
$\card{\kappa_1}+1\le(\card\iota+1)^{(3^{2^d})^n}$, an expansion of $T$ on $W$ of weight at most $w$,
with a symmetric factor in class $o$ at every $J$ with $\card J\ge(d+1)\tm n$. Let
$F=\{J\subseteq\nset d:\card J=d\tm n\}$; then $\card F\le2^d$. Every $J$ with $\card J>d\tm n$
satisfies $\card J\ge(d+1)\tm n$, so (a) applies with $s=d\tm n$ and gives
$(t^2_c)_{c\in\kappa_2}$ with a symmetric factor in class $o$ at every $J$ with $\card J>d\tm n$ and
at every $J\in F$, that is, at every $J$ with $\card J\ge d\tm n=(d+1)\tm(n+1)$. Its size satisfies
\[
\card{\kappa_2}+1\le(\card{\kappa_1}+1)^{3^{\card F}}
\le\bigl((\card\iota+1)^{(3^{2^d})^n}\bigr)^{3^{\card F}}
\le\bigl((\card\iota+1)^{(3^{2^d})^n}\bigr)^{3^{2^d}}=(\card\iota+1)^{(3^{2^d})^{n+1}},
\]
where the third inequality uses $\card F\le2^d$ and that the base is at least $1$.
\end{proof}

With $n=d+1$ the bound $(d+1)\tm n$ in (b) is $0$, so the family of (b) then has a symmetric factor
in class $o$ at every $J\subseteq\nset d$; (b) is used in this form in \cref{thm:decomposition-weight}.

Singleton blocks carry linear forms in one coordinate, and they disappear on the common kernel of
these forms.

\begin{lemma}\label{lem:singletons}
Let $W\subseteq V$, $T\in\Fun d$, $w\in\N$, and let $(t_a)_{a\in\iota}$ be a family of terms indexed
by a finite set $\iota$ that is an expansion of $T$ on $W$ of weight at most $w$. Then there are a
finite set $L$ of linear forms on $V$ with $\card L\le\card\iota\cdot d$, a finite set $\kappa$ with
$\card\kappa\le\card\iota$ and a map $e\colon\kappa\to\iota$ such that $(t_{e(b)})_{b\in\kappa}$ is
an expansion of $T$ on $W\cap\ker L$ of weight at most $w$ and $\card B\ge2$ for every $b\in\kappa$
and every block $B$ of $t_{e(b)}$.
\end{lemma}

\begin{proof}
For $a\in\iota$ and $i\in\nset d$ choose a linear form $\ell_{a,i}$ on $V$ as follows: if $\{i\}$ is
a block of $t_a$, the factor $f_{a,\{i\}}$ is multilinear on $\{i\}$, and \cref{lem:closure}(e)
gives $\ell_{a,i}$ with $f_{a,\{i\}}(h)=\ell_{a,i}(h_i)$ for every $h\in V^d$; otherwise
$\ell_{a,i}=0$. Let $L=\{\ell_{a,i}:a\in\iota,\ i\in\nset d\}$, so $\card L\le\card\iota\cdot d$. Let
$\kappa$ be the set of $a\in\iota$ such that every block of $t_a$ has at least two elements, and $e$
the inclusion; then $\card\kappa\le\card\iota$, and each $t_{e(b)}$ is valid on $\nset d$, has at
least two blocks and weight at most $w$.

Let $h\in(W\cap\ker L)^d$. Then $T(h)=\sum_{a\in\iota}\ev(t_a)(h)$, and we split the sum into the
$a\in\kappa$ and the others. For $a\notin\kappa$ some block $B$ of $t_a$ has fewer than two
elements; it is nonempty, so $B=\{i\}$ for some $i$, and the factor of $\ev(t_a)(h)$ at $B$ is
$f_{a,\{i\}}(h)=\ell_{a,i}(h_i)=0$, as $h_i\in\ker L$. Hence $\ev(t_a)(h)=0$ for $a\notin\kappa$, and
$T(h)=\sum_{b\in\kappa}\ev(t_{e(b)})(h)$.
\end{proof}

\subsection{The cancellation lemma}\label{sec:cancellation}

The next proposition describes the linear relations among the terms of a given shape $\pi$ of top
weight in a combination of terms that vanishes on $W^d$: after the factors are replaced by linear
functionals, block by block, the relation is generated by boundedly many functions $u_j$ on blocks
$B_j$, each of bounded partition rank relative to its block on $W^d$. It is the linear algebraic
input of the top-weight reduction (\cref{prop:top-weight}).

\begin{proposition}\label{prop:cancellation}
Let $W\subseteq V$ with $0\in W$, and let $n\in\N$. Let $J\subseteq\nset d$ with $\card J\le n$, let
$(t_a)_{a\in\iota}$, $t_a=(P_a,f_a,c_a)$, be a family of terms indexed by a finite set $\iota$, and
let $\pi$ be a finite set of subsets of $\nset d$, such that
\begin{enumerate}[label=(\roman*)]
\item $t_a$ is valid on $J$ for every $a\in\iota$;
\item $\pi$ is a partition of $J$;
\item $\wt(P_a)\le\wt(\pi)$ for every $a\in\iota$;
\item $\sum_{a\in\iota}\ev(t_a)(h)=0$ for every $h\in W^d$.
\end{enumerate}
Then there are a finite set $\kappa$ and pairs $(B_j,u_j)_{j\in\kappa}$ with $B_j\subseteq\nset d$
and $u_j\in\Fun d$ such that
\begin{enumerate}[label=(\arabic*)]
\item $\card\kappa+1\le(\card\iota+1)^n$;
\item for every $j\in\kappa$, $u_j$ is multilinear on $B_j$ and $\Dec(W,B_j,u_j,\card\iota)$ holds;
\item for every family $(\psi_B)_{B\subseteq\nset d}$ of elements $\psi_B\in\Fun d^\ast$ with
$\psi_{B_j}(u_j)=0$ for every $j\in\kappa$,
\[
\sum_{a\in\iota,\ P_a=\pi}c_a\prod_{B\in\pi}\psi_B(f_{a,B})=0.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
The empty case. We first show the conclusion, with any exponent $e\in\N$ in place of $n$ in
(1), when $J=\emptyset$. Then $\pi=\emptyset$ and $P_a=\emptyset$ for every $a$, as $\emptyset$ has
only the empty partition (\cref{lem:weight}(a)). Take $\kappa=\emptyset$; then
$\card\kappa+1=1\le(\card\iota+1)^e$, and (2) is empty. Hypothesis (iv) at $h=0$, which lies in
$W^d$ as $0\in W$, reads $\sum_ac_a=0$, since all products are empty. In (3), every $a$ satisfies
$P_a=\pi$ and all products are empty, so the sum is $\sum_ac_a=0$.

We now prove the proposition by induction on $n$, for all $J$, $\iota$, $(t_a)$ and $\pi$. If $n=0$,
then $J=\emptyset$ and the empty case applies. Let the claim hold for $n$, and let $\card J\le n+1$.
If $J=\emptyset$, the empty case applies; let $J\ne\emptyset$. Then $\pi\ne\emptyset$, since a point
of $J$ lies in a block of $\pi$. Let $I\in\pi$ be a block of maximal size; then $I\ne\emptyset$ and
$I\subseteq J$ (\cref{lem:weight}(a)), and $\card{J\setminus I}\le n$.

Step 1: no block contains $I$ strictly. If $I\notin P_a$, then no block of $t_a$ contains
$I$: a block $B\supseteq I$ of $t_a$ would satisfy $B\ne I$, so $\card B>\card I$, while every block
of $\pi$ has at most $\card I$ elements; \cref{lem:weight}(d) would give $\wt(\pi)<\wt(P_a)$,
contradicting (iii).

Step 2: span representatives. Let $T_1=\{a\in\iota:I\in P_a\}$, and for $a\in T_1$ let
$A_a=f_{a,I}$ and $B_a(y)=c_a\prod_{B\in P_a\setminus\{I\}}f_{a,B}(y)$. For $y\in W^d$ put
$u(y)=\sum_{a\in T_1}B_a(y)A_a\in\Fun d$, an element of the span of $\{A_a:a\in T_1\}$.
\Cref{lem:span-reps} gives $q\le\card{T_1}$, points $y_0,\dots,y_{q-1}\in W^d$ and
$\varphi_0,\dots,\varphi_{q-1}\in\Fun d^\ast$ with $u(y)=\sum_{l\in\nset q}\varphi_l(u(y))u(y_l)$
for every $y\in W^d$. As in Step 1 of the proof of \cref{prop:symmetrise-block}
(\cref{lem:terms}(a) and multilinearity of $f_{a,I}$ on $I$), $\ev(t_a)(\pw_I(x,y))=B_a(y)A_a(x)$ for
$a\in T_1$ and all $x,y$.

Step 3: the functions $u(y)$. Let $y\in W^d$. The function $u(y)$ is multilinear on $I$ by
\cref{lem:closure}(a), as each $A_a$ is. We show $\Dec(W,I,u(y),\card\iota)$. Let
$R_s=\iota\setminus T_1$ and, for $a\in R_s$, let $r_a=\coef(-c'_a,\slice(I,y,t_a))$, where $c'_a$ is
the coefficient of $\slice(I,y,t_a)$. Each $r_a$ is valid on $I$, since $I\subseteq J$
(\cref{lem:terms}(c), (b)), and has at least two blocks by \cref{lem:terms}(c) and Step 1; and
$\card{R_s}\le\card\iota$. For $x\in W^d$ the point $\pw_I(x,y)$ lies in $W^d$, so (iv) gives
$0=\sum_{a\in T_1}\ev(t_a)(\pw_I(x,y))+\sum_{a\in R_s}\ev(t_a)(\pw_I(x,y))$, where the first sum is
$u(y)(x)$ by Step 2. Moreover $\ev(r_a)(x)=-c'_a\prod_Bf'_B(x)=-\ev(\slice(I,y,t_a))(x)
=-\ev(t_a)(\pw_I(x,y))$ by \cref{lem:terms}(b), (c), where $f'$ are the factors of the slice. Hence
$u(y)(x)=\sum_{a\in R_s}\ev(r_a)(x)$ for every $x\in W^d$.

Step 4: the annihilator. Let $\Phi\colon\Fun d^\ast\to K^{T_1}$ be the linear map
$\psi\mapsto(\psi(A_a))_{a\in T_1}$, let $\mathrm{Ann}$ be the subspace of those $\psi\in\Fun d^\ast$
with $\psi(u(y_l))=0$ for every $l\in\nset q$, and let $\mathcal A=\Phi(\mathrm{Ann})\subseteq
K^{T_1}$. Its dimension $m$ satisfies $m\le\card{T_1}$. Choose a basis $b_0,\dots,b_{m-1}$ of
$\mathcal A$ and $\chi_0,\dots,\chi_{m-1}\in\mathrm{Ann}$ with $\Phi(\chi_j)=b_j$.

Step 5: the induction hypothesis. Fix $j\in\nset m$ and consider the family of terms
$t^{(j)}_a=(P_a\setminus\{I\},f_a,c_a\chi_j(A_a))$, $a\in T_1$. Each $t^{(j)}_a$ is valid on
$J\setminus I$, since $P_a\setminus\{I\}$ is a partition of $J\setminus I$ (\cref{lem:weight}(a))
and the factors at its blocks are those of $t_a$. The set $\pi\setminus\{I\}$ is a partition of
$J\setminus I$. By \cref{lem:weight}(b) and (iii),
$\wt(P_a\setminus\{I\})=\wt(P_a)-(d+1)^{\card I}\le\wt(\pi)-(d+1)^{\card I}=\wt(\pi\setminus\{I\})$.
For $y\in W^d$, by linearity of $\chi_j$, the representation of Step 2 and $\chi_j\in\mathrm{Ann}$,
\[
\sum_{a\in T_1}\ev(t^{(j)}_a)(y)=\sum_{a\in T_1}B_a(y)\chi_j(A_a)=\chi_j\bigl(u(y)\bigr)
=\sum_l\varphi_l\bigl(u(y)\bigr)\chi_j\bigl(u(y_l)\bigr)=0.
\]
Since $\card{J\setminus I}\le n$, the induction hypothesis applied to $J\setminus I$, the family
$(t^{(j)}_a)_{a\in T_1}$ and $\pi\setminus\{I\}$ gives a finite set $\kappa_j$ and pairs
$(B^{(j)}_k,u^{(j)}_k)_{k\in\kappa_j}$ with $\card{\kappa_j}+1\le(\card{T_1}+1)^n$, with
$u^{(j)}_k$ multilinear on $B^{(j)}_k$ and $\Dec(W,B^{(j)}_k,u^{(j)}_k,\card{T_1})$, and such that
for every family $(\psi_B)$ vanishing on these pairs
\[
\sum_{a\in T_1,\ P_a\setminus\{I\}=\pi\setminus\{I\}}c_a\chi_j(A_a)
\prod_{B\in\pi\setminus\{I\}}\psi_B(f_{a,B})=0.
\tag{$\dagger$}
\]

Step 6: the output. Let $\kappa=\nset q\sqcup\bigsqcup_{j\in\nset m}\kappa_j$, with the pairs
$(I,u(y_l))$ for $l\in\nset q$ and $(B^{(j)}_k,u^{(j)}_k)$ for $k\in\kappa_j$.

(1) Let $N=\card\iota$, $X=(N+1)^n\ge1$ and $S=\sum_j\card{\kappa_j}$. Since $\card{T_1}\le N$,
$S+m=\sum_j(\card{\kappa_j}+1)\le mX$, so $S\le m(X-1)$. With $q\le N$ and $m\le N$,
$\card\kappa+1=q+S+1\le N+N(X-1)+1=NX+1\le X(N+1)=(N+1)^{n+1}$.

(2) For the pairs $(I,u(y_l))$ this is Step 3. For the pairs from $\kappa_j$, multilinearity is
given, and $\Dec(W,B^{(j)}_k,u^{(j)}_k,\card{T_1})$ implies
$\Dec(W,B^{(j)}_k,u^{(j)}_k,\card\iota)$ by \cref{lem:decomp}(a), as $\card{T_1}\le\card\iota$.

(3) Let $(\psi_B)$ vanish on all pairs. Then $\psi_I(u(y_l))=0$ for every $l$, so
$\psi_I\in\mathrm{Ann}$ and $\Phi(\psi_I)\in\mathcal A$; write $\Phi(\psi_I)=\sum_j\beta_jb_j$, that
is, $\psi_I(A_a)=\sum_j\beta_j\chi_j(A_a)$ for every $a\in T_1$. The $a\in\iota$ with $P_a=\pi$ are
exactly the $a\in T_1$ with $P_a\setminus\{I\}=\pi\setminus\{I\}$: if $P_a=\pi$, then $I\in P_a$;
conversely, if $I\in P_a$ and $P_a\setminus\{I\}=\pi\setminus\{I\}$, then
$P_a=(P_a\setminus\{I\})\cup\{I\}=(\pi\setminus\{I\})\cup\{I\}=\pi$. For such $a$, splitting off the
factor at $I\in\pi$,
\[
c_a\prod_{B\in\pi}\psi_B(f_{a,B})=c_a\psi_I(A_a)\prod_{B\in\pi\setminus\{I\}}\psi_B(f_{a,B})
=\sum_j\beta_j\,c_a\chi_j(A_a)\prod_{B\in\pi\setminus\{I\}}\psi_B(f_{a,B}).
\]
For $j\in\nset m$ write $D_j$ for the left side of $(\dagger)$ associated to $j$. Summing over these
$a$ and exchanging the sums, the left side of (3) is $\sum_{j\in\nset m}\beta_jD_j$. Each $D_j$
vanishes by $(\dagger)$, because $(\psi_B)$ vanishes on the pairs from $\kappa_j$.
\end{proof}

In \cref{lem:singletons} the set $L$ has at most $\card\iota\cdot d$ elements; one linear form for
each discarded term suffices.

\begin{corollary}\label{cor:singletons-one}
Let $W\subseteq V$, $T\in\Fun d$, $w\in\N$, and let $(t_a)_{a\in\iota}$ be a family of terms indexed
by a finite set $\iota$ that is an expansion of $T$ on $W$ of weight at most $w$. Then there are a
finite set $L$ of linear forms on $V$, a finite set $\kappa$ and a map $e\colon\kappa\to\iota$ such
that $\card L+\card\kappa\le\card\iota$, $(t_{e(b)})_{b\in\kappa}$ is an expansion of $T$ on
$W\cap\ker L$ of weight at most $w$, and $\card B\ge2$ for every $b\in\kappa$ and every block $B$ of
$t_{e(b)}$.
\end{corollary}

\begin{proof}
Let $\iota_1$ be the set of $a\in\iota$ such that $t_a$ has a block with one element. For
$a\in\iota_1$ choose such a block $\{i_a\}$; the factor $f_{a,\{i_a\}}$ is multilinear on
$\{i_a\}$, and \cref{lem:closure}(e) gives a linear form $\ell_a$ with
$f_{a,\{i_a\}}(h)=\ell_a(h_{i_a})$ for every $h\in V^d$. Let $L=\{\ell_a:a\in\iota_1\}$, let
$\kappa$ be the set of $a\in\iota$ such that every block of $t_a$ has at least two elements, and
$e$ the inclusion. Then $\kappa\cap\iota_1=\emptyset$, so $\card L+\card\kappa\le\card{\iota_1}+
\card{(\iota\setminus\iota_1)}=\card\iota$, and each $t_{e(b)}$ is valid on $\nset d$, has at least
two blocks and weight at most $w$. Let $h\in(W\cap\ker L)^d$. For $a\notin\kappa$ some block of
$t_a$ has fewer than two elements; it is nonempty, so $a\in\iota_1$, and the factor of
$\ev(t_a)(h)$ at $\{i_a\}$ is $\ell_a(h_{i_a})=0$. Hence $T(h)=\sum_{a\in\iota}\ev(t_a)(h)=
\sum_{b\in\kappa}\ev(t_{e(b)})(h)$.
\end{proof}

\section{The decomposition theorem and the proof of \texorpdfstring{\cref{thm:symmetric}}{Theorem 1.1}}\label{sec:decomposition}


This section proves the decomposition theorem, \cref{thm:decomposition}: if $o$ is a class
parameter such that $K$ has characteristic $p$ and $p$ is prime whenever $o=p\in\N$, and $T$ is a
function on $V^d$ which is multilinear, symmetric and in class $o$ on $\nset d$ with
$\Dec(\ker L,\nset d,T,N)$, then $T$ agrees on $(\ker L')^d$, for a finite set $L'\supseteq L$ of
at most $\card L+\pB(C,N)$ linear forms, with a linear combination of symmetrised products of at
most $\pB(C,N)$ forms of orders between $2$ and $d-1$ that are multilinear, symmetric and in class
$o$, where $C$ depends on $d$ only. The proof is an induction on the weight of an
expansion (\cref{thm:decomposition-weight}). Its step consists of the symmetrisation of the block factors and the removal of singleton blocks
(\cref{prop:symmetrise-all,lem:singletons}), followed by the top-weight reduction of
\cref{sec:top-weight}, whose main input is the cancellation lemma (\cref{prop:cancellation}). \Cref{sec:induction} collects the arithmetic of the
bounds and carries out the induction, and \cref{sec:proof-A} deduces \cref{thm:symmetric}.
\Cref{thm:decomposition} is used again in \cref{sec:binomial,sec:structure}, in the proofs of
\cref{prop:classical,prop:contraction}.

Throughout this section $K$ is a field, $V$ a $K$-vector space and $d\in\N$, except in
\cref{def:reduction-const} and \cref{lem:bounds}(h), which quantify over $d$, and in
\cref{thm:decomposition-weight} and \cref{thm:decomposition}, which quantify over $d$, $K$ and $V$
as stated, and we use the
notation of \cref{sec:defs-blocks,sec:defs-terms,sec:defs-labellings}. For a family
$g=(g_x)_{x\in\Lambda}$ of forms we always write $g_x=(s_x,S_x)$, and for a family of terms we
write $t_a=(P_a,f_a,c_a)$ and $f_{a,B}$ for the factor of $t_a$ at $B$; the sets $\N^\Lambda$ and
$\nset{d+1}^\Lambda$ are those of \cref{sec:symmetrise}.

\subsection{The top-weight reduction}\label{sec:top-weight}

The following proposition removes the terms of top weight from an expansion of a symmetric
function whose block factors are already symmetric, in class $o$ and of order at least $2$. It
subtracts a linear combination of symmetrised products of polynomially many forms and leaves an
expansion of smaller weight.

\begin{proposition}[top-weight reduction]\label{prop:top-weight}
Let $o$ be a class parameter, $W\subseteq V$ with $0\in W$, $T\in\Fun d$ symmetric on $\nset d$,
$w\in\N$, and let $(t_a)_{a\in\iota}$ be an expansion of $T$ on $W$ of weight at most $w+1$, indexed
by a finite set $\iota$, such that for every $a\in\iota$ and every $B\in P_a$ the factor $f_{a,B}$ is
symmetric on $B$ and in class $o$ on $B$, and $\card B\ge2$. Put $N=\card\iota$. Then there are a
finite set $\Lambda$, forms $g_x=(s_x,S_x)$ for $x\in\Lambda$, a map $c\colon\N^\Lambda\to K$, a finite
set $\kappa$ and terms $(t'_b)_{b\in\kappa}$ such that
\begin{enumerate}[label=(\arabic*)]
\item $\card\Lambda\le(d+1)(N\cdot2^d)$;
\item $\card\kappa\le N+N\cdot2^d\cdot\bigl(d!\cdot2^{2^d}\cdot(2N+1)^d\cdot(2N)\bigr)$;
\item for every $x\in\Lambda$ we have $2\le s_x<d$, and $S_x$ is multilinear, symmetric and in class
$o$ on $\nset{s_x}$;
\item $(t'_b)_{b\in\kappa}$ is an expansion on $W$ of weight at most $w$ of the function
\[
h\longmapsto T(h)-\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $S_d$ be the set of permutations of $\nset d$.

Step 1: relations. For $\sigma\in S_d$ let $\rho_\sigma$ be the family of terms indexed by the
disjoint union $\iota\sqcup\iota$ given by $\rho_\sigma(a)=t_a$ on the first copy and
$\rho_\sigma(a)=\coef(-c_a,\perm(\sigma,t_a))$ on the second copy. By \cref{lem:terms}(b),
$\ev(\coef(-c_a,\perm(\sigma,t_a)))(h)=-\ev(t_a)(h\circ\sigma)$. For $h\in W^d$ also
$h\circ\sigma\in W^d$, and $T(h\circ\sigma)=T(h)$ because $T$ is symmetric on $\nset d$ and every
permutation fixes every point outside $\nset d$. Hence, for $h\in W^d$,
\[
\sum_{a\in\iota\sqcup\iota}\ev(\rho_\sigma(a))(h)=\sum_{a\in\iota}\ev(t_a)(h)-\sum_{a\in\iota}\ev(t_a)(h\circ\sigma)
=T(h)-T(h\circ\sigma)=0.
\]
Every $\rho_\sigma(a)$ is valid on $\nset d$ and has weight at most $w+1$: on the first copy this is
part of the hypothesis, and on the second copy it follows from \cref{lem:terms}(b), since
$\perm(\sigma,\cdot)$ preserves validity on $\nset d$ and the weight, and $\coef$ preserves validity.

Step 2: generators. Let $\sigma\in S_d$ and let $\pi$ be a finite set of subsets of $\nset d$. If
$\pi$ is a partition of $\nset d$ with $\wt(\pi)=w+1$, we apply \cref{prop:cancellation} with
$n=d$, $J=\nset d$ (so $\card J\le n$), the family $\rho_\sigma$ (whose index set has $2N$ elements)
and the partition $\pi$; its hypotheses hold by Step 1, since $\wt$ of every member of
$\rho_\sigma$ is at most $w+1=\wt(\pi)$ and $0\in W$. It gives a finite set $\kappa_{\sigma,\pi}$
and pairs $(B_j,u_j)_{j\in\kappa_{\sigma,\pi}}$ with $B_j\subseteq\nset d$ and $u_j\in\Fun d$ such that
$\card{\kappa_{\sigma,\pi}}+1\le(2N+1)^d$, every $u_j$ is multilinear on $B_j$ and satisfies
$\Dec(W,B_j,u_j,2N)$, and
\[
\sum_{a\in\iota\sqcup\iota,\ P_{\rho_\sigma(a)}=\pi}c_{\rho_\sigma(a)}\prod_{B\in\pi}\psi_B\bigl(f_{\rho_\sigma(a),B}\bigr)=0
\tag{$\dagger$}
\]
for every family $(\psi_B)_{B\subseteq\nset d}$ in $\Fun d^\ast$ with $\psi_{B_j}(u_j)=0$ for every
$j\in\kappa_{\sigma,\pi}$; here $(P_{\rho_\sigma(a)},f_{\rho_\sigma(a)},c_{\rho_\sigma(a)})=\rho_\sigma(a)$.
Otherwise we put $\kappa_{\sigma,\pi}=\emptyset$, and then $\card{\kappa_{\sigma,\pi}}+1=1\le(2N+1)^d$.
Let $\Gamma$ be the disjoint union of the sets $\kappa_{\sigma,\pi}$ over all pairs $(\sigma,\pi)$ of
a permutation and a set of subsets of $\nset d$. There are $d!$ permutations and $2^{2^d}$ sets of
subsets, and $\card{\kappa_{\sigma,\pi}}\le(2N+1)^d$, so
\[
\card\Gamma\le d!\cdot2^{2^d}\cdot(2N+1)^d .
\]
For every $j\in\Gamma$, $u_j$ is multilinear on $B_j$ and $\Dec(W,B_j,u_j,2N)$ holds.

Step 3: representatives. For $s\in\N$ let $\mathcal N_s\subseteq\Fun s$ be the span of the
functions $\Tr_{s,B_j}(u_j)$, $j\in\Gamma$. Let $\tau_s$ be the set of pairs $(a,B)$ with $a\in\iota$,
$B\subseteq\nset d$, $\wt(P_a)=w+1$, $B\in P_a$ and $\card B=s$, and for $(a,B)\in\tau_s$ put
$F_s(a,B)=\Tr_{s,B}(f_{a,B})\in\Fun s$. We apply \cref{lem:span-reps} in the quotient space
$E=\Fun s/\mathcal N_s$, with $Y$ and the index set both equal to the finite set $\tau_s$ and both
maps equal to $(a,B)\mapsto F_s(a,B)+\mathcal N_s$; the hypothesis of the lemma holds trivially. We
obtain $q_s\le\card{\tau_s}$, elements $y_{s,0},\dots,y_{s,q_s-1}\in\tau_s$ and functionals on $E$;
composing them with the quotient map $\Fun s\to E$ gives functionals
$\varphi_{s,0},\dots,\varphi_{s,q_s-1}\in\Fun s^\ast$ that vanish on $\mathcal N_s$ and satisfy
\[
F_s(a,B)-\sum_{l\in\nset{q_s}}\varphi_{s,l}\bigl(F_s(a,B)\bigr)\,F_s(y_{s,l})\in\mathcal N_s
\qquad\text{for every }(a,B)\in\tau_s .
\tag{$\ddagger$}
\]

Step 4: the forms. Let $\Lambda$ be the set of pairs $x=(s,l)$ with $s\in\nset{d+1}$ and
$l\in\nset{q_s}$, and put $g_x=(s,F_s(y_{s,l}))$, so $s_x=s$ and $S_x=F_s(y_{s,l})$. For $x=(s,l)\in\Lambda$
and $B\subseteq\nset d$ let $\psi^B_x=\varphi_{s,l}\circ\Tr_{s,B}\in\Fun d^\ast$. We verify clause~(3).
Let $x=(s,l)$ and $y_{s,l}=(a,B)$, so $\wt(P_a)=w+1$, $B\in P_a$, $\card B=s$ and
$S_x=\Tr_{s,B}(f_{a,B})=\tr(e_B,f_{a,B})$ by \cref{lem:block-forms}(g). First, $s=\card B\ge2$ by hypothesis. Second, $t_a$ is valid on $\nset d$
with $\card{P_a}\ge2$, so $B$ is a proper subset of $\nset d$ by \cref{lem:weight}(a), and
$s=\card B<d$. Third, $f_{a,B}$ is multilinear on $B$ (validity of $t_a$), symmetric on $B$ and in
class $o$ on $B$ (hypothesis), and $e_B$ is an injection with image $B$; by \cref{lem:block-forms}(a),
$S_x=\tr(e_B,f_{a,B})$ is multilinear and symmetric on $\nset s$, and $p$-classical on $\nset s$
if $o=p$, that is, in class $o$ on $\nset s$.

Step 5: coefficients on labellings. For a labelling $L$ of $\nset d$ by $\Lambda$ put
\[
C(L)=\sum_{a\in\iota,\ P_a=\supp L,\ \wt(P_a)=w+1}c_a\prod_{B\in\supp L}\psi^B_{L(B)}(f_{a,B}).
\]
If $\supp L$ is not a partition of $\nset d$, or $\wt(\supp L)\ne w+1$, then the sum is empty and
$C(L)=0$: in the first case because every $P_a$ is a partition of $\nset d$, in the second case
because $P_a=\supp L$ forces $\wt(P_a)\ne w+1$.

Step 6: invariance. Let $L$ be a labelling with $\supp L$ a partition of $\nset d$ and
$\sigma\in S_d$. We show $C(\pl\sigma L)=C(L)$.

Suppose first that $\wt(\supp L)=w+1$. We apply (${\dagger}$) for the pair
$(\sigma^{-1},\supp L)$, for which $\kappa_{\sigma^{-1},\supp L}$ is the set of Step 2, with
$\psi_B=\psi^B_{L(B)}$ for $B\in\supp L$ and $\psi_B=0$ for $L(B)=\bot$. These functionals kill all
generators: for every $j\in\Gamma$, either $L(B_j)=\bot$ and $\psi_{B_j}=0$, or $L(B_j)=(s,l)$ and
$\psi_{B_j}(u_j)=\varphi_{s,l}(\Tr_{s,B_j}(u_j))=0$ because $\Tr_{s,B_j}(u_j)\in\mathcal N_s$. The
left side of (${\dagger}$) is the sum of a contribution of the first copy of $\iota$ and one
of the second copy.

The first copy contributes
$\sum_{a:\,P_a=\supp L}c_a\prod_{B\in\supp L}\psi^B_{L(B)}(f_{a,B})$; for these $a$ we have
$\wt(P_a)=\wt(\supp L)=w+1$, so this is $C(L)$.

In the second copy, the term $\rho_{\sigma^{-1}}(a)=\coef(-c_a,\perm(\sigma^{-1},t_a))$ has the blocks
$\sigma^{-1}(B')$, $B'\in P_a$, the coefficient $-c_a$, and the factor
$h\mapsto f_{a,\sigma(B)}(h\circ\sigma^{-1})$ at $B$. Its set of blocks equals $\supp L$ if and only
if $P_a=\{\sigma(B):B\in\supp L\}$, and $\{\sigma(B):B\in\supp L\}=\supp(\pl\sigma L)$
(\cref{lem:symprod}(b)); here we use that applying $\sigma$ blockwise to $\{\sigma^{-1}(B'):B'\in P\}$ returns $P$, and
applying $\sigma^{-1}$ blockwise to $\{\sigma(B):B\in P\}$ returns $P$, for every finite set $P$
of subsets of $\nset d$. For such $a$ we have
$\wt(P_a)=\wt(\supp L)=w+1$ by the invariance of the weight under permutations
(\cref{lem:weight}(b)). Reindexing the product over $B\in\supp L$ by $B=\sigma^{-1}(B')$ with
$B'\in P_a$ (an injective reindexing), the factor at $B$ becomes
$\psi^{\sigma^{-1}(B')}_{L(\sigma^{-1}(B'))}\bigl(h\mapsto f_{a,B'}(h\circ\sigma^{-1})\bigr)$. Now
$L(\sigma^{-1}(B'))=(\pl\sigma L)(B')$, and if this label is $x=(s,l)$, then
\[
\psi^{\sigma^{-1}(B')}_x\bigl(h\mapsto f_{a,B'}(h\circ\sigma^{-1})\bigr)
=\varphi_{s,l}\bigl(\Tr_{s,\sigma^{-1}(B')}(h\mapsto f_{a,B'}(h\circ\sigma^{-1}))\bigr)
=\varphi_{s,l}\bigl(\Tr_{s,B'}(f_{a,B'})\bigr)=\psi^{B'}_x(f_{a,B'}),
\]
by \cref{lem:block-forms}(g) applied to the permutation $\sigma^{-1}$, which uses that $f_{a,B'}$ is
symmetric on $B'$. Hence the second copy contributes
$-\sum_{a:\,P_a=\supp(\pl\sigma L),\ \wt(P_a)=w+1}c_a\prod_{B'\in P_a}\psi^{B'}_{(\pl\sigma L)(B')}(f_{a,B'})=-C(\pl\sigma L)$.
Thus (${\dagger}$) reads $C(L)-C(\pl\sigma L)=0$.

If $\wt(\supp L)\ne w+1$, then also $\wt(\supp(\pl\sigma L))=\wt(\supp L)\ne w+1$ by
\cref{lem:relabel}, and $C(L)=0=C(\pl\sigma L)$ by Step 5.

Step 7: collecting coefficients. By Steps 5 and 6, $C$ satisfies the hypotheses of
\cref{lem:coeff-collect} for the family $g$ and the weight $w+1$. Hence there is
$c\colon\N^\Lambda\to K$ with
\[
\sum_L C(L)\,\lev(g,L,h)=\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h)\qquad\text{for every }h\in V^d,
\tag{$\ast$}
\]
where $L$ runs over all labellings of $\nset d$ by $\Lambda$.

Step 8: splitting the factors. For $a\in\iota$ and $B\subseteq\nset d$ define
$f^{\mathrm{main}}_{a,B},f^{\mathrm{err}}_{a,B}\in\Fun d$ by
\[
f^{\mathrm{main}}_{a,B}(h)=\sum_{x\in\Lambda}\psi^B_x(f_{a,B})\,\blk{S_x}{B}(h),\qquad
f^{\mathrm{err}}_{a,B}=f_{a,B}-f^{\mathrm{main}}_{a,B}.
\]
Every $f^{\mathrm{main}}_{a,B}$ is multilinear on $B$, by \cref{lem:block-forms}(d) (each $S_x$ is
multilinear on $\nset{s_x}$ by Step 4) and \cref{lem:closure}(a); hence $f^{\mathrm{err}}_{a,B}$ is
multilinear on $B$ for every $B\in P_a$, by validity of $t_a$ and \cref{lem:closure}(a).

We show that $\Dec(W,B,f^{\mathrm{err}}_{a,B},\card\Gamma\cdot2N)$ holds whenever $\wt(P_a)=w+1$ and
$B\in P_a$. Let $s=\card B$; then $s\le d$, so $(s,l)\in\Lambda$ for $l\in\nset{q_s}$, and
$(a,B)\in\tau_s$. By (${\ddagger}$) there are $\alpha_j\in K$, $j\in\Gamma$, with
\[
F_s(a,B)-\sum_{l\in\nset{q_s}}\varphi_{s,l}\bigl(F_s(a,B)\bigr)\,F_s(y_{s,l})=\sum_{j\in\Gamma}\alpha_j\Tr_{s,B_j}(u_j).
\]
Since $\card B=s$, we have $F_s(a,B)=\tr(e_B,f_{a,B})$ and $\blk{F_s(a,B)}{B}=f_{a,B}$ by
\cref{lem:block-forms}(c). For $x=(s',l)$ with $s'\ne s$ we have $\Tr_{s',B}=0$, hence
$\psi^B_x=0$; therefore
$f^{\mathrm{main}}_{a,B}(h)=\sum_{l\in\nset{q_s}}\varphi_{s,l}(F_s(a,B))\,\blk{F_s(y_{s,l})}{B}(h)$. Using the
linearity of the block evaluation in its form (\cref{lem:block-forms}(h)) twice we get, for every
$h\in V^d$,
\[
\sum_{j\in\Gamma}\alpha_j\,\blk{\Tr_{s,B_j}(u_j)}{B}(h)
=\blk{F_s(a,B)}{B}(h)-\sum_{l\in\nset{q_s}}\varphi_{s,l}(F_s(a,B))\,\blk{F_s(y_{s,l})}{B}(h)
=f^{\mathrm{err}}_{a,B}(h).
\]
For each $j\in\Gamma$, \cref{lem:decomp}(d) applied to $u_j$, which is multilinear on $B_j$ with
$\Dec(W,B_j,u_j,2N)$, gives $\Dec(W,B,\blk{\Tr_{s,B_j}(u_j)}{B},2N)$. By \cref{lem:decomp}(a)
(multiplication by $\alpha_j$, the sum over the $\card\Gamma$ elements of $\Gamma$, and the
identity just shown) we obtain $\Dec(W,B,f^{\mathrm{err}}_{a,B},\card\Gamma\cdot2N)$. Choose, for every
such pair $(a,B)$, a finite set $\kappa_{a,B}$ with $\card{\kappa_{a,B}}\le\card\Gamma\cdot2N$ and
terms $(r_{a,B,k})_{k\in\kappa_{a,B}}$, each valid on $B$ with at least two blocks, such that
$f^{\mathrm{err}}_{a,B}(h)=\sum_{k\in\kappa_{a,B}}\ev(r_{a,B,k})(h)$ for every $h\in W^d$.

Step 9: expansion of the terms. Since $f_{a,B}=f^{\mathrm{main}}_{a,B}+f^{\mathrm{err}}_{a,B}$, the identity
$\prod_{B\in P}(x_B+y_B)=\sum_{S\subseteq P}\prod_{B\in S}x_B\prod_{B\in P\setminus S}y_B$, with the
summand $S=P_a$ split off, gives for every $a\in\iota$ and $h\in V^d$
\[
\ev(t_a)(h)=c_a\prod_{B\in P_a}f^{\mathrm{main}}_{a,B}(h)
+\sum_{S\subseteq P_a,\ S\ne P_a}c_a\prod_{B\in S}f^{\mathrm{main}}_{a,B}(h)\prod_{B\in P_a\setminus S}f^{\mathrm{err}}_{a,B}(h).
\tag{$\ast\ast$}
\]
For the first summands we show
\[
\sum_{a\in\iota,\ \wt(P_a)=w+1}c_a\prod_{B\in P_a}f^{\mathrm{main}}_{a,B}(h)=\sum_LC(L)\,\lev(g,L,h).
\tag{$\sharp$}
\]
For fixed $a$, \cref{lem:symprod}(e) with $P=P_a$ and
$(B,x)\mapsto\psi^B_x(f_{a,B})\,\blk{S_x}B(h)$ gives
\[
\prod_{B\in P_a}f^{\mathrm{main}}_{a,B}(h)=\sum_{L:\ \supp L=P_a}\ \prod_{B\in P_a}\psi^B_{L(B)}(f_{a,B})\,\blk{S_{L(B)}}B(h)
=\sum_{L:\ \supp L=P_a}\Bigl(\prod_{B\in\supp L}\psi^B_{L(B)}(f_{a,B})\Bigr)\lev(g,L,h),
\]
where the second equality is the product formula for $\lev$ in \cref{def:symmetrised}. Multiplying
by $c_a$, summing over the $a$ with $\wt(P_a)=w+1$ and exchanging the two sums (the pairs $(a,L)$
with $\wt(P_a)=w+1$ and $\supp L=P_a$ are the pairs with $P_a=\supp L$ and $\wt(P_a)=w+1$) gives
(${\sharp}$) by the definition of $C$.

Step 10: the remaining summands. Let $a$ satisfy $\wt(P_a)=w+1$ and let $S\subseteq P_a$ with
$S\ne P_a$. Choose $B_0(a,S)\in P_a\setminus S$, and let $\mathrm{bs}(a,S)$ be the term with blocks
$P_a$, factor $f^{\mathrm{main}}_{a,B}$ at $B\in S$ and $f^{\mathrm{err}}_{a,B}$ at every other $B$, and coefficient
$c_a$. It is valid on $\nset d$, since $P_a$ is a partition of $\nset d$ and both kinds of factors
are multilinear on their blocks (Step 8). For $k\in\kappa_{a,B_0}$, with $B_0=B_0(a,S)$, put
\[
t^{\mathrm{err}}_{a,S,k}=\repl\bigl(\mathrm{bs}(a,S),B_0,r_{a,B_0,k}\bigr).
\]
Since $B_0\in P_a$ and $r_{a,B_0,k}$ is valid on $B_0$ with at least two blocks,
\cref{lem:terms}(d) shows that $t^{\mathrm{err}}_{a,S,k}$ is valid on $\nset d$, has at least two
blocks and has weight smaller than $\wt(P_a)=w+1$, that is, at most $w$. By \cref{lem:terms}(d) and
Step 8, for $h\in W^d$,
\[
\sum_{k\in\kappa_{a,B_0}}\ev(t^{\mathrm{err}}_{a,S,k})(h)
=c_a\Bigl(\prod_{B\in P_a\setminus\{B_0\}}\mathrm{bs}(a,S)_B(h)\Bigr)f^{\mathrm{err}}_{a,B_0}(h)
=c_a\prod_{B\in P_a}\mathrm{bs}(a,S)_B(h),
\]
where $\mathrm{bs}(a,S)_B$ is the factor of $\mathrm{bs}(a,S)$ at $B$ and the second equality holds
because $B_0\notin S$. For $S\subseteq P$ and any $u,v$ on blocks,
$\prod_{B\in P}(u_B\text{ if }B\in S,\ v_B\text{ otherwise})=\prod_{B\in S}u_B\prod_{B\in P\setminus S}v_B$;
hence the last expression equals
$c_a\prod_{B\in S}f^{\mathrm{main}}_{a,B}(h)\prod_{B\in P_a\setminus S}f^{\mathrm{err}}_{a,B}(h)$, the summand of
(${\ast\ast}$) for $S$.

Step 11: the output. Let $\kappa$ be the disjoint union of the set of $a\in\iota$ with
$\wt(P_a)\ne w+1$ and of the set of triples $(a,S,k)$ with $\wt(P_a)=w+1$, $S\subseteq P_a$,
$S\ne P_a$ and $k\in\kappa_{a,B_0(a,S)}$; the term at $a$ is $t_a$ and the term at $(a,S,k)$ is
$t^{\mathrm{err}}_{a,S,k}$. Every $t_a$ with $\wt(P_a)\ne w+1$ is valid on $\nset d$, has at least two
blocks and has weight at most $w$, since its weight is at most $w+1$; the terms
$t^{\mathrm{err}}_{a,S,k}$ have these properties by Step 10.

Clause (1): $\card\Lambda=\sum_{s\in\nset{d+1}}q_s\le\sum_{s\in\nset{d+1}}\card{\tau_s}$, and $\tau_s$
is a subset of the set of pairs of an element of $\iota$ and a subset of $\nset d$, which has
$N\cdot2^d$ elements; hence $\card\Lambda\le(d+1)(N\cdot2^d)$.

Clause (2): the first part of $\kappa$ has at most $N$ elements. For fixed $a$, the number of
$S\subseteq P_a$ with $S\ne P_a$ is at most $2^{\card{P_a}}\le2^d$ by \cref{lem:weight}(a), and each
$\kappa_{a,B_0(a,S)}$ has at most $\card\Gamma\cdot2N$ elements; so the second part has at most
$N\cdot2^d\cdot(\card\Gamma\cdot2N)\le N\cdot2^d\cdot(d!\cdot2^{2^d}\cdot(2N+1)^d\cdot(2N))$ elements
by Step 2.

Clause (3) is Step 4. Clause (4): let $h\in W^d$. Splitting the expansion of $T$ according to
whether $\wt(P_a)=w+1$, and using (${\ast\ast}$), (${\sharp}$), Step 10 and
(${\ast}$),
\[
T(h)=\sum_{\wt(P_a)\ne w+1}\ev(t_a)(h)+\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h)
+\sum_{(a,S,k)}\ev(t^{\mathrm{err}}_{a,S,k})(h),
\]
which is the identity of clause (4) for the family $(t'_b)_{b\in\kappa}$.
\end{proof}

\subsection{Polynomial bounds and the induction on the weight}\label{sec:induction}

We first record the arithmetic of the bounds $\pB(C,r)=C(1+r)^C$ (\cref{def:polybound}) and the
constant of one application of \cref{prop:top-weight}.

\begin{definition}[the reduction constant]\label{def:reduction-const}
For $d\in\N$ we put
\[
\redc(d)=2^d\cdot d!\cdot2^{2^d}\cdot2^d\cdot2+d+3 .
\]
\end{definition}

\begin{lemma}[polynomial bounds]\label{lem:bounds}
Let $a,b,c,k,r,r',C,C',C_1,C_2\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $1\le(1+r)^C$.
\item If $C\le C'$ and $r\le r'$, then $\pB(C,r)\le\pB(C',r')$.
\item $c\le\pB(c,r)$.
\item If $a\le\pB(C_1,r)$ and $b\le\pB(C_2,r)$, then $a+b\le\pB(C_1+C_2,r)$.
\item If $a\le\pB(C_1,r)$ and $b\le\pB(C_2,r)$, then $ab\le\pB(C_1C_2+C_1+C_2,r)$.
\item If $a\le\pB(C_1,r)$, then $\pB(C_2,a)\le\pB\bigl(C_2(1+C_1)^{C_2}+C_1C_2,r\bigr)$.
\item $(1+r)^k\le\pB(k+1,r)$.
\item For all $d,N\in\N$,
\[
N+N\cdot2^d\cdot\bigl(d!\cdot2^{2^d}\cdot(2N+1)^d\cdot(2N)\bigr)\le\pB(\redc(d),N).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $1+r\ge1$. (b) $C(1+r)^C\le C'(1+r)^{C'}\le C'(1+r')^{C'}$, by monotonicity of products and of
powers with base at least $1$. (c) $c\le c(1+r)^c$ by (a). (d) Since $1+r\ge1$,
$a\le C_1(1+r)^{C_1+C_2}$ and $b\le C_2(1+r)^{C_1+C_2}$; add. (e)
$ab\le C_1(1+r)^{C_1}\cdot C_2(1+r)^{C_2}=C_1C_2(1+r)^{C_1+C_2}$, and
$C_1C_2\le C_1C_2+C_1+C_2$, $C_1+C_2\le C_1C_2+C_1+C_2$. (f) By (a),
$1+a\le1+C_1(1+r)^{C_1}\le(1+C_1)(1+r)^{C_1}$, hence
\[
C_2(1+a)^{C_2}\le C_2\bigl((1+C_1)(1+r)^{C_1}\bigr)^{C_2}=C_2(1+C_1)^{C_2}(1+r)^{C_1C_2},
\]
and both $C_2(1+C_1)^{C_2}$ and $C_1C_2$ are at most $C_2(1+C_1)^{C_2}+C_1C_2$. (g)
$(1+r)^k\le(1+r)^{k+1}\le(k+1)(1+r)^{k+1}$. (h) Put $D=2^d\cdot d!\cdot2^{2^d}\cdot2^d\cdot2$, so that
$\redc(d)=D+d+3$. From $(2N+1)^d\le(2(1+N))^d=2^d(1+N)^d$, $2N\le2(1+N)$ and $N\le1+N$ we get
\[
N\cdot2^d\cdot\bigl(d!\cdot2^{2^d}\cdot(2N+1)^d\cdot(2N)\bigr)
\le(1+N)\cdot2^d\cdot d!\cdot2^{2^d}\cdot2^d(1+N)^d\cdot2(1+N)=D(1+N)^{d+2}.
\]
Also $N\le1+N\le(1+N)^{d+2}$. Hence the left side of (h) is at most
$(D+1)(1+N)^{d+2}\le(D+d+3)(1+N)^{D+d+3}=\pB(\redc(d),N)$.
\end{proof}

\begin{lemma}[kernels]\label{lem:kernels}
Let $L$, $L_1$ and $L'$ be finite sets of linear forms on $V$.
\begin{enumerate}[label=(\alph*)]
\item $0\in\ker L$.
\item $\{v\in\ker L:\ell(v)=0\text{ for every }\ell\in L_1\}=\ker(L\cup L_1)$.
\item If $L\subseteq L'$, then $\ker L'\subseteq\ker L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every linear form vanishes at $0$. (b) A vector is killed by every member of $L\cup L_1$ if and
only if it is killed by every member of $L$ and every member of $L_1$. (c) A vector killed by every
member of $L'$ is killed by every member of $L$.
\end{proof}

The decomposition theorem is proved first for expansions of bounded weight, by induction on the
weight. In the inductive step the block factors are first made symmetric
(\cref{prop:symmetrise-all}), the singleton blocks are then removed at the cost of linear forms
(\cref{lem:singletons}), and \cref{prop:top-weight} lowers the weight.

\begin{theorem}[decomposition by weight]\label{thm:decomposition-weight}
For all $d,w\in\N$ there is $C\in\N$ with the following property. Let $K$ be a field, $V$ a
$K$-vector space and $o$ a class parameter such that, if $o=p\in\N$, then $K$ has characteristic
$p$ and $p$ is prime. Let $T\in\Fun d$, let $L$ be a finite set of linear forms on $V$ and let
$(t_a)_{a\in\iota}$ be a family of terms indexed by a finite set $\iota$. Assume that $T$ is
multilinear, symmetric and in class $o$ on $\nset d$, and that $(t_a)_{a\in\iota}$ is an expansion of
$T$ on $\ker L$ of weight at most $w$. Then there are a finite set $L'$ of linear forms on $V$, a
finite set $\Lambda$, forms $g_x=(s_x,S_x)$ for $x\in\Lambda$ and a map $c\colon\N^\Lambda\to K$ such
that
\begin{enumerate}[label=(\arabic*)]
\item $L\subseteq L'$, $\card{L'}\le\card L+\pB(C,\card\iota)$ and $\card\Lambda\le\pB(C,\card\iota)$;
\item for every $x\in\Lambda$ we have $2\le s_x<d$, and $S_x$ is multilinear, symmetric and in class
$o$ on $\nset{s_x}$;
\item for every $h\in(\ker L')^d$,
\[
T(h)=\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $d$. We prove the statement by induction on $w$.

The case $w=0$. We take $C=0$; then $\pB(0,n)=0$ for every $n$. Every member of an expansion of
weight at most $0$ satisfies $2\le\card{P_a}\le\wt(P_a)\le0$ by \cref{lem:weight}(b), which is
impossible; hence $\iota=\emptyset$, and $T(h)=0$ for every $h\in(\ker L)^d$. We take $L'=L$,
$\Lambda=\emptyset$ and $c=0$. Then (1) and (2) hold trivially, and for $h\in(\ker L)^d$ both sides
of (3) are $0$.

The step from $w$ to $w+1$. Let $C_w$ be the constant for $w$, and put
\begin{gather*}
E=(3^{2^d})^{d+1},\quad C_1=E+1,\quad A=\redc(d),\quad C_2=C_1d+C_1+d,\quad
C_3=A(1+C_1)^A+C_1A,\\
C_4=C_w(1+C_3)^{C_w}+C_3C_w,\quad C_5=C_1\bigl((d+1)2^d\bigr)+C_1+(d+1)2^d .
\end{gather*}
We show that $C=C_2+C_4+C_5$ has the property for $w+1$. Let $K,V,o,T,L$ and $(t_a)_{a\in\iota}$
be as in the statement, with weight at most $w+1$, and put $N=\card\iota$.

Step 1. \Cref{prop:symmetrise-all}(b) with $W=\ker L$, the weight $w+1$ and $n=d+1$ gives a finite set
$\kappa_1$ and an expansion $(t^1_b)_{b\in\kappa_1}$ of $T$ on $\ker L$ of weight at most $w+1$ with
$\card{\kappa_1}+1\le(N+1)^E$ which has a symmetric factor in class $o$ at every $J$ with
$\card J\ge d+1\tm(d+1)=0$, that is, at every $J\subseteq\nset d$.

Step 2. \Cref{lem:singletons} applied to $(t^1_b)_{b\in\kappa_1}$ gives a finite set $L_s$ of linear
forms with $\card{L_s}\le\card{\kappa_1}\cdot d$, a finite set $\kappa_2$ with
$\card{\kappa_2}\le\card{\kappa_1}$ and a map $e_2\colon\kappa_2\to\kappa_1$ such that
$(t^1_{e_2(b)})_{b\in\kappa_2}$ is an expansion of $T$ of weight at most $w+1$ on
$\{v\in\ker L:\ell(v)=0\text{ for every }\ell\in L_s\}$, which is $\ker(L\cup L_s)$ by
\cref{lem:kernels}(b), all of whose blocks have at least two elements. By Step 1, every factor of
$t^1_{e_2(b)}$ at a block $B$ is symmetric on $B$ and in class $o$ on $B$.

Step 3. \Cref{prop:top-weight} with $W=\ker(L\cup L_s)$, which contains $0$ by
\cref{lem:kernels}(a), and the family $(t^1_{e_2(b)})_{b\in\kappa_2}$ gives a finite set $\Lambda$,
forms $g_x=(s_x,S_x)$, a map $c$, a finite set $\kappa_3$ and an expansion $(t^3_b)_{b\in\kappa_3}$ on
$\ker(L\cup L_s)$ of weight at most $w$ of the function
\[
T'(h)=T(h)-\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h),
\]
with $\card\Lambda\le(d+1)(\card{\kappa_2}\cdot2^d)$,
$\card{\kappa_3}\le\card{\kappa_2}+\card{\kappa_2}\cdot2^d\cdot(d!\cdot2^{2^d}\cdot(2\card{\kappa_2}+1)^d\cdot(2\card{\kappa_2}))$,
and such that for every $x\in\Lambda$, $2\le s_x<d$ and $S_x$ is multilinear, symmetric and in class
$o$ on $\nset{s_x}$.

Step 4. $T'$ is multilinear, symmetric and in class $o$ on $\nset d$. Indeed, every $\SP_g(\mu)$ is
multilinear on $\nset d$ by \cref{lem:symprod}(a) and symmetric on $\nset d$ by
\cref{lem:symprod}(b). If $o=p\in\N$, then $K$ has characteristic $p$, $p$ is prime, and every
$S_x$ is symmetric and $p$-classical on $\nset{s_x}$ with $s_x\ge2$, so every $\SP_g(\mu)$ is
$p$-classical on $\nset d$ by \cref{lem:symprod-classical}; if $o=\bot$ there is nothing to show.
The three properties pass to $T'$ by \cref{lem:closure}(a), applied to scalar multiples, finite
sums and differences.

Step 5. The induction hypothesis for $w$, applied to $K,V,o$, the function $T'$, the set $L\cup L_s$
and the family $(t^3_b)_{b\in\kappa_3}$, gives a finite set $L_2\supseteq L\cup L_s$ with
$\card{L_2}\le\card{L\cup L_s}+\pB(C_w,\card{\kappa_3})$, a finite set $\Lambda'$ with
$\card{\Lambda'}\le\pB(C_w,\card{\kappa_3})$, forms $g'_x$ for $x\in\Lambda'$ with the properties of
(2), and $c'\colon\N^{\Lambda'}\to K$ with
$T'(h)=\sum_{\nu\in\nset{d+1}^{\Lambda'}}c'(\nu)\,\SP_{g'}(\nu)(h)$ for every $h\in(\ker L_2)^d$. With
$g\sqcup g'$ as in \cref{sec:symmetrise}, \cref{lem:symprod}(g) gives
$c''\colon\N^{\Lambda\sqcup\Lambda'}\to K$ with
\[
\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h)+\sum_{\nu\in\nset{d+1}^{\Lambda'}}c'(\nu)\,\SP_{g'}(\nu)(h)
=\sum_{\xi\in\nset{d+1}^{\Lambda\sqcup\Lambda'}}c''(\xi)\,\SP_{g\sqcup g'}(\xi)(h)
\]
for every $h\in V^d$. We output $L_2$, $\Lambda\sqcup\Lambda'$, $g\sqcup g'$ and $c''$.

Step 6: bounds. All inequalities below use \cref{lem:bounds}.
\begin{itemize}
\item $\card{\kappa_1}<(N+1)^E=(1+N)^E\le\pB(E+1,N)=\pB(C_1,N)$ by (g), and hence
$\card{\kappa_2}\le\card{\kappa_1}\le\pB(C_1,N)$.
\item $\card{L_s}\le\card{\kappa_1}\cdot d\le\pB(C_1,N)\cdot d\le\pB(C_1d+C_1+d,N)=\pB(C_2,N)$, by (e)
with $d\le\pB(d,N)$ from (c).
\item $\card{\kappa_3}\le\pB(A,\card{\kappa_2})$ by Step 3 and (h); then
$\pB(A,\card{\kappa_2})\le\pB(A,\pB(C_1,N))$ by (b), and
$\pB(A,\pB(C_1,N))\le\pB(A(1+C_1)^A+C_1A,N)=\pB(C_3,N)$ by (f).
\item $\pB(C_w,\card{\kappa_3})\le\pB(C_w,\pB(C_3,N))\le\pB(C_w(1+C_3)^{C_w}+C_3C_w,N)=\pB(C_4,N)$, by
(b) and (f).
\item $\card\Lambda\le(d+1)(\card{\kappa_2}\cdot2^d)=\card{\kappa_2}\cdot\bigl((d+1)2^d\bigr)\le\pB(C_5,N)$,
by (e) with $(d+1)2^d\le\pB((d+1)2^d,N)$ from (c).
\end{itemize}
Hence $L\subseteq L\cup L_s\subseteq L_2$ and
\[
\card{L_2}\le\card L+\card{L_s}+\pB(C_4,N)\le\card L+\pB(C_2,N)+\pB(C_4,N)\le\card L+\pB(C_2+C_4,N)
\le\card L+\pB(C,N),
\]
using $\card{L\cup L_s}\le\card L+\card{L_s}$, (d) and (b). Similarly
$\card{\Lambda\sqcup\Lambda'}=\card\Lambda+\card{\Lambda'}\le\pB(C_5,N)+\pB(C_4,N)\le\pB(C_5+C_4,N)\le\pB(C,N)$
by (d) and (b). This is (1).

Property (2) holds for every $x\in\Lambda$ by Step 3 and for every $x\in\Lambda'$ by Step 5. For (3),
let $h\in(\ker L_2)^d$. By the definition of $T'$ and Step 5,
\[
T(h)=\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h)+T'(h)
=\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h)+\sum_{\nu\in\nset{d+1}^{\Lambda'}}c'(\nu)\,\SP_{g'}(\nu)(h),
\]
which is $\sum_{\xi\in\nset{d+1}^{\Lambda\sqcup\Lambda'}}c''(\xi)\,\SP_{g\sqcup g'}(\xi)(h)$.
\end{proof}

Every partition of $\nset d$ has weight at most $d(d+1)^d$ (\cref{lem:weight}(e)), so a relative
partition rank decomposition on $\ker L$ is an expansion of weight at most $d(d+1)^d$. This turns
\cref{thm:decomposition-weight} into the decomposition theorem.

\begin{theorem}[decomposition theorem]\label{thm:decomposition}
For every $d\in\N$ there is $C\in\N$ with the following property. Let $K$ be a field, $V$ a
$K$-vector space and $o$ a class parameter such that, if $o=p\in\N$, then $K$ has characteristic
$p$ and $p$ is prime. Let $T\in\Fun d$, let $L$ be a finite set of linear forms on $V$ and let
$N\in\N$. Assume that $T$ is multilinear, symmetric and in class $o$ on $\nset d$, and that
$\Dec(\ker L,\nset d,T,N)$ holds. Then there are a finite set $L'$ of linear forms on $V$, a finite
set $\Lambda$, forms $g_x=(s_x,S_x)$ for $x\in\Lambda$ and a map $c\colon\N^\Lambda\to K$ such that
\begin{enumerate}[label=(\arabic*)]
\item $L\subseteq L'$, $\card{L'}\le\card L+\pB(C,N)$ and $\card\Lambda\le\pB(C,N)$;
\item for every $x\in\Lambda$ we have $2\le s_x<d$, and $S_x$ is multilinear, symmetric and in class
$o$ on $\nset{s_x}$;
\item for every $h\in(\ker L')^d$,
\[
T(h)=\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Let $C$ be the constant of \cref{thm:decomposition-weight} for $d$ and $w=d(d+1)^d$. Let
$K,V,o,T,L,N$ be as in the statement. By \cref{def:decomp} there are a finite set $\iota$ with
$\card\iota\le N$ and terms $(t_a)_{a\in\iota}$, each valid on $\nset d$ and with at least two blocks,
such that $T(h)=\sum_{a\in\iota}\ev(t_a)(h)$ for every $h\in(\ker L)^d$. Since every $P_a$ is a
partition of $\nset d$, $\wt(P_a)\le d(d+1)^d$ by \cref{lem:weight}(e), so $(t_a)_{a\in\iota}$ is an
expansion of $T$ on $\ker L$ of weight at most $d(d+1)^d$. \Cref{thm:decomposition-weight} gives
$L',\Lambda,g,c$ with (2), (3), $L\subseteq L'$, $\card{L'}\le\card L+\pB(C,\card\iota)$ and
$\card\Lambda\le\pB(C,\card\iota)$; finally $\pB(C,\card\iota)\le\pB(C,N)$ by \cref{lem:bounds}(b).
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:symmetric}}{Theorem 1.1}}\label{sec:proof-A}

\Cref{thm:symmetric} is \cref{thm:decomposition} with $L=\emptyset$ and $N=r$, translated into the
language of $k$-linear forms and concatenated symmetric products of \cref{sec:defs-main}.

\begin{proof}[Proof of \cref{thm:symmetric}]
Let $d\in\N$ and let $C$ be the constant of \cref{thm:decomposition} for $d$. Let $K$ be a field,
$V$ a $K$-vector space, $T\colon V^d\to K$ a $d$-linear form and $r\in\N$, such that
$T(h\circ\sigma)=T(h)$ for every permutation $\sigma$ of $\nset d$ and every $h\in V^d$, and $T$ has
partition rank at most $r$.

Let $o$ be the class parameter with $o=\operatorname{char}K$ if $\operatorname{char}K\ne0$ and $T$
is $(\operatorname{char}K)$-classical, and $o=\bot$ otherwise. If $o=p\in\N$, then $p=\operatorname{char}K\ne0$,
so $K$ has characteristic $p$ and $p$ is prime, because the characteristic of a field is $0$ or a
prime. The underlying function of $T$ is multilinear on $\nset d$ by \cref{lem:closure}(f), and
symmetric on $\nset d$ by hypothesis. It is in class $o$ on $\nset d$: if $o=p$, then $T$ is
$p$-classical (\cref{def:classical}), which says that $T(h)=0$ for every $A\subseteq\nset d$ with
$\card A=p$ and every $h$ with $h_i=h_j$ for all $i,j\in A$. By \cref{lem:decomp}(c),
$\Dec(\ker\emptyset,\nset d,T,r)$ holds. \Cref{thm:decomposition} with $L=\emptyset$ and $N=r$ gives a
finite set $L'$ of linear forms with $\card{L'}\le0+\pB(C,r)$, a finite set $\Lambda$ with
$\card\Lambda\le\pB(C,r)$, forms $g_x=(s_x,S_x)$ with the properties (2) of
\cref{thm:decomposition}, and $c\colon\N^\Lambda\to K$ with
$T(h)=\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h)$ for every $h\in(\ker L')^d$.

Let $m=\card{L'}$ and enumerate $L'=\{\ell_0,\dots,\ell_{m-1}\}$. Let $M=\card\Lambda$ and fix a
bijection $e\colon\nset M\to\Lambda$. For $i\in\nset M$ put $k_i=s_{e(i)}$, let $S_i$ be the
$k_i$-linear form whose underlying function is $S_{e(i)}$, which exists since $S_{e(i)}$ is
multilinear on $\nset{k_i}$ (\cref{lem:closure}(f)), and put $\gamma(\mu)=c(\mu\circ e^{-1})$ for
$\mu\colon\nset M\to\N$; $\gamma$ is the coefficient map of \cref{thm:symmetric}. Then
$m\le\pB(C,r)=C(1+r)^C$ and $M\le C(1+r)^C$. For every $i$, $2\le k_i<d$, and $S_i$ is symmetric:
every permutation $\tau$ of $\nset{k_i}$ fixes every point outside $\nset{k_i}$, so
$S_i(z\circ\tau)=S_i(z)$ because $S_{e(i)}$ is symmetric on $\nset{k_i}$. If
$\operatorname{char}K\ne0$ and $T$ is $(\operatorname{char}K)$-classical, then
$o=\operatorname{char}K$, so every $S_{e(i)}$ is $(\operatorname{char}K)$-classical on
$\nset{k_i}$; by \cref{def:blockfns}(c) with $B=\nset{k_i}$ and \cref{def:classical}, this says
that $S_i$ is $(\operatorname{char}K)$-classical.

Let $h\in V^d$ with $\ell_t(h_j)=0$ for all $j\in\nset d$ and $t\in\nset m$. Every member of $L'$ is
some $\ell_t$, so $h\in(\ker L')^d$ and
$T(h)=\sum_{\mu\in\nset{d+1}^\Lambda}c(\mu)\,\SP_g(\mu)(h)$. For $\mu\colon\nset M\to\N$ we have
$\Sym^\mu(S)(h)=\SP_{(k_i,S_i)_i}(\mu)(h)$ by \cref{lem:symprod}(c); the forms $(k_i,S_i)$ and
$g_{e(i)}$ have the same order and the same underlying function, so this is $\SP_{g\circ e}(\mu)(h)$.
By \cref{lem:symprod}(d), applied to the injection $e$ and to $\mu\circ e^{-1}$, which vanishes off
the image of $e$ because $e$ is surjective, $\SP_g(\mu\circ e^{-1})=\SP_{g\circ e}(\mu\circ e^{-1}\circ e)=\SP_{g\circ e}(\mu)$.
Finally, $\mu\mapsto\mu\circ e^{-1}$ is a bijection from $\nset{d+1}^M$ onto
$\nset{d+1}^\Lambda$ with inverse $\nu\mapsto\nu\circ e$. Reindexing the sum along it,
\[
T(h)=\sum_{\nu\in\nset{d+1}^\Lambda}c(\nu)\,\SP_g(\nu)(h)
=\sum_{\mu\in\nset{d+1}^M}c(\mu\circ e^{-1})\,\SP_g(\mu\circ e^{-1})(h)
=\sum_{\mu\in\nset{d+1}^M}\gamma(\mu)\,\Sym^\mu(S)(h).
\]
This proves \cref{thm:symmetric}.
\end{proof}

\section{Differences, top forms and binomial products}\label{sec:differences}


This section provides the calculus on which the proof of \cref{thm:polynomial} rests.
\Cref{sec:diff-calculus} collects the rules for the iterated differences of \cref{def:cubediff},
the mixed differences of \cref{def:mixeddiff} and the non-classical polynomials of
\cref{def:ncpoly}. \Cref{sec:top-forms} relates the iterated differences of a map into $\T$ to its
top form (\cref{def:topform}). \Cref{sec:mult-p} shows that on an $\F_p$-vector space
multiplication by $p$ sends a map of degree at most $D$ to a map of degree at most $D\tm(p-1)$, and
computes the
difference of $pP$ for a polynomial $P$ of degree at most $r+p$. \Cref{sec:padic} studies the
$p$-adic degree of \cref{def:padic}, and \cref{sec:cube-expansion,sec:valuation} expand the iterated
difference of a product of binomial coefficients and bound the $p$-adic valuation of every term of
the expansion; the outcome is that, under the conditions of \cref{cor:padic-product}, a product
$\prod_i\binom{R_i}{m_i}$ of binomial coefficients of maps $R_i$ of $p$-adic degree at most $s_i$ has
$p$-adic degree at most $\sum_im_is_i$. The binomial terms of \cref{def:binterm} are built from these products,
and \cref{sec:binomial} computes their top forms from \cref{lem:cube-expansion,lem:val-product}.

Throughout this section $G$, $G'$, $H$ and $H'$ are abelian groups, and for $k\in\N$, $h\in G^k$
and $S\subseteq\nset k$ we write $h_S=\sum_{i\in S}h_i$. For a map $P\colon G\to H$, $h\in G^k$ and
$A\subseteq\nset k$, the map $y\mapsto\md hAP(y)$ is again a map $G\to H$, and $\md hAP$,
$\cd hP$ and $\cd vP$ (for $v\in G$) denote these maps. For $a,b\in\N$, $u\in G^a$ and $w\in G^b$,
the concatenation $(u,w)\in G^{a+b}$ is the tuple with $(u,w)_i=u_i$ for $i\in\nset a$ and
$(u,w)_{a+i}=w_i$ for $i\in\nset b$; for $v\in G$ and $h\in G^k$ we write
$(v,h)=(v,h_0,\dots,h_{k-1})\in G^{k+1}$, and for $n\in\N$ we write $v^{(n)}=(v,\dots,v)\in G^n$
for the constant tuple. A subset $A'\subseteq\nset a$ is regarded as a subset of $\nset{a+b}$, and
for $B'\subseteq\nset b$ we put $a+B'=\{a+i:i\in B'\}\subseteq\nset{a+b}$. For $n\in\Z$ and
$P\colon G\to H$, $nP$ is the map $y\mapsto n\cdot P(y)$.

\subsection{Calculus of differences}\label{sec:diff-calculus}

The following lemma collects the rules for differences used in the rest of the paper.

\begin{lemma}\label{lem:differences}
Let $P,Q\colon G\to H$, $k\in\N$, $h\in G^k$, $A,B\subseteq\nset k$ and $x\in G$.
\begin{enumerate}[label=(\alph*)]
\item We have $\cd hP(x)=\md h{\nset k}P(x)$ and $\md h\emptyset P(x)=P(x)$. If
$i\in\nset k\setminus A$, then
\[
\md h{A\cup\{i\}}P(x)=\md hAP(x+h_i)-\md hAP(x).
\]
If $h'\in G^k$ satisfies $h_i=h'_i$ for every $i\in A$, then $\md hAP(x)=\md{h'}AP(x)$. If
$k'\in\N$, $g\in G^{k'}$ and $e\colon\nset k\to\nset{k'}$ is injective, then
$\md{g\circ e}AP(x)=\md g{e(A)}P(x)$.
\item For an additive map $\varphi\colon H\to H'$ we have
$\md hA(\varphi\circ P)(x)=\varphi\bigl(\md hAP(x)\bigr)$. We have
$\md hA(P-Q)(x)=\md hAP(x)-\md hAQ(x)$, and $\md hA(nP)(x)=n\cdot\md hAP(x)$ for every $n\in\Z$
and for every $n\in\N$. For a finite set $I$ and maps $P_a\colon G\to H$ ($a\in I$),
$\md hA\bigl(y\mapsto\sum_{a\in I}P_a(y)\bigr)(x)=\sum_{a\in I}\md hA{P_a}(x)$. If $A\ne\emptyset$
and $c\in H$, then $\md hA(y\mapsto c)(x)=0$. For an additive map $L\colon G\to G'$, $c\in G'$ and
$P'\colon G'\to H$,
\[
\md hA\bigl(y\mapsto P'(L(y)+c)\bigr)(x)=\md{L\circ h}A{P'}(L(x)+c),
\]
and $\cd h(P'\circ L)(x)=\cd{L\circ h}P'(L(x))$. For $c\in G$,
$\md hA\bigl(y\mapsto P(y+c)\bigr)(x)=\md hAP(x+c)$.
\item If $A\cap B=\emptyset$, then $\md h{A\cup B}P(x)=\md hB(\md hAP)(x)$. Let $a,b\in\N$,
$u\in G^a$, $w\in G^b$, $A'\subseteq\nset a$ and $B'\subseteq\nset b$. Then $A'$ and $a+B'$ are
disjoint, $\nset a\cup(a+\nset b)=\nset{a+b}$,
\[
\md w{B'}\bigl(\md u{A'}P\bigr)(x)=\md{(u,w)}{A'\cup(a+B')}P(x)
\qquad\text{and}\qquad
\cd{(u,w)}P(x)=\cd u(\cd wP)(x).
\]
For $v\in G$ we have $\md{(v)}{\nset1}P(x)=P(x+v)-P(x)$, $\cd h(\cd vP)(x)=\cd hP(x+v)-\cd hP(x)$,
$\cd{(v,h)}P(x)=\cd h(\cd vP)(x)$, and $\cd v^nP(x)=\cd{v^{(n)}}P(x)$ for every $n\in\N$. If
$k'\in\N$, $g\in G^{k'}$ and $e\colon\nset k\to\nset{k'}$ is a bijection, then
$\cd{g\circ e}P(x)=\cd gP(x)$. For $i\in\nset k$ and $a',b'\in G$,
\[
\cd{\upd hi{a'+b'}}P(x)=\cd{\upd hi{a'}}P(x+b')+\cd{\upd hi{b'}}P(x).
\]
If $P(x+h_S)=Q(x+h_S)$ for every $S\subseteq\nset k$, then $\cd hP(x)=\cd hQ(x)$.
\item For every $S\subseteq\nset k$,
\[
P(x+h_S)=\sum_{A'\subseteq S}\md h{A'}P(x).
\]
\item Let $D\in\N$. If $I$ is a finite set and $P_a\colon G\to H$ satisfies $\deg P_a\le D$ for
every $a\in I$, then $\deg\bigl(y\mapsto\sum_{a\in I}P_a(y)\bigr)\le D$. Now let $\deg P\le D$. If
$\card A>D$, then $\md hAP(x)=0$. If $D\le D'$, then
$\deg P\le D'$. We have $\deg\md hAP\le D\tm\card A$; for $v\in G$ and $n\in\N$,
$\deg\cd vP\le D\tm1$ and $\deg\cd v^nP\le D\tm n$, and $\cd v^nP(y)=0$ for every $y\in G$ if
$n>D$. For $r\in\N$ and $w\in G^r$, $\deg\bigl(y\mapsto\cd wP(y)\bigr)\le D\tm r$. For $g\in G^D$
and $y\in G$, $\cd gP(x+y)=\cd gP(x)$. If $\deg Q\le D$, then $\deg(P-Q)\le D$; $\deg(nP)\le D$
for every $n\in\Z$; and for an additive map
$L\colon G'\to G$, $\deg(P\circ L)\le D$.
\end{enumerate}
\end{lemma}

In particular, by the first identity of (a) and the first identity for $v$ in (c), the iterated
difference $\cd{(v)}P$ along the one-term tuple $(v)$ is the difference $\cd vP$ in the direction
$v$, so the two notations agree.

\begin{proof}
(a) The subsets of $\nset k$ are the members of its power set and $\card{\nset k}=k$, so the
definitions of $\cd hP(x)$ and $\md h{\nset k}P(x)$ coincide; the only subset of $\emptyset$ is
$\emptyset$, which gives $\md h\emptyset P(x)=P(x)$. Let $i\notin A$. The subsets of $A\cup\{i\}$
are the sets $S\subseteq A$ and the sets $S\cup\{i\}$ with $S\subseteq A$. For $S\subseteq A$ we
have $\card{A\cup\{i\}}-\card S=(\card A-\card S)+1$, so these subsets contribute
$-\sum_{S\subseteq A}(-1)^{\card A-\card S}P(x+h_S)=-\md hAP(x)$. For $S\subseteq A$ we have
$i\notin S$, so $\card{A\cup\{i\}}-\card{S\cup\{i\}}=\card A-\card S$ and
$x+h_{S\cup\{i\}}=(x+h_i)+h_S$; these subsets contribute $\md hAP(x+h_i)$. This proves the
recursion. If $h$ and $h'$ agree on $A$, then $h_S=h'_S$ for every $S\subseteq A$, and the two
sums agree term by term. The identity for an injection $e$ is proved by induction on $A$: for
$A=\emptyset$ both sides equal $P(x)$; if $i\notin A$, then $e(i)\notin e(A)$ by injectivity, and
the recursion applied on both sides, together with $(g\circ e)_i=g_{e(i)}$ and the induction
hypothesis at the points $x+g_{e(i)}$ and $x$, gives the identity for $A\cup\{i\}$.

(b) An additive map commutes with finite sums and with integer multiples, which gives the first
identity. The identities for $P-Q$, $nP$ and $\sum_aP_a$ follow from the linearity of the defining
sum in $P$ and, for the last one, from an exchange of two finite sums. If $A\ne\emptyset$, choose
$i\in A$ and apply the recursion of (a) to $A=(A\setminus\{i\})\cup\{i\}$: the result is
$\md h{A\setminus\{i\}}c(x+h_i)-\md h{A\setminus\{i\}}c(x)$, and both terms equal
$\sum_{S\subseteq A\setminus\{i\}}(-1)^{\card A-1-\card S}c$, so the difference is $0$. For an
additive map $L$ we have $L(x+h_S)+c=(L(x)+c)+\sum_{i\in S}L(h_i)$ for every $S$, which gives the
identity for $y\mapsto P'(L(y)+c)$ term by term; for $A=\nset k$ and $c=0$ it becomes, by the
first identity of (a), $\cd h(P'\circ L)(x)=\cd{L\circ h}P'(L(x))$. Finally
$(x+h_S)+c=(x+c)+h_S$ gives the identity for the translate.

(c) The identity for disjoint $A$ and $B$ is proved by induction on $B$. For $B=\emptyset$ it is
$\md hAP(x)=\md h\emptyset(\md hAP)(x)$, which is (a). Let $j\notin B$ and let $A$ be disjoint from
$B\cup\{j\}$. Then $j\notin A\cup B$, and the recursion of (a), applied to $(A\cup B)\cup\{j\}$ for
$P$ and to $B\cup\{j\}$ for $\md hAP$, together with the induction hypothesis at $x+h_j$ and at $x$,
gives
\[
\md h{A\cup B\cup\{j\}}P(x)=\md h{A\cup B}P(x+h_j)-\md h{A\cup B}P(x)
=\md hB(\md hAP)(x+h_j)-\md hB(\md hAP)(x)=\md h{B\cup\{j\}}(\md hAP)(x).
\]

Let $j_1\colon\nset a\to\nset{a+b}$, $i\mapsto i$, and $j_2\colon\nset b\to\nset{a+b}$,
$i\mapsto a+i$. Both are injective, and the elements of $j_1(A')=A'$ are smaller than $a$ while
those of $j_2(B')=a+B'$ are at least $a$, so the two sets are disjoint. Every $i\in\nset{a+b}$
satisfies $i<a$ or $i=a+j$ with $j\in\nset b$, so $\nset a\cup(a+\nset b)=\nset{a+b}$. Since
$u=(u,w)\circ j_1$ and $w=(u,w)\circ j_2$, the identity for disjoint sets and the identity
for injections in (a) give
\[
\md{(u,w)}{A'\cup(a+B')}P(x)=\md{(u,w)}{a+B'}\bigl(\md{(u,w)}{A'}P\bigr)(x)
=\md w{B'}\bigl(\md u{A'}P\bigr)(x).
\]
Similarly, by the first identity of (a), $\cd{(u,w)}P(x)=\md{(u,w)}{(a+\nset b)\cup\nset a}P(x)$,
and the identity for disjoint sets (with the two sets in this order) and the identity for
injections give $\md{(u,w)}{\nset a}(\md{(u,w)}{a+\nset b}P)(x)=\md u{\nset a}(\md w{\nset b}P)(x)
=\cd u(\cd wP)(x)$.

For $v\in G$, $\nset1=\{0\}\cup\emptyset$, and the recursion and the identity for $\emptyset$ in
(a) give $\md{(v)}{\nset1}P(x)=P(x+v)-P(x)$. Since $\cd vP$ is the map $y\mapsto P(y+v)-P(y)$, the
first identity of (a) and the rules for differences and translates in (b) give
$\cd h(\cd vP)(x)=\cd hP(x+v)-\cd hP(x)$. For the tuple $(v,h)\in G^{k+1}$ let
$\sigma\colon\nset k\to\nset{k+1}$, $i\mapsto i+1$. Then $\nset{k+1}=\{0\}\cup\sigma(\nset k)$ with
$0\notin\sigma(\nset k)$, and $(v,h)\circ\sigma=h$, so the identity for injections gives
$\md{(v,h)}{\sigma(\nset k)}P(y)=\cd hP(y)$ for every $y$. By the recursion,
\[
\cd{(v,h)}P(x)=\md{(v,h)}{\sigma(\nset k)}P(x+v)-\md{(v,h)}{\sigma(\nset k)}P(x)
=\cd hP(x+v)-\cd hP(x)=\cd h(\cd vP)(x).
\]
The identity $\cd v^nP(x)=\cd{v^{(n)}}P(x)$ is proved by induction on $n$, for all $P$ at once.
For $n=0$ the right side is $\md{v^{(0)}}\emptyset P(x)=P(x)$. For the step,
$\cd v^{n+1}P=\cd v^n(\cd vP)$, which at $x$ equals $\cd{v^{(n)}}(\cd vP)(x)$ by the induction
hypothesis, and this is $\cd{(v,v^{(n)})}P(x)=\cd{v^{(n+1)}}P(x)$ by the preceding identity. For a
bijection $e$ the identity for injections gives $\md{g\circ e}{\nset k}P(x)=\md g{e(\nset k)}P(x)$
with $e(\nset k)=\nset{k'}$, and the first identity of (a) gives $\cd{g\circ e}P(x)=\cd gP(x)$.

For the identity with $\upd hi{a'+b'}$ put $E(y)=\md h{\nset k\setminus\{i\}}P(y)$. For $c\in G$
the tuples $\upd hic$ and $h$ agree on $\nset k\setminus\{i\}$, and the $i$-th entry of $\upd hic$
is $c$; so the first identity of (a), the recursion for $\nset k=(\nset k\setminus\{i\})\cup\{i\}$
and the identity for tuples that agree on a set give $\cd{\upd hic}P(y)=E(y+c)-E(y)$ for every
$y$. Hence the left side is $E(x+a'+b')-E(x)$ and the right side is
$\bigl(E(x+b'+a')-E(x+b')\bigr)+\bigl(E(x+b')-E(x)\bigr)$, and the two agree. The last statement
holds because the defining sums of $\cd hP(x)$ and $\cd hQ(x)$ agree term by term.

(d) Induction on $S$, for all $x$ at once. For $S=\emptyset$ both sides equal $P(x)$ by (a). Let
$i\notin S$. By the induction hypothesis at $x+h_i$,
$P(x+h_{S\cup\{i\}})=P((x+h_i)+h_S)=\sum_{A'\subseteq S}\md h{A'}P(x+h_i)$. The subsets of
$S\cup\{i\}$ are the sets $A'$ and $A'\cup\{i\}$ with $A'\subseteq S$, so the right side of the
claim for $S\cup\{i\}$ is $\sum_{A'\subseteq S}\bigl(\md h{A'}P(x)+\md h{A'\cup\{i\}}P(x)\bigr)$,
and by the recursion of (a) every summand equals $\md h{A'}P(x+h_i)$.

(e) Let $\card A>D$. Choose $A''\subseteq A$ with $\card{A''}=D+1$ and let
$e=e_{A''}\colon\nset{D+1}\to\nset k$ be its increasing enumeration, so that $e(\nset{D+1})=A''$.
For every $y\in G$, (a) gives $\md h{A''}P(y)=\md{h\circ e}{\nset{D+1}}P(y)=\cd{h\circ e}P(y)$,
which is $0$ because $\deg P\le D$. Since $A=A''\cup(A\setminus A'')$ is a disjoint union, (c) gives
$\md hAP(x)=\md h{A\setminus A''}(\md h{A''}P)(x)$, a mixed difference of the zero map, which is
$0$. If $D\le D'$, then for $g\in G^{D'+1}$ we have $\cd gP(y)=\md g{\nset{D'+1}}P(y)$ by (a) with
$\card{\nset{D'+1}}=D'+1>D$, so this vanishes by the first statement.

For the degree of $\md hAP$ let $n=(D\tm\card A)+1$, $w\in G^n$ and $y\in G$. By (a) and (c),
$\cd w(\md hAP)(y)=\md w{\nset n}(\md hAP)(y)=\md{(h,w)}{A\cup(k+\nset n)}P(y)$, and the set
$A\cup(k+\nset n)$ is a disjoint union with $\card A+(D\tm\card A)+1>D$ elements, so the value is
$0$ by the first statement. For $v\in G$ the case $k=1$, $h=(v)$, $A=\nset1$ of this, together
with $\md{(v)}{\nset1}P=\cd vP$ from (c), gives $\deg\cd vP\le D\tm1$. By induction on $n$, using
$\cd v^{n+1}P=\cd v(\cd v^nP)$ and $(D\tm n)\tm1=D\tm(n+1)$, we get $\deg\cd v^nP\le D\tm n$. If
$n>D$, then $\cd v^nP(y)=\cd{v^{(n)}}P(y)=\md{v^{(n)}}{\nset n}P(y)$ by (c) and (a), and this is $0$
by the first statement. For $w\in G^r$, the degree bound for $\md w{\nset r}P$, which equals
$\cd wP$ by (a), gives $\deg(y\mapsto\cd wP(y))\le D\tm r$. For $g\in G^D$ and $y\in G$, (c) gives
$0=\cd{(y,g)}P(x)=\cd g(\cd yP)(x)=\cd gP(x+y)-\cd gP(x)$, where the first equality holds because
$(y,g)\in G^{D+1}$ and $\deg P\le D$.

If $\deg Q\le D$ and $g\in G^{D+1}$, then by (a) and (b),
$\cd g(P-Q)(y)=\cd gP(y)-\cd gQ(y)=0$; in the same way $\cd g(nP)(y)=n\cdot\cd gP(y)=0$ and
$\cd g\bigl(\sum_aP_a\bigr)(y)=\sum_a\cd g{P_a}(y)=0$. For an additive map $L\colon G'\to G$ and
$g\in G'^{D+1}$, (b) gives $\cd g(P\circ L)(y)=\cd{L\circ g}P(L(y))$, which is $0$ because
$L\circ g\in G^{D+1}$.
\end{proof}

\subsection{Top forms}\label{sec:top-forms}

This subsection relates a map $P\colon V\to\T$ of degree at most $k\ge1$ to the function
$\topf_p(P,k)$ of \cref{def:topform}: for $p\ge1$ and a $\Zm p$-module $V$ its values describe the
$k$-th iterated differences of $P$ (part (c)), and for a prime $p$ and an $\F_p$-vector space $V$
every function that describes them is equal to it and is multilinear and symmetric (part (d)). The top forms of the binomial terms of \cref{def:binterm} are computed in
\cref{sec:binomial-top} with these rules.

\begin{lemma}\label{lem:top-forms}
Let $p\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $k,j\in\N$ and $m,n\in\Z$. Then $\cdiv pk(n)$ is the class of $n/p^k$ modulo $\Z$. If
$p\ge1$, then $\cdiv pk(n)=0$ if and only if $p^k$ divides $n$; $\cdiv pk(m)=\cdiv pk(n)$ if and only
if $p^k$ divides $m-n$; $\cdiv p{k+j}(p^jn)=\cdiv pk(n)$; and $p\cdot\cdiv p{k+1}(n)=\cdiv pk(n)$.
\item Let $a,b,c\in\Zm p$, $z\in\Z$, $u\in\T$, and let $(a_t)_{t\in I}$ be a finite family in
$\Zm p$. Then $\tcirc p(a)=\cdiv p1(\val(a))$ and $\tcirc p(0)=0$. If $p\ge1$, then
$\cdiv p1(z)=\tcirc p(z\bmod p)$ and $\tcirc p(a+b)=\tcirc p(a)+\tcirc p(b)$, so that $\tcirc p$ is
a homomorphism of groups $\Zm p\to\T$; $\tcirc p(a)=0$ if and only if $a=0$, and $\tcirc p$ is
injective; $\tcirc p(ca)=\val(c)\cdot\tcirc p(a)$, $\tcirc p\bigl(\sum_{t\in I}a_t\bigr)=\sum_{t\in
I}\tcirc p(a_t)$, $\tcirc p(-a)=-\tcirc p(a)$, $\tcirc p(a-b)=\tcirc p(a)-\tcirc p(b)$ and
$\tcirc p\bigl((z\bmod p)\,a\bigr)=z\cdot\tcirc p(a)$; and if $p\cdot u=0$, then $u=\tcirc p(a')$
for some $a'\in\Zm p$.
\item Let $V$ be a $\Zm p$-module. Then $p\cdot v=0$ for every $v\in V$. If $p\ge1$,
$P\colon V\to\T$, $k\ge1$ and $\deg P\le k$, then $\tcirc p\bigl(\topf_p(P,k)(h)\bigr)=\cd hP(x)$
for every $h\in V^k$ and every $x\in V$.
\item Let $p$ be a prime, $V$ an abelian group, $k\in\N$, $P\colon V\to\T$ and
$T\colon V^k\to\F_p$ a map with $\cd hP(x)=\tcirc p(T(h))$ for every $h\in V^k$ and every $x\in
V$. Then $T(\upd hi{a+b})=T(\upd hia)+T(\upd hib)$ for every $h\in V^k$, $i\in\nset k$ and
$a,b\in V$, and $T(h\circ\sigma)=T(h)$ for every permutation $\sigma$ of $\nset k$ and every
$h\in V^k$. If $V$ is an $\F_p$-vector space, then $T$ is multilinear on $\nset k$ in the sense of
\cref{def:blockfns}(a) (with $K=\F_p$ and $d=k$), and if moreover $\deg P\le k$ and $k\ge1$, then
$\topf_p(P,k)(h)=T(h)$ for every $h\in V^k$. Finally, if $V$ is an $\F_p$-vector space,
$P\colon V\to\T$, $\deg P\le k$ and $k\ge1$, then $\topf_p(P,k)$ is multilinear on $\nset k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $\cdiv pk$ is the additive map $\Z\to\T$ with $\cdiv pk(1)$ the class of $1/p^k$, so
$\cdiv pk(n)=n\cdot\cdiv pk(1)$ is the class of $n/p^k$. Now let $p\ge1$. This class is $0$ if and only if
$n/p^k=z$ for some $z\in\Z$, that is $n=p^kz$. Since $\cdiv pk$ is additive,
$\cdiv pk(m)=\cdiv pk(n)$ is equivalent to $\cdiv pk(m-n)=0$, hence to $p^k\mid m-n$. The last two
identities hold already for the real numbers: $p^jn/p^{k+j}=n/p^k$ and $p\cdot n/p^{k+1}=n/p^k$.

(b) By definition $\tcirc p(a)$ is the class of $\val(a)/p$, which is $\cdiv p1(\val(a))$ by (a).
Clearly $\tcirc p(0)=0$. Now let $p\ge1$. For $z\in\Z$ the integer $\val(z\bmod p)$ is congruent to
$z$ modulo $p$, so (a) gives $\cdiv p1(z)=\cdiv p1(\val(z\bmod p))=\tcirc p(z\bmod p)$, and
\[
\tcirc p(a)+\tcirc p(b)=\cdiv p1(\val(a)+\val(b))=\tcirc p\bigl((\val(a)+\val(b))\bmod p\bigr)
=\tcirc p(a+b).
\]
By (a), $\tcirc p(a)=0$ if and only if $p$ divides $\val(a)$; since $0\le\val(a)<p$ this means
$\val(a)=0$, that is $a=0$. A homomorphism with trivial kernel is injective. Since
$c=\val(c)\bmod p$ we have $ca=\val(c)\cdot a$ in $\Zm p$, and additivity gives
$\tcirc p(ca)=\val(c)\cdot\tcirc p(a)$; in the same way additivity gives the identities for sums,
negatives, differences and for $(z\bmod p)a=z\cdot a$. If $p\cdot u=0$, let $y\in[0,1)$ represent
$u$; then $py\in\Z$, so $y=m/p$ with $m\in\{0,\dots,p-1\}$, and $a'=m\bmod p$ satisfies
$\val(a')=m$ and $\tcirc p(a')=u$.

(c) For $v\in V$, $p\cdot v=(p\bmod p)v=0\cdot v=0$. Now let $p\ge1$ and $\deg P\le k$ with $k\ge1$, and let
$h\in V^k$ and $x\in V$. By \cref{lem:differences}(e) (applied with $D=k$),
$\cd hP(x)=\cd hP(0+x)=\cd hP(0)$. Let $i=0\in\nset k$ and $F(v)=\cd{\upd hiv}P(0)$ for $v\in V$.
By \cref{lem:differences}(c) and again (e),
\[
F(a+b)=\cd{\upd hia}P(0+b)+\cd{\upd hib}P(0)=F(a)+F(b),
\]
so $F\colon V\to\T$ is additive. Since $\upd hi{h_i}=h$, we get
$p\cdot\cd hP(0)=p\cdot F(h_i)=F(p\cdot h_i)=F(0)=0$. By (b) there is $a\in\Zm p$ with
$\tcirc p(a)=\cd hP(0)$, so $\cd hP(0)$ lies in the image of $\tcirc p$, and by
\cref{def:topform} $\topf_p(P,k)(h)=\upsilon_p(\cd hP(0))$ is a preimage of it under $\tcirc p$; thus
$\tcirc p(\topf_p(P,k)(h))=\cd hP(0)=\cd hP(x)$.

(d) Let $h\in V^k$, $i\in\nset k$ and $a,b\in V$. By the hypothesis at the point $0$ and
\cref{lem:differences}(c),
\[
\tcirc p\bigl(T(\upd hi{a+b})\bigr)=\cd{\upd hi{a+b}}P(0)=\cd{\upd hia}P(b)+\cd{\upd hib}P(0)
=\tcirc p\bigl(T(\upd hia)\bigr)+\tcirc p\bigl(T(\upd hib)\bigr),
\]
and by (b) the right side is $\tcirc p\bigl(T(\upd hia)+T(\upd hib)\bigr)$; injectivity of
$\tcirc p$ gives the additivity of $T$ in the $i$-th entry. For a permutation $\sigma$ of $\nset k$,
\cref{lem:differences}(c) gives
$\tcirc p(T(h\circ\sigma))=\cd{h\circ\sigma}P(0)=\cd hP(0)=\tcirc p(T(h))$, and injectivity gives
$T(h\circ\sigma)=T(h)$.

Let $V$ be an $\F_p$-vector space. We check the conditions of \cref{def:blockfns}(a) for
$B=\nset k$. If $h_i=h'_i$ for every $i\in\nset k$, then $h=h'$. Additivity in each entry was
proved above. For $c\in\F_p$, the map $v\mapsto T(\upd hiv)$ is additive, and $c\cdot a=\val(c)\cdot
a$ in $V$, so $T(\upd hi{ca})=\val(c)\cdot T(\upd hia)=c\,T(\upd hia)$. If moreover $\deg P\le k$
and $k\ge1$, then by (c) and the hypothesis at $x=0$,
$\tcirc p(\topf_p(P,k)(h))=\cd hP(0)=\tcirc p(T(h))$, and injectivity gives
$\topf_p(P,k)(h)=T(h)$. Finally, if $\deg P\le k$ and $k\ge1$, then by (c) the map
$T=\topf_p(P,k)$ satisfies $\cd hP(x)=\tcirc p(T(h))$ for all $h$ and $x$, so it is multilinear on
$\nset k$ by what was just proved.
\end{proof}

\subsection{Multiplication by \texorpdfstring{$p$}{p}}\label{sec:mult-p}

On an $\F_p$-vector space $V$ every translate by $p\cdot v$ is trivial. Newton's expansion of a
translate in iterated differences therefore yields relations between the differences of a map on
$V$, from which the following lemma derives that multiplication by $p$ sends a map of degree at most $D$ to a map of degree at most
$D\tm(p-1)$.
Parts (c) and (d) are used in the proof of \cref{thm:structure}, and part (e) in the proof of
\cref{lem:padic-base}(c).

\begin{lemma}\label{lem:mult-p}
Let $H$ be an abelian group.
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\N$, let $V$ be a $\Zm p$-module, $f\colon V\to H$ and $v,y\in V$. Then
\[
\sum_{k=0}^{p}\binom pk\cdot\cd v^kf(y)=f(y).
\]
\end{enumerate}
In (b) to (e), $p$ is a prime and $V$ is an $\F_p$-vector space.
\begin{enumerate}[label=(\alph*),resume]
\item Let $e\in\N$ with $e\le p-1$. For every $f\colon V\to H$ with $\deg f\le e$ and all
$v,y\in V$, $p\cdot\cd vf(y)=0$.
\item If $P\colon V\to H$, $D\in\N$ and $\deg P\le D$, then $\deg(pP)\le D\tm(p-1)$.
\item Let $r\in\N$ and $P\colon V\to H$ with $\deg P\le r+p$. Then for all $v\in V$, $w\in V^r$ and
$x\in V$,
\[
\cd{(v,w)}(pP)(x)=-\cd{(v^{(p)},w)}P(x).
\]
\item Let $v\in V$, $j\in\N$ and $g\colon V\to H$ with $p^j\cdot g(y)=0$ for every $y\in V$. Then
$\cd v^{j(p-1)+1}g(y)=0$ for every $y\in V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $E$ be the operator $f\mapsto(y\mapsto f(y+v))$ on the abelian group of maps $V\to H$, and
$I$ the identity. Then $\cd v=E-I$, and $E=I+\cd v$; the operators $I$ and $\cd v$ commute, so the
binomial theorem gives $E^n=\sum_{k=0}^n\binom nk\cd v^k$ for every $n\in\N$, that is
$f(y+n\cdot v)=\sum_{k=0}^n\binom nk\cdot\cd v^kf(y)$. For $n=p$ we have $p\cdot v=0$ by
\cref{lem:top-forms}(c), so the left side is $f(y)$.

(b) Strong induction on $e$. Let $e\le p-1$, $\deg f\le e$ and $v,y\in V$. Since $p\ge2$, the
terms $k=0$ and $k=1$ of (a) are $f(y)$ and $p\cdot\cd vf(y)$. Let $2\le k\le p$. If $k>e$, then
$\cd v^kf(y)=0$ by \cref{lem:differences}(e). Otherwise $2\le k\le e\le p-1$, so $p$ divides
$\binom pk$, say $\binom pk=pc$, and $k=n+1$ with $1\le n$. By \cref{lem:differences}(e),
$\deg\cd v^nf\le e-n$, and $e-n<e$ and $e-n\le p-1$, so the induction hypothesis applied to
$\cd v^nf$ gives $p\cdot\cd v(\cd v^nf)(y)=0$; hence
$\binom pk\cdot\cd v^kf(y)=c\cdot\bigl(p\cdot\cd v(\cd v^nf)(y)\bigr)=0$. Thus (a) becomes
$f(y)+p\cdot\cd vf(y)=f(y)$, and $p\cdot\cd vf(y)=0$.

(c) Let $h\in V^{(D\tm(p-1))+1}$ and $x\in V$, and write $h=(h_0,h')$ with
$h'\in V^{D\tm(p-1)}$. By \cref{lem:differences}(c) and (b),
\[
\cd h(pP)(x)=\cd{h'}(pP)(x+h_0)-\cd{h'}(pP)(x)=p\cdot\bigl(\cd{h'}P(x+h_0)-\cd{h'}P(x)\bigr)
=p\cdot\cd{h_0}g(x),
\]
where $g=\cd{h'}P$. By \cref{lem:differences}(e), $\deg g\le D\tm(D\tm(p-1))$, and this number is
at most $p-1$; so $p\cdot\cd{h_0}g(x)=0$ by (b).

(d) Let $f=\cd wP$. By \cref{lem:differences}(e), $\deg f\le(r+p)\tm r=p$. By
\cref{lem:differences}(c) and (b), as in (c),
$\cd{(v,w)}(pP)(x)=\cd w(pP)(x+v)-\cd w(pP)(x)=p\cdot\cd vf(x)$, and
$\cd{(v^{(p)},w)}P(x)=\cd{v^{(p)}}f(x)=\cd v^pf(x)$. In (a) for $f$ at the point $x$, separate the
terms $k=0$, $k=1$ and $k=p$, which are distinct since $p\ge2$ and equal $f(x)$,
$p\cdot\cd vf(x)$ and $\cd v^pf(x)$. For $2\le k\le p-1$ we have $\binom pk=pc$ and $k=n+1$ with
$n\ge1$; by \cref{lem:differences}(e), $\deg\cd v^nf\le p-n\le p-1$, so (b) with $e=p-n$ gives
$p\cdot\cd v(\cd v^nf)(x)=0$, and the term vanishes. Hence
$f(x)+p\cdot\cd vf(x)+\cd v^pf(x)=f(x)$, that is $p\cdot\cd vf(x)=-\cd v^pf(x)$, which is the
claim.

(e) Induction on $j$, for all $g$ at once. For $j=0$ the hypothesis says $g=0$, and
$\cd vg(y)=g(y+v)-g(y)=0$. Let $p^{j+1}\cdot g(y)=0$ for every $y$. Then $p^j\cdot(pg)(y)=0$ for
every $y$, so the induction hypothesis gives $\cd v^{j(p-1)+1}(pg)=0$. Let
$f=\cd v^{j(p-1)}g$. Since $\cd v$ commutes with multiplication by $p$,
$\cd v(pf)=\cd v^{j(p-1)+1}(pg)=0$, and hence for every $k\ge1$,
$p\cdot\cd v^kf=\cd v^{k-1}\bigl(\cd v(pf)\bigr)=0$, because the difference of the zero map is
zero. In (a) for $f$ at $y$, the terms $1\le k\le p-1$ are $\binom pk\cdot\cd v^kf(y)=c\cdot
p\cdot\cd v^kf(y)=0$ with $\binom pk=pc$, so (a) becomes $f(y)+\cd v^pf(y)=f(y)$, that is
$\cd v^pf(y)=0$. Since $(j+1)(p-1)+1=p+j(p-1)$, we get
$\cd v^{(j+1)(p-1)+1}g(y)=\cd v^p\bigl(\cd v^{j(p-1)}g\bigr)(y)=\cd v^pf(y)=0$.
\end{proof}

\subsection{\texorpdfstring{$p$}{p}-adic degree}\label{sec:padic}

For $p\ge1$, a map of $p$-adic degree at most $s$ yields, after division by $p^{j+1}$ in $\T$, a non-classical
polynomial of degree at most $s+j(p-1)$ (\cref{lem:padic}(b)); this is how the binomial terms of \cref{def:binterm} become non-classical polynomials. The basic
example is the representative $\val$ of an element of $\F_p$ (\cref{lem:padic-base}).

\begin{lemma}\label{lem:padic}
Let $p,s\in\N$ and $R\colon G\to\Z$.
\begin{enumerate}[label=(\alph*)]
\item If $R$ has $p$-adic degree at most $s$, then so has $x\mapsto c\,R(x)$ for every $c\in\Z$, and so has
$x\mapsto R(L(x)+c)$ on $G'$ for every additive map $L\colon G'\to G$ and every $c\in G$. If $I$ is
a finite set and $R_a\colon G\to\Z$ has $p$-adic degree at most $s$ for every $a\in I$, then
$x\mapsto\sum_{a\in I}R_a(x)$ has $p$-adic degree at most $s$.
\item If $R$ has $p$-adic degree at most $s$ and $p\ge1$, then $\deg(\cdiv p{j+1}\circ R)\le s+j(p-1)$ for
every $j\in\N$.
\item For $n,k\in\N$, $h\in G^k$ and $x\in G$, the residue of $\cd hR(x)$ modulo $n$ equals
$\cd h\bar R(x)$, where $\bar R\colon G\to\Zm n$, $\bar R(y)=R(y)\bmod n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $j,t\in\N$ with $t>s+j(p\tm1)$, $h\in G^t$ and $x\in G$. By \cref{lem:differences}(a)
and (b), $\cd h(cR)(x)=c\cdot\cd hR(x)$, which is divisible by $p^{j+1}$, and
$\cd h\bigl(\sum_aR_a\bigr)(x)=\sum_a\cd h{R_a}(x)$, a sum of multiples of $p^{j+1}$. For
$h\in G'^t$ and $x\in G'$, \cref{lem:differences}(b) gives
$\cd h\bigl(y\mapsto R(L(y)+c)\bigr)(x)=\cd{L\circ h}R(L(x)+c)$, which is divisible by $p^{j+1}$ by
the hypothesis applied to $L\circ h\in G^t$.

(b) Let $t=s+j(p-1)+1$, $h\in G^t$ and $x\in G$. By \cref{lem:differences}(a) and (b), applied to
the additive map $\cdiv p{j+1}$, $\cd h(\cdiv p{j+1}\circ R)(x)=\cdiv p{j+1}(\cd hR(x))$. Since
$t>s+j(p-1)$, $p^{j+1}$ divides $\cd hR(x)$, and the value is $0$ by \cref{lem:top-forms}(a).

(c) This is \cref{lem:differences}(a) and (b) applied to the reduction homomorphism
$\Z\to\Zm n$.
\end{proof}

\begin{lemma}\label{lem:padic-base}
Let $p$ be a prime and $H$ an abelian group.
\begin{enumerate}[label=(\alph*)]
\item For $f\colon\F_p\to H$ and $c,y\in\F_p$,
$\cd cf(y)=\sum_{0\le i<\val(c)}\cd1f(y+i)$, where $i$ is read in $\F_p$.
\item Let $n\in\N$ and $f\colon\F_p\to H$ with $\cd1^nf(y)=0$ for every $y\in\F_p$. Then
$\cd hf(x)=0$ for every $t\in\N$ with $n\le t$, every $h\in\F_p^t$ and every $x\in\F_p$.
\item The map $\F_p\to\Z$, $a\mapsto\val(a)$, has $p$-adic degree at most $1$.
\item For every additive map $\ell\colon G\to\F_p$, the map $x\mapsto\val(\ell(x))$ has $p$-adic
degree at most $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $i\in\N$, $\cd1f(y+i)=f(y+(i+1))-f(y+i)$. The sum over the $i\in\N$ with $0\le i<\val(c)$
telescopes to $f(y+\val(c))-f(y)=f(y+c)-f(y)=\cd cf(y)$.

(b) Induction on $n$, for all $f$ at once. For $n=0$ the hypothesis says $f=0$, and every term of
$\cd hf(x)$ is $0$. Let $\cd1^{n+1}f=0$, $t\ge n+1$, and write $t=t'+1$ and $h=(h_0,h')$ with
$h'\in\F_p^{t'}$. By \cref{lem:differences}(c), $\cd hf(x)=\cd{h'}(\cd{h_0}f)(x)$. By (a),
$\cd{h_0}f$ is the map $y\mapsto\sum_{i<\val(h_0)}\cd1f(y+i)$, so by \cref{lem:differences}(a)
and (b),
\[
\cd{h'}(\cd{h_0}f)(x)=\sum_{i<\val(h_0)}\cd{h'}(\cd1f)(x+i).
\]
The map $\cd1f$ satisfies $\cd1^n(\cd1f)=\cd1^{n+1}f=0$, and $t'\ge n$, so every summand is $0$
by the induction hypothesis.

(c) Let $j,t\in\N$ with $t>1+j(p-1)$, $h\in\F_p^t$ and $x\in\F_p$. Put $N=p^{j+1}$ and
$g\colon\F_p\to\Zm N$, $g(a)=\val(a)\bmod N$. For $a\in\F_p$ the integers $\val(a+1)$ and
$\val(a)+1$ are congruent modulo $p$, so $\val(a+1)-\val(a)-1=pm$ for some $m\in\Z$, and
$\cd1g(a)-1=(pm)\bmod N$. Hence $p^j\cdot(\cd1g(a)-1)=(p^{j+1}m)\bmod N=0$ for every $a$.
\Cref{lem:mult-p}(e), applied to the $\F_p$-vector space $\F_p$, $v=1$ and the map
$a\mapsto\cd1g(a)-1$, gives $\cd1^{j(p-1)+1}(\cd1g-1)=0$. Since $\cd1g=(\cd1g-1)+1$, the iterated
difference is additive, and every difference of the constant map $1$ is $0$, we get
\[
\cd1^{j(p-1)+2}g=\cd1^{j(p-1)+1}(\cd1g)=\cd1^{j(p-1)+1}(\cd1g-1)+\cd1^{j(p-1)+1}(1)=0.
\]
Since $t\ge j(p-1)+2$, (b) gives $\cd hg(x)=0$. By \cref{lem:padic}(c), $\cd hg(x)$ is the residue
modulo $N$ of $\cd h\val(x)$, so $p^{j+1}$ divides $\cd h\val(x)$.

(d) By (c) and \cref{lem:padic}(a), applied with $L=\ell$ and $c=0$, the map
$x\mapsto\val(\ell(x)+0)=\val(\ell(x))$ has $p$-adic degree at most $1$.
\end{proof}

\subsection{The cube expansion of a product of binomial coefficients}\label{sec:cube-expansion}

The iterated difference of a product of binomial coefficients $\binom{R_i(y)}{m_i}$ is expanded
into the products $\beta(R,h,x,l)$ of \cref{def:multiindex} over the multi-indices whose support is
the whole index set. This expansion is used in \cref{sec:valuation} and in the computation of the
top form of a binomial term in \cref{sec:binomial-top}.

\begin{lemma}\label{lem:cube-expansion}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $I$ be a set, $s\subseteq I$ a finite subset, $n\colon I\to\Z$ and $m\in\N$. Then
\[
\binom{\sum_{a\in s}n_a}m=\sum_l\ \prod_{a\in s}\binom{n_a}{l_a},
\]
where $l$ runs over the maps $l\colon I\to\N$ with $l_a=0$ for every $a\notin s$ and
$\sum_{a\in s}l_a=m$.
\item Let $L,D\in\N$, $R\colon\nset L\to\Z^G$, $m\colon\nset L\to\N$, $h\in G^D$, $x\in G$ and
$S\subseteq\nset D$. If $l=(l_i(A))$ is a family of natural numbers as in
\cref{def:multiindex}(b) with $\supp l\subseteq S$, then $A\subseteq S$ for all $i\in\nset L$ and
$A\subseteq\nset D$ with $l_i(A)\ne0$. Moreover
\[
\prod_{i\in\nset L}\binom{R_i(x+h_S)}{m_i}=\sum_{\substack{l\in\MI(L,D,m)\\ \supp l\subseteq S}}
\beta(R,h,x,l).
\]
\item Let $D\in\N$ and $U\subseteq\nset D$. Then
\[
\sum_{U\subseteq S\subseteq\nset D}(-1)^{D-\card S}=\begin{cases}1&\text{if }U=\nset D,\\
0&\text{otherwise.}\end{cases}
\]
\item Let $L,D\in\N$, $R\colon\nset L\to\Z^G$, $m\colon\nset L\to\N$, $h\in G^D$ and $x\in G$.
Then
\[
\cd h\Bigl(y\mapsto\prod_{i\in\nset L}\binom{R_i(y)}{m_i}\Bigr)(x)
=\sum_{\substack{l\in\MI(L,D,m)\\ \supp l=\nset D}}\beta(R,h,x,l).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on $s$, for all $m$ at once. For $s=\emptyset$ the left side is $\binom0m$, which is
$1$ for $m=0$ and $0$ for $m\ge1$; the only admissible $l$ for $m=0$ is $l=0$, with the empty
product $1$, and there is no admissible $l$ for $m\ge1$. Let $a\notin s$. Vandermonde's identity
$\binom{u+u'}m=\sum_{i+i'=m}\binom ui\binom{u'}{i'}$ for $u,u'\in\Z$, a polynomial identity in $u$
and $u'$, gives
\[
\binom{n_a+\sum_{b\in s}n_b}m=\sum_{i+i'=m}\binom{n_a}i\binom{\sum_{b\in s}n_b}{i'},
\]
and by the induction hypothesis the second factor is $\sum_f\prod_{b\in s}\binom{n_b}{f_b}$ over the
maps $f$ supported in $s$ with $\sum_{b\in s}f_b=i'$. The maps $l$ supported in $s\cup\{a\}$ with
$\sum_{b\in s\cup\{a\}}l_b=m$ correspond bijectively to the triples $(i,i',f)$ with $i+i'=m$ and
$f$ as above, by $l=f+i\,\delta_a$, where $\delta_a$ is the indicator of $a$. Since $f_a=0$, we have
$\prod_{b\in s\cup\{a\}}\binom{n_b}{l_b}=\binom{n_a}i\prod_{b\in s}\binom{n_b}{f_b}$, and the claim
follows.

(b) If $\supp l\subseteq S$, $l_i(A)\ne0$ and $j\in A$, then $j\in\supp l\subseteq S$ by the
definition of the support. For the identity, fix $i\in\nset L$. By \cref{lem:differences}(d),
$R_i(x+h_S)=\sum_{A\subseteq S}\md hA{R_i}(x)$, and (a), applied to the finite set of subsets of
$S$, gives
\[
\binom{R_i(x+h_S)}{m_i}=\sum_{f}\ \prod_{A\subseteq S}\binom{\md hA{R_i}(x)}{f(A)}
=\sum_{f}\ \prod_{A\subseteq\nset D}\binom{\md hA{R_i}(x)}{f(A)},
\]
where $f$ runs over the maps from the subsets of $\nset D$ to $\N$ with $f(A)=0$ unless
$A\subseteq S$ and $\sum_{A\subseteq S}f(A)=m_i$; the product may be extended to all
$A\subseteq\nset D$ because $\binom n0=1$. Multiplying over $i$ and expanding the product of sums,
the left side of the claim is the sum of $\beta(R,h,x,l)$ over the families $l=(l_i)_{i\in\nset L}$
such that every $l_i$ is such a map $f$ for $m_i$. It remains to show that these are exactly the
$l\in\MI(L,D,m)$ with $\supp l\subseteq S$; recall that $l\in\MI(L,D,m)$ means
$\sum_{A\subseteq\nset D}l_i(A)=m_i$ for every $i$. If every $l_i$ vanishes outside the subsets of
$S$ and $\sum_{A\subseteq S}l_i(A)=m_i$, then $\sum_{A\subseteq\nset D}l_i(A)=m_i$, and every
$j\in\supp l$ lies in some $A$ with $l_i(A)\ne0$, hence in $S$. Conversely, if $l\in\MI(L,D,m)$
and $\supp l\subseteq S$, then $l_i(A)\ne0$ implies $A\subseteq S$ by the first statement, so
$l_i$ vanishes outside the subsets of $S$ and $\sum_{A\subseteq S}l_i(A)=\sum_{A\subseteq\nset
D}l_i(A)=m_i$.

(c) Let $U^c=\nset D\setminus U$. The maps $S\mapsto S\setminus U$ and $T\mapsto U\cup T$ are
inverse bijections between the sets $S$ with $U\subseteq S\subseteq\nset D$ and the subsets $T$ of
$U^c$, and $D-\card S=\card{U^c}-\card{S\setminus U}$ because $\card S=\card U+\card{S\setminus U}$
and $D=\card U+\card{U^c}$. So the sum equals $\sum_{T\subseteq U^c}(-1)^{\card{U^c}-\card T}$. If
$U=\nset D$, then $U^c=\emptyset$ and the sum is $1$. Otherwise $U^c\ne\emptyset$, and the sum is
$\md 0{U^c}(y\mapsto1)(0)$ for the constant map $1\colon\Z\to\Z$ and the zero tuple $0\in\Z^D$, which
is $0$ by \cref{lem:differences}(b).

(d) By \cref{def:cubediff} and (b), the left side is
\[
\sum_{S\subseteq\nset D}(-1)^{D-\card S}\prod_{i}\binom{R_i(x+h_S)}{m_i}
=\sum_{S\subseteq\nset D}\ \sum_{l\in\MI(L,D,m)}[\supp l\subseteq S]\,(-1)^{D-\card S}\beta(R,h,x,l),
\]
where $[\,\cdot\,]$ is $1$ if the condition holds and $0$ otherwise. Exchanging the two sums, the
coefficient of $\beta(R,h,x,l)$ is $\sum_{\supp l\subseteq S\subseteq\nset D}(-1)^{D-\card S}$,
which is $1$ if $\supp l=\nset D$ and $0$ otherwise by (c).
\end{proof}

\subsection{The valuation estimate}\label{sec:valuation}

Each product $\beta(R,h,x,l)$ in \cref{lem:cube-expansion}(d) is divisible by a power of $p$ that
grows with the number of directions $D$. The estimate is made factor by factor
(\cref{lem:val-choose}) and then for the product (\cref{lem:val-product}); its case of equality is
used in \cref{sec:binomial-top} to identify the terms that contribute to the top form of a
binomial term.

\begin{lemma}\label{lem:val-choose}
Let $p$ be a prime, $s\in\N$ with $s\ge1$, $R\colon G\to\Z$ a map of $p$-adic degree at most $s$,
$D\in\N$, $h\in G^D$, $A\subseteq\nset D$, $x\in G$ and $l\in\N$ with $l\ge1$, and assume that
$s\ge2$ or $l<p$. Then there is $k\in\N$ such that $p^k$ divides $\binom{\md hAR(x)}l$,
$\card A\le(p-1)k+ls$, and, if $\card A=(p-1)k+ls$, then $l=1$ and $A\ne\emptyset$.
\end{lemma}

\begin{proof}
If $A=\emptyset$, take $k=0$: then $p^0=1$ divides the binomial coefficient, $\card A=0\le ls$, and
$0=ls$ is impossible because $l,s\ge1$. Let $A\ne\emptyset$ and $n=\md hAR(x)$. Since $p-1\ge1$,
$\card A\le s+\card A\,(p-1)$, so there is a least $j_0\in\N$ with $\card A\le s+j_0(p-1)$.

We show that $p^{j_0}$ divides $n$. This is clear if $j_0=0$. If $j_0>0$, the minimality of $j_0$
gives $\card A>s+(j_0-1)(p-1)$. Let $e=e_A\colon\nset{\card A}\to\nset D$ be the increasing
enumeration of $A$, so that $e(\nset{\card A})=A$. By \cref{def:padic} with $j=j_0-1$ and
$t=\card A$, $p^{j_0}$ divides $\cd{h\circ e}R(x)$, and by \cref{lem:differences}(a),
$\cd{h\circ e}R(x)=\md{h\circ e}{\nset{\card A}}R(x)=\md h{e(\nset{\card A})}R(x)=n$.

Write $l=p^vu$ with $v,u\in\N$ and $p\nmid u$; then $u\ge1$. Bernoulli's inequality
$(1+(p-1))^v\ge1+v(p-1)$ gives $(p-1)v+1\le p^v\le l$. Moreover
\[
l\binom nl=n\binom{n-1}{l-1},
\]
a polynomial identity in $n$. Write $p=q+1$, $l=a+1$ and $s=b+1$ with $q,a,b\in\N$. Then
$qv\le a$, and $\card A\le(b+1)+j_0q$.

Suppose first that $v\le j_0$ and put $w=j_0-v$. From $\card A\le(b+1)+(v+w)q$ and $qv\le a$ we
get
\[
qw+(a+1)(b+1)-\bigl((b+1)+(v+w)q\bigr)=ab+(a-qv)\ge0,
\]
so $\card A\le qw+(a+1)(b+1)=(p-1)w+ls$; and if $\card A=(p-1)w+ls$, then $ab+(a-qv)\le0$, so
$ab=0$ and $qv=a$. For the divisibility, $p^{v+w}=p^{j_0}$ divides $n\binom{n-1}{l-1}=l\binom nl
=p^v\,u\binom nl$, so $p^w$ divides $u\binom nl$; since $p$ is prime and $p\nmid u$, $p^w$ divides
$\binom nl$. Take $k=w$. In the case of equality, $ab=0$ and $qv=a$. If $a=0$, then $l=1$. If
$b=0$, then $s=1$, so $l<p$ by hypothesis; if $v\ge1$, then $p\le p^v\le l<p$, which is impossible,
so $v=0$, $a=qv=0$ and $l=1$. In both cases $A\ne\emptyset$ holds by assumption.

Suppose now that $j_0<v$, and take $k=0$; then $p^0$ divides the binomial coefficient. Since
$q\ge1$, $j_0q<vq$, so $\card A\le(b+1)+j_0q<(b+1)+vq\le(b+1)+a\le(a+1)(b+1)=ls$. Hence
$\card A\le(p-1)\cdot0+ls$, and equality does not hold.
\end{proof}

\begin{lemma}\label{lem:val-product}
Let $p$ be a prime, $L,D\in\N$, $R\colon\nset L\to\Z^G$ and $s,m\colon\nset L\to\N$, and assume
that for every $i\in\nset L$ the map $R_i$ has $p$-adic degree at most $s_i$, $s_i\ge1$, and $s_i\ge2$ or
$m_i<p$. Let $h\in G^D$, $x\in G$ and $l\in\MI(L,D,m)$ with $\supp l=\nset D$. Then there is
$k^\ast\in\N$ such that
\begin{enumerate}[label=(\roman*)]
\item $p^{k^\ast}$ divides $\beta(R,h,x,l)$;
\item $D\le(p-1)k^\ast+\sum_{i\in\nset L}m_is_i$;
\item if $D=(p-1)k^\ast+\sum_{i\in\nset L}m_is_i$, then for all $i\in\nset L$ and $A\subseteq\nset D$
with $l_i(A)\ne0$ we have $l_i(A)=1$, $A\ne\emptyset$ and $\card A=(p-1)k+s_i$ for some $k\in\N$,
and
\[
\sum_{i\in\nset L}\ \sum_{\substack{A\subseteq\nset D\\ l_i(A)\ne0}}\card A=D.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For $i\in\nset L$ and $A\subseteq\nset D$ we choose $k_{i,A}\in\N$ as follows. If $l_i(A)=0$, let
$k_{i,A}=0$. If $l_i(A)\ne0$, then $l_i(A)\le\sum_{A'}l_i(A')=m_i$, so $l_i(A)<p$ if $m_i<p$, and
\cref{lem:val-choose}, applied to $R_i$, $s_i$ and $l=l_i(A)$, gives $k_{i,A}$ with
$p^{k_{i,A}}\mid\binom{\md hA{R_i}(x)}{l_i(A)}$, $\card A\le(p-1)k_{i,A}+l_i(A)s_i$, and
$l_i(A)=1$ and $A\ne\emptyset$ in the case of equality. Let $k^\ast=\sum_{i}\sum_Ak_{i,A}$.

(i) We have $p^{k^\ast}=\prod_i\prod_Ap^{k_{i,A}}$, and $p^{k_{i,A}}$ divides the factor
$\binom{\md hA{R_i}(x)}{l_i(A)}$ of $\beta(R,h,x,l)$: for $l_i(A)\ne0$ by the choice of
$k_{i,A}$, and for $l_i(A)=0$ because $p^0=1$.

(ii) Let $c_{i,A}=\card A$ if $l_i(A)\ne0$ and $c_{i,A}=0$ otherwise. Then
$c_{i,A}\le(p-1)k_{i,A}+l_i(A)s_i$ for all $i,A$, and
\[
\sum_i\sum_A\bigl((p-1)k_{i,A}+l_i(A)s_i\bigr)=(p-1)k^\ast+\sum_im_is_i,
\]
because $\sum_Al_i(A)=m_i$. Since $\supp l=\nset D$, the set $\nset D$ is the union of the sets $A$
over the pairs $(i,A)$ with $l_i(A)\ne0$, so $D\le\sum_i\sum_Ac_{i,A}$. Hence
$D\le\sum_i\sum_Ac_{i,A}\le(p-1)k^\ast+\sum_im_is_i$.

(iii) If $D=(p-1)k^\ast+\sum_im_is_i$, then both inequalities of the last chain are equalities. Since
$c_{i,A}\le(p-1)k_{i,A}+l_i(A)s_i$ for every pair, equality of the sums forces equality for every
$i$ of the inner sums, and then for every pair. So $\sum_i\sum_Ac_{i,A}=D$, which is the last
claim, and for $l_i(A)\ne0$ we have $\card A=(p-1)k_{i,A}+l_i(A)s_i$; by the case of equality in
\cref{lem:val-choose}, $l_i(A)=1$ and $A\ne\emptyset$, and then $\card A=(p-1)k_{i,A}+s_i$.
\end{proof}

\begin{corollary}\label{cor:padic-product}
Let $p$ be a prime, $L\in\N$, $R\colon\nset L\to\Z^G$ and $s,m\colon\nset L\to\N$, and assume that
for every $i\in\nset L$ the map $R_i$ has $p$-adic degree at most $s_i$, $s_i\ge1$, and $s_i\ge2$ or
$m_i<p$. Then the map $y\mapsto\prod_{i\in\nset L}\binom{R_i(y)}{m_i}$ has $p$-adic degree at most
$\sum_{i\in\nset L}m_is_i$.
\end{corollary}

\begin{proof}
Let $j,t\in\N$ with $t>\sum_im_is_i+j(p-1)$, $h\in G^t$ and $x\in G$. By
\cref{lem:cube-expansion}(d) with $D=t$, the iterated difference of the product at $x$ is the sum
of $\beta(R,h,x,l)$ over the $l\in\MI(L,t,m)$ with $\supp l=\nset t$. For each such $l$,
\cref{lem:val-product} gives $k^\ast$ with $p^{k^\ast}\mid\beta(R,h,x,l)$ and
$t\le(p-1)k^\ast+\sum_im_is_i$. If $k^\ast\le j$, then $(p-1)k^\ast\le(p-1)j$ and
$t\le(p-1)j+\sum_im_is_i<t$, which is impossible; so $k^\ast\ge j+1$, and $p^{j+1}$ divides
$\beta(R,h,x,l)$. Hence $p^{j+1}$ divides the sum.
\end{proof}

\section{Binomial terms and the classical case}\label{sec:binomial}

This section studies the binomial terms of \cref{def:binterm}. Throughout, $p$ is a prime unless stated otherwise.
\Cref{sec:binomial-top} computes the iterated difference of order
$D=\sum_im_is_i+(e-1)(p-1)$ of the map $y\mapsto\cdiv pe\bigl(\prod_i\binom{R_i(y)}{m_i}\bigr)$
exactly, as the value under $\tcirc p$ of the binomial top form of \cref{def:bintopform}
(\cref{prop:binomial-top}). \Cref{sec:binomial-terms} derives from it the properties of binomial
terms that the structure theorem uses: their degree, their top form and its relative partition
rank, division by $p$, and the fact that a valid binomial term is a function of a bounded number
of non-classical polynomials of lower degree (\cref{prop:lower-factors}). \Cref{sec:integration}
shows that for every multilinear, symmetric and $p$-classical $g\colon(\F_p^n)^k\to\F_p$ there is
a map $R\colon\F_p^n\to\Z$ of $p$-adic degree at most $k$ with $\cd h(\cdiv p1\circ R)(x)=\tcirc p(g(h))$
for all $h\in(\F_p^n)^k$ and $x\in\F_p^n$, and \cref{sec:classical-case} combines this with
\cref{thm:decomposition} to treat a non-classical polynomial whose iterated difference of top
order is $\tcirc p\circ T$ for a map $T$ of bounded relative partition rank that is $p$-classical
on the kernel of a finite set of linear forms (\cref{prop:classical}), which is used in the proof
of \cref{thm:structure}.

\subsection{The top form of a binomial term}\label{sec:binomial-top}

Let $M,D\in\N$ and $s\colon\nset M\to\N$. A labelling $L$ of $\nset D$ by $\nset M$ is
\emph{admissible} (for $s$ and $p$) if $s_i\le\card B$ and $p-1$ divides $\card B-s_i$ for every
$B\subseteq\nset D$ and every $i\in\nset M$ with $L(B)=i$.

\begin{definition}[the multi-index of a labelling]\label{def:multi-index-of}
Let $M,D\in\N$ and let $L$ be a labelling of $\nset D$ by $\nset M$. Then $\mi(L)$ is the family
$(\mi(L)_i(A))_{i\in\nset M,\,A\subseteq\nset D}$ with $\mi(L)_i(A)=1$ if $L(A)=i$ and
$\mi(L)_i(A)=0$ otherwise.
\end{definition}

In the following lemma, $\bfac$, $\bev$ and $\btop$ are formed with the data $R$ and $s$ (and
$m$) named in each part, as in \cref{def:bintopform}, and $\beta$ is the binomial product of
\cref{def:multiindex}(c).

\begin{lemma}[block factors and labelled partitions]\label{lem:binomial-factor}
Let $M,D\in\N$. In \textup{(a)} to \textup{(e)}, $p$ is a prime.
\begin{enumerate}[label=(\alph*)]
\item Let $V$ be an $\F_p$-vector space, $s\in\N$ with $s\ge1$, $R\colon V\to\Z$ of $p$-adic
degree at most $s$, and $B\subseteq\nset D$ with $s\le\card B$ and $p-1$ dividing $\card B-s$; put
$v=(\card B-s)/(p-1)$. Then for every $h\in V^D$ and every $x\in V$ there is $q\in\Z$ with
\[
\md hBR(x)=p^vq\qquad\text{and}\qquad\bfac(R,s,B)(h)=q\bmod p.
\]
\item Let $s,m\colon\nset M\to\N$ and $e\in\N$ with $D=\sum_{i\in\nset M}m_is_i+(e\tm1)(p-1)$,
and let $L\in\PL(M,D,m)$ be admissible. Then
\[
\sum_{B\subseteq\nset D}\varphi_B=e\tm1,\qquad\text{where }\varphi_B=0\text{ if }L(B)=\bot\text{
and }\varphi_B=\fl{(\card B\tm s_{L(B)})/(p-1)}\text{ otherwise.}
\]
\item Let $V$ be an $\F_p$-vector space, $R\colon\nset M\to\Z^V$, $s,m\colon\nset M\to\N$ and
$e\in\N$, such that $R_i$ has $p$-adic degree at most $s_i$ and $s_i\ge1$ for every $i\in\nset M$,
$e\ge1$ and $D=\sum_{i\in\nset M}m_is_i+(e-1)(p-1)$. Let $L\in\PL(M,D,m)$ be admissible. Then for
every $h\in V^D$ and every $x\in V$,
\[
\tcirc p\bigl(\bev(L)(h)\bigr)=\cdiv pe\bigl(\beta(R,h,x,\mi(L))\bigr).
\]
\item Let $V$ be an $\F_p$-vector space, $R\colon\nset M\to\Z^V$, $s\colon\nset M\to\N$, $L$ a
labelling of $\nset D$ by $\nset M$ and $h\in V^D$. If $\bev(L)(h)\ne0$, then $L$ is admissible.
\item Let $V$ be an abelian group, $R\colon\nset M\to\Z^V$, $s,m\colon\nset M\to\N$ and $e\in\N$,
such that for every $i\in\nset M$ the map $R_i$ has $p$-adic degree at most $s_i$, $s_i\ge1$, and $s_i\ge2$
or $m_i<p$; let $e\ge1$ and $D=\sum_{i\in\nset M}m_is_i+(e-1)(p-1)$. Let $h\in V^D$, $x\in V$ and
$l\in\MI(M,D,m)$ with $\supp l=\nset D$, and assume that $p^e$ does not divide $\beta(R,h,x,l)$.
Then there is an admissible $L\in\PL(M,D,m)$ with $\mi(L)=l$.
\item Let $m\colon\nset M\to\N$. For every $L\in\PL(M,D,m)$ we have $\mi(L)\in\MI(M,D,m)$ and
$\supp\mi(L)=\nset D$. The map $L\mapsto\mi(L)$ on the labellings of $\nset D$ by $\nset M$ is
injective.
\item Let $\Lambda$ be a finite set, $d\in\N$, $N$ a commutative monoid written additively, $L$ a
labelling of $\nset d$ by $\Lambda$ and $f\colon\Lambda\to N$. Then
\[
\sum_{B\subseteq\nset d}\varphi_B=\sum_{x\in\Lambda}\cnt_L(x)\,f(x),\qquad\text{where
}\varphi_B=0\text{ if }L(B)=\bot\text{ and }\varphi_B=f(L(B))\text{ otherwise.}
\]
\item Let $G$ be an abelian group, $R\colon\nset M\to\Z^G$, $h\in G^D$, $x\in G$ and $L$ a
labelling of $\nset D$ by $\nset M$. Then
\[
\beta(R,h,x,\mi(L))=\prod_{B\subseteq\nset D}\psi_B,\qquad\text{where }\psi_B=1\text{ if
}L(B)=\bot\text{ and }\psi_B=\md hB{R_{L(B)}}(x)\text{ otherwise.}
\]
\item Let $K$ be a field, $V$ a $K$-vector space, $d,s\in\N$, $S\in\Fun s$, $B\subseteq\nset d$
and $h\in V^d$. If $\card B=s$, then $\blk SB(h)=S(h_{e_B(0)},\dots,h_{e_B(s-1)})$; if
$\card B\ne s$, then $\blk SB(h)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) This is \cref{def:form}.

We prove (g) and (h) next.

(g) For every $B$ we have $\varphi_B=\sum_{x\in\Lambda}[L(B)=x]\,f(x)$, where $[L(B)=x]f(x)$ is
$f(x)$ if $L(B)=x$ and $0$ otherwise. Exchanging the two sums gives
$\sum_{x\in\Lambda}\sum_{B\subseteq\nset d}[L(B)=x]\,f(x)$, and the inner sum is
$\cnt_L(x)\,f(x)$ by the definition of $\cnt_L$ (\cref{def:labelling}(b)).

(h) By definition $\beta(R,h,x,\mi(L))=\prod_{i\in\nset M}\prod_{A\subseteq\nset D}
\binom{\md hA{R_i}(x)}{\mi(L)_i(A)}$. Exchange the two products and fix $A$. If $L(A)=\bot$, every
lower index $\mi(L)_i(A)$ is $0$ and every factor is $\binom n0=1$. If $L(A)=i_0$, then
$\mi(L)_{i_0}(A)=1$ and $\mi(L)_i(A)=0$ for $i\ne i_0$, so the product over $i$ is
$\binom{\md hA{R_{i_0}}(x)}1=\md hA{R_{i_0}}(x)$. In both cases the product over $i$ is $\psi_A$.

(a) Since $p-1$ divides $\card B-s$ and $s\le\card B$, we have $s+v(p-1)=\card B$. Let $e_B\colon
\nset{\card B}\to\nset D$ be the increasing enumeration of $B$. For every $R'\colon V\to\Z$,
\begin{equation*}
\cd{h\circ e_B}R'(x)=\md hB{R'}(x),\tag{$\ast$}
\end{equation*}
since $\cd{h\circ e_B}=\md{h\circ e_B}{\nset{\card B}}$, $\md{h\circ e_B}{A}=\md h{e_B(A)}$ for
$A\subseteq\nset{\card B}$, and $e_B(\nset{\card B})=B$ (\cref{lem:differences}(a)). We show that
$p^v$ divides $\md hBR(x)$. This is trivial for $v=0$. If $v\ge1$, apply the definition of
$p$-adic degree (\cref{def:padic}) with $j=v-1$, $t=\card B$ and the tuple $h\circ e_B$; this is
allowed because $s+(v-1)(p-1)<s+v(p-1)=\card B$, as $p-1\ge1$. It gives that $p^v$ divides
$\cd{h\circ e_B}R(x)$, which is $\md hBR(x)$ by ($\ast$). Write
$\md hBR(x)=p^vq$ with $q\in\Z$.

The map $\cdiv p{v+1}\circ R$ has degree at most $s+v(p-1)=\card B$ (\cref{lem:padic}(b) with
$j=v$), and $\card B\ge s\ge1$. Since $\card B=s+v(p-1)$, the number $v_B$ of
\cref{def:bintopform}(a) is $v$, the number $k_B$ is $\card B$, and by (i)
\[
\bfac(R,s,B)(h)=\topf_p\bigl(\cdiv p{v+1}\circ R,\card B\bigr)(h\circ e_B).
\]
By \cref{lem:top-forms}(c), the image of this element under $\tcirc p$ is
$\cd{h\circ e_B}(\cdiv p{v+1}\circ R)(x)$. As $\cdiv p{v+1}$ is additive, this equals
$\cdiv p{v+1}\bigl(\cd{h\circ e_B}R(x)\bigr)$ (\cref{lem:differences}(a), (b)), which is
$\cdiv p{1+v}(p^vq)=\cdiv p1(q)=\tcirc p(q\bmod p)$ by ($\ast$) and
\cref{lem:top-forms}(a), (b). Since $\tcirc p$ is injective (\cref{lem:top-forms}(b)),
$\bfac(R,s,B)(h)=q\bmod p$.

(b) Let $\sigma_B=s_{L(B)}$ and $\kappa_B=\card B$ if $L(B)\ne\bot$, and $\sigma_B=\kappa_B=0$
if $L(B)=\bot$. For every $B$ we have $(p-1)\varphi_B+\sigma_B=\kappa_B$: for unlabelled $B$ all
three numbers are $0$, and for $L(B)=i$ admissibility gives $\varphi_B=(\card B-s_i)/(p-1)$ and
$s_i\le\card B$. Summing over $B\subseteq\nset D$: first,
$\sum_B\kappa_B=\sum_{B\in\supp L}\card B=D$, because $\supp L$ is a partition of $\nset D$
(\cref{lem:weight}(a)); second, $\sum_B\sigma_B=\sum_{i\in\nset M}\cnt_L(i)\,s_i=\sum_im_is_i$ by
(g) with $f=s$ and since $\cnt_L=m$. Hence
\[
(p-1)\sum_B\varphi_B+\sum_im_is_i=D=\sum_im_is_i+(e\tm1)(p-1),
\]
so $(p-1)\sum_B\varphi_B=(p-1)(e\tm1)$, and since $p-1\ge1$, $\sum_B\varphi_B=e\tm1$.

(c) For every $B\subseteq\nset D$ we choose $q_B\in\Z$ as follows. If $L(B)=\bot$, then $q_B=1$.
If $L(B)=i$, then $s_i\le\card B$ and $p-1$ divides $\card B-s_i$, and (a) applied to $R_i$,
$s_i$, $B$, $h$ and $x$ gives $q_B$ with $\md hB{R_i}(x)=p^{\varphi_B}q_B$ and
$\bfac(R_i,s_i,B)(h)=q_B\bmod p$, where $\varphi_B$ is as in (b). In both cases $\psi_B=
p^{\varphi_B}q_B$, with $\psi_B$ as in (h), and the factor of $\bev(L)(h)$ at $B$
(\cref{def:bintopform}(b)) is $q_B\bmod p$. By (h) and (b) (note $e\tm1=e-1$),
\[
\beta(R,h,x,\mi(L))=\prod_Bp^{\varphi_B}q_B=p^{e-1}\prod_Bq_B,\qquad
\bev(L)(h)=\Bigl(\prod_Bq_B\Bigr)\bmod p.
\]
By \cref{lem:top-forms}(b) and (a),
$\tcirc p(\bev(L)(h))=\cdiv p1\bigl(\prod_Bq_B\bigr)=\cdiv p{1+(e-1)}\bigl(p^{e-1}\prod_Bq_B\bigr)
=\cdiv pe\bigl(\beta(R,h,x,\mi(L))\bigr)$.

(d) A nonzero product has nonzero factors, so for every $B$ with $L(B)=i$ the element
$\bfac(R_i,s_i,B)(h)$ is nonzero. It is the block evaluation at $B$ of a function of order
$k_B=s_i+v_B(p-1)$, with $v_B=\fl{(\card B\tm s_i)/(p-1)}$, and it is $0$ if $\card B\ne k_B$
(by (i)). Hence $\card B=s_i+v_B(p-1)$, so $s_i\le\card B$ and $\card B-s_i=v_B(p-1)$ is
divisible by $p-1$.

(e) By \cref{lem:val-product} there is $k^\ast\in\N$ such that $p^{k^\ast}$ divides $\beta(R,h,x,l)$,
$D\le(p-1)k^\ast+\sum_im_is_i$, and, if $D=(p-1)k^\ast+\sum_im_is_i$, then every nonzero $l_i(A)$ equals
$1$, $A\ne\emptyset$ and $\card A=(p-1)k+s_i$ for some $k\in\N$, and
$\sum_{i,A:\,l_i(A)\ne0}\card A=D$. If $k^\ast\ge e$, then $p^e$ would divide $p^{k^\ast}$ and hence
$\beta(R,h,x,l)$; so $k^\ast\le e-1$, and $D\le(p-1)k^\ast+\sum_im_is_i\le(p-1)(e-1)+\sum_im_is_i=D$. Thus
$D=(p-1)k^\ast+\sum_im_is_i$, and the conclusions of the equality case hold.

Let $\mathcal Q$ be the set of pairs $(i,A)\in\nset M\times2^{\nset D}$ with $l_i(A)\ne0$. Then
$\sum_{(i,A)\in\mathcal Q}\card A=D$. Counting incidences,
\[
\sum_{j\in\nset D}\card{\{(i,A)\in\mathcal Q : j\in A\}}=\sum_{(i,A)\in\mathcal Q}\card A=D.
\]
Every $j\in\nset D$ lies in $\supp l$, so every term on the left is at least $1$; as there are $D$
terms with sum $D$, every term equals $1$. Hence two pairs $(i,A),(i',A')\in\mathcal Q$ with a
common point $j\in A\cap A'$ are equal.

Define the labelling $L$ by $L(A)=i$ for an $i$ with $l_i(A)\ne0$, if such an $i$ exists, and
$L(A)=\bot$ otherwise. Then $L(A)=i$ if and only if $l_i(A)\ne0$: if $l_i(A)\ne0$ and $L(A)=i'$,
then $(i,A),(i',A)\in\mathcal Q$, and $A$ is nonempty, so the two pairs share a point and $i=i'$.
Since every nonzero $l_i(A)$ equals $1$, $l_i(A)=1$ if $l_i(A)\ne0$ and $l_i(A)=0$ otherwise, so
$\mi(L)=l$. A block $A$ lies in $\supp L$ if and only if $l_i(A)\ne0$ for some $i$. The blocks of
$\supp L$ are nonempty; two distinct blocks $B\ne B'$ of $\supp L$ are disjoint, because a common
point would force $(i,B)=(i',B')$ for their labels $i,i'$; and every $j\in\nset D$ lies in some
$A$ with $l_i(A)\ne0$, since $\supp l=\nset D$. So $\supp L$ is a partition of $\nset D$. For
every $i$, $\cnt_L(i)=\card{\{A : l_i(A)\ne0\}}=\sum_Al_i(A)=m_i$, as $l$ takes only the values
$0$ and $1$ and $l\in\MI(M,D,m)$. Hence $L\in\PL(M,D,m)$. Finally, if $L(B)=i$ then $l_i(B)\ne0$
and $\card B=(p-1)k+s_i$ for some $k$, so $s_i\le\card B$ and $p-1$ divides $\card B-s_i$: $L$ is
admissible.

(f) Let $L\in\PL(M,D,m)$. For every $i$, $\sum_A\mi(L)_i(A)=\card{\{A : L(A)=i\}}=\cnt_L(i)=m_i$,
so $\mi(L)\in\MI(M,D,m)$. Every $j\in\nset D$ lies in a block $B\in\supp L$, since $\supp L$ is a
partition of $\nset D$; if $L(B)=i$ then $\mi(L)_i(B)=1\ne0$, so $j\in\supp\mi(L)$. For
injectivity let $\mi(L_1)=\mi(L_2)$ and $A\subseteq\nset D$. If $L_1(A)=i$, then
$\mi(L_2)_i(A)=\mi(L_1)_i(A)=1$, so $L_2(A)=i$. If $L_1(A)=\bot$ and $L_2(A)=i$, then
$\mi(L_1)_i(A)=0\ne1=\mi(L_2)_i(A)$, which is impossible. So $L_1(A)=L_2(A)$ for every $A$.
\end{proof}

\begin{proposition}[the top form of a binomial term]\label{prop:binomial-top}
Let $p$ be a prime, $V$ an $\F_p$-vector space, $M,D\in\N$, $R\colon\nset M\to\Z^V$,
$s,m\colon\nset M\to\N$ and $e\in\N$. Assume that for every $i\in\nset M$ the map $R_i$ has
$p$-adic degree at most $s_i$, $s_i\ge1$, and $s_i\ge2$ or $m_i<p$; that $e\ge1$; and that
$D=\sum_{i\in\nset M}m_is_i+(e-1)(p-1)$. Let $F\colon V\to\T$ be the map
$F(y)=\cdiv pe\bigl(\prod_{i\in\nset M}\binom{R_i(y)}{m_i}\bigr)$. Then for every $h\in V^D$ and
every $x\in V$,
\[
\cd hF(x)=\tcirc p\bigl(\btop(R,s,m)(h)\bigr).
\]
\end{proposition}

\begin{proof}
Since $\cdiv pe$ is additive, $\cd hF(x)=\cdiv pe\bigl(\cd h\Phi(x)\bigr)$ with
$\Phi(y)=\prod_i\binom{R_i(y)}{m_i}$ (\cref{lem:differences}(a), (b)). By
\cref{lem:cube-expansion}(d) and additivity of $\cdiv pe$,
\[
\cd hF(x)=\sum_{l\in\MI(M,D,m),\ \supp l=\nset D}\cdiv pe\bigl(\beta(R,h,x,l)\bigr).
\]
On the other side, $\tcirc p(\btop(R,s,m)(h))=\sum_{L\in\PL(M,D,m)}\tcirc p(\bev(L)(h))$
(\cref{lem:top-forms}(b)). We compare the two sums through the map $L\mapsto\mi(L)$, using the
following elementary fact: two finite sums $\sum_{a\in A}f(a)$ and $\sum_{b\in B}g(b)$ are equal
if there is a map $\phi$, defined on the $a\in A$ with $f(a)\ne0$, with values in $B$, injective,
with $g(\phi(a))=f(a)$, and such that every $b\in B$ with $g(b)\ne0$ is $\phi(a)$ for some $a$
with $f(a)\ne0$.

Here $A=\PL(M,D,m)$, $f(L)=\tcirc p(\bev(L)(h))$, $B$ is the set of $l\in\MI(M,D,m)$ with
$\supp l=\nset D$, $g(l)=\cdiv pe(\beta(R,h,x,l))$ and $\phi(L)=\mi(L)$. By
\cref{lem:binomial-factor}(f), $\phi$ takes values in $B$ and is injective. Let $L\in A$ with
$f(L)\ne0$. Then $\bev(L)(h)\ne0$, since $\tcirc p(0)=0$, so $L$ is admissible by
\cref{lem:binomial-factor}(d), and $g(\mi(L))=f(L)$ by \cref{lem:binomial-factor}(c). Let $l\in B$
with $g(l)\ne0$. Then $p^e$ does not divide $\beta(R,h,x,l)$ (\cref{lem:top-forms}(a)), so by
\cref{lem:binomial-factor}(e) there is an admissible $L\in\PL(M,D,m)$ with $\mi(L)=l$, and
$f(L)=g(l)\ne0$ by \cref{lem:binomial-factor}(c). The two sums are therefore equal.
\end{proof}

\subsection{Binomial terms}\label{sec:binomial-terms}

We collect the properties of binomial terms used in \cref{sec:classical-case,sec:structure}. For a
binomial term $Q=(M,R,s,m,e)$ we write $Q$ also for its function (\cref{def:binterm}(a)).

\begin{lemma}[binomial terms]\label{lem:binomial-terms}
In \textup{(b)}, \textup{(c)}, \textup{(e)}, \textup{(f)}, \textup{(h)} and in the last
sentence of \textup{(a)}, $p$ is a prime; in the other sentences of \textup{(a)} and in
\textup{(d)}, $p\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $G$ be an abelian group. If $Q$ is a valid binomial term on $G$, then $Q/p$ is valid and
$\db(Q/p)=\db(Q)+(p\tm1)$. For every set $X$, every binomial term $Q$ on $X$ and every $x\in X$,
$p\cdot(Q/p)(x)=Q(x)$.
\item Let $G$ be an abelian group and $Q$ a valid binomial term on $G$. Then $\deg Q\le\db(Q)$.
\item Let $V$ be an $\F_p$-vector space, $Q=(M,R,s,m,e)$ a valid binomial term on $V$ and $D\in\N$
with $\db(Q)=D$. Then $\cd hQ(x)=\tcirc p\bigl(\btop(R,s,m)(h)\bigr)$ for every $h\in V^D$ and
every $x\in V$.
\item Let $G$ be an abelian group and $Q=(M,R,s,m,e)$ a valid binomial term on $G$. Then
$M\le\db(Q)$.
\item Let $V$ be an $\F_p$-vector space, $Q=(M,R,s,m,e)$ a valid binomial term on $V$ and $D\in\N$
with $\db(Q)=D$. Then $\Dec\bigl(V,\nset D,\btop(R,s,m),(D+1)^{2^D}\bigr)$ holds, for the field
$\F_p$ and the function $h\mapsto\btop(R,s,m)(h)$ on $V^D$.
\item Let $V$ be an $\F_p$-vector space, $Q=(M,R,s,m,e)$ a binomial term on $V$ with $e=1$, and
$D\in\N$ with $\db(Q)=D$. Let $g\colon\nset M\to$ forms be given by
$g_i=\bigl(s_i,\topf_p(\cdiv p1\circ R_i,s_i)\bigr)$. Then $\btop(R,s,m)(h)=\SP_g(m)(h)$ for every
$h\in V^D$.
\item Let $\Lambda$ be a finite set, $d\in\N$ and $L$ a labelling of $\nset d$ by $\Lambda$. Then
$\card{\supp L}=\sum_{x\in\Lambda}\cnt_L(x)$.
\item Let $V$ be an $\F_p$-vector space, $R\colon V\to\Z$, $s,D\in\N$, $B\subseteq\nset D$ with
$\card B=s$ and $h\in V^D$. Then
$\bfac(R,s,B)(h)=\blk{\topf_p(\cdiv p1\circ R,s)}{B}(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The binomial term $Q/p$ has the same $M$, $R$, $s$, $m$ as $Q$, and $e+1\ge1$; so it is valid
if $Q$ is. Since $e\ge1$, $(e+1)\tm1=(e\tm1)+1$, hence $\db(Q/p)=\sum_im_is_i+(e\tm1)(p\tm1)+(p\tm1)
=\db(Q)+(p\tm1)$. For every $n\in\Z$, $p\cdot\cdiv p{e+1}(n)=\cdiv pe(n)$
(\cref{lem:top-forms}(a)); with $n=\prod_i\binom{R_i(x)}{m_i}$ this is $p\cdot(Q/p)(x)=Q(x)$.

(b) Every $R_i$ has $p$-adic degree at most $s_i$ with $s_i\ge2$, so by \cref{cor:padic-product} (with the
alternative $s_i\ge2$) the map $y\mapsto\prod_i\binom{R_i(y)}{m_i}$ has $p$-adic degree at most
$\sum_im_is_i$. By \cref{lem:padic}(b) with $j=e-1$, the map
$\cdiv p{(e-1)+1}\circ\prod_i\binom{R_i}{m_i}$ has degree at most $\sum_im_is_i+(e-1)(p-1)=\db(Q)$;
since $e\ge1$ this map is $Q$.

(c) This is \cref{prop:binomial-top}: its hypotheses hold because $s_i\ge2\ge1$, the alternative
$s_i\ge2$ holds for every $i$, $e\ge1$, and $D=\db(Q)=\sum_im_is_i+(e-1)(p-1)$.

(d) $M=\sum_{i\in\nset M}1\le\sum_im_is_i\le\db(Q)$, since $m_is_i\ge1\cdot2\ge1$ for every $i$.

(g) Apply \cref{lem:binomial-factor}(g) with $N=\N$ and $f=1$: the left side becomes the number
of $B$ with $L(B)\ne\bot$, which is $\card{\supp L}$.

(e) For $L\in\PL(M,D,m)$ let $t_L=(\supp L,f^L,1)$ be the term whose factor at $B\subseteq\nset D$
is $f^L_B(h)=\bfac(R_i,s_i,B)(h)$ if $L(B)=i$ and $f^L_B(h)=1$ if $L(B)=\bot$. The index set is
$\PL(M,D,m)$, and its size is at most the number of all labellings of $\nset D$ by $\nset M$, which
is $(M+1)^{2^D}\le(D+1)^{2^D}$ by (d).

Each $t_L$ is valid on $\nset D$. Indeed $\supp L$ is a partition of $\nset D$. Let $B\in\supp L$
with $L(B)=i$, and let $v=v_B$ and $k=k_B=s_i+v(p-1)$ be as in \cref{def:bintopform}(a). The map
$\cdiv p{v+1}\circ R_i$ has degree at most $s_i+v(p-1)=k$ (\cref{lem:padic}(b) with $j=v$), and
$k\ge s_i\ge2\ge1$, so $\topf_p(\cdiv p{v+1}\circ R_i,k)$ is multilinear on $\nset k$
(\cref{lem:top-forms}(d)), and $f^L_B=\blk{\topf_p(\cdiv p{v+1}\circ R_i,k)}{B}$ is multilinear on
$B$ (\cref{lem:block-forms}(d)). Each $t_L$ has at least two blocks, since
$\card{\supp L}=\sum_i\cnt_L(i)=\sum_im_i\ge2$ by (g). Finally, for every $h\in V^D$,
$\ev(t_L)(h)=\prod_{B\in\supp L}f^L_B(h)=\prod_{B\subseteq\nset D}f^L_B(h)=\bev(L)(h)$, because the
factors at unlabelled blocks are $1$; summing over $L\in\PL(M,D,m)$ gives $\btop(R,s,m)(h)$.

(h) If $\card B=s$, then $v_B=\fl{0/(p-1)}=0$ and $k_B=s$ in \cref{def:bintopform}(a), so
$\bfac(R,s,B)(h)=\blk{\topf_p(\cdiv p1\circ R,s)}{B}(h)$.

(f) Since $\db(Q)=D$ and $e=1$, we have $D=\sum_im_is_i+(1\tm1)(p-1)$. Both sides are sums over
$L\in\PL(M,D,m)$: the labellings in the sum defining $\SP_g(m)$ (\cref{def:symmetrised}) are
those whose support is a partition of $\nset D$ and with $\cnt_L=m$. Fix such an $L$.

If $\card B=s_i$ for every $B$ with $L(B)=i$, then by (h) the factor $\bfac(R_i,s_i,B)(h)$ of
$\bev(L)(h)$ at every labelled $B$ is $\blk{\topf_p(\cdiv p1\circ R_i,s_i)}{B}(h)$, which is the
factor of $\lev(g,L,h)$ at $B$; at unlabelled blocks both factors are $1$. So the summands agree.

Otherwise there is $B_0$ with $L(B_0)=i_0$ and $\card{B_0}\ne s_{i_0}$, the order of $g_{i_0}$, and
$\lev(g,L,h)=0$ by \cref{lem:symprod}(f). Suppose that $\bev(L)(h)\ne0$. Then $L$ is admissible by
\cref{lem:binomial-factor}(d), and \cref{lem:binomial-factor}(b) gives that the sum of the
$\varphi_B$ is $1\tm1=0$, so $\varphi_{B_0}=(\card{B_0}-s_{i_0})/(p-1)=0$. Since $p-1$ divides
$\card{B_0}-s_{i_0}$, this gives $\card{B_0}-s_{i_0}=0$, and with $s_{i_0}\le\card{B_0}$ we get
$\card{B_0}=s_{i_0}$, a contradiction. Hence $\bev(L)(h)=0$ and the summands agree again.
\end{proof}

The next lemma is the arithmetic input of \cref{prop:lower-factors}.

\begin{lemma}[binomial coefficients modulo prime powers]\label{lem:choose-congr}
Let $p$ be a prime and $e,f,u,m\in\N$ with $m!=p^fu$ and $p\nmid u$, and let $a,b\in\Z$ be such
that $p^{e+f}$ divides $a-b$. Then $p^e$ divides $\binom am-\binom bm$.
\end{lemma}

\begin{proof}
Let $\Phi(X)=X(X-1)\cdots(X-m+1)\in\Z[X]$. By the definition of the generalised binomial
coefficient, $m!\binom nm=\Phi(n)$ for every $n\in\Z$, so
$m!\bigl(\binom am-\binom bm\bigr)=\Phi(a)-\Phi(b)$. For a polynomial with integer coefficients,
$a-b$ divides $\Phi(a)-\Phi(b)$, because $a-b$ divides $a^k-b^k$ for every $k$. Hence $p^{e+f}$
divides $p^fu\bigl(\binom am-\binom bm\bigr)$, and cancelling $p^f\ne0$ gives that $p^e$ divides
$u\bigl(\binom am-\binom bm\bigr)$. Since $p$ is prime and $p\nmid u$, $u$ is prime to $p^e$, so
$p^e$ divides $\binom am-\binom bm$.
\end{proof}

\begin{proposition}[valid binomial terms are functions of polynomials of lower degree]\label{prop:lower-factors}
Let $p$ be a prime, $G$ an abelian group and $Q=(M,R,s,m,e)$ a valid binomial term on $G$. Then
there are maps $F_0,\dots,F_{M-1}\colon G\to\T$ with $\deg F_i\le\db(Q)\tm1$ for every
$i\in\nset M$, such that $Q(x)=Q(x')$ for all $x,x'\in G$ with $F_i(x)=F_i(x')$ for every
$i\in\nset M$.
\end{proposition}

\begin{proof}
For every $i\in\nset M$, $m_i!\ne0$ and $p\ne1$, so there are $f_i,u_i\in\N$ with $p\nmid u_i$ and
$m_i!=p^{f_i}u_i$. Put $F_i=\cdiv p{e+f_i}\circ R_i$.

Degree. First, $(p-1)f_i<m_i$. Indeed, $p^{f_i}$ divides $m_i!$, so $f_i$ is at most the
exponent $v_p(m_i!)$ of $p$ in $m_i!$, and for $m_i\ge1$ Legendre's formula
$v_p(m_i!)=\sum_{t\ge1}\fl{m_i/p^t}$ gives $(p-1)v_p(m_i!)<(p-1)\sum_{t\ge1}m_i/p^t=m_i$; here
$m_i\ge1$ by validity. Hence $f_i(p-1)\le m_i-1$. Second,
\[
s_i+m_i-1<\sum_{j\in\nset M}m_js_j.
\]
Write $\sum_jm_js_j=m_is_i+\sum_{j\ne i}m_js_j$ and $\sum_jm_j=m_i+\sum_{j\ne i}m_j$; by validity
$\sum_{j\ne i}m_j\le\sum_{j\ne i}m_js_j$ (as $s_j\ge2$), $\sum_jm_j\ge2$, $s_i\ge2$ and $m_i\ge1$.
If $m_i=1$, then $\sum_{j\ne i}m_j\ge1$, so $\sum_jm_js_j\ge s_i+1>s_i+m_i-1$. If $m_i\ge2$, then
$(m_i-1)(s_i-1)\ge1$, that is $s_i+m_i<m_is_i+1$, so $s_i+m_i-1<m_is_i\le\sum_jm_js_j$.

Since $e\ge1$, \cref{lem:padic}(b) with $j=e+f_i-1$ shows that $F_i$ has degree at most
$s_i+(e+f_i-1)(p-1)=s_i+(e-1)(p-1)+f_i(p-1)$. By the two inequalities this is at most
$s_i+m_i-1+(e-1)(p-1)\le\sum_jm_js_j-1+(e-1)(p-1)=\db(Q)\tm1$, and $\deg F_i\le\db(Q)\tm1$ follows
by \cref{lem:differences}(e).

Factorisation. Let $x,x'\in G$ with $F_i(x)=F_i(x')$ for every $i$. By
\cref{lem:top-forms}(a), $p^{e+f_i}$ divides $R_i(x)-R_i(x')$, so by \cref{lem:choose-congr}
$p^e$ divides $\binom{R_i(x)}{m_i}-\binom{R_i(x')}{m_i}$. Thus the images of
$\binom{R_i(x)}{m_i}$ and $\binom{R_i(x')}{m_i}$ in $\Zm{p^e}$ agree for every $i$, hence so do the
images of the products over $i$, that is, $p^e$ divides
$\prod_i\binom{R_i(x)}{m_i}-\prod_i\binom{R_i(x')}{m_i}$. By \cref{lem:top-forms}(a),
$Q(x)=Q(x')$.
\end{proof}

\subsection{Integration of classical forms}\label{sec:integration}

In this subsection $p$ is a prime and $n,k\in\N$. We regard $\F_p^n$ as the $\F_p$-vector space of
maps $\nset n\to\F_p$ and write $y_i$ (or $y(i)$) for the $i$-th coordinate of $y\in\F_p^n$; for
$h\in(\F_p^n)^k$, $h_j(i)$ is the $i$-th coordinate of $h_j$. For $i\in\nset n$, $\epsilon_i\in
\F_p^n$ is the vector with $\epsilon_i(l)=1$ if $l=i$ and $\epsilon_i(l)=0$ otherwise.

\begin{definition}[fibre counts and singleton labellings]\label{def:singleton-labelling}
Let $\sigma\colon\nset k\to\nset n$. For $i\in\nset n$, $\fc_\sigma(i)=\card{\{j\in\nset k :
\sigma(j)=i\}}$. The \emph{singleton labelling} $\sgl(\sigma)$ is the labelling of $\nset k$ by
$\nset n$ with $\sgl(\sigma)(B)=\sigma(e_B(0))$ if $\card B=1$ and $\sgl(\sigma)(B)=\bot$ if
$\card B\ne1$.
\end{definition}

The following proposition shows, in part (f), that for every multilinear, symmetric and
$p$-classical $g\colon(\F_p^n)^k\to\F_p$ there is a map $R\colon\F_p^n\to\Z$ of $p$-adic degree at most $k$
with $\cd h(\cdiv p1\circ R)(x)=\tcirc p(g(h))$ for all $h$ and $x$. Parts (a) to (e) are the steps
of its proof.

\begin{proposition}[integration of classical forms]\label{prop:integration}
Let $p$ be a prime and $n,k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $\sigma\colon\nset k\to\nset n$. Then $\sgl(\sigma)(\{j\})=\sigma(j)$ for every
$j\in\nset k$; $\sgl(\sigma)(B)=\bot$ for every $B$ with $\card B\ne1$; if $\sgl(\sigma)(B)=i$,
then $B=\{j\}$ for some $j$ with $\sigma(j)=i$; and $\supp\sgl(\sigma)$ is a partition of
$\nset k$.
\item For every $\sigma\colon\nset k\to\nset n$, $\cnt_{\sgl(\sigma)}=\fc_\sigma$.
\item Let $g\colon\nset n\to$ forms be given by $g_i=(1,z\mapsto z_0(i))$, forms for the field
$\F_p$ and the space $\F_p^n$. Then for every $a\colon\nset n\to\N$ and every $h\in(\F_p^n)^k$,
\[
\SP_g(a)(h)=\sum_{\sigma\colon\nset k\to\nset n,\ \fc_\sigma=a}\ \prod_{j\in\nset k}h_j(\sigma(j)).
\]
\item Let $a\colon\nset n\to\N$ with $a_i<p$ for every $i$ and $\sum_ia_i=k$, and let
$F\colon\F_p^n\to\T$ be the map $F(y)=\cdiv p1\bigl(\prod_{i\in\nset n}\binom{\val(y_i)}{a_i}\bigr)$.
Then for every $h\in(\F_p^n)^k$ and every $x\in\F_p^n$,
\[
\cd hF(x)=\tcirc p\Bigl(\sum_{\sigma\colon\nset k\to\nset n,\ \fc_\sigma=a}\ \prod_{j\in\nset k}
h_j(\sigma(j))\Bigr).
\]
\item Let $g\colon(\F_p^n)^k\to\F_p$ be multilinear on $\nset k$. Then for every
$h\in(\F_p^n)^k$,
\[
g(h)=\sum_{\sigma\colon\nset k\to\nset n}\Bigl(\prod_{j\in\nset k}h_j(\sigma(j))\Bigr)\,
g\bigl(\epsilon_{\sigma(0)},\dots,\epsilon_{\sigma(k-1)}\bigr).
\]
\item Let $g\colon(\F_p^n)^k\to\F_p$ be multilinear, symmetric and $p$-classical on $\nset k$. Then
there is a map $R\colon\F_p^n\to\Z$ of $p$-adic degree at most $k$ such that
$\cd h(\cdiv p1\circ R)(x)=\tcirc p(g(h))$ for every $h\in(\F_p^n)^k$ and every $x\in\F_p^n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The increasing enumeration of $\{j\}$ sends $0$ to $j$, so $\sgl(\sigma)(\{j\})=\sigma(j)$; the
second claim is the definition. If $\sgl(\sigma)(B)=i\ne\bot$, then $\card B=1$, so $B=\{j\}$ for
some $j$, and $\sigma(j)=\sgl(\sigma)(\{j\})=i$. Hence the blocks of $\supp\sgl(\sigma)$ are the
singletons $\{j\}$, $j\in\nset k$, all of which are labelled; they are nonempty, pairwise
disjoint, and cover $\nset k$.

(b) By (a), the blocks labelled $i$ by $\sgl(\sigma)$ are the sets $\{j\}$ with $\sigma(j)=i$.
Since $j\mapsto\{j\}$ is injective, their number is $\card{\{j : \sigma(j)=i\}}=\fc_\sigma(i)$.

(c) First, for every $\sigma$,
\begin{equation*}
\lev(g,\sgl(\sigma),h)=\prod_{j\in\nset k}h_j(\sigma(j)).\tag{$\ast$}
\end{equation*}
Indeed, by (a) the factor of $\lev$ at a block $B$ with $\card B\ne1$ is $1$, so the product over
$B\subseteq\nset k$ reduces to the product over the singletons $\{j\}$, which we index by $j$
since $j\mapsto\{j\}$ is injective; and the factor at $\{j\}$ is
$\blk{(z\mapsto z_0(\sigma(j)))}{\{j\}}(h)=h_j(\sigma(j))$.

We compare the two sums with the elementary fact recalled in the proof of
\cref{prop:binomial-top}, with the map $\sigma\mapsto\sgl(\sigma)$ from the $\sigma$ with
$\fc_\sigma=a$ to the labellings in the sum defining $\SP_g(a)$. It takes values there, since
$\supp\sgl(\sigma)$ is a partition of $\nset k$ by (a) and $\cnt_{\sgl(\sigma)}=\fc_\sigma=a$ by
(b). It is injective, since $\sigma(j)=\sgl(\sigma)(\{j\})$. Corresponding terms agree by
($\ast$). Let $L$ be a labelling with $\supp L$ a partition of $\nset k$,
$\cnt_L=a$ and $\lev(g,L,h)\ne0$. Every block $B$ with $L(B)=i$ has $\card B=1$, the order of
$g_i$, by \cref{lem:symprod}(f). For $j\in\nset k$, the block of $\supp L$ containing $j$ is a
singleton, hence equals $\{j\}$, so $L(\{j\})\ne\bot$; let $\sigma(j)\in\nset n$ be this label.
Then $\sgl(\sigma)=L$: both labellings agree on singletons, and on a block $B$ with $\card B\ne1$
both are $\bot$, as labelled blocks of $L$ have one element. Hence $\fc_\sigma=\cnt_{\sgl(\sigma)}
=\cnt_L=a$ by (b), and the term of $\sigma$ is $\lev(g,L,h)\ne0$. The two sums are equal.

(d) Let $Q=(n,R,s,a,1)$ be the binomial term on $\F_p^n$ with $R_i(y)=\val(y_i)$ and $s_i=1$ for
every $i\in\nset n$; its function is $F$, and $\db(Q)=\sum_ia_i+0=k$. Each $R_i$ has $p$-adic
degree at most $1$ by \cref{lem:padic-base}(d), applied to the additive map $y\mapsto y_i$. By
\cref{prop:binomial-top}, with $s_i=1\ge1$, the alternative $a_i<p$, $e=1$ and
$k=\sum_ia_i\cdot1+(1-1)(p-1)$,
\[
\cd hF(x)=\tcirc p\bigl(\btop(R,s,a)(h)\bigr),
\]
and by \cref{lem:binomial-terms}(f) (here $e=1$ and $\db(Q)=k$), $\btop(R,s,a)(h)=\SP_{g'}(a)(h)$
with $g'_i=\bigl(1,\topf_p(\cdiv p1\circ R_i,1)\bigr)$.

We show $\topf_p(\cdiv p1\circ R_i,1)(z)=z_0(i)$ for every $z\in(\F_p^n)^1$. The map
$\cdiv p1\circ R_i$ has degree at most $1$ (\cref{lem:padic}(b) with $j=0$). For $z\in(\F_p^n)^1$
and $y\in\F_p^n$, the iterated difference of a one-element tuple is a single difference
(\cref{lem:differences}(a), (c)), so
\[
\cd z(\cdiv p1\circ R_i)(y)=\cdiv p1\bigl(\val(y_i+z_0(i))\bigr)-\cdiv p1\bigl(\val(y_i)\bigr)
=\cdiv p1\bigl(\val(y_i+z_0(i))-\val(y_i)\bigr)=\tcirc p\bigl(z_0(i)\bigr),
\]
by additivity of $\cdiv p1$, \cref{lem:top-forms}(b) and because the image of
$\val(y_i+z_0(i))-\val(y_i)$ in $\F_p$ is $z_0(i)$. Hence \cref{lem:top-forms}(d), applied with the
form $z\mapsto z_0(i)$ of order $1\ge1$, gives $\topf_p(\cdiv p1\circ R_i,1)(z)=z_0(i)$. Thus
$g'=g$ with $g$ as in (c), and (c) gives the claim.

(e) For every $j$, $h_j=\sum_{i\in\nset n}h_j(i)\,\epsilon_i$. Since $g$ is multilinear on
$\nset k$, it is $\F_p$-linear in each argument (\cref{def:blockfns}(a), \cref{lem:closure}(f)), and expanding each
argument in turn gives
\[
g(h)=\sum_{\sigma\colon\nset k\to\nset n}g\bigl(h_0(\sigma(0))\epsilon_{\sigma(0)},\dots,
h_{k-1}(\sigma(k-1))\epsilon_{\sigma(k-1)}\bigr)
=\sum_\sigma\Bigl(\prod_jh_j(\sigma(j))\Bigr)\,g(\epsilon_{\sigma(0)},\dots,
\epsilon_{\sigma(k-1)}).
\]

(f) For $\sigma\colon\nset k\to\nset n$ put
$c(\sigma)=g(\epsilon_{\sigma(0)},\dots,\epsilon_{\sigma(k-1)})$.

Step 1: $c(\sigma)$ depends only on $\fc_\sigma$. Let $\fc_\sigma=\fc_\tau$. For every $i$
the fibres $\sigma^{-1}(i)$ and $\tau^{-1}(i)$ have the same number of elements; choosing a
bijection between them for every $i$ and gluing, we obtain a permutation $\beta$ of $\nset k$ with
$\tau(\beta(j))=\sigma(j)$ for every $j$. Let $z_l=\epsilon_{\tau(l)}$. Then
$(z\circ\beta)_j=\epsilon_{\tau(\beta(j))}=\epsilon_{\sigma(j)}$, and symmetry of $g$ on $\nset k$
(\cref{def:blockfns}(b), applied to the permutation $\beta$ of $\nset k$) gives
$c(\sigma)=g(z\circ\beta)=g(z)=c(\tau)$.

Step 2: $c(\sigma)=0$ if $\fc_\sigma(i)\ge p$ for some $i$. Choose $A\subseteq
\sigma^{-1}(i)$ with $\card A=p$. The tuple $(\epsilon_{\sigma(j)})_j$ has the entry $\epsilon_i$
at every $j\in A$, so $c(\sigma)=0$ because $g$ is $p$-classical on $\nset k$.

Step 3: the map $R$. Let $S$ be the set of $\sigma\colon\nset k\to\nset n$ with
$\fc_\sigma(i)<p$ for every $i$, and $\mathcal A=\{\fc_\sigma : \sigma\in S\}$. For
$a\colon\nset n\to\N$ let $\gamma(a)=c(\sigma)$ for a $\sigma$ with $\fc_\sigma=a$, chosen once and
for all, and $\gamma(a)=0$ if there is none; by Step 1, $\gamma(\fc_\sigma)=c(\sigma)$ for every
$\sigma$. For every $\sigma$, $\sum_i\fc_\sigma(i)=k$, since the fibres of $\sigma$ partition
$\nset k$. Hence every $a\in\mathcal A$ satisfies $a_i<p$ for every $i$ and $\sum_ia_i=k$. Put
\[
R(y)=\sum_{a\in\mathcal A}\val(\gamma(a))\prod_{i\in\nset n}\binom{\val(y_i)}{a_i}.
\]
For $a\in\mathcal A$, the maps $y\mapsto\val(y_i)$ have $p$-adic degree at most $1$
(\cref{lem:padic-base}(d)), so by \cref{cor:padic-product} with $s_i=1$, the multiplicities $a_i$
and the alternative $a_i<p$, the product $y\mapsto\prod_i\binom{\val(y_i)}{a_i}$ has $p$-adic
degree at most $\sum_ia_i\cdot1=k$. By \cref{lem:padic}(a) (integer multiples and finite sums), $R$ has
$p$-adic degree at most $k$.

Step 4: the iterated difference. Let $F_a(y)=\cdiv p1\bigl(\prod_i\binom{\val(y_i)}{a_i}
\bigr)$. By additivity of $\cdiv p1$, $\cdiv p1(R(y))=\sum_{a\in\mathcal A}\val(\gamma(a))\cdot
F_a(y)$, and since iterated differences commute with finite sums and with multiplication by natural
numbers (\cref{lem:differences}(a), (b)), (d) and \cref{lem:top-forms}(b) give
\[
\cd h(\cdiv p1\circ R)(x)=\sum_{a\in\mathcal A}\val(\gamma(a))\cdot\cd hF_a(x)
=\tcirc p\Bigl(\sum_{a\in\mathcal A}\gamma(a)\sum_{\fc_\sigma=a}\prod_jh_j(\sigma(j))\Bigr),
\]
using $\tcirc p(ca)=\val(c)\cdot\tcirc p(a)$ and additivity of $\tcirc p$. On the other hand, by
(e), Step 2 and grouping $\sigma\in S$ by $\fc_\sigma\in\mathcal A$,
\[
g(h)=\sum_{\sigma}\Bigl(\prod_jh_j(\sigma(j))\Bigr)c(\sigma)
=\sum_{\sigma\in S}\Bigl(\prod_jh_j(\sigma(j))\Bigr)c(\sigma)
=\sum_{a\in\mathcal A}\ \sum_{\sigma\in S,\ \fc_\sigma=a}\gamma(a)\prod_jh_j(\sigma(j)).
\]
For $a\in\mathcal A$, every $\sigma$ with $\fc_\sigma=a$ lies in $S$, since $a_i<p$; so the inner
sum is over all $\sigma$ with $\fc_\sigma=a$, and the two expressions agree. Hence
$\cd h(\cdiv p1\circ R)(x)=\tcirc p(g(h))$.
\end{proof}

\subsection{Projections}\label{sec:projections}

The following lemma passes between the kernel of a finite set of linear forms and the whole
space. It is used in \cref{prop:classical} and \cref{prop:function-of-structure}.

\begin{lemma}[projections onto kernels]\label{lem:projection}
Let $K$ be a field, $V$ a $K$-vector space and $L$ a finite set of linear forms on $V$. Then there
are a linear map $\pi\colon V\to V$ and vectors $u_\ell\in V$ for $\ell\in L$ such that
$\ell(\pi x)=0$ for every $\ell\in L$ and every $x\in V$, $\pi x=x$ for every $x\in\ker L$, and
\[
x=\pi x+\sum_{\ell\in L}\ell(x)\,u_\ell\qquad\text{for every }x\in V.
\]
\end{lemma}

\begin{proof}
Let $\Lambda_L\colon V\to K^L$ be the linear map $x\mapsto(\ell(x))_{\ell\in L}$, and $U$ its
range. The map $V\to U$, $x\mapsto\Lambda_Lx$, is surjective, so it has a linear right inverse
$g\colon U\to V$; extend $g$ to a linear map $g'\colon K^L\to V$ (choose a complement of $U$ in
$K^L$). Then $\Lambda_L(g'(\Lambda_Lx))=\Lambda_Lx$ for every $x\in V$, as $\Lambda_Lx\in U$.
Put $\pi=\mathrm{id}-g'\circ\Lambda_L$ and $u_\ell=g'(\delta_\ell)$, where $\delta_\ell\in K^L$ is
the $\ell$-th unit vector. For $\ell\in L$, the $\ell$-th coordinate of the identity above gives
$\ell(\pi x)=\ell(x)-\ell(g'(\Lambda_Lx))=0$. For $x\in\ker L$, $\Lambda_Lx=0$, so $\pi x=x$.
Finally $\Lambda_Lx=\sum_{\ell\in L}\ell(x)\,\delta_\ell$, so $g'(\Lambda_Lx)=\sum_\ell\ell(x)\,
u_\ell$ and $x=\pi x+g'(\Lambda_Lx)$.
\end{proof}

\subsection{The classical case}\label{sec:classical-case}

We now treat a non-classical polynomial $P$ of degree at most $D+1$ on $\F_p^n$ whose top form $T$
has bounded relative partition rank and is $p$-classical on the kernel of a finite set of linear
forms (\cref{prop:classical}). The proof applies \cref{thm:decomposition} to $T$, integrates the
forms it produces by \cref{prop:integration}, and builds one binomial term for every admissible
multiplicity vector. We first count multiplicity vectors.

\begin{lemma}[counting multiplicity vectors]\label{lem:count-bound}
Let $\Lambda$ be a finite set and $D,E\in\N$. The number of maps $\mu\colon\Lambda\to\{0,1,\dots,
E-1\}$ with $\sum_{x\in\Lambda}\mu_x\le D$ is at most $(\card\Lambda+1)^D$.
\end{lemma}

\begin{proof}
Fix for every finite multiset on $\Lambda$ a list of its elements, in some order. For $\mu$ let
$w_\mu\colon\nset D\to\Lambda\cup\{\bot\}$ be the map whose value at $t$ is the $t$-th entry of the
fixed list of the multiset $\sum_x\mu_x\{x\}$ (each $x$ with multiplicity $\mu_x$), and $\bot$ if
the list has at most $t$ entries. If $\sum_x\mu_x\le D$, the list has length $\sum_x\mu_x\le D$,
so it is determined by $w_\mu$: two maps $\mu,\nu$ in the set with $w_\mu=w_\nu$ have lists that
agree at all positions below $D$ and have no entries at positions $D$ or above; so the lists, and
hence the multisets, are equal, and $\mu_x=\nu_x$ is the multiplicity of $x$ for every $x$. Thus
$\mu\mapsto w_\mu$ is injective on the set, whose size is therefore at most the number
$(\card\Lambda+1)^D$ of maps $\nset D\to\Lambda\cup\{\bot\}$.
\end{proof}

\begin{definition}[the binomial term of a multiplicity vector]\label{def:term-of-count}
Let $p$ be a prime, $n\in\N$, $\Lambda$ a finite set, $R\colon\Lambda\to\Z^{\F_p^n}$ and
$k,\mu\colon\Lambda\to\N$. Let $\Lambda_\mu=\{x\in\Lambda : \mu_x\ne0\}$, $M_\mu=\card{\Lambda_\mu}$,
and let $\omega_\mu\colon\nset{M_\mu}\to\Lambda_\mu$ be a bijection chosen once and for all. Then
$\toc(R,k,\mu)$ is the binomial term
$\bigl(M_\mu,R\circ\omega_\mu,k\circ\omega_\mu,\mu\circ\omega_\mu,1\bigr)$ on $\F_p^n$.
\end{definition}

\begin{lemma}[reindexing]\label{lem:term-of-count}
Let $\Lambda$ be a finite set and $\mu,f\colon\Lambda\to\N$, and let $M_\mu$ and $\omega_\mu$ be
as in \cref{def:term-of-count}. Then
\[
\sum_{i\in\nset{M_\mu}}\mu_{\omega_\mu(i)}f_{\omega_\mu(i)}=\sum_{x\in\Lambda}\mu_xf_x.
\]
\end{lemma}

\begin{proof}
Reindexing by the bijection $\omega_\mu$, the left side is $\sum_{x\in\Lambda_\mu}\mu_xf_x$, and
the terms with $x\notin\Lambda_\mu$ in the right side are $0$.
\end{proof}

\begin{proposition}[the classical case]\label{prop:classical}
For every $D\in\N$ there is $C\in\N$ with the following property. Let $p$ be a prime, $n,E\in\N$
with $E=D+1$, $P\colon\F_p^n\to\T$, $T\colon(\F_p^n)^E\to\F_p$, $L_0$ a finite set of linear forms
on $\F_p^n$ and $N\in\N$, and assume:
\begin{enumerate}[label=(\alph*)]
\item $\deg P\le E$;
\item $\cd hP(x)=\tcirc p(T(h))$ for every $h\in(\F_p^n)^E$ and every $x\in\F_p^n$;
\item $\Dec(\ker L_0,\nset E,T,N)$;
\item $T(h)=0$ for every $h\in(\ker L_0)^E$ and every $A\subseteq\nset E$ with $\card A=p$ such
that $h_i=h_j$ for all $i,j\in A$.
\end{enumerate}
Then there are a finite set $L$ of linear forms on $\F_p^n$, $m\in\N$, binomial terms
$Q_0,\dots,Q_{m-1}$ on $\F_p^n$, integers $z_0,\dots,z_{m-1}$ and a map $\mathrm{Lo}\colon\F_p^n\to
\T$ such that $L_0\subseteq L$, $\card L\le\card{L_0}+\pB(C,N)$, $m\le\pB(C,N)$, every $Q_j$ is valid
with $\db(Q_j)=E$, $\deg\mathrm{Lo}\le E-1$, and
\[
P(x)=\mathrm{Lo}(x)+\sum_{j\in\nset m}z_j\,Q_j(x)\qquad\text{for every }x\in\ker L.
\]
\end{proposition}

\begin{proof}
Let $C_0$ be the constant of \cref{thm:decomposition} for $d=D+1$, put
$C_1=(D+2)(1+C_0)^{D+2}+C_0(D+2)$ and $C=C_0+C_1$. Let $p,n,E=D+1,P,T,L_0,N$ satisfy (a) to (d),
and write $V=\F_p^n$.

Step 1: moving to the whole space. \Cref{lem:projection} gives a linear $\pi\colon V\to V$
with $\pi x\in\ker L_0$ for every $x\in V$ and $\pi x=x$ for $x\in\ker L_0$. By (b) and
\cref{lem:top-forms}(d), $T$ is multilinear and symmetric on $\nset{D+1}$. Let
$T_1(h)=T(\pi\circ h)$, where $(\pi\circ h)_i=\pi h_i$. Then $T_1$ is multilinear and symmetric on
$\nset{D+1}$ (\cref{lem:closure}(g)). It is in class $p$ on $\nset{D+1}$: if $A\subseteq\nset{D+1}$,
$\card A=p$ and $h_i=h_j$ for $i,j\in A$, then $\pi\circ h\in(\ker L_0)^{D+1}$ has equal entries on
$A$, so $T_1(h)=0$ by (d). Since $\pi$ maps $\ker\emptyset=V$ into $\ker L_0$, (c) and
\cref{lem:decomp}(b) give $\Dec(\ker\emptyset,\nset{D+1},T_1,N)$.

Step 2: decomposition. Apply \cref{thm:decomposition} with $d=D+1$, $K=\F_p$, $V$, the class
parameter $p$ (the field $\F_p$ has characteristic $p$, a prime), $T_1$, the empty set of linear
forms and $N$. It gives a finite set $L'$ of linear forms with $\card{L'}\le\pB(C_0,N)$, a finite
set $\Lambda$ with $\card\Lambda\le\pB(C_0,N)$, forms $g_x=(k_x,S_x)$ for $x\in\Lambda$ with
$2\le k_x<D+1$ and $S_x$ multilinear, symmetric and $p$-classical on $\nset{k_x}$, and
$c\colon\N^\Lambda\to\F_p$ with
\begin{equation*}
T_1(h)=\sum_{\mu\in\{0,\dots,D+1\}^\Lambda}c(\mu)\,\SP_g(\mu)(h)\qquad\text{for every }h\in
(\ker L')^{D+1}.\tag{$\ast$}
\end{equation*}

Step 3: integration. For every $x\in\Lambda$, \cref{prop:integration}(f) applied to $S_x$
gives $R_x\colon V\to\Z$ of $p$-adic degree at most $k_x$ with $\cd h(\cdiv p1\circ R_x)(y)=
\tcirc p(S_x(h))$ for all $h\in V^{k_x}$ and $y\in V$. The map $\cdiv p1\circ R_x$ has degree at
most $k_x$ (\cref{lem:padic}(b) with $j=0$), and $k_x\ge1$, so
$\topf_p(\cdiv p1\circ R_x,k_x)=S_x$ by \cref{lem:top-forms}(d).

Step 4: the binomial terms. Let $\mathcal M$ be the set of $\mu\in\{0,\dots,D+1\}^\Lambda$
with $\sum_x\mu_xk_x=D+1$, and for $\mu\in\mathcal M$ let $Q_\mu=\toc(R,k,\mu)$, with
$\omega_\mu$ and $M_\mu$ as in \cref{def:term-of-count}. Then $Q_\mu$ is valid and
$\db(Q_\mu)=D+1$. Indeed, the $i$-th factor $R_{\omega_\mu(i)}$ has $p$-adic degree at most
$k_{\omega_\mu(i)}$ by Step 3, and $k_{\omega_\mu(i)}\ge2$ by Step 2; its multiplicity $\mu_{\omega_\mu(i)}$ is at least $1$ because
$\omega_\mu(i)\in\Lambda_\mu$; and $e=1$. By \cref{lem:term-of-count}, $\sum_i\mu_{\omega_\mu(i)}
k_{\omega_\mu(i)}=\sum_x\mu_xk_x=D+1$, so $\db(Q_\mu)=D+1+(1\tm1)(p-1)=D+1$. By
\cref{lem:term-of-count} with $f=1$, the sum of the multiplicities of $Q_\mu$ is $\sum_x\mu_x$. If
it were at most $1$, then, as $k_x\le D$ for every $x$, $\sum_x\mu_xk_x\le(\sum_x\mu_x)D\le D<D+1$,
a contradiction; so it is at least $2$.

Step 5: the top forms of the binomial terms. Let $\mu\in\mathcal M$, $h\in V^{D+1}$ and
$y\in V$. By \cref{lem:binomial-terms}(c) and (f) (here $e=1$),
$\cd hQ_\mu(y)=\tcirc p(\SP_{g'}(\mu\circ\omega_\mu)(h))$ with
$g'_i=\bigl(k_{\omega_\mu(i)},\topf_p(\cdiv p1\circ R_{\omega_\mu(i)},k_{\omega_\mu(i)})\bigr)$
for $i\in\nset{M_\mu}$, and $g'_i=g_{\omega_\mu(i)}$ by Step 3. The map $\nset{M_\mu}\to\Lambda$,
$i\mapsto\omega_\mu(i)$, is injective and $\mu$ vanishes outside its image $\Lambda_\mu$, so
\cref{lem:symprod}(d) gives $\SP_{g\circ\omega_\mu}(\mu\circ\omega_\mu)=\SP_g(\mu)$. Hence
\begin{equation*}
\cd hQ_\mu(y)=\tcirc p\bigl(\SP_g(\mu)(h)\bigr).\tag{$\ast\ast$}
\end{equation*}

Step 6: the remainder. Let
$F(x)=P(x)-\sum_{\mu\in\mathcal M}\val(c(\mu))\cdot Q_\mu(x)$. Let $h\in(\ker(L_0\cup L'))^{D+1}$
and $y\in V$. Then $h\in(\ker L_0)^{D+1}$ and $h\in(\ker L')^{D+1}$ (\cref{lem:kernels}), so
$\pi\circ h=h$ and $T(h)=T_1(h)$. By \cref{lem:differences}(a), (b), hypothesis (b) and ($\ast\ast$),
\[
\cd hF(y)=\tcirc p(T_1(h))-\sum_{\mu\in\mathcal M}\val(c(\mu))\cdot\tcirc p\bigl(\SP_g(\mu)(h)
\bigr).
\]
In ($\ast$), the terms with $\sum_x\mu_xk_x\ne D+1$ vanish by
\cref{lem:symprod}(f), so the sum may be restricted to $\mu\in\mathcal M$; applying $\tcirc p$ and
$\tcirc p(c\,a)=\val(c)\cdot\tcirc p(a)$ (\cref{lem:top-forms}(b)) gives
$\tcirc p(T_1(h))=\sum_{\mu\in\mathcal M}\val(c(\mu))\cdot\tcirc p(\SP_g(\mu)(h))$. Hence
$\cd hF(y)=0$.

Step 7: the lower-degree part. \Cref{lem:projection} for $L_0\cup L'$ gives a linear
$\pi_2\colon V\to V$ with $\pi_2x\in\ker(L_0\cup L')$ for every $x$ and $\pi_2x=x$ for
$x\in\ker(L_0\cup L')$. Put $\mathrm{Lo}=F\circ\pi_2$. For $h\in V^{D+1}$ and $x\in V$,
$\cd h\mathrm{Lo}(x)=\cd{\pi_2\circ h}F(\pi_2x)=0$ by \cref{lem:differences}(b) and Step 6, since
$\pi_2\circ h\in(\ker(L_0\cup L'))^{D+1}$. So $\deg\mathrm{Lo}\le D=E-1$.

Step 8: counting. Since $k_x\ge1$, $\mu_x\le\mu_xk_x$, so every $\mu\in\mathcal M$ has
$\sum_x\mu_x\le D+1$. By \cref{lem:count-bound}, applied with $D+2$ in place of $E$ and $D+1$ in
place of $D$, and by \cref{lem:bounds},
\[
\card{\mathcal M}\le(\card\Lambda+1)^{D+1}\le\pB(D+2,\card\Lambda)\le\pB(C_1,N)\le\pB(C,N),
\]
where the second inequality is $(1+r)^k\le\pB(k+1,r)$, the third follows from
$\card\Lambda\le\pB(C_0,N)$ and the composition rule for $\pB$, and the last is monotonicity of
$\pB$ in its first argument. Moreover $\card{L_0\cup L'}\le\card{L_0}+\card{L'}\le\card{L_0}+
\pB(C_0,N)\le\card{L_0}+\pB(C,N)$.

Step 9: conclusion. Let $L=L_0\cup L'$, $m=\card{\mathcal M}$, let $Q_0,\dots,Q_{m-1}$ be
the $Q_\mu$, $\mu\in\mathcal M$, in some enumeration of $\mathcal M$, and $z_j=\val(c(\mu))$ for
the $\mu$ of index $j$. By Steps 4, 7 and 8 all claims hold except the last. For $x\in\ker L$ we
have $\pi_2x=x$, so $\mathrm{Lo}(x)=F(x)=P(x)-\sum_jz_jQ_j(x)$.
\end{proof}

\section{Contraction, the structure theorem and the proof of \texorpdfstring{\cref{thm:polynomial}}{Theorem 1.2}}\label{sec:structure}

This section completes the proof of \cref{thm:polynomial}. In \cref{sec:contraction} we show that
putting the same vector into $p$ slots of a symmetric multilinear form of order $r+p$ over $\F_p$
gives a multilinear form of order $r+1$, and that this operation preserves bounded relative
partition rank up to polynomial losses (\cref{prop:contraction}). In
\cref{sec:structure-theorem} we combine this with the classical case (\cref{prop:classical}) to
show, by induction on the degree, that a non-classical polynomial whose top iterated difference has
bounded relative partition rank is, on the common kernel of few linear forms, a polynomial of lower
degree plus an integer combination of few binomial terms (\cref{thm:structure}). In
\cref{sec:lower-degree} we deduce from such a representation that the polynomial is a function of
few polynomials of lower degree (\cref{prop:function-of-structure}), and \cref{sec:proof-B}
assembles the proof of \cref{thm:polynomial}.

\subsection{Contraction}\label{sec:contraction}

In \cref{lem:contraction-forms}, $p$ is a prime, $V$ is an $\F_p$-vector space and $d\in\N$.

\begin{lemma}\label{lem:contraction-forms}
Let $B,A\subseteq\nset d$ with $A\subseteq B$, let $F\colon V^d\to\F_p$ be multilinear on $B$, and let
$a,b\in V$ and $y\in V^d$.
\begin{enumerate}[label=(\alph*)]
\item $F(\pw_A(a+b,y))=\sum_{S\subseteq A}F\bigl(\pw_S(a,\pw_A(b,y))\bigr)$.
\item For every $c\in\F_p$, $F(\pw_A(ca,y))=c^{\card A}F(\pw_A(a,y))$.
\item If $F$ is moreover symmetric on $B$ and $\card A=p$, then
$F(\pw_A(a+b,y))=F(\pw_A(a,y))+F(\pw_A(b,y))$.
\item Let $d'\in\N$, assume that $F$ is moreover symmetric on $B$ and that $A=\emptyset$ or
$\card A=p$, and let $\kappa\colon\nset d\to\nset{d'}$ be a map with $\kappa(j)=\kappa(j')$ for all
$j,j'\in A$ and such that $j=j'$ whenever $j,j'\in B$, $\kappa(j)=\kappa(j')$ and $j\notin A$. Then
the function $h'\mapsto F(h'\circ\kappa)$ on $V^{d'}$ is multilinear on $\kappa(B)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use two identities of tuples, valid for $j\notin A$, $v,w\in V$ and $y\in V^d$:
$\pw_{A\cup\{j\}}(v,y)=\upd{\pw_A(v,y)}{j}{v}$, and $\upd{\pw_A(v,y)}{j}{w}=\pw_A(v,\upd yjw)$.

(a) By induction on $A$, for all $y$ simultaneously. For $A=\emptyset$ both sides equal $F(y)$. Let
$j\notin A$ with $A\cup\{j\}\subseteq B$. By the two identities and additivity of $F$ in the
coordinate $j\in B$,
\[
F(\pw_{A\cup\{j\}}(a+b,y))=F\bigl(\pw_A(a+b,\upd yja)\bigr)+F\bigl(\pw_A(a+b,\upd yjb)\bigr),
\]
and the induction hypothesis expands each summand as a sum over $S\subseteq A$. On the right-hand
side of (a) for $A\cup\{j\}$ we split the subsets of $A\cup\{j\}$ into the sets $S\subseteq A$ and
the sets $S\cup\{j\}$ with $S\subseteq A$. Since $\pw_{A\cup\{j\}}(b,y)=\pw_A(b,\upd yjb)$, the sets
$S\subseteq A$ give $\sum_{S\subseteq A}F(\pw_S(a,\pw_A(b,\upd yjb)))$, the expansion of the second
summand. For $S\subseteq A$ we have $j\notin S$, and the two identities give
\[
\pw_{S\cup\{j\}}\bigl(a,\pw_A(b,\upd yjb)\bigr)=\pw_S\bigl(a,\pw_A(b,\upd{\upd yjb}ja)\bigr)
=\pw_S\bigl(a,\pw_A(b,\upd yja)\bigr),
\]
so the sets $S\cup\{j\}$ give the expansion of the first summand.

(b) By induction on $A$, for all $y$. For $A=\emptyset$ both sides equal $F(y)$. For $j\notin A$ with
$A\cup\{j\}\subseteq B$, the two identities, homogeneity of $F$ in the coordinate $j$ and the
induction hypothesis give
\[
F(\pw_{A\cup\{j\}}(ca,y))=c\,F\bigl(\pw_A(ca,\upd yja)\bigr)=c\cdot c^{\card A}F\bigl(\pw_A(a,\upd yja)\bigr)
=c^{\card A+1}F(\pw_{A\cup\{j\}}(a,y)).
\]

(c) By \cref{lem:fixed-points}(b), applied to $A$ and $p\ge2$, there is a permutation $c$ of $\nset d$
with $c^p=1$, $c(i)=i$ for every $i\notin A$, and for all $i,j\in A$ some $m\in\N$ with $c^m(i)=j$.
Then $c(i)\in A$ for $i\in A$ (otherwise $c(c(i))=c(i)$ and injectivity give $c(i)=i\in A$), and
$i\in A$ if and only if $c^{-1}(i)\in A$. By (a), $F(\pw_A(a+b,y))=\sum_{S\subseteq A}G(S)$ with
$G(S)=F(\pw_S(a,\pw_A(b,y)))$ for $S\subseteq\nset d$. Consider the map $S\mapsto c(S)$ on the subsets
of $\nset d$. Its $p$-th iterate is $S\mapsto c^p(S)=S$ by \cref{lem:fixed-points}(d), and it maps the
subsets of $A$ to subsets of $A$. For $S\subseteq A$ we have
\[
\pw_{c(S)}\bigl(a,\pw_A(b,y)\bigr)=\pw_S\bigl(a,\pw_A(b,y)\bigr)\circ c^{-1}:
\]
at a coordinate $k$ with $c^{-1}(k)\in S$ both sides equal $a$; otherwise the left-hand side is
$\pw_A(b,y)_k$ and the right-hand side is $\pw_A(b,y)_{c^{-1}(k)}$, and these agree, since for $k\in A$
also $c^{-1}(k)\in A$ and both equal $b$, while for $k\notin A$ we have $c^{-1}(k)=k$. The permutation
$c^{-1}$ fixes every point outside $A$, hence every point outside $B$, so symmetry of $F$ on $B$ gives
$G(c(S))=G(S)$. By \cref{lem:fixed-points}(a), applied to the ring $\F_p$ of characteristic $p$,
\[
\sum_{S\subseteq A}G(S)=\sum_{S\subseteq A,\ c(S)=S}G(S).
\]
The subsets $S\subseteq A$ with $c(S)=S$ are exactly $\emptyset$ and $A$. Indeed, both are fixed,
since $c(A)\subseteq A$ and $\card{c(A)}=\card A$. Conversely, if $c(S)=S$ and $j\in S$, then for every
$j'\in A$ there is $m$ with $c^m(j)=j'$, and $c^m(S)=S$ (the $m$-th iterate of a map fixes its fixed
points, and equals $S\mapsto c^m(S)$ by \cref{lem:fixed-points}(d)), so $j'\in S$ and $S=A$. As
$\card A=p>0$, the sets $\emptyset$ and $A$ are distinct, and the sum equals
$G(\emptyset)+G(A)=F(\pw_A(b,y))+F(\pw_A(a,y))$, because $\pw_A(a,\pw_A(b,y))=\pw_A(a,y)$.

(d) Let $h'\in V^{d'}$ and $i'\in\kappa(B)$. We claim that one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item There is $j_0\in A$ with $\kappa(j_0)=i'$, $\card A=p$, and
$F(\upd{h'}{i'}{v}\circ\kappa)=F(\pw_A(v,h'\circ\kappa))$ for every $v\in V$.
\item There is $j\in B$ with $F(\upd{h'}{i'}{v}\circ\kappa)=F(\upd{(h'\circ\kappa)}{j}{v})$ for every
$v\in V$.
\end{enumerate}
In both cases the two tuples compared have the same coordinates in $B$, and the equality follows from
the first condition of multilinearity on $B$. Suppose first that $\kappa(j_0)=i'$ for some $j_0\in A$.
Then $A\ne\emptyset$, so $\card A=p$. For $j\in B\cap A$ we have $\kappa(j)=\kappa(j_0)=i'$, and both
tuples have the entry $v$ at $j$. For $j\in B\setminus A$ we have $\kappa(j)\ne i'$, since otherwise
the hypothesis on $\kappa$ applied to $j,j_0\in B$ would give $j=j_0\in A$; both tuples have the entry
$h'_{\kappa(j)}$ at $j$. This is (i). Suppose now that no $j_0\in A$ has $\kappa(j_0)=i'$, and write
$i'=\kappa(j)$ with $j\in B$; then $j\notin A$. At $j$ both tuples have the entry $v$. For $j''\in B$
with $j''\ne j$ we have $\kappa(j'')\ne\kappa(j)$, since otherwise the hypothesis on $\kappa$ applied to
$j,j''$ would give $j=j''$; both tuples have the entry $h'_{\kappa(j'')}$ at $j''$. This is (ii).

Now we verify the three conditions of multilinearity on $\kappa(B)$ for $h'\mapsto F(h'\circ\kappa)$. If
$h',h''\in V^{d'}$ agree on $\kappa(B)$, then $h'\circ\kappa$ and $h''\circ\kappa$ agree on $B$, so
$F(h'\circ\kappa)=F(h''\circ\kappa)$. Let $i'\in\kappa(B)$. In case (i), additivity in the coordinate
$i'$ is (c) applied to the tuple $h'\circ\kappa$, and homogeneity is (b) together with
$c^{\card A}=c^p=c$ for $c\in\F_p$ (Fermat's little theorem). In case (ii), additivity and homogeneity
in the coordinate $i'$ are those of $F$ in the coordinate $j\in B$.
\end{proof}

The contraction index puts the first $p$ coordinates of a tuple of length $r+p$ together.

\begin{definition}[contraction index]\label{def:contraction-index}
Let $p,r\in\N$. The map $\kappa_{p,r}\colon\nset{r+p}\to\nset{r+1}$ is given by $\kappa_{p,r}(i)=0$ for
$i<p$ and $\kappa_{p,r}(i)=i-p+1$ for $i\ge p$.
\end{definition}

\begin{lemma}\label{lem:contraction-index}
Let $p,r\in\N$ and $\kappa=\kappa_{p,r}$.
\begin{enumerate}[label=(\alph*)]
\item For $i\in\nset{r+p}$, $\kappa(i)=0$ if and only if $i<p$.
\item If $i,j\in\nset{r+p}$, $i\ge p$ and $\kappa(i)=\kappa(j)$, then $i=j$.
\item If $p$ is prime, then $\kappa$ is surjective.
\item Let $X$ be a set and $h'\in X^{r+1}$, and let $u\in X^{p+r}$ be the tuple with $u_i=h'_0$ for
$i<p$ and $u_{p+j}=h'_{j+1}$ for $j<r$. Then $h'\circ\kappa=u\circ e$, where
$e\colon\nset{r+p}\to\nset{p+r}$ is the bijection $i\mapsto i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $i\ge p$, $\kappa(i)=i-p+1\ge1$. (b) If $j<p$, then $\kappa(j)=0$ by (a), while $\kappa(i)\ne0$
by (a); so $j\ge p$, and $i-p+1=j-p+1$ gives $i=j$. (c) Since $p\ge2$, $0\in\nset{r+p}$ and
$\kappa(0)=0$; for $1\le i'\le r$ the element $i'-1+p\in\nset{r+p}$ satisfies
$\kappa(i'-1+p)=i'$. (d) For $i<p$ both sides equal $h'_0$; for $i\ge p$ both sides equal
$h'_{i-p+1}$.
\end{proof}

The next proposition is the contraction lemma. Its proof applies the decomposition theorem without
classicality, and then the fixed point argument of \cref{lem:fixed-points} to the labellings of the
resulting symmetrised products.

\begin{proposition}\label{prop:contraction}
For every $D\in\N$ there is $C\in\N$ with the following property. Let $p$ be a prime and $r\in\N$
with $r+p=D$, let $V$ be an $\F_p$-vector space, $T\colon V^{r+p}\to\F_p$, $L$ a finite set of
linear forms on $V$ and $N\in\N$. If $T$ is multilinear on $\nset{r+p}$ and symmetric on $\nset{r+p}$,
and $\Dec(\ker L,\nset{r+p},T,N)$ holds, then there is a finite set $L'\supseteq L$ of linear forms
on $V$ with $\card{L'}\le\card L+\pB(C,N)$ and
\[
\Dec\bigl(\ker L',\nset{r+1},\ h\mapsto T(h\circ\kappa_{p,r}),\ \pB(C,N)\bigr).
\]
\end{proposition}

\begin{proof}
Let $C_0$ be the constant of \cref{thm:decomposition} for $D$, and put
$C=C_0+\bigl((2^D+1)(1+C_0)^{2^D+1}+C_0(2^D+1)\bigr)$. Let $p,r,V,T,L,N$ be as in the statement and
$\kappa=\kappa_{p,r}$; thus $D=r+p$.

Step 1. We apply \cref{thm:decomposition} for $D$ with $K=\F_p$ and the class parameter
$\bot$; the condition on the class parameter is vacuous and $T$ is in class $\bot$ on $\nset D$. It
gives a finite set $L'\supseteq L$ of linear forms with $\card{L'}\le\card L+\pB(C_0,N)$, a finite set
$\Lambda$ with $\card\Lambda\le\pB(C_0,N)$, forms $g_x=(s_x,S_x)$ for $x\in\Lambda$ with $2\le s_x<D$
and $S_x$ multilinear and symmetric on $\nset{s_x}$, and coefficients $c\colon\N^\Lambda\to\F_p$ with
\[
T(h)=\sum_{\mu\in\{0,\dots,D\}^\Lambda}c(\mu)\,\SP_g(\mu)(h)\qquad\text{for every }h\in(\ker L')^D.
\]
Since $\pB(C_0,N)\le\pB(C,N)$ (\cref{lem:bounds}), $\card{L'}\le\card L+\pB(C,N)$.

Step 2. Let $P_0=\{i\in\nset{r+p}:i<p\}$; it is the image of $\nset p$ under the inclusion,
so $\card{P_0}=p$. By \cref{lem:fixed-points}(b) there is a permutation $c_0$ of $\nset{r+p}$ with
$c_0^p=1$, $c_0(i)=i$ for $i\notin P_0$, and for all $i,j\in P_0$ some $m$ with $c_0^m(i)=j$. Let $Y$
be the set of labellings $\omega$ of $\nset{r+p}$ by $\Lambda$ such that $\supp\omega$ is a partition of
$\nset{r+p}$, $\pl{c_0}{\omega}=\omega$, and $\card B=s_x$ whenever $\omega(B)=x$.

Step 3. Let $\omega\in Y$. Every block of $\supp\omega$ has size $s_x\ge2$ for its label $x$, so by
\cref{lem:fixed-points}(c) some block $B_0\in\supp\omega$ contains $P_0$. By
\cref{lem:contraction-index}(a), $\kappa(i)=0$ if and only if $i\in P_0$. We claim: if
$B_1,B_2\in\supp\omega$, $j_1\in B_1$, $j_2\in B_2$ and $\kappa(j_1)=\kappa(j_2)$, then $B_1=B_2$. If
$j_1\in P_0$, then $\kappa(j_2)=\kappa(j_1)=0$, so $j_2\in P_0$; thus $j_1,j_2\in B_0$, and since two
blocks of a partition sharing a point are equal (\cref{lem:weight}(a)), $B_1=B_0=B_2$. If
$j_1\notin P_0$, then $j_1\ge p$ and $j_1=j_2$ by \cref{lem:contraction-index}(b), so $B_1$ and $B_2$
share a point and are equal. Consequently the map $B\mapsto\kappa(B)$ is injective on $\supp\omega$:
if $\kappa(B_1)=\kappa(B_2)$, choose $j\in B_1$ (blocks are nonempty); then $\kappa(j)=\kappa(j_2)$ for
some $j_2\in B_2$, and the claim gives $B_1=B_2$.

Step 4. For $\omega\in Y$ let $t(\omega)$ be the term on $\nset{r+1}$ with blocks
$\{\kappa(B):B\in\supp\omega\}$, factor
\[
h\mapsto\prod_{B\in\supp\omega,\ \kappa(B)=B'}\blk{S_{\omega(B)}}{B}(h\circ\kappa)
\]
at every $B'\subseteq\nset{r+1}$, and coefficient $c(\cnt_{\omega})$.

Step 5. The number of labellings of $\nset{r+p}$ by $\Lambda$ is $(1+\card\Lambda)^{2^D}$, so by
\cref{lem:bounds}
\[
\card Y\le(1+\card\Lambda)^{2^D}\le\pB(2^D+1,\card\Lambda)\le
\pB\bigl((2^D+1)(1+C_0)^{2^D+1}+C_0(2^D+1),N\bigr)\le\pB(C,N).
\]

Step 6. Every $t(\omega)$ is valid on $\nset{r+1}$ and has at least two blocks. The blocks
$\kappa(B)$ are nonempty. If $\kappa(B_1)\ne\kappa(B_2)$ and $i'\in\kappa(B_1)\cap\kappa(B_2)$, say
$i'=\kappa(j_1)=\kappa(j_2)$ with $j_1\in B_1$, $j_2\in B_2$, then $B_1=B_2$ by Step 3, a
contradiction; so distinct blocks are disjoint. Every $i'\in\nset{r+1}$ equals $\kappa(j)$ for some $j$
by \cref{lem:contraction-index}(c), and $j$ lies in a block $B$ of $\supp\omega$, so
$i'\in\kappa(B)$. Thus the blocks form a partition of $\nset{r+1}$. Let $B\in\supp\omega$ with label
$x$. By the injectivity of Step 3, the only $B_2\in\supp\omega$ with $\kappa(B_2)=\kappa(B)$ is $B$, so the
factor at $\kappa(B)$ is $h\mapsto\blk{S_x}{B}(h\circ\kappa)$. The function $F=\blk{S_x}{B}$ is
multilinear on $B$ by \cref{lem:block-forms}(d) and symmetric on $B$ by \cref{lem:block-forms}(e).
We apply \cref{lem:contraction-forms}(d) with $A=B\cap P_0$. If $B=B_0$, then $A=P_0$ and $\card A=p$;
if $B\ne B_0$, then $A=\emptyset$, since a point of $B\cap P_0$ lies in $B$ and in $B_0$. The map
$\kappa$ is constant on $A$, with value $0$, by \cref{lem:contraction-index}(a). If $j,j'\in B$,
$\kappa(j)=\kappa(j')$ and $j\notin A$, then $j\notin P_0$, so $j\ge p$ and $j=j'$ by
\cref{lem:contraction-index}(b). Hence the factor is multilinear on $\kappa(B)$. By injectivity, the
number of blocks of $t(\omega)$ is $\card{\supp\omega}$. Suppose it is at most $1$. The point $0\in\nset{r+p}$
lies in a block $B$; any other block $B_2$ would give two blocks, so $\supp\omega=\{B\}$, and every
point of $\nset{r+p}$ lies in $B$, so $B=\nset{r+p}$. If $x$ is the label of $B$, then
$s_x=\card B=r+p=D$, contradicting $s_x<D$.

Step 7. Let $h'\in(\ker L')^{r+1}$. Then $h'\circ\kappa\in(\ker L')^D$, and
the identity of Step 1 gives $T(h'\circ\kappa)=\sum_\mu c(\mu)\SP_g(\mu)(h'\circ\kappa)$. We have
$(h'\circ\kappa)\circ c_0=h'\circ\kappa$: for $i\in P_0$ also $c_0(i)\in P_0$, and both coordinates are
$h'_0$; for $i\notin P_0$, $c_0(i)=i$. We claim that for every $\mu$,
\[
\SP_g(\mu)(h'\circ\kappa)=\sum_{\omega\in Y,\ \cnt_{\omega}=\mu}\lev(g,\omega,h'\circ\kappa).
\]
By definition $\SP_g(\mu)(h'\circ\kappa)$ is the sum of $\lev(g,\omega,h'\circ\kappa)$ over the set $X_\mu$
of labellings $\omega$ with $\supp\omega$ a partition of $\nset{r+p}$ and $\cnt_{\omega}=\mu$. We apply
\cref{lem:fixed-points}(a) to the ring $\F_p$, the map $e(\omega)=\pl{c_0}{\omega}$ on the finite set of
labellings, and $X_\mu$. The $p$-th iterate of $e$ is $\omega\mapsto\pl{c_0^p}{\omega}=\omega$ by
\cref{lem:fixed-points}(d); $e$ maps $X_\mu$ into $X_\mu$ by \cref{lem:symprod}(b); and
\[
\lev(g,\pl{c_0}{\omega},h'\circ\kappa)=\lev(g,\omega,(h'\circ\kappa)\circ c_0)=\lev(g,\omega,h'\circ\kappa)
\]
by \cref{lem:symprod}(b), since every $S_x$ is symmetric. Hence the sum over $X_\mu$ equals the sum
over the $\omega\in X_\mu$ with $\pl{c_0}{\omega}=\omega$. Among these, a labelling with a block $B$ labelled
$x$ and $\card B\ne s_x$ has $\lev(g,\omega,\cdot)=0$ by \cref{lem:symprod}(f), and the remaining ones
are the $\omega\in Y$ with $\cnt_{\omega}=\mu$. This proves the claim. For $\omega\in Y$ we
have $\cnt_{\omega}(x)\le D$ for every $x$ by \cref{lem:symprod}(f), so $\cnt_{\omega}\in\{0,\dots,D\}^\Lambda$,
and grouping the elements of $Y$ by their counts gives
\[
T(h'\circ\kappa)=\sum_{\mu\in\{0,\dots,D\}^\Lambda}\ \sum_{\omega\in Y,\ \cnt_{\omega}=\mu}
c(\mu)\lev(g,\omega,h'\circ\kappa)=\sum_{\omega\in Y}c(\cnt_{\omega})\lev(g,\omega,h'\circ\kappa).
\]
Finally, for $\omega\in Y$, grouping the blocks $B\in\supp\omega$ by their images $\kappa(B)$,
\[
\ev(t(\omega))(h')=c(\cnt_{\omega})\prod_{B'\in\kappa(\supp\omega)}\ \prod_{B\in\supp\omega,\ \kappa(B)=B'}
\blk{S_{\omega(B)}}{B}(h'\circ\kappa)=c(\cnt_{\omega})\lev(g,\omega,h'\circ\kappa),
\]
by the expression of $\lev$ as a product over $\supp\omega$ (\cref{def:symmetrised}). Therefore
$T(h'\circ\kappa)=\sum_{\omega\in Y}\ev(t(\omega))(h')$ for every $h'\in(\ker L')^{r+1}$, and together with
Steps 5 and 6 this is $\Dec(\ker L',\nset{r+1},h\mapsto T(h\circ\kappa),\pB(C,N))$.
\end{proof}

\subsection{The structure theorem}\label{sec:structure-theorem}

The structure theorem is proved by induction on the degree, and its statement is the following
property of a degree $E$ and a constant $C$.

\begin{definition}[structure statement]\label{def:struct}
Let $E,C\in\N$. The \emph{structure statement} $\Struct(E,C)$ is the following assertion. For every
prime $p$, every $n\in\N$, every $P\colon\F_p^n\to\T$, every $T\colon(\F_p^n)^E\to\F_p$ and every
$N\in\N$ such that $\deg P\le E$, $\cd hP(x)=\tcirc p(T(h))$ for all $h\in(\F_p^n)^E$ and $x\in\F_p^n$,
and $\Dec(\F_p^n,\nset E,T,N)$, there are a finite set $L$ of linear forms on $\F_p^n$, a number
$m\in\N$, binomial terms $Q_0,\dots,Q_{m-1}$ on $\F_p^n$, integers $z_0,\dots,z_{m-1}$ and a map
$\mathrm{Lo}\colon\F_p^n\to\T$ such that $\card L\le\pB(C,N)$, $m\le\pB(C,N)$, $Q_j$ is valid with
$\db(Q_j)=E$ for every $j\in\nset m$, $\deg \mathrm{Lo}\le E\tm1$, and
\[
P(x)=\mathrm{Lo}(x)+\sum_{j\in\nset m}z_jQ_j(x)\qquad\text{for every }x\in\ker L.
\]
\end{definition}

Here validity, the degree bound and the function of a binomial term are those of
\cref{def:binterm} for the prime $p$.

\begin{lemma}\label{lem:struct-mono}
Let $E,C,C'\in\N$. If $\Struct(E,C)$ holds and $C\le C'$, then $\Struct(E,C')$ holds.
\end{lemma}

\begin{proof}
The same witnesses work, since $\pB(C,N)\le\pB(C',N)$ by \cref{lem:bounds}.
\end{proof}

\begin{theorem}\label{thm:structure}
For every $D\in\N$ there is $C\in\N$ such that $\Struct(E,C)$ holds for every $E\in\N$ with
$1\le E\le D$.
\end{theorem}

\begin{proof}
By induction on $D$. For $D=0$ there is no $E$ with $1\le E\le0$, and $C=0$ works.

Let $D\in\N$ and let $C$ be a constant for $D$. Let $C_{\mathrm{cl}}$ be the constant of
\cref{prop:classical} for $D$, and $C_{\mathrm{ct}}$ the constant of \cref{prop:contraction} for
$D+1$. Put
\[
C_A=C(1+C_{\mathrm{ct}})^C+C_{\mathrm{ct}}C,\quad C_K=(D+2)^{2^{D+1}},\quad
C_N=1+(C_AC_K+C_A+C_K),\quad C_B=C_{\mathrm{cl}}(1+C_N)^{C_{\mathrm{cl}}}+C_NC_{\mathrm{cl}},
\]
and $C^\ast=C+C_{\mathrm{ct}}+C_A+C_B+C_{\mathrm{cl}}$. We show that $\Struct(E,C^\ast)$ holds for every
$E$ with $1\le E\le D+1$. If $E\le D$, then $\Struct(E,C)$ holds and $C\le C^\ast$, so
\cref{lem:struct-mono} applies. Let $E=D+1$, and let $p,n,P,T,N$ be as in \cref{def:struct}; thus
$\deg P\le E$, $\cd hP(x)=\tcirc p(T(h))$ for all $h,x$, and $\Dec(\F_p^n,\nset E,T,N)$. Note $p\ge2$.

Case $E<p$. We apply \cref{prop:classical} for $D$ to $p$, $n$, $E=D+1$, $P$, $T$, $L_0=\emptyset$
and $N$. Hypotheses (a) and (b) hold, (c) is $\Dec(\ker\emptyset,\nset E,T,N)$, which follows from
$\Dec(\F_p^n,\nset E,T,N)$ by \cref{lem:decomp}(a), and (d) is vacuous, since a set
$A\subseteq\nset E$ has $\card A\le E<p$. We obtain $L,m,Q,z,\mathrm{Lo}$ with
$\card L\le0+\pB(C_{\mathrm{cl}},N)$, $m\le\pB(C_{\mathrm{cl}},N)$, every $Q_j$ valid with $\db(Q_j)=E$,
$\deg \mathrm{Lo}\le E\tm1$, and $P=\mathrm{Lo}+\sum_jz_jQ_j$ on $\ker L$. Since $C_{\mathrm{cl}}\le C^\ast$, these
witnesses satisfy $\Struct(E,C^\ast)$ by \cref{lem:bounds}.

Case $E\ge p$. Write $E=r+p$ with $r=E-p$; then $r+1\le D$. By \cref{lem:top-forms}(d), $T$ is
multilinear on $\nset{r+p}$ and symmetric on $\nset{r+p}$. Let $\kappa=\kappa_{p,r}$.

Step 1 (contraction). \Cref{prop:contraction} for $D+1$, applied to $p$, $r$ (with
$r+p=D+1$), $V=\F_p^n$, $T$, $L=\emptyset$ and $N$, where $\Dec(\ker\emptyset,\nset{r+p},T,N)$ holds by
\cref{lem:decomp}(a), gives a finite set $L_1$ of linear forms with $\card{L_1}\le\pB(C_{\mathrm{ct}},N)$
and $\Dec(\ker L_1,\nset{r+1},h\mapsto T(h\circ\kappa),\pB(C_{\mathrm{ct}},N))$. By
\cref{lem:projection} there is a linear map $\pi_1\colon\F_p^n\to\F_p^n$ with $\ell(\pi_1x)=0$ for
$\ell\in L_1$, that is $\pi_1x\in\ker L_1$, for every $x$, and $\pi_1x=x$ for $x\in\ker L_1$.

Step 2 (multiplication by $p$). Define $P_1\colon\F_p^n\to\T$ and
$T_1\colon(\F_p^n)^{r+1}\to\F_p$ by
\[
P_1(x)=p\,P(\pi_1x),\qquad T_1(h)=-T\bigl((\pi_1\circ h)\circ\kappa\bigr).
\]
By \cref{lem:mult-p}(c), $\deg(pP)\le(r+p)\tm(p-1)=r+1$, and by \cref{lem:differences}(e) the
composition with $\pi_1$ gives $\deg P_1\le r+1$. Let $h\in(\F_p^n)^{r+1}$ and $x\in\F_p^n$. By
\cref{lem:differences}(b), $\cd hP_1(x)=\cd{\pi_1\circ h}(pP)(\pi_1x)$. Write
$\pi_1\circ h=(\pi_1h_0,w)$ with $w=(\pi_1h_1,\dots,\pi_1h_r)$. By \cref{lem:mult-p}(d), applied to
$P$ with $\deg P\le r+p$,
\[
\cd{\pi_1\circ h}(pP)(\pi_1x)=-\cd uP(\pi_1x),
\]
where $u\in(\F_p^n)^{p+r}$ consists of $\pi_1h_0$ repeated $p$ times followed by $w$. By
\cref{lem:differences}(c), $\cd uP=\cd{u\circ e}P$ for the bijection $e\colon\nset{r+p}\to\nset{p+r}$ of
\cref{lem:contraction-index}(d), and $u\circ e=(\pi_1\circ h)\circ\kappa$ by
\cref{lem:contraction-index}(d). Hence, by the hypothesis on $P$ and $\tcirc p(-a)=-\tcirc p(a)$
(\cref{lem:top-forms}(b)),
\[
\cd hP_1(x)=-\tcirc p\bigl(T((\pi_1\circ h)\circ\kappa)\bigr)=\tcirc p(T_1(h)).
\]
From Step 1, \cref{lem:decomp}(b) applied with $\pi_1$, which maps $\F_p^n$ into $\ker L_1$, gives
$\Dec(\F_p^n,\nset{r+1},h\mapsto T((\pi_1\circ h)\circ\kappa),\pB(C_{\mathrm{ct}},N))$, and
\cref{lem:decomp}(a) (multiplication by $-1$ and pointwise equality) gives
$\Dec(\F_p^n,\nset{r+1},T_1,\pB(C_{\mathrm{ct}},N))$.

Step 3 (induction hypothesis). Since $1\le r+1\le D$, $\Struct(r+1,C)$ applied to $p$, $n$,
$P_1$, $T_1$ and $N'=\pB(C_{\mathrm{ct}},N)$ gives a finite set $L_2$, a number $m_2$, binomial terms
$Q^{(2)}_0,\dots,Q^{(2)}_{m_2-1}$, integers $z^{(2)}_j$ and a map $\mathrm{Lo}_2$ with $\card{L_2}\le\pB(C,N')$,
$m_2\le\pB(C,N')$, every $Q^{(2)}_j$ valid with $\db(Q^{(2)}_j)=r+1$, $\deg \mathrm{Lo}_2\le r$, and
\[
P_1(y)=\mathrm{Lo}_2(y)+\sum_{j\in\nset{m_2}}z^{(2)}_jQ^{(2)}_j(y)\qquad\text{for every }y\in\ker L_2.
\]
By \cref{lem:bounds}, $\pB(C,\pB(C_{\mathrm{ct}},N))\le\pB(C_A,N)$.

Step 4 (division by $p$). For $j\in\nset{m_2}$ write $Q^{(2)}_j=(M_j,R_j,s_j,\mu_j,e_j)$. By
\cref{lem:binomial-terms}(a), $Q^{(2)}_j/p$ is valid and $\db(Q^{(2)}_j/p)=r+1+(p-1)=r+p$. Define
$P_2\colon\F_p^n\to\T$ and $T_2\colon(\F_p^n)^{r+p}\to\F_p$ by
\[
P_2(x)=P(x)-\sum_{j\in\nset{m_2}}z^{(2)}_j\,(Q^{(2)}_j/p)(x),\qquad
T_2(h)=T(h)-\sum_{j\in\nset{m_2}}(z^{(2)}_j\bmod p)\,\btop(R_j,s_j,\mu_j)(h).
\]
By \cref{lem:binomial-terms}(b), $\deg(Q^{(2)}_j/p)\le r+p$,
and \cref{lem:differences}(e) gives $\deg P_2\le r+p$. For $h\in(\F_p^n)^{r+p}$ and $x$, the additivity
and $\Z$-linearity of iterated differences (\cref{lem:differences}(a), (b)) give
\[
\cd hP_2(x)=\cd hP(x)-\sum_jz^{(2)}_j\,\cd h(Q^{(2)}_j/p)(x)
=\tcirc p(T(h))-\sum_jz^{(2)}_j\,\tcirc p\bigl(\btop(R_j,s_j,\mu_j)(h)\bigr)=\tcirc p(T_2(h)),
\]
by \cref{lem:binomial-terms}(c) for $Q^{(2)}_j/p$ (whose data $R_j,s_j,\mu_j$ are those of $Q^{(2)}_j$) and
the identities $\tcirc p((z\bmod p)a)=z\,\tcirc p(a)$, $\tcirc p(\sum_ja_j)=\sum_j\tcirc p(a_j)$ and
$\tcirc p(a-b)=\tcirc p(a)-\tcirc p(b)$ of \cref{lem:top-forms}(b). Since $(r+p+1)^{2^{r+p}}=C_K$,
\cref{lem:binomial-terms}(e) gives $\Dec(\F_p^n,\nset{r+p},\btop(R_j,s_j,\mu_j),C_K)$ for every $j$, and by
\cref{lem:decomp}(a) (multiplication by $-(z^{(2)}_j\bmod p)$, the sum over $j\in\nset{m_2}$, the sum with
$\Dec(\F_p^n,\nset{r+p},T,N)$ and pointwise equality)
\[
\Dec(\F_p^n,\nset{r+p},T_2,N+m_2C_K).
\]

Step 5 (classicality of $T_2$). We show: if $h\in(\ker(L_1\cup L_2))^{r+p}$ and
$A\subseteq\nset{r+p}$ satisfy $\card A=p$ and $h_i=h_j$ for all $i,j\in A$, then $T_2(h)=0$. By
\cref{lem:top-forms}(d), $T_2$ is symmetric on $\nset{r+p}$. Let $P_0=\{i\in\nset{r+p}:i<p\}$; then
$\card{P_0}=p$. Since $\card{P_0}=\card A$ and $\card{\nset{r+p}\setminus P_0}=\card{\nset{r+p}\setminus A}$,
there are bijections $P_0\to A$ and $\nset{r+p}\setminus P_0\to\nset{r+p}\setminus A$, and together they
form a permutation $\sigma$ of $\nset{r+p}$ with $\sigma(i)\in A$ for every $i\in P_0$. By symmetry,
$T_2(h\circ\sigma)=T_2(h)$. For each $j\in\nset{r+1}$ choose $c_j\in\nset{r+p}$ with $\kappa(c_j)=j$
(\cref{lem:contraction-index}(c)), and put $h''_j=h_{\sigma(c_j)}$. Then $h\circ\sigma=h''\circ\kappa$.
Indeed, let $i\in\nset{r+p}$. If $i<p$, then $\kappa(c_{\kappa(i)})=\kappa(i)=0$, so $c_{\kappa(i)}<p$ by
\cref{lem:contraction-index}(a); hence $\sigma(i)$ and $\sigma(c_{\kappa(i)})$ lie in $A$, and
$h_{\sigma(i)}=h_{\sigma(c_{\kappa(i)})}$. If $i\ge p$, then $c_{\kappa(i)}=i$ by
\cref{lem:contraction-index}(b). Every $h''_j$ lies in $\ker(L_1\cup L_2)$.

Next, $p\,P_2(y)=\mathrm{Lo}_2(y)$ for every $y\in\ker(L_1\cup L_2)$. Indeed, $y\in\ker L_1$ and $y\in\ker L_2$ by
\cref{lem:kernels}. Since $\pi_1y=y$, $p\,P(y)=p\,P(\pi_1y)=P_1(y)$, and by the identity of Step 3 and
$p\cdot(Q/p)(y)=Q(y)$ (\cref{lem:binomial-terms}(a)),
\[
p\,P_2(y)=p\,P(y)-\sum_jz^{(2)}_j\,p\,(Q^{(2)}_j/p)(y)=\mathrm{Lo}_2(y)+\sum_jz^{(2)}_jQ^{(2)}_j(y)-\sum_jz^{(2)}_jQ^{(2)}_j(y)
=\mathrm{Lo}_2(y).
\]
For every $S\subseteq\nset{r+1}$ the point $0+\sum_{i\in S}h''_i$ lies in $\ker(L_1\cup L_2)$, by linearity
of the forms in $L_1\cup L_2$. By \cref{lem:differences}(c), the iterated differences of $y\mapsto
p\,P_2(y)$ and of $\mathrm{Lo}_2$ along $h''$ at $0$ coincide, and as $h''\in(\F_p^n)^{r+1}$ and $\deg \mathrm{Lo}_2\le r$,
\[
\cd{h''}(pP_2)(0)=\cd{h''}\mathrm{Lo}_2(0)=0.
\]
On the other hand, by the formula for $\cd hP_2$ in Step 4, \cref{lem:contraction-index}(d) and
\cref{lem:differences}(c),
$\tcirc p(T_2(h''\circ\kappa))=\cd{h''\circ\kappa}P_2(0)=\cd{u''}P_2(0)$, where $u''$ consists of $h''_0$
repeated $p$ times followed by $h''_1,\dots,h''_r$, and by \cref{lem:mult-p}(d) applied to $P_2$ with
$\deg P_2\le r+p$, $\cd{u''}P_2(0)=-\cd{h''}(pP_2)(0)$. Hence
\[
\tcirc p(T_2(h))=\tcirc p(T_2(h\circ\sigma))=\tcirc p(T_2(h''\circ\kappa))=-\cd{h''}(pP_2)(0)=0,
\]
and $T_2(h)=0$, since $\tcirc p(a)=0$ only for $a=0$ (\cref{lem:top-forms}(b)).

Step 6 (the classical case). We apply \cref{prop:classical} for $D$ to $p$, $n$, $E=r+p=D+1$,
$P_2$, $T_2$, $L_0=L_1\cup L_2$ and $N+m_2C_K$. Hypotheses (a) and (b) are Step 4, (c) follows from Step 4
by \cref{lem:decomp}(a), and (d) is Step 5. We obtain a finite set $L_3\supseteq L_1\cup L_2$, a number
$m_3$, binomial terms $Q^{(3)}_j$, integers $z^{(3)}_j$ and a map $\mathrm{Lo}_3$ with
$\card{L_3}\le\card{L_1\cup L_2}+\pB(C_{\mathrm{cl}},N+m_2C_K)$, $m_3\le\pB(C_{\mathrm{cl}},N+m_2C_K)$, every
$Q^{(3)}_j$ valid with $\db(Q^{(3)}_j)=r+p$, $\deg \mathrm{Lo}_3\le(r+p)\tm1$, and
$P_2(x)=\mathrm{Lo}_3(x)+\sum_{j\in\nset{m_3}}z^{(3)}_jQ^{(3)}_j(x)$ for every $x\in\ker L_3$.

Step 7 (output and bounds). We take $L=L_3$, the $m_2+m_3$ binomial terms
$Q^{(2)}_0/p,\dots,Q^{(2)}_{m_2-1}/p,Q^{(3)}_0,\dots,Q^{(3)}_{m_3-1}$ with the integers
$z^{(2)}_0,\dots,z^{(2)}_{m_2-1},z^{(3)}_0,\dots,z^{(3)}_{m_3-1}$, and $\mathrm{Lo}=\mathrm{Lo}_3$. Every binomial term is
valid with degree bound $r+p=E$ (Steps 4 and 6), and $\deg \mathrm{Lo}_3\le E\tm1$. For $x\in\ker L_3$,
\[
P(x)=P_2(x)+\sum_jz^{(2)}_j(Q^{(2)}_j/p)(x)=\mathrm{Lo}_3(x)+\sum_jz^{(3)}_jQ^{(3)}_j(x)+\sum_jz^{(2)}_j(Q^{(2)}_j/p)(x).
\]
It remains to bound $\card{L_3}$ and $m_2+m_3$, by \cref{lem:bounds}. First, $N\le1+N=\pB(1,N)$,
$m_2\le\pB(C_A,N)$ and $C_K\le\pB(C_K,N)$, so $m_2C_K\le\pB(C_AC_K+C_A+C_K,N)$ and $N+m_2C_K\le\pB(C_N,N)$. Hence
\[
\pB(C_{\mathrm{cl}},N+m_2C_K)\le\pB(C_{\mathrm{cl}},\pB(C_N,N))\le\pB(C_B,N).
\]
Then $\card{L_3}\le\card{L_1}+\card{L_2}+\pB(C_B,N)\le\pB(C_{\mathrm{ct}}+C_A+C_B,N)\le\pB(C^\ast,N)$, and
$m_2+m_3\le\pB(C_A+C_B,N)\le\pB(C^\ast,N)$. This proves $\Struct(E,C^\ast)$.
\end{proof}

\subsection{From the structure theorem to a bounded number of polynomials of lower degree}\label{sec:lower-degree}

The representation of \cref{def:struct} holds only on the kernel of $L$. To pass to all of $\F_p^n$ we
expand a polynomial along a complement of the kernel by the multivariate Newton formula, which
involves the following iterated differences in the directions of a tuple.

\begin{definition}[iterated differences along a tuple]\label{def:iterated-diff}
Let $V$ and $G$ be abelian groups, $m\in\N$, $u\in V^m$, $b\in\N^m$ and $f\colon V\to G$. The map
$\cd u^{b}f\colon V\to G$ is defined by recursion on $m$: for $m=0$ it is $f$, and for $m\ge1$ it is
$\cd{u'}^{b'}\bigl(\cd{u_0}^{b_0}f\bigr)$, where $u'=(u_1,\dots,u_{m-1})$ and $b'=(b_1,\dots,b_{m-1})$.
Thus $\cd u^{b}f=\cd{u_{m-1}}^{b_{m-1}}\cdots\cd{u_0}^{b_0}f$.
\end{definition}

\begin{lemma}\label{lem:iterated-diff}
Let $V$ and $G$ be abelian groups, $m\in\N$ and $u\in V^m$.
\begin{enumerate}[label=(\alph*)]
\item For every $b\in\N^m$, $\cd u^{b}0=0$ for the zero map $0\colon V\to G$; and $\cd u^{0}f=f$ for
every $f\colon V\to G$, where $0\in\N^m$ is the zero tuple.
\item Let $E\in\N$ and $f\colon V\to G$ with $\deg f\le E$, and let $b\in\N^m$. If
$E<\sum_{i\in\nset m}b_i$, then $\cd u^{b}f(y)=0$ for every $y\in V$; and
$\deg\cd u^{b}f\le E\tm\sum_{i\in\nset m}b_i$.
\item For every $f\colon V\to G$, $a\in\N^m$ and $y\in V$,
\[
f\Bigl(y+\sum_{i\in\nset m}a_iu_i\Bigr)=\sum_{b}\Bigl(\prod_{i\in\nset m}\binom{a_i}{b_i}\Bigr)\cd u^{b}f(y),
\]
where $b$ runs over the $b\in\N^m$ with $b_i\le a_i$ for every $i$, and $a_iu_i$ and the products with
the binomial coefficients are multiples by natural numbers.
\item Let $p$ be a prime, $n\in\N$ and $\varphi\colon\F_p^n\to\T$ an additive map. Then $\deg\varphi\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction on $m$. For every $v$, $\cd v0=0$, so every iterate of $\cd v$ fixes $0$; and the
$0$-th iterate is the identity.

(b) The vanishing is proved by induction on $m$, for all $E$ and $f$. For $m=0$ the sum is $0$ and
there is nothing to prove. For $m\ge1$, $\sum_ib_i=b_0+\sum_{i\ge1}b_i$. If $E<b_0$, then
$\cd{u_0}^{b_0}f=0$ by \cref{lem:differences}(e), and (a) gives $\cd u^{b}f=\cd{u'}^{b'}0=0$. Otherwise
$\deg\cd{u_0}^{b_0}f\le E-b_0$ by \cref{lem:differences}(e), and $E-b_0<\sum_{i\ge1}b_i$, so the
induction hypothesis applies to $\cd{u_0}^{b_0}f$, $u'$ and $b'$. The degree bound is proved by the same
induction: $\deg\cd{u_0}^{b_0}f\le E\tm b_0$, and by the induction hypothesis
$\deg\cd{u'}^{b'}(\cd{u_0}^{b_0}f)\le(E\tm b_0)\tm\sum_{i\ge1}b_i=E\tm\sum_ib_i$.

(c) By induction on $m$. For $m=0$ both sides equal $f(y)$. For $m\ge1$ let
$z=y+\sum_{i\ge1}a_iu_i$, so that $y+\sum_ia_iu_i=z+a_0u_0$. Newton's formula
$g(z+nv)=\sum_{k=0}^{n}\binom nk\cd v^kg(z)$, valid for every map $g\colon V\to G$, $v\in V$ and
$n\in\N$, gives
\[
f\Bigl(y+\sum_ia_iu_i\Bigr)=\sum_{k=0}^{a_0}\binom{a_0}{k}\cd{u_0}^kf(z).
\]
The induction hypothesis for $\cd{u_0}^kf$, $u'$ and $a'=(a_1,\dots,a_{m-1})$ gives
$\cd{u_0}^kf(z)=\sum_{b'}\prod_{i\in\nset{m-1}}\binom{a_{i+1}}{b'_i}\cd{u'}^{b'}(\cd{u_0}^kf)(y)$. The pairs $(k,b')$
with $k\le a_0$ and $b'_i\le a_{i+1}$ for every $i\in\nset{m-1}$ correspond bijectively to the tuples $b=(k,b'_0,\dots,b'_{m-2})$ with
$b_i\le a_i$ for every $i$; under this correspondence
$\binom{a_0}{k}\prod_{i\in\nset{m-1}}\binom{a_{i+1}}{b'_i}=\prod_i\binom{a_i}{b_i}$ and
$\cd{u'}^{b'}(\cd{u_0}^kf)=\cd u^{b}f$ by \cref{def:iterated-diff}.

(d) Let $h\in(\F_p^n)^2$ and $x\in\F_p^n$. By \cref{lem:differences}(c),
$\cd h\varphi(x)=\cd{(h_1)}(\cd{h_0}\varphi)(x)$. Since $\varphi$ is additive,
$\cd{h_0}\varphi(y)=\varphi(y+h_0)-\varphi(y)=\varphi(h_0)$ is constant in $y$, and the iterated difference
of a constant along a nonempty set of directions vanishes (\cref{lem:differences}(a), (b)).
\end{proof}

\begin{proposition}\label{prop:function-of-structure}
Let $p$ be a prime, $n,E\in\N$ with $E\ge2$, $P\colon\F_p^n\to\T$ with $\deg P\le E$, $L$ a finite set
of linear forms on $\F_p^n$, $m_q\in\N$, $Q_0,\dots,Q_{m_q-1}$ binomial terms on $\F_p^n$,
$z\in\Z^{m_q}$ and $\mathrm{Lo}\colon\F_p^n\to\T$, such that $Q_j$ is valid with $\db(Q_j)=E$ for every
$j\in\nset{m_q}$, $\deg \mathrm{Lo}\le E\tm1$, and
\[
P(x)=\mathrm{Lo}(x)+\sum_{j\in\nset{m_q}}z_jQ_j(x)\qquad\text{for every }x\in\ker L.
\]
Then there are $m\in\N$, maps $F^0_0,\dots,F^0_{m-1}\colon\F_p^n\to\T$ and a map $F\colon\T^m\to\T$
such that $m\le\card L+(\card L+1)^E+1+m_qE$, $\deg F^0_i\le E\tm1$ for every $i\in\nset m$, and
\[
P(x)=F\bigl(F^0_0(x),\dots,F^0_{m-1}(x)\bigr)\qquad\text{for every }x\in\F_p^n.
\]
\end{proposition}

\begin{proof}
Step 1. By \cref{lem:projection} there are a linear map $\pi\colon\F_p^n\to\F_p^n$ and vectors
$u_\ell$ ($\ell\in L$) with $\ell(\pi x)=0$ for $\ell\in L$, so that $\pi x\in\ker L$, for every $x$,
$\pi x=x$ for $x\in\ker L$, and $x=\pi x+\sum_{\ell\in L}\ell(x)u_\ell$ for every $x$. Let $k=\card L$,
enumerate $L=\{\ell_0,\dots,\ell_{k-1}\}$, and put $u_t=u_{\ell_t}$, so that $u\in(\F_p^n)^k$.

Step 2. Let $\mathcal B$ be the set of $b\in\{0,\dots,E\}^k$ with $\sum_tb_t\le E$ and $b\ne0$.
By \cref{lem:count-bound}, applied to $\Lambda=\nset k$ with $D=E$ and with $E+1$ in place of $E$, the set of
$b\in\{0,\dots,E\}^k$ with $\sum_tb_t\le E$ has at most $(k+1)^E$ elements, so
$\card{\mathcal B}\le(k+1)^E$.

Step 3. For $j\in\nset{m_q}$ let $M_j$ be the number of factors of $Q_j$. By
\cref{prop:lower-factors} there are maps $G_{j,0},\dots,G_{j,M_j-1}\colon\F_p^n\to\T$ with
$\deg G_{j,i}\le\db(Q_j)\tm1=E\tm1$ such that $Q_j(x)=Q_j(x')$ whenever $G_{j,i}(x)=G_{j,i}(x')$ for every
$i\in\nset{M_j}$.

Step 4. Let $I$ be the disjoint union of $\nset k$, $\mathcal B$, a one-point set $\{\ast\}$ and
the set of pairs $(j,i)$ with $j\in\nset{m_q}$ and $i\in\nset{M_j}$. For $\alpha\in I$ define
$\mathrm{in}_\alpha\colon\F_p^n\to\T$ by
\[
\mathrm{in}_t(x)=\tcirc p(\ell_t(x)),\quad \mathrm{in}_b(x)=\cd u^{b}P(\pi x),\quad
\mathrm{in}_\ast(x)=\mathrm{Lo}(\pi x),\quad \mathrm{in}_{(j,i)}(x)=G_{j,i}(\pi x).
\]
Every $\mathrm{in}_\alpha$ has degree at most $E\tm1$. The map $\tcirc p\circ\ell_t$ is additive
(\cref{lem:top-forms}(b)), so it has degree at most $1$ by \cref{lem:iterated-diff}(d), hence at most
$E-1$ by \cref{lem:differences}(e), as $E\ge2$. For $b\in\mathcal B$ we have $\sum_tb_t\ge1$ since $b\ne0$,
so $\deg\cd u^{b}P\le E\tm\sum_tb_t\le E-1$ by \cref{lem:iterated-diff}(b), and composition with $\pi$
preserves the bound (\cref{lem:differences}(e)); the same composition rule applies to $\mathrm{Lo}$ and to the
$G_{j,i}$.

Step 5. We claim that $P(x)=P(x')$ whenever $\mathrm{in}_\alpha(x)=\mathrm{in}_\alpha(x')$ for every
$\alpha\in I$. First, $\ell_t(x)=\ell_t(x')$ for every $t$, by injectivity of $\tcirc p$
(\cref{lem:top-forms}(b)). For every $y\in\F_p^n$ and $t$, $\ell_t(y)u_t=\val(\ell_t(y))\,u_t$, where on the
right $\val(\ell_t(y))\in\N$ acts as a natural multiple, so $y=\pi y+\sum_t\val(\ell_t(y))\,u_t$. By
\cref{lem:iterated-diff}(c) applied at the point $\pi y$ with $a_t=\val(\ell_t(y))$,
\[
P(y)=\sum_{b}\Bigl(\prod_{t\in\nset k}\binom{\val(\ell_t(y))}{b_t}\Bigr)\cd u^{b}P(\pi y),
\]
where $b$ runs over the $b\in\N^k$ with $b_t\le\val(\ell_t(y))$. For $y=x$ and $y=x'$ the index sets and
the coefficients coincide, since $\ell_t(x)=\ell_t(x')$, and we compare the terms for each $b$. If
$\sum_tb_t>E$, both $\cd u^{b}P(\pi x)$ and $\cd u^{b}P(\pi x')$ vanish by \cref{lem:iterated-diff}(b). If
$b=0$, then $\cd u^{0}P=P$ by \cref{lem:iterated-diff}(a), and since $\pi x,\pi x'\in\ker L$,
\[
P(\pi x)=\mathrm{Lo}(\pi x)+\sum_jz_jQ_j(\pi x),\qquad P(\pi x')=\mathrm{Lo}(\pi x')+\sum_jz_jQ_j(\pi x');
\]
here $\mathrm{Lo}(\pi x)=\mathrm{Lo}(\pi x')$ is $\mathrm{in}_\ast(x)=\mathrm{in}_\ast(x')$, and $Q_j(\pi x)=Q_j(\pi x')$ by Step 3,
because $G_{j,i}(\pi x)=G_{j,i}(\pi x')$ for every $i$. Otherwise $b\ne0$ and $\sum_tb_t\le E$, so every
$b_t\le E$ and $b\in\mathcal B$, and $\cd u^{b}P(\pi x)=\cd u^{b}P(\pi x')$ is
$\mathrm{in}_b(x)=\mathrm{in}_b(x')$. Hence $P(x)=P(x')$.

Step 6. Let $m=\card I$, fix a bijection $\epsilon\colon\nset m\to I$, and put
$F^0_i=\mathrm{in}_{\epsilon(i)}$. For $w\in\T^m$ let $F(w)=P(x_w)$ for an element $x_w$ chosen among the
$x$ with $\mathrm{in}_{\epsilon(i)}(x)=w_i$ for every $i$, if there is such an $x$, and $F(w)=0$
otherwise. For every $x$, the tuple $w=(F^0_i(x))_i$ admits such an element, and $x_w$ has the same
inputs as $x$, so $F(w)=P(x_w)=P(x)$ by Step 5. The degrees were bounded in Step 4. Finally, by
\cref{lem:binomial-terms}(d), $M_j\le\db(Q_j)=E$, so $\sum_jM_j\le m_qE$ and
\[
m=k+\card{\mathcal B}+1+\sum_{j\in\nset{m_q}}M_j\le\card L+(\card L+1)^E+1+m_qE.\qedhere
\]
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:polynomial}}{Theorem 1.2}}\label{sec:proof-B}

\begin{proof}[Proof of \cref{thm:polynomial}]
Let $d\in\N$.

Case $d=0$. We take $C=0$. Let $p,n,R,P,T$ be as in \cref{thm:polynomial}. By
\cref{lem:decomp}(c), $\Dec(\F_p^n,\nset1,T,R)$ holds, with terms $t_a$, $a\in\iota$, each valid on
$\nset1$ and with at least two blocks. A partition of $\nset1$ has at most $\card{\nset1}=1$ blocks
(\cref{lem:weight}(a)), so $\iota$ is empty and $T(h)=0$ for every $h\in(\F_p^n)^1$. Let $x\in\F_p^n$. By
\cref{lem:differences}(c) and (a), the iterated difference of $P$ along the tuple $(x)$ at $0$ is
$\cd xP(0)=P(0+x)-P(0)$, and by hypothesis it equals $\tcirc p(T((x)))=\tcirc p(0)=0$. Hence $P(x)=P(0)$
for every $x$, and $m=0$, the empty family of polynomials and the constant map $F$ with value $P(0)$
satisfy the conclusion, with $m=0\le0\cdot(1+R)^0$.

Case $d\ge1$. Let $C_s$ be the constant of \cref{thm:structure} for $D=d+1$, so that
$\Struct(d+1,C_s)$ holds. Put
\[
C_2=(d+2)(1+C_s)^{d+2}+C_s(d+2),\qquad C_4=C_s(d+1)+C_s+(d+1),\qquad C=C_s+C_2+1+C_4.
\]
Let $p,n,R,P,T$ be as in \cref{thm:polynomial}: $p$ is prime, $\deg P\le d+1$, $T$ has partition rank
at most $R$, and $\cd hP(x)=\tcirc p(T(h))$ for all $h\in(\F_p^n)^{d+1}$ and $x$. By \cref{lem:decomp}(c),
$\Dec(\F_p^n,\nset{d+1},T,R)$. Then $\Struct(d+1,C_s)$ gives a finite set $L$ of linear forms, $m_q\in\N$,
binomial terms $Q_0,\dots,Q_{m_q-1}$, integers $z_j$ and a map $\mathrm{Lo}\colon\F_p^n\to\T$ with $\card L\le\pB(C_s,R)$,
$m_q\le\pB(C_s,R)$, every $Q_j$ valid with $\db(Q_j)=d+1$, $\deg \mathrm{Lo}\le d$, and $P=\mathrm{Lo}+\sum_jz_jQ_j$ on
$\ker L$. \Cref{prop:function-of-structure} with $E=d+1\ge2$ gives $m$, maps $F^0_i$ with
$\deg F^0_i\le(d+1)\tm1=d$ and $F\colon\T^m\to\T$ with $P(x)=F(F^0_0(x),\dots,F^0_{m-1}(x))$ for every
$x$, and $m\le\card L+(\card L+1)^{d+1}+1+m_q(d+1)$; the maps $F^0_0,\dots,F^0_{m-1}$ are the maps of the conclusion of \cref{thm:polynomial}. By \cref{lem:bounds},
\[
(\card L+1)^{d+1}=(1+\card L)^{d+1}\le\pB(d+2,\card L)\le\pB(C_2,R),
\]
$1\le\pB(1,R)$, and $m_q(d+1)\le\pB(C_4,R)$, since $d+1\le\pB(d+1,R)$. Adding the four bounds,
$m\le\pB(C_s+C_2+1+C_4,R)=C(1+R)^C$.
\end{proof}

\section{Linear bounds in order four}\label{sec:linear}

This section proves \cref{thm:quartic-forms} in
\cref{sec:flattening,sec:elimination,sec:symmetric-flattening,sec:proof-quartic-forms} and
\cref{thm:quartic-polynomial} in
\cref{sec:diagonals,sec:quartics,sec:proof-quartic-polynomial}. From the preceding sections it uses
only the definitions of \cref{sec:defs-main} and \cref{def:mixeddiff}, \cref{lem:differences} and \cref{lem:top-forms}(b); in
particular it does not use \cref{thm:symmetric,thm:polynomial}.

Throughout \cref{sec:flattening,sec:elimination,sec:symmetric-flattening,sec:proof-quartic-forms},
$K$ is a field and $V$ a vector space over $K$ of arbitrary dimension, and $V^*$ is its algebraic
dual, the vector space of linear forms $V\to K$. A \emph{bilinear form} is a $K$-bilinear map
$V\times V\to K$; it is not assumed to be symmetric. For a bilinear form $F$, the bilinear form
$F^\top$ is given by $F^\top(x,y)=F(y,x)$. For elements $x,y,z,w$ of a set, $(x,y,z,w)$ is the
tuple of length $4$ with the entries $x,y,z,w$ at the positions $0,1,2,3$, and for a map $X$ on
$V^4$ we write $X(x,y,z,w)$ for its value at this tuple. A subspace is a $K$-linear subspace of
$V$, and for a subspace $W$ and $h\in V^4$, $h\in W^4$ means $h_i\in W$ for every $i\in\nset4$, as
in \cref{sec:conventions}.

\subsection{Common kernels, pairings and flattening rank}\label{sec:flattening}

\begin{definition}[common kernels]\label{def:common-kernel}
Let $s\in\N$ and $\psi=(\psi_0,\dots,\psi_{s-1})\in(V^*)^s$. The \emph{common kernel} of $\psi$ is
the subspace
\[
\ker\psi=\bigcap_{t\in\nset s}\ker\psi_t
\]
of $V$. For $s=0$ it is $V$.
\end{definition}

The bounds of this section count the length $s$ of a tuple.

\begin{definition}[pairings]\label{def:pairings}
The \emph{pairing permutations} $\omega_0,\omega_1,\omega_2$ of $\nset4$ and the maps
$\omega_0^{-1},\omega_1^{-1},\omega_2^{-1}\colon\nset4\to\nset4$ are given by their values at
$0,1,2,3$:
\begin{gather*}
\omega_0=(0,1,2,3),\quad\omega_1=(0,2,1,3),\quad\omega_2=(0,3,1,2),\\
\omega_0^{-1}=(0,1,2,3),\quad\omega_1^{-1}=(0,2,1,3),\quad\omega_2^{-1}=(0,2,3,1).
\end{gather*}
Let $\Gamma$ be a finite set and let $F_\gamma$ and $G_\gamma$ be bilinear forms for
$\gamma\in\Gamma$. For $k\in\nset3$ and $h\in V^4$, the \emph{pairing sum} is
\[
\ps_k(F,G)(h)=\sum_{\gamma\in\Gamma}F_\gamma\bigl(h_{\omega_k(0)},h_{\omega_k(1)}\bigr)\,
G_\gamma\bigl(h_{\omega_k(2)},h_{\omega_k(3)}\bigr).
\]
\end{definition}

The pairing $k$ splits $\nset4$ into the pairs $\{\omega_k(0),\omega_k(1)\}$ and
$\{\omega_k(2),\omega_k(3)\}$, that is $\{0,1\},\{2,3\}$ for $k=0$, $\{0,2\},\{1,3\}$ for $k=1$ and
$\{0,3\},\{1,2\}$ for $k=2$. By \cref{lem:positions}(a), $\omega_k^{-1}(\omega_k(m))=m$ for every
$m\in\nset4$, which explains the notation, and \cref{lem:positions}(e) writes the three pairing sums
out.

\begin{definition}[flattening rank]\label{def:flattening-rank}
Let $W$ be a subspace, $k\in\nset3$, $X\colon V^4\to K$ a map and $n\in\N$. Then $X$ has
\emph{flattening rank at most $n$ along the pairing $k$ on $W$}, written $\fr^W_k(X)\le n$, if
there are a finite set $\Gamma$ with $\card\Gamma\le n$ and bilinear forms $F_\gamma$ and
$G_\gamma$ for $\gamma\in\Gamma$ such that $X(h)=\ps_k(F,G)(h)$ for every $h\in W^4$.
\end{definition}

The forms $F_\gamma$ and $G_\gamma$ in \cref{def:flattening-rank} are defined on all of $V$; only the
identity is required on $W^4$. A family $(\Gamma,F,G)$ as in \cref{def:flattening-rank} is called a
\emph{representation} of $X$ along the pairing $k$ on $W$. For maps $X,Y\colon V^4\to K$ we write
$X+Y$, $-X$ and $X-Y$ for the pointwise sum, negative and difference.

\begin{lemma}\label{lem:flattening-calculus}
Let $W$ and $W'$ be subspaces, $k,k'\in\nset3$, $X,Y\colon V^4\to K$ maps and $n,n'\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $\fr^W_k(X)\le n$ and $n\le n'$, then $\fr^W_k(X)\le n'$.
\item If $\fr^W_k(X)\le n$ and $W'\subseteq W$, then $\fr^{W'}_k(X)\le n$.
\item If $\fr^W_k(X)\le n$ and $\fr^W_k(Y)\le n'$, then $\fr^W_k(X+Y)\le n+n'$,
$\fr^W_k(-X)\le n$ and $\fr^W_k(X-Y)\le n+n'$.
\item Let $\tau\colon\nset4\to\nset4$ be a map such that for all bilinear forms $F$ and $G$ there are
bilinear forms $F'$ and $G'$ with
\[
F\bigl(h_{\tau(\omega_k(0))},h_{\tau(\omega_k(1))}\bigr)\,G\bigl(h_{\tau(\omega_k(2))},h_{\tau(\omega_k(3))}\bigr)
=F'\bigl(h_{\omega_{k'}(0)},h_{\omega_{k'}(1)}\bigr)\,G'\bigl(h_{\omega_{k'}(2)},h_{\omega_{k'}(3)}\bigr)
\]
for every $h\in V^4$. If $\fr^W_k(X)\le n$, then the map $h\mapsto X(h\circ\tau)$ has flattening
rank at most $n$ along the pairing $k'$ on $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A representation with $\card\Gamma\le n$ has $\card\Gamma\le n'$. (b) A representation of $X$
on $W$ is one on $W'$, since $W'^4\subseteq W^4$.

(c) Let $(\Gamma,F,G)$ represent $X$ and $(\Gamma',F',G')$ represent $Y$ along the pairing $k$ on
$W$. On the disjoint union $\Gamma\sqcup\Gamma'$, which has $\card\Gamma+\card{\Gamma'}\le n+n'$
elements, take the forms $F_\gamma,G_\gamma$ at $\gamma\in\Gamma$ and $F'_\gamma,G'_\gamma$ at
$\gamma\in\Gamma'$; the pairing sum of this family is $X(h)+Y(h)$ for $h\in W^4$, since a sum over
a disjoint union is the sum of the two sums. The family $(\Gamma,-F,G)$ represents $-X$. Finally
$X-Y=X+(-Y)$, and the two statements just proved give $\fr^W_k(X-Y)\le n+n'$.

(d) Let $(\Gamma,F,G)$ represent $X$ along the pairing $k$ on $W$, and choose for every
$\gamma\in\Gamma$ forms $F'_\gamma,G'_\gamma$ as in the hypothesis for the pair
$(F_\gamma,G_\gamma)$. Let $h\in W^4$. Then $h\circ\tau\in W^4$ and $(h\circ\tau)_i=h_{\tau(i)}$, so
\[
X(h\circ\tau)=\sum_{\gamma\in\Gamma}F_\gamma\bigl(h_{\tau(\omega_k(0))},h_{\tau(\omega_k(1))}\bigr)\,
G_\gamma\bigl(h_{\tau(\omega_k(2))},h_{\tau(\omega_k(3))}\bigr)=\ps_{k'}(F',G')(h),
\]
the last equality term by term by the choice of $F'_\gamma,G'_\gamma$. Hence $(\Gamma,F',G')$
represents $h\mapsto X(h\circ\tau)$ along the pairing $k'$ on $W$.
\end{proof}

In every application of (d) below the pair $(F',G')$ is one of $(F,G)$, $(F^\top,G)$,
$(F,G^\top)$, $(G,F)$, $(G^\top,F)$, and the hypothesis is checked by computing the positions
$\tau(\omega_k(0)),\dots,\tau(\omega_k(3))$.

The next lemma describes the summands of a partition rank decomposition of a $4$-linear form
(\cref{def:prank} with $d=4$): a summand whose block has one or three elements vanishes on the
tuples on which one linear form vanishes, and a summand whose block has two elements is a product
of two bilinear forms along one of the three pairings.

\begin{lemma}\label{lem:summands}
Let $S\subseteq\nset4$, let $a$ be a multilinear form on $V^S$ and $b$ a multilinear form on
$V^{\nset4\setminus S}$.
\begin{enumerate}[label=(\alph*)]
\item If $s_1,s_2\in\nset4$, $s_1\ne s_2$ and $S=\{s_1,s_2\}$, then there is a bilinear form $F$
with $a(\res hS)=F(h_{s_1},h_{s_2})$ for every $h\in V^4$.
\item If $\card S=2$, then $S$ is one of $\{0,1\}$, $\{0,2\}$, $\{0,3\}$, $\{1,2\}$, $\{1,3\}$,
$\{2,3\}$.
\item Let $s_1,s_2,s_3,s_4\in\nset4$ with $s_1\ne s_2$ and $s_3\ne s_4$, and assume that
$S=\{s_1,s_2\}$ and $\nset4\setminus S=\{s_3,s_4\}$, or that $S=\{s_3,s_4\}$ and
$\nset4\setminus S=\{s_1,s_2\}$. Then there are bilinear forms $F$ and $G$ with
\[
a(\res hS)\,b(\res h{\nset4\setminus S})=F(h_{s_1},h_{s_2})\,G(h_{s_3},h_{s_4})
\qquad\text{for every }h\in V^4.
\]
\item If $\card S=2$, then there are $k\in\nset3$ and bilinear forms $F$ and $G$ with
\[
a(\res hS)\,b(\res h{\nset4\setminus S})=F\bigl(h_{\omega_k(0)},h_{\omega_k(1)}\bigr)\,
G\bigl(h_{\omega_k(2)},h_{\omega_k(3)}\bigr)\qquad\text{for every }h\in V^4.
\]
\item If $\card S=1$, then there are $i\in\nset4$ and $\psi\in V^*$ with $a(\res hS)=\psi(h_i)$ for
every $h\in V^4$.
\item If $S\ne\emptyset$, $\nset4\setminus S\ne\emptyset$ and $\card S\ne2$, then there are
$i\in\nset4$ and $\psi\in V^*$ such that $a(\res hS)\,b(\res h{\nset4\setminus S})=0$ for every
$h\in V^4$ with $\psi(h_i)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $v,w\in V$ let $e(v,w)\in V^S$ be the tuple with $e(v,w)_{s_1}=v$ and $e(v,w)_{s_2}=w$,
and put $F(v,w)=a(e(v,w))$. The tuple $e(v,w)$ is the tuple with all entries $w$ updated at $s_1$
to $v$, so $F$ is linear in $v$ by the multilinearity of $a$; since every element of $S$ other than
$s_1$ is $s_2$, it is also the tuple with all entries $v$ updated at $s_2$ to $w$, so $F$ is linear
in $w$. Thus $F$ is a bilinear form. For $h\in V^4$ the restriction $\res hS$ has the entry
$h_{s_1}$ at $s_1$ and $h_{s_2}$ at $s_2$, so $\res hS=e(h_{s_1},h_{s_2})$ and
$a(\res hS)=F(h_{s_1},h_{s_2})$.

(b) A set with two elements is $S=\{x,y\}$ with $x,y\in\nset4$ and $x\ne y$, and each of the twelve
ordered pairs $(x,y)$ gives one of the six sets.

(c) In the first case apply (a) to $a$ with $(s_1,s_2)$, which gives $F$, and to $b$ with
$(s_3,s_4)$, which gives $G$. In the second case (a) applied to $a$ with $(s_3,s_4)$ gives $G$ and
applied to $b$ with $(s_1,s_2)$ gives $F$, and the two factors of the product are exchanged.

(d) By (b), $S$ is one of the six sets. If $S\in\{\{0,1\},\{2,3\}\}$, take $k=0$ and apply (c) with
$(s_1,s_2,s_3,s_4)=(0,1,2,3)=\omega_0$; if $S\in\{\{0,2\},\{1,3\}\}$, take $k=1$ and apply (c) with
$(s_1,s_2,s_3,s_4)=(0,2,1,3)=\omega_1$; if $S\in\{\{0,3\},\{1,2\}\}$, take $k=2$ and apply (c) with
$(s_1,s_2,s_3,s_4)=(0,3,1,2)=\omega_2$. In each case one of the two alternatives of (c) holds.

(e) We have $S=\{i\}$ for some $i\in\nset4$. Let $\psi(v)=a(e_v)$, where $e_v\in V^S$ is the tuple
with the entry $v$; then $\psi$ is linear by the multilinearity of $a$, and $\res hS=e_{h_i}$ gives
$a(\res hS)=\psi(h_i)$.

(f) We have $\card S+\card{\nset4\setminus S}=4$ with both summands positive, and $\card S\ne2$; so
$\card S=1$ or $\card{\nset4\setminus S}=1$. In the first case (e) applied to $a$ gives $i$ and
$\psi$ with $a(\res hS)=\psi(h_i)$, and the product vanishes if $\psi(h_i)=0$. In the second case
(e) applied to $b$ on the block $\nset4\setminus S$ gives $i$ and $\psi$ with
$b(\res h{\nset4\setminus S})=\psi(h_i)$, and again the product vanishes if $\psi(h_i)=0$.
\end{proof}

For $s,s'\in\N$, $\psi\in(V^*)^s$ and $\psi'\in(V^*)^{s'}$, the concatenation
$(\psi,\psi')\in(V^*)^{s+s'}$ is the tuple with $(\psi,\psi')_t=\psi_t$ for $t\in\nset s$ and
$(\psi,\psi')_{s+t}=\psi'_t$ for $t\in\nset{s'}$, as in \cref{sec:differences}.

\begin{lemma}\label{lem:common-kernel}
Let $s,s'\in\N$, $\psi\in(V^*)^s$, $\psi'\in(V^*)^{s'}$, $W$ a subspace and $v\in V$.
\begin{enumerate}[label=(\alph*)]
\item $v\in\ker\psi$ if and only if $\psi_t(v)=0$ for every $t\in\nset s$.
\item $W\cap\ker(\psi,\psi')=W\cap\ker\psi\cap\ker\psi'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the definition of an intersection of kernels. (b) By (a), $v\in\ker(\psi,\psi')$ if and only
if $(\psi,\psi')_t(v)=0$ for every $t\in\nset{s+s'}$. Every $t\in\nset{s+s'}$ is either some
$t\in\nset s$, where the entry is $\psi_t$, or $s+t'$ with $t'\in\nset{s'}$, where the entry is
$\psi'_{t'}$; so the condition says that $v\in\ker\psi$ and $v\in\ker\psi'$, by (a) again.
\end{proof}

\subsection{Elimination along the pairings}\label{sec:elimination}

For a subspace $W$, this subsection treats two relations among maps of bounded flattening rank:
the relation $X_0+X_1+X_2=0$ on $W^4$, with $X_k$ of bounded flattening rank along the pairing $k$
(\cref{prop:three-pairings}), and the relation $X(h)+Y(h)-Y(h_1,h_0,h_2,h_3)=0$ on $W^4$, with $X$
and $Y$ of bounded flattening rank along the pairings $0$ and $1$ (\cref{prop:transposition}). Each
relation forces the maps to vanish on the common kernel in $W$ of a number of linear forms bounded by
the sum of the flattening rank bounds. The step that lowers
the flattening rank is the reduction lemma (\cref{lem:reduction}).

\begin{lemma}\label{lem:independent-subfamily}
Let $\Gamma$ be a set, $W$ a subspace, $\alpha\colon\Gamma\to V^*$ a map and $S\subseteq\Gamma$ a
finite subset. Then there is $I\subseteq S$ such that
\begin{enumerate}[label=(\roman*)]
\item for every map $c\colon\Gamma\to K$ with $\sum_{s\in I}c_s\,\alpha_s(y)=0$ for every $y\in W$,
we have $c_s=0$ for every $s\in I$;
\item for every $i\in S$ there is a map $\mu\colon\Gamma\to K$ with
$\alpha_i(y)=\sum_{s\in I}\mu_s\,\alpha_s(y)$ for every $y\in W$.
\end{enumerate}
\end{lemma}

\begin{proof}
By induction on the finite set $S$. For $S=\emptyset$ take $I=\emptyset$; both conditions are
empty. Let $j\in\Gamma\setminus S$, and let $I\subseteq S$ satisfy (i) and (ii) for $S$; we find a
set for $S\cup\{j\}$.

If there is $\mu\colon\Gamma\to K$ with $\alpha_j(y)=\sum_{s\in I}\mu_s\,\alpha_s(y)$ for every
$y\in W$, then $I\subseteq S\cup\{j\}$ satisfies (i) as before, and (ii) holds for $i=j$ by the
choice of $\mu$ and for $i\in S$ as before.

Otherwise take $I\cup\{j\}$; note that $j\notin I$, since $I\subseteq S$. For (i) let
$c\colon\Gamma\to K$ satisfy $c_j\alpha_j(y)+\sum_{s\in I}c_s\,\alpha_s(y)=0$ for every $y\in W$.
If $c_j\ne0$, then $\alpha_j(y)=\sum_{s\in I}(-c_j^{-1}c_s)\,\alpha_s(y)$ for every $y\in W$,
contrary to the case we are in; so $c_j=0$. Then $\sum_{s\in I}c_s\,\alpha_s(y)=0$ for every $y\in
W$, and (i) for $I$ gives $c_s=0$ for every $s\in I$. For (ii), let $i\in S\cup\{j\}$. If $i=j$,
take $\mu_s=1$ for $s=j$ and $\mu_s=0$ otherwise; then $\sum_{s\in I\cup\{j\}}\mu_s\,\alpha_s=
\alpha_j$. If $i\in S$, let $\mu$ be given by (ii) for $I$ and let $\mu'$ agree with $\mu$ except
that $\mu'_j=0$; since $j\notin I$, $\sum_{s\in I\cup\{j\}}\mu'_s\,\alpha_s(y)=
\sum_{s\in I}\mu_s\,\alpha_s(y)=\alpha_i(y)$ for every $y\in W$.
\end{proof}

\begin{lemma}[reduction]\label{lem:reduction}
Let $\Gamma$ be a finite set, $W$ a subspace and $\alpha\colon\Gamma\to V^*$ a map. Then there are
$I\subseteq\Gamma$ and a map $\mu\colon\Gamma\times\Gamma\to K$, $(i,s)\mapsto\mu_{i,s}$, such that
\begin{enumerate}[label=(\roman*)]
\item for every $y\in W$ with $\alpha_s(y)=0$ for every $s\in I$, we have $\alpha_i(y)=0$ for every
$i\in\Gamma$;
\item if $\alpha_i(y)\ne0$ for some $i\in\Gamma$ and some $y\in W$, then $I\ne\emptyset$;
\item for every map $g\colon\Gamma\to K$ with $\sum_{i\in\Gamma}\alpha_i(y)\,g_i=0$ for every $y\in
W$ and every map $f\colon\Gamma\to K$,
\[
\sum_{i\in\Gamma}f_ig_i=\sum_{i\in\Gamma\setminus I}\Bigl(f_i-\sum_{s\in I}\mu_{i,s}f_s\Bigr)g_i.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $I\subseteq\Gamma$ be given by \cref{lem:independent-subfamily} with $S=\Gamma$. For every
$i\in\Gamma$ choose $\mu_{i,\cdot}\colon\Gamma\to K$ with $\alpha_i(y)=\sum_{s\in I}\mu_{i,s}\,
\alpha_s(y)$ for every $y\in W$, as follows: if $i\in I$, let $\mu_{i,s}=1$ for $s=i$ and
$\mu_{i,s}=0$ for $s\ne i$, which satisfies the identity since $i\in I$; if $i\notin I$, take the
map given by \cref{lem:independent-subfamily}(ii). Thus $\mu_{i,s}=\delta_{is}$ for $i,s\in I$.

(i) If $y\in W$ and $\alpha_s(y)=0$ for every $s\in I$, then $\alpha_i(y)=\sum_{s\in
I}\mu_{i,s}\,\alpha_s(y)=0$ for every $i$. (ii) If $I=\emptyset$, then $\alpha_i(y)$ is an empty sum
for every $i\in\Gamma$ and $y\in W$, hence $0$.

(iii) Let $g$ and $f$ be as stated, and put $c_s=\sum_{i\in\Gamma}g_i\,\mu_{i,s}$ for $s\in\Gamma$.
For $y\in W$,
\[
\sum_{s\in I}c_s\,\alpha_s(y)=\sum_{i\in\Gamma}g_i\sum_{s\in I}\mu_{i,s}\,\alpha_s(y)
=\sum_{i\in\Gamma}\alpha_i(y)\,g_i=0,
\]
so \cref{lem:independent-subfamily}(i) gives $c_s=0$ for every $s\in I$. Let $s\in I$. Splitting
the sum defining $c_s$ into the indices $i\in I$, where $\mu_{i,s}=\delta_{is}$, and the indices
$i\in\Gamma\setminus I$ gives $0=c_s=g_s+\sum_{i\in\Gamma\setminus I}\mu_{i,s}\,g_i$, that is
$g_s=-\sum_{i\in\Gamma\setminus I}\mu_{i,s}\,g_i$. Hence
\[
\sum_{s\in I}f_sg_s=-\sum_{i\in\Gamma\setminus I}\ \sum_{s\in I}\mu_{i,s}f_s\,g_i,
\]
and adding $\sum_{i\in\Gamma\setminus I}f_ig_i$ to both sides gives (iii), since
$\sum_{i\in\Gamma}f_ig_i=\sum_{s\in I}f_sg_s+\sum_{i\in\Gamma\setminus I}f_ig_i$.
\end{proof}

\begin{lemma}\label{lem:lowering}
Let $U$ and $W$ be subspaces with $U\subseteq W$, $k\in\nset3$, $X\colon V^4\to K$ a map, $\Gamma$ a
finite set, $F_\gamma$ and $G_\gamma$ bilinear forms for $\gamma\in\Gamma$ with
$X(h)=\ps_k(F,G)(h)$ for every $h\in W^4$, $I\subseteq\Gamma$ and $\mu\colon\Gamma\times\Gamma\to K$
a map.
\begin{enumerate}[label=(\alph*)]
\item If for all $a,b\in V$ and $z,w\in U$
\[
\sum_{\gamma\in\Gamma}F_\gamma(a,b)\,G_\gamma(z,w)=\sum_{\gamma\in\Gamma\setminus I}
\Bigl(F_\gamma(a,b)-\sum_{s\in I}\mu_{\gamma,s}F_s(a,b)\Bigr)G_\gamma(z,w),
\]
then $\fr^U_k(X)\le\card\Gamma-\card I$.
\item If for all $a,b\in U$ and $z,w\in V$
\[
\sum_{\gamma\in\Gamma}F_\gamma(a,b)\,G_\gamma(z,w)=\sum_{\gamma\in\Gamma\setminus I}
F_\gamma(a,b)\Bigl(G_\gamma(z,w)-\sum_{s\in I}\mu_{\gamma,s}G_s(z,w)\Bigr),
\]
then $\fr^U_k(X)\le\card\Gamma-\card I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take the index set $\Gamma\setminus I$, which has $\card\Gamma-\card I$ elements, with the
bilinear forms $F'_\gamma=F_\gamma-\sum_{s\in I}\mu_{\gamma,s}F_s$ and $G_\gamma$. Let $h\in U^4$.
Then $h\in W^4$, so $X(h)=\ps_k(F,G)(h)$, and the hypothesis with
$(a,b)=(h_{\omega_k(0)},h_{\omega_k(1)})$ and $(z,w)=(h_{\omega_k(2)},h_{\omega_k(3)})$, where
$z,w\in U$, turns this pairing sum into the pairing sum of the forms $F'_\gamma,G_\gamma$
($\gamma\in\Gamma\setminus I$) at $h$. (b) In the same way, with the forms $F_\gamma$ and
$G_\gamma-\sum_{s\in I}\mu_{\gamma,s}G_s$ for $\gamma\in\Gamma\setminus I$, and with
$a,b\in U$.
\end{proof}

\begin{lemma}\label{lem:positions}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\omega_k^{-1}(\omega_k(m))=m$ for every $k\in\nset3$ and every $m\in\nset4$.
\item $\omega_k(0)=0$ for every $k\in\nset3$.
\item $\omega_k^{-1}(0)=0$ for every $k\in\nset3$.
\item If $k,k'\in\nset3$ and $k\ne k'$, then $\omega_k^{-1}(\omega_{k'}(1))\ge2$.
\item Let $\Gamma$ be a finite set, $F_\gamma$ and $G_\gamma$ bilinear forms for $\gamma\in\Gamma$ and
$h\in V^4$. Then
\begin{align*}
\ps_0(F,G)(h)&=\sum_{\gamma\in\Gamma}F_\gamma(h_0,h_1)\,G_\gamma(h_2,h_3),\\
\ps_1(F,G)(h)&=\sum_{\gamma\in\Gamma}F_\gamma(h_0,h_2)\,G_\gamma(h_1,h_3),\\
\ps_2(F,G)(h)&=\sum_{\gamma\in\Gamma}F_\gamma(h_0,h_3)\,G_\gamma(h_1,h_2).
\end{align*}
\item Let $U$ be a subspace and $x,y,z,w\in V$ with $z,w\in U$. Then the entry of $(x,y,z,w)$ at
every $m\in\nset4$ with $m\ge2$ lies in $U$. If moreover $x,y\in U$, then the entry of $(x,y,z,w)$
at every $m\in\nset4$ lies in $U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) to (d) are finite checks with the tables of \cref{def:pairings}. For (d), the six pairs
$(k,k')$ give $\omega_0^{-1}(\omega_1(1))=\omega_0^{-1}(2)=2$, $\omega_0^{-1}(\omega_2(1))=
\omega_0^{-1}(3)=3$, $\omega_1^{-1}(\omega_0(1))=\omega_1^{-1}(1)=2$, $\omega_1^{-1}(\omega_2(1))=
\omega_1^{-1}(3)=3$, $\omega_2^{-1}(\omega_0(1))=\omega_2^{-1}(1)=2$ and
$\omega_2^{-1}(\omega_1(1))=\omega_2^{-1}(2)=3$. (e) is \cref{def:pairings} with the values of
$\omega_0,\omega_1,\omega_2$. (f) The entries at $2$ and $3$ are $z$ and $w$, and those at $0$ and
$1$ are $x$ and $y$.
\end{proof}

\begin{proposition}\label{prop:three-pairings}
Let $N\in\N$, $W$ a subspace, $X_0,X_1,X_2\colon V^4\to K$ maps and $n_0,n_1,n_2\in\N$ with
$n_0+n_1+n_2\le N$. Assume that $\fr^W_k(X_k)\le n_k$ for every $k\in\nset3$ and that
$X_0(h)+X_1(h)+X_2(h)=0$ for every $h\in W^4$. Then there are $s\in\N$ and $\psi\in(V^*)^s$ with
$s\le n_0+n_1+n_2$ such that $X_k(h)=0$ for every $k\in\nset3$ and every
$h\in(W\cap\ker\psi)^4$.
\end{proposition}

\begin{proof}
By strong induction on $N$: we assume the statement for every $N'<N$, for all subspaces, maps and
numbers, and prove it for $N$.

If $X_k(h)=0$ for every $k$ and every $h\in W^4$, take $s=0$; then $\ker\psi=V$ and $W\cap\ker\psi=W$. Otherwise
fix $h^0\in W^4$ and $k_0\in\nset3$ with $X_{k_0}(h^0)\ne0$, and for every $k$ a representation
$(\Gamma_k,F_k,G_k)$ of $X_k$ along the pairing $k$ on $W$ with $\card{\Gamma_k}\le n_k$. For
$k\in\nset3$ and $\gamma\in\Gamma_k$ let $\alpha_{k,\gamma}\in V^*$ be the linear form
$\alpha_{k,\gamma}(y)=F_{k,\gamma}(h^0_0,y)$. For every $k$ apply \cref{lem:reduction} to the family
$(\alpha_{k,\gamma})_{\gamma\in\Gamma_k}$ on $W$; it gives $I_k\subseteq\Gamma_k$ and $\mu_k$.

We show $I_{k_0}\ne\emptyset$. Since $\omega_{k_0}(0)=0$ (\cref{lem:positions}(b)),
\[
0\ne X_{k_0}(h^0)=\sum_{\gamma\in\Gamma_{k_0}}\alpha_{k_0,\gamma}\bigl(h^0_{\omega_{k_0}(1)}\bigr)\,
G_{k_0,\gamma}\bigl(h^0_{\omega_{k_0}(2)},h^0_{\omega_{k_0}(3)}\bigr),
\]
so some $\alpha_{k_0,\gamma}$ does not vanish at $h^0_{\omega_{k_0}(1)}\in W$, and
\cref{lem:reduction}(ii) gives $I_{k_0}\ne\emptyset$.

Let $\psi^0$ be a tuple whose entries are the forms $\alpha_{k,s}$ with $k\in\nset3$ and $s\in I_k$,
each pair $(k,s)$ occurring once; its length is $\card{I_0}+\card{I_1}+\card{I_2}$. Put
$U=W\cap\ker\psi^0$, a subspace contained in $W$. For $v\in U$, \cref{lem:common-kernel}(a) gives
$\alpha_{k,s}(v)=0$ for all $k$ and $s\in I_k$, so $\alpha_{k,\gamma}(v)=0$ for all $k$ and
$\gamma\in\Gamma_k$ by \cref{lem:reduction}(i).

We show that for every $k\in\nset3$, every $y\in W$ and all $z,w\in U$
\begin{equation}\label{eq:three-pairings-vanishing}
\sum_{\gamma\in\Gamma_k}\alpha_{k,\gamma}(y)\,G_{k,\gamma}(z,w)=0.
\end{equation}
Let $h\in V^4$ be the tuple with $h_j=(h^0_0,y,z,w)_{\omega_k^{-1}(j)}$ for $j\in\nset4$. By
\cref{lem:positions}(a), $h_{\omega_k(m)}$ is the entry of $(h^0_0,y,z,w)$ at $m$, for every $m$.
All entries of $h$ lie in $W$ by \cref{lem:positions}(f), since $h^0_0,y\in W$ and $z,w\in U\subseteq
W$. Let $k'\ne k$. By \cref{lem:positions}(b) and (c), $h_{\omega_{k'}(0)}=h_0$ is the entry of
$(h^0_0,y,z,w)$ at $\omega_k^{-1}(0)=0$, that is $h^0_0$; by \cref{lem:positions}(d) and (f),
$h_{\omega_{k'}(1)}$, the entry at $\omega_k^{-1}(\omega_{k'}(1))\ge2$, lies in $U$. Hence every
summand of
\[
X_{k'}(h)=\sum_{\gamma\in\Gamma_{k'}}\alpha_{k',\gamma}\bigl(h_{\omega_{k'}(1)}\bigr)\,
G_{k',\gamma}\bigl(h_{\omega_{k'}(2)},h_{\omega_{k'}(3)}\bigr)
\]
vanishes, and $X_{k'}(h)=0$. The relation at $h\in W^4$ gives $X_k(h)=0$, and
$X_k(h)=\sum_{\gamma}F_{k,\gamma}(h^0_0,y)\,G_{k,\gamma}(z,w)$ is the left side of
\eqref{eq:three-pairings-vanishing}.

Let $k\in\nset3$. For $a,b\in V$ and $z,w\in U$, \cref{lem:reduction}(iii) with
$g_\gamma=G_{k,\gamma}(z,w)$, whose hypothesis is \eqref{eq:three-pairings-vanishing}, and
$f_\gamma=F_{k,\gamma}(a,b)$ gives the hypothesis of \cref{lem:lowering}(a) for $U\subseteq W$,
$I_k$ and $\mu_k$. So $\fr^U_k(X_k)\le\card{\Gamma_k}-\card{I_k}$, hence $\fr^U_k(X_k)\le
n_k-\card{I_k}$ by \cref{lem:flattening-calculus}(a). Since $\card{I_k}\le\card{\Gamma_k}\le n_k$
for every $k$ and $\card{I_0}+\card{I_1}+\card{I_2}\ge\card{I_{k_0}}\ge1$, the number
$N'=\sum_{k}(n_k-\card{I_k})$ satisfies $N'<N$. The relation holds on $U^4\subseteq W^4$. The
induction hypothesis for $N'$, $U$, the maps $X_k$ and the numbers $n_k-\card{I_k}$ gives $s'\le N'$
and $\psi'\in(V^*)^{s'}$ with $X_k(h)=0$ for every $k$ and every $h\in(U\cap\ker\psi')^4$. Take
$\psi=(\psi^0,\psi')$. Its length is $\sum_k\card{I_k}+s'\le\sum_kn_k$, and $W\cap\ker\psi=W\cap
\ker\psi^0\cap\ker\psi'=U\cap\ker\psi'$ by \cref{lem:common-kernel}(b).
\end{proof}

\begin{proposition}\label{prop:transposition}
Let $N\in\N$, $W$ a subspace, $X,Y\colon V^4\to K$ maps and $n,n'\in\N$ with $n+n'\le N$. Assume
that $\fr^W_0(X)\le n$, $\fr^W_1(Y)\le n'$ and
\[
X(h)+Y(h)-Y(h_1,h_0,h_2,h_3)=0\qquad\text{for every }h\in W^4.
\]
Then there are $s\in\N$ and $\psi\in(V^*)^s$ with $s\le n+n'$ such that $X(h)=0$ and $Y(h)=0$ for
every $h\in(W\cap\ker\psi)^4$.
\end{proposition}

\begin{proof}
By strong induction on $N$, as in \cref{prop:three-pairings}. If $X$ and $Y$ vanish on $W^4$, take
$s=0$. Otherwise fix $h^0\in W^4$ with $X(h^0)\ne0$ or $Y(h^0)\ne0$, and representations
$(\Gamma,F,G)$ of $X$ along the pairing $0$ and $(\Gamma',F',G')$ of $Y$ along the pairing $1$ on
$W$, with $\card\Gamma\le n$ and $\card{\Gamma'}\le n'$; by \cref{lem:positions}(e),
$X(h)=\sum_\gamma F_\gamma(h_0,h_1)G_\gamma(h_2,h_3)$ and $Y(h)=\sum_\delta F'_\delta(h_0,h_2)
G'_\delta(h_1,h_3)$ for $h\in W^4$. Let $\alpha_\gamma(y)=G_\gamma(h^0_2,y)$ for $\gamma\in\Gamma$
and $\beta_\delta(y)=F'_\delta(y,h^0_2)$ for $\delta\in\Gamma'$, linear forms on $V$.
\Cref{lem:reduction} on $W$ gives $I\subseteq\Gamma$ and $\mu$ for $\alpha$, and $J\subseteq\Gamma'$
and $\nu$ for $\beta$.

We show $\card I+\card J\ge1$. If $X(h^0)=0$, then
$0\ne Y(h^0)=\sum_\delta\beta_\delta(h^0_0)\,G'_\delta(h^0_1,h^0_3)$, so some $\beta_\delta$ does not
vanish at $h^0_0\in W$, and $J\ne\emptyset$ by \cref{lem:reduction}(ii). Otherwise
$0\ne X(h^0)=\sum_\gamma F_\gamma(h^0_0,h^0_1)\,\alpha_\gamma(h^0_3)$, so some $\alpha_\gamma$ does
not vanish at $h^0_3\in W$, and $I\ne\emptyset$.

Let $\psi^0$ be a tuple whose entries are the forms $\alpha_s$ for $s\in I$ and $\beta_s$ for $s\in
J$, each once; its length is $\card I+\card J$. Put $U=W\cap\ker\psi^0$. As in the proof of
\cref{prop:three-pairings}, \cref{lem:common-kernel}(a) and \cref{lem:reduction}(i) give
$\alpha_\gamma(v)=0$ and $\beta_\delta(v)=0$ for all $\gamma,\delta$ and every $v\in U$.

For $x,y,w\in W$ the tuple $(x,y,h^0_2,w)$ lies in $W^4$ (\cref{lem:positions}(f)), and the tuple
obtained from it by exchanging the first two entries is $(y,x,h^0_2,w)$. The relation at
$(x,y,h^0_2,w)$ therefore reads
\begin{equation}\label{eq:transposition-relation}
\sum_{\gamma\in\Gamma}F_\gamma(x,y)\,\alpha_\gamma(w)+\sum_{\delta\in\Gamma'}\beta_\delta(x)\,
G'_\delta(y,w)-\sum_{\delta\in\Gamma'}\beta_\delta(y)\,G'_\delta(x,w)=0.
\end{equation}

Let $a,b\in U$ and $y\in W$. In \eqref{eq:transposition-relation} at $(a,b,y)$ the two sums over $\Gamma'$
vanish, since $\beta_\delta(a)=\beta_\delta(b)=0$, so $\sum_\gamma\alpha_\gamma(y)\,F_\gamma(a,b)=0$.
\Cref{lem:reduction}(iii) for $\alpha$ with $g_\gamma=F_\gamma(a,b)$ and $f_\gamma=G_\gamma(z,w)$, for
arbitrary $z,w\in V$, gives the hypothesis of \cref{lem:lowering}(b) for $U\subseteq W$, $I$ and
$\mu$ (after commuting the factors). Hence $\fr^U_0(X)\le\card\Gamma-\card I\le n-\card I$ by
\cref{lem:flattening-calculus}(a).

Let $z,w\in U$ and $x\in W$. In \eqref{eq:transposition-relation} at $(x,z,w)$ the first sum vanishes,
since $\alpha_\gamma(w)=0$, and the third sum vanishes, since $\beta_\delta(z)=0$; so
$\sum_\delta\beta_\delta(x)\,G'_\delta(z,w)=0$. \Cref{lem:reduction}(iii) for $\beta$ with
$g_\delta=G'_\delta(z,w)$ and $f_\delta=F'_\delta(a,b)$, for arbitrary $a,b\in V$, gives the
hypothesis of \cref{lem:lowering}(a) for $U\subseteq W$, $J$ and $\nu$. Hence
$\fr^U_1(Y)\le n'-\card J$.

Since $\card I\le n$, $\card J\le n'$ and $\card I+\card J\ge1$, the number
$N'=(n-\card I)+(n'-\card J)$ satisfies $N'<N$. The relation holds on $U^4\subseteq W^4$, and the
induction hypothesis for $N'$, $U$, $X$, $Y$ and the numbers $n-\card I$, $n'-\card J$ gives $s'\le
N'$ and $\psi'\in(V^*)^{s'}$ with $X$ and $Y$ vanishing on $(U\cap\ker\psi')^4$. Take
$\psi=(\psi^0,\psi')$, of length $\card I+\card J+s'\le n+n'$; by \cref{lem:common-kernel}(b),
$W\cap\ker\psi=U\cap\ker\psi'$.
\end{proof}

\subsection{Symmetric flattenings}\label{sec:symmetric-flattening}

\begin{lemma}\label{lem:projection-subspace}
For every subspace $U$ there is a linear map $\pi_U\colon V\to V$ with $\pi_U(v)\in U$ for every
$v\in V$ and $\pi_U(u)=u$ for every $u\in U$.
\end{lemma}

\begin{proof}
The inclusion $\iota\colon U\to V$ is an injective linear map of vector spaces over $K$, so it has
a linear left inverse $g\colon V\to U$, that is $g(\iota(u))=u$ for every $u\in U$; this is a fact of
linear algebra. Put $\pi_U=\iota\circ g$. Then $\pi_U(v)=g(v)\in U$, and $\pi_U(u)=\iota(g(\iota(u)))=u$
for $u\in U$.
\end{proof}

The next proposition writes a flattening along the pairing $0$ that is symmetric inside each pair
and under the exchange of the two pairs through symmetric bilinear forms and an invertible symmetric
matrix, with the least possible number of forms.

\begin{proposition}\label{prop:symmetric-flattening}
Let $U$ be a subspace, $\Gamma$ a finite set and $F_\gamma$, $G_\gamma$ bilinear forms for
$\gamma\in\Gamma$, and put $D(x,y,z,w)=\sum_{\gamma\in\Gamma}F_\gamma(x,y)\,G_\gamma(z,w)$ for
$x,y,z,w\in V$. Assume that for all $x,y,z,w\in U$
\[
D(y,x,z,w)=D(x,y,z,w)\qquad\text{and}\qquad D(z,w,x,y)=D(x,y,z,w).
\]
Then there are $t\in\N$, bilinear forms $B_0,\dots,B_{t-1}$ and a matrix
$c=(c_{ij})_{i,j\in\nset t}$ with entries in $K$ such that
\begin{enumerate}[label=(\alph*)]
\item $B_i(x,y)=B_i(y,x)$ for every $i\in\nset t$ and all $x,y\in V$;
\item $c_{ij}=c_{ji}$ for all $i,j\in\nset t$, and $\det c\ne0$;
\item $D(x,y,z,w)=\sum_{i\in\nset t}\sum_{j\in\nset t}c_{ij}\,B_i(x,y)\,B_j(z,w)$ for all
$x,y,z,w\in U$;
\item for every finite set $\Gamma'$ and all bilinear forms $F'_\gamma$, $G'_\gamma$ for
$\gamma\in\Gamma'$ with $D(x,y,z,w)=\sum_{\gamma\in\Gamma'}F'_\gamma(x,y)\,G'_\gamma(z,w)$ for all
$x,y,z,w\in U$, we have $t\le\card{\Gamma'}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For all $x,y,z,w\in U$ the two hypotheses give
\begin{equation}\label{eq:pair-swap-inner}
D(x,y,w,z)=D(w,z,x,y)=D(z,w,x,y)=D(x,y,z,w).
\end{equation}
Fix $\pi=\pi_U$ as in \cref{lem:projection-subspace}. The maps $V\times V\to K$ form a vector space
over $K$ under pointwise operations. For $x,y\in U$ let $\varepsilon_{x,y}\colon V\times V\to K$ be
the map $\varepsilon_{x,y}(z,w)=D(x,y,\pi z,\pi w)$, and for $\gamma\in\Gamma$ let
$g_\gamma(z,w)=G_\gamma(\pi z,\pi w)$. Then $\varepsilon_{x,y}=\sum_\gamma F_\gamma(x,y)\,g_\gamma$,
so the set $\mathcal S=\{\varepsilon_{x,y}:x,y\in U\}$ is contained in the span of the finite family
$(g_\gamma)_{\gamma\in\Gamma}$.

By a fact of linear algebra, $\mathcal S$ contains a linearly independent subset $\mathcal B$ with
the same span as $\mathcal S$. A linearly independent set contained in the span of a finite family
is finite, so $\mathcal B$ is finite; let $t=\card{\mathcal B}$ and enumerate it as
$R_0,\dots,R_{t-1}$, a linearly independent family. Choose $u_j,v_j\in U$ with
$R_j=\varepsilon_{u_j,v_j}$, and let $B_j$ be the bilinear form
\[
B_j(z,w)=\sum_{\gamma\in\Gamma}F_\gamma(u_j,v_j)\,G_\gamma(\pi z,\pi w)=D(u_j,v_j,\pi z,\pi w),
\]
so that $B_j(z,w)=R_j(z,w)$ for all $z,w\in V$.

(a) Since $\pi z,\pi w\in U$, \eqref{eq:pair-swap-inner} gives $B_j(z,w)=D(u_j,v_j,\pi z,\pi w)=
D(u_j,v_j,\pi w,\pi z)=B_j(w,z)$.

We expand $D$ in the forms $B_j$. Let $x,y\in U$. Since $\varepsilon_{x,y}$ lies in the span of $\mathcal S$, which
is the span of $R_0,\dots,R_{t-1}$, there are coefficients $a_j(x,y)\in K$ with
$\varepsilon_{x,y}=\sum_{j\in\nset t}a_j(x,y)\,R_j$; we fix such coefficients for every pair $x,y\in
U$. Evaluating at $(z,w)$ gives $D(x,y,\pi z,\pi w)=\sum_ja_j(x,y)\,B_j(z,w)$ for all $z,w\in V$,
and since $\pi$ fixes $U$,
\begin{equation}\label{eq:flattening-expansion}
D(x,y,z,w)=\sum_{j\in\nset t}a_j(x,y)\,B_j(z,w)\qquad\text{for all }x,y,z,w\in U.
\end{equation}

Let $N=(N_{jl})_{j,l\in\nset t}$ with $N_{jl}=B_j(u_l,v_l)$. Since $\pi$
fixes $u_l,v_l\in U$, $N_{jl}=D(u_j,v_j,u_l,v_l)$, and the second hypothesis gives $N_{lj}=N_{jl}$;
so $N$ is symmetric.

We show $\det N\ne0$. Assume $\det N=0$. By a fact of linear algebra there is $e\in K^t$, $e\ne0$, with
$\sum_je_jN_{jl}=0$ for every $l$, and by symmetry $\sum_je_jN_{lj}=0$ for every $l$. Let
$(z,w)\in V\times V$. Since $\pi z,\pi w,u_j,v_j\in U$, the second hypothesis and
\eqref{eq:flattening-expansion} give
\[
R_j(z,w)=D(u_j,v_j,\pi z,\pi w)=D(\pi z,\pi w,u_j,v_j)=\sum_{l\in\nset t}a_l(\pi z,\pi w)\,N_{lj},
\]
hence $\sum_je_jR_j(z,w)=\sum_la_l(\pi z,\pi w)\sum_je_jN_{lj}=0$. So $\sum_je_jR_j=0$, and the
linear independence of the $R_j$ gives $e=0$, a contradiction.

(c) Let $x,y\in U$. By the second hypothesis and \eqref{eq:flattening-expansion},
\[
B_i(x,y)=D(u_i,v_i,x,y)=D(x,y,u_i,v_i)=\sum_{j\in\nset t}a_j(x,y)\,N_{ji}
\]
for every $i$; that is, the row vector $(B_i(x,y))_{i\in\nset t}$ is the product of the row vector
$(a_j(x,y))_j$ with $N$. Since $\det N\ne0$, $N$ has an inverse $N^{-1}$, and $(a_j(x,y))_j$ is the
product of $(B_i(x,y))_i$ with $N^{-1}$. Let $c=N^{-1}$. Then for $z,w\in U$,
\eqref{eq:flattening-expansion} gives
\[
D(x,y,z,w)=\sum_{j\in\nset t}\sum_{i\in\nset t}B_i(x,y)\,c_{ij}\,B_j(z,w),
\]
which is (c).

(b) The transpose of the inverse of an invertible matrix is the inverse of its transpose, so
$c^\top=(N^\top)^{-1}=N^{-1}=c$; and $\det c=(\det N)^{-1}\ne0$.

(d) Let $\Gamma'$, $F'$ and $G'$ be as stated, and $g'_\gamma(z,w)=G'_\gamma(\pi z,\pi w)$ for
$\gamma\in\Gamma'$. Since $u_j,v_j,\pi z,\pi w\in U$,
$R_j(z,w)=D(u_j,v_j,\pi z,\pi w)=\sum_{\gamma\in\Gamma'}F'_\gamma(u_j,v_j)\,g'_\gamma(z,w)$, so every
$R_j$ lies in the span of the family $(g'_\gamma)_{\gamma\in\Gamma'}$, whose range has at most
$\card{\Gamma'}$ elements. By the exchange lemma of linear algebra, a linearly independent family
in the span of a set with at most $\card{\Gamma'}$ elements has at most $\card{\Gamma'}$ members;
so $t\le\card{\Gamma'}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:quartic-forms}}{Theorem 1.7}}\label{sec:proof-quartic-forms}

We use four maps $\nset4\to\nset4$, given by their values at $0,1,2,3$:
\[
\tau_s=(1,0,2,3),\qquad\tau_r=(1,2,3,0),\qquad\sigma_1=(0,2,1,3),\qquad\sigma_2=(0,3,2,1).
\]
All four are bijections. For $h\in V^4$ we have $h\circ\tau_s=(h_1,h_0,h_2,h_3)$,
$h\circ\tau_r=(h_1,h_2,h_3,h_0)$, $h\circ\sigma_1=(h_0,h_2,h_1,h_3)$ and
$h\circ\sigma_2=(h_0,h_3,h_2,h_1)$.

\begin{lemma}\label{lem:tuple-identities}
Let $x,y,z,w$ be elements of a set $\Sigma$ and $h\in\Sigma^4$. Then $(x,y,z,w)\circ\tau_s=(y,x,z,w)$,
$(x,y,z,w)\circ\tau_r=(y,z,w,x)$ and $(h_0,h_1,h_2,h_3)=h$.
\end{lemma}

\begin{proof}
Compare the entries at $0,1,2,3$.
\end{proof}

\begin{proposition}\label{prop:equivariant-kernel}
Let $W$ be a subspace, $T,A,B,C\colon V^4\to K$ maps and $a,b,c,m\in\N$. Assume that
$\fr^W_0(A)\le a$, $\fr^W_1(B)\le b$, $\fr^W_2(C)\le c$, that $T(h)=A(h)+B(h)+C(h)$ for every
$h\in W^4$, that $T(h\circ\tau_s)=T(h)$ and $T(h\circ\tau_r)=T(h)$ for every $h\in V^4$, and that
$2a\le b+c$ and $a+b+c=m$. Then there are $s,t\in\N$, $\psi\in(V^*)^s$, bilinear forms
$E_0,\dots,E_{t-1}$ and a matrix $c'=(c'_{ij})_{i,j\in\nset t}$ with entries in $K$ such that
$3s\le10m$, $3t\le m$, $E_i(x,y)=E_i(y,x)$ for every $i\in\nset t$ and all $x,y\in V$,
$c'_{ij}=c'_{ji}$ for all $i,j\in\nset t$, $\det c'\ne0$, and
\[
T(h)=\sum_{i\in\nset t}\sum_{j\in\nset t}c'_{ij}\bigl(E_i(h_0,h_1)E_j(h_2,h_3)
+E_i(h_0,h_2)E_j(h_1,h_3)+E_i(h_0,h_3)E_j(h_1,h_2)\bigr)
\]
for every $h\in(W\cap\ker\psi)^4$.
\end{proposition}

\begin{proof}
We first bound the flattening ranks of five relabelled maps by
\cref{lem:flattening-calculus}(d), writing $X\circ\tau$ for the map $h\mapsto X(h\circ\tau)$. For
bilinear forms $F,G$ and $h\in V^4$, the left side of the condition in
\cref{lem:flattening-calculus}(d) follows from the values of $\omega_k$ and $\tau$:
\begin{itemize}
\item for $k=0$ and $\tau=\tau_s$ it is $F(h_1,h_0)G(h_2,h_3)=F^\top(h_0,h_1)G(h_2,h_3)$, the right
side for $k'=0$ and $(F^\top,G)$;
\item for $k=2$ and $\tau=\tau_s$ it is $F(h_1,h_3)G(h_0,h_2)=G(h_0,h_2)F(h_1,h_3)$, the right side
for $k'=1$ and $(G,F)$;
\item for $k=2$ and $\tau=\tau_r$ it is $F(h_1,h_0)G(h_2,h_3)=F^\top(h_0,h_1)G(h_2,h_3)$, the right
side for $k'=0$ and $(F^\top,G)$;
\item for $k=1$ and $\tau=\tau_r$ it is $F(h_1,h_3)G(h_2,h_0)=G^\top(h_0,h_2)F(h_1,h_3)$, the right
side for $k'=1$ and $(G^\top,F)$;
\item for $k=0$ and $\tau=\tau_r$ it is $F(h_1,h_2)G(h_3,h_0)=G^\top(h_0,h_3)F(h_1,h_2)$, the right
side for $k'=2$ and $(G^\top,F)$.
\end{itemize}
Hence
\[
\fr^W_0(A\circ\tau_s)\le a,\quad\fr^W_1(C\circ\tau_s)\le c,\quad\fr^W_0(C\circ\tau_r)\le c,
\quad\fr^W_1(B\circ\tau_r)\le b,\quad\fr^W_2(A\circ\tau_r)\le a.
\]

Step 1 uses the transposition $\tau_s$. Let $X=A-A\circ\tau_s$ and $Y=B-C\circ\tau_s$. By
\cref{lem:flattening-calculus}(c), $\fr^W_0(X)\le a+a$ and $\fr^W_1(Y)\le b+c$. Let $h\in W^4$.
Then $h\circ\tau_s\in W^4$ and $(h\circ\tau_s)\circ\tau_s=h$, so
\[
X(h)+Y(h)-Y(h\circ\tau_s)=\bigl(A(h)+B(h)+C(h)\bigr)-\bigl(A+B+C\bigr)(h\circ\tau_s)
=T(h)-T(h\circ\tau_s)=0.
\]
\Cref{prop:transposition} with $N=2a+b+c$ gives $s_1\le2a+b+c$ and $\psi_1\in(V^*)^{s_1}$ such that
$X$ and $Y$ vanish on $W_1^4$, where $W_1=W\cap\ker\psi_1$.

Step 2 uses the rotation $\tau_r$. Let $X_0=A-C\circ\tau_r$, $X_1=B-B\circ\tau_r$ and
$X_2=C-A\circ\tau_r$. By \cref{lem:flattening-calculus}(c) and (b), $\fr^{W_1}_0(X_0)\le a+c$,
$\fr^{W_1}_1(X_1)\le b+b$ and $\fr^{W_1}_2(X_2)\le c+a$. For $h\in W_1^4$ we have $h,h\circ\tau_r\in
W^4$, so
\[
X_0(h)+X_1(h)+X_2(h)=\bigl(A(h)+B(h)+C(h)\bigr)-\bigl(A+B+C\bigr)(h\circ\tau_r)=T(h)-T(h\circ\tau_r)=0.
\]
\Cref{prop:three-pairings} with $N=(a+c)+(b+b)+(c+a)$ gives $s_2\le(a+c)+(b+b)+(c+a)$ and
$\psi_2\in(V^*)^{s_2}$ such that $X_0,X_1,X_2$ vanish on $V_1^4$, where $V_1=W_1\cap\ker\psi_2$.

Let $x,y,z,w\in V_1$. Then $(x,y,z,w)\in V_1^4\subseteq W_1^4$ by
\cref{lem:positions}(f), and $V_1\subseteq W$. By Step 1 and \cref{lem:tuple-identities},
\begin{equation}\label{eq:swap-consequence}
A(x,y,z,w)=A(y,x,z,w)\qquad\text{and}\qquad B(x,y,z,w)=C(y,x,z,w),
\end{equation}
and by Step 2 (the maps $X_0$ and $X_2$) and \cref{lem:tuple-identities},
\begin{equation}\label{eq:rotation-consequence}
A(x,y,z,w)=C(y,z,w,x)\qquad\text{and}\qquad C(x,y,z,w)=A(y,z,w,x).
\end{equation}
Applying the two identities of \eqref{eq:rotation-consequence} at $(x,y,z,w)$ and at $(y,z,w,x)$ gives
$A(x,y,z,w)=C(y,z,w,x)=A(z,w,x,y)$. The second identity of \eqref{eq:swap-consequence} and the
second identity of \eqref{eq:rotation-consequence} at $(y,x,z,w)$ give $B(x,y,z,w)=C(y,x,z,w)=
A(x,z,w,y)$. Since $(x,y,z,w)\in W^4$, it follows that
\begin{equation}\label{eq:T-on-V1}
T(x,y,z,w)=A(x,y,z,w)+A(x,z,w,y)+A(y,z,w,x).
\end{equation}

Step 3 represents $A$ on $V_1$ by symmetric bilinear forms and an invertible symmetric coefficient
matrix, and bounds the number of these forms. Let $(\Gamma_A,F_A,G_A)$, $(\Gamma_B,F_B,G_B)$ and
$(\Gamma_C,F_C,G_C)$ represent $A$, $B$ and $C$ along the pairings $0$, $1$ and $2$ on $W$, with
$\card{\Gamma_A}\le a$, $\card{\Gamma_B}\le b$ and $\card{\Gamma_C}\le c$. For $x,y,z,w\in V_1$,
$A(x,y,z,w)=\sum_\gamma F_{A,\gamma}(x,y)\,G_{A,\gamma}(z,w)$. The first identity of
\eqref{eq:swap-consequence} and the identity $A(z,w,x,y)=A(x,y,z,w)$ are the two hypotheses of
\cref{prop:symmetric-flattening} for $U=V_1$ and the family $(\Gamma_A,F_A,G_A)$, which gives
$t\in\N$, symmetric bilinear forms $E_0,\dots,E_{t-1}$ and a symmetric matrix $c'$ with
$\det c'\ne0$ such that
\begin{equation}\label{eq:A-decomposed}
A(x,y,z,w)=\sum_{i\in\nset t}\sum_{j\in\nset t}c'_{ij}\,E_i(x,y)\,E_j(z,w)\qquad
\text{for all }x,y,z,w\in V_1.
\end{equation}
\Cref{prop:symmetric-flattening}(d) is applied to three representations of $A$ on $V_1$. The family
$(\Gamma_A,F_A,G_A)$ itself gives $t\le\card{\Gamma_A}\le a$. For $x,y,z,w\in V_1$, the identity
$B(x,y,z,w)=A(x,z,w,y)$ at $(x,w,y,z)$ gives
\[
A(x,y,z,w)=B(x,w,y,z)=\sum_\gamma F_{B,\gamma}(x,y)\,G_{B,\gamma}(w,z)
=\sum_\gamma F_{B,\gamma}(x,y)\,G_{B,\gamma}^\top(z,w),
\]
so $t\le\card{\Gamma_B}\le b$; and the second identity of \eqref{eq:rotation-consequence} at
$(w,x,y,z)$ gives
\[
A(x,y,z,w)=C(w,x,y,z)=\sum_\gamma F_{C,\gamma}(w,z)\,G_{C,\gamma}(x,y)
=\sum_\gamma G_{C,\gamma}(x,y)\,F_{C,\gamma}^\top(z,w),
\]
so $t\le\card{\Gamma_C}\le c$. Hence $3t\le a+b+c=m$.

Let $\psi=(\psi_1,\psi_2)$ and $s=s_1+s_2$. Then $s\le(2a+b+c)+(2a+2b+2c)=4a+3b+3c$,
and $3(4a+3b+3c)\le10(a+b+c)$ is the inequality $2a\le b+c$; so $3s\le10m$. By
\cref{lem:common-kernel}(b), $W\cap\ker\psi=W\cap\ker\psi_1\cap\ker\psi_2=V_1$.

Let $h\in V_1^4$. By \cref{lem:tuple-identities}, $h=(h_0,h_1,h_2,h_3)$, and by
\eqref{eq:T-on-V1} and \eqref{eq:A-decomposed},
\begin{align*}
T(h)={}&\sum_{i,j}c'_{ij}\,E_i(h_0,h_1)E_j(h_2,h_3)+\sum_{i,j}c'_{ij}\,E_i(h_0,h_2)E_j(h_3,h_1)
+\sum_{i,j}c'_{ij}\,E_i(h_1,h_2)E_j(h_3,h_0),
\end{align*}
with $i,j$ running over $\nset t$. In the third sum we exchange the names $i$ and $j$ and use
$c'_{ji}=c'_{ij}$ and $E_i(h_3,h_0)=E_i(h_0,h_3)$, which turns it into
$\sum_{i,j}c'_{ij}E_i(h_0,h_3)E_j(h_1,h_2)$; in the second sum we use $E_j(h_3,h_1)=E_j(h_1,h_3)$.
Adding the three sums gives the formula of the statement.
\end{proof}

\begin{proof}[Proof of \cref{thm:quartic-forms}]
Let $K$, $V$, $T$, $r$, $A_j$, $a_j$, $b_j$, $l$ and $m$ be as in \cref{thm:quartic-forms}. Every
bijection of $\nset4$ is a permutation, so hypothesis (i) gives $T(h\circ\tau)=T(h)$ for every $h\in
V^4$ and $\tau\in\{\tau_s,\tau_r,\sigma_1,\sigma_2\}$.

For every $j\in\nset r$ with $\card{A_j}\ne2$, hypothesis
(ii) and \cref{lem:summands}(f) give $i_j\in\nset4$ and $\psi_j\in V^*$ such that
$a_j(\res h{A_j})\,b_j(\res h{\nset4\setminus A_j})=0$ whenever $\psi_j(h_{i_j})=0$. Let
$\psi^{\mathrm{odd}}$ be a tuple whose entries are these forms $\psi_j$, each $j$ with
$\card{A_j}\ne2$ occurring once; its length is $l$. Put $W=\ker\psi^{\mathrm{odd}}$. For $h\in W^4$
we have $\psi_j(h_{i_j})=0$ by \cref{lem:common-kernel}(a), so every summand with $\card{A_j}\ne2$
in hypothesis (iii) vanishes at $h$.

For every $j$ with $\card{A_j}=2$, \cref{lem:summands}(d)
gives $\kappa_j\in\nset3$ and bilinear forms $F_j,G_j$ with $a_j(\res h{A_j})\,
b_j(\res h{\nset4\setminus A_j})=F_j(h_{\omega_{\kappa_j}(0)},h_{\omega_{\kappa_j}(1)})\,
G_j(h_{\omega_{\kappa_j}(2)},h_{\omega_{\kappa_j}(3)})$ for every $h\in V^4$. For $q\in\nset3$ let
$S_q$ be the set of $j\in\nset r$ with $\card{A_j}=2$ and $\kappa_j=q$, and
\[
X_q(h)=\sum_{j\in S_q}a_j(\res h{A_j})\,b_j(\res h{\nset4\setminus A_j}).
\]
The index set $S_q$ with the forms $F_j,G_j$ represents $X_q$ along the pairing $q$ on $W$, so
$\fr^W_q(X_q)\le\card{S_q}$. By hypothesis (iii), the vanishing of the summands with
$\card{A_j}\ne2$ and the splitting of the remaining $j$ according to the value $\kappa_j$,
$T(h)=X_0(h)+X_1(h)+X_2(h)$ for every $h\in W^4$; and $\card{S_0}+\card{S_1}+\card{S_2}=m$, since
the sets $S_q$ are the fibres of $j\mapsto\kappa_j$ on the set of $j$ with $\card{A_j}=2$.

We apply \cref{prop:equivariant-kernel} to $W$, $T$ and maps
$A,B,C$, with numbers $n_0,n_1,n_2$ in place of its numbers $a,b,c$, chosen as follows; we write
$n_0,n_1,n_2$ because $c$ denotes the matrix of \cref{thm:quartic-forms}.
\begin{itemize}
\item If $\card{S_0}\le\card{S_1}$ and $\card{S_0}\le\card{S_2}$: $(A,B,C)=(X_0,X_1,X_2)$ and
$(n_0,n_1,n_2)=(\card{S_0},\card{S_1},\card{S_2})$.
\item Otherwise, if $\card{S_1}\le\card{S_0}$ and $\card{S_1}\le\card{S_2}$: $A=X_1\circ\sigma_1$,
$B=X_0\circ\sigma_1$, $C=X_2\circ\sigma_1$ and $(n_0,n_1,n_2)=(\card{S_1},\card{S_0},\card{S_2})$. Here
\cref{lem:flattening-calculus}(d) with $\tau=\sigma_1$ gives the three bounds: for $k=1$ the left
side of its condition is $F(h_0,h_1)G(h_2,h_3)$, the right side for $k'=0$ and $(F,G)$; for $k=0$
it is $F(h_0,h_2)G(h_1,h_3)$, the right side for $k'=1$ and $(F,G)$; for $k=2$ it is
$F(h_0,h_3)G(h_2,h_1)=F(h_0,h_3)G^\top(h_1,h_2)$, the right side for $k'=2$ and $(F,G^\top)$. For $h\in W^4$,
$h\circ\sigma_1\in W^4$ and $T(h)=T(h\circ\sigma_1)=X_0(h\circ\sigma_1)+X_1(h\circ\sigma_1)+
X_2(h\circ\sigma_1)=A(h)+B(h)+C(h)$.
\item Otherwise $A=X_2\circ\sigma_2$, $B=X_1\circ\sigma_2$, $C=X_0\circ\sigma_2$ and
$(n_0,n_1,n_2)=(\card{S_2},\card{S_1},\card{S_0})$. Here \cref{lem:flattening-calculus}(d) with $\tau=\sigma_2$
gives the three bounds, each with $(F,G^\top)$: for $k=2$ the left side of its condition is
$F(h_0,h_1)G(h_3,h_2)=F(h_0,h_1)G^\top(h_2,h_3)$, the right side for $k'=0$; for $k=1$ it is
$F(h_0,h_2)G(h_3,h_1)=F(h_0,h_2)G^\top(h_1,h_3)$, the right side for $k'=1$; for $k=0$ it is
$F(h_0,h_3)G(h_2,h_1)=F(h_0,h_3)G^\top(h_1,h_2)$, the right side for $k'=2$. For $h\in W^4$, $T(h)=T(h\circ\sigma_2)=A(h)+B(h)+C(h)$ as before.
\end{itemize}
In the third case neither $\card{S_0}$ nor $\card{S_1}$ is a least element of
$\{\card{S_0},\card{S_1},\card{S_2}\}$, so $\card{S_2}$ is less than both. In each case $n_0$ is the
least of the three numbers, so $2n_0\le n_1+n_2$, and $n_0+n_1+n_2=m$; the invariances under $\tau_s$ and
$\tau_r$ were noted at the beginning. \Cref{prop:equivariant-kernel} gives $s,t\in\N$,
$\psi\in(V^*)^s$, bilinear forms $E_0,\dots,E_{t-1}$ and a matrix $c'$ with $3s\le10m$, $3t\le m$,
every $E_i$ symmetric, $c'$ symmetric with $\det c'\ne0$, and the formula of
\cref{prop:equivariant-kernel} on $(W\cap\ker\psi)^4$.

Let $\ell=(\psi^{\mathrm{odd}},\psi)$, of length $k=l+s$, and take $B_i=E_i$ and $c=c'$. Then
$3k=3l+3s\le3l+10m$ and $3t\le m$, which is (a); (b) and (c) hold by the properties of $E_i$ and
$c'$. If $h\in V^4$ satisfies $\ell_q(h_j)=0$ for all $j\in\nset4$ and $q\in\nset k$, then the
entries of $\ell$ are those of $\psi^{\mathrm{odd}}$ followed by those of $\psi$, so
\cref{lem:common-kernel}(a) gives $h_j\in W\cap\ker\psi$ for every $j$, and the formula of
\cref{prop:equivariant-kernel} is (d).
\end{proof}

\subsection{Differences of diagonals}\label{sec:diagonals}

From here on $\T$ and $\tcirc p$ are as in
\cref{def:circle}. For $p\ge1$ the map $\tcirc p$ is a homomorphism of groups $\Zm p\to\T$, and it is
injective, by \cref{lem:top-forms}(b). In this subsection and in \cref{sec:quartics}, for a commutative ring $\mathcal R$, a multilinear form on $V^\Omega$ for an
$\mathcal R$-module $V$ and a finite set $\Omega$ is an $\mathcal R$-multilinear map $V^\Omega\to \mathcal R$, and a bilinear
form on $V$ is an $\mathcal R$-bilinear map $V\times V\to \mathcal R$. For such a multilinear form $M$, the
\emph{diagonal} of $M$ is the map $\diag M\colon V\to \mathcal R$, $\diag M(y)=M(y,\dots,y)$, the value of $M$ at
the tuple with all entries $y$. For $j\in\N$ we write $\nset j\sqcup\{\ast\}$ for the set $\nset j$
with one further element $\ast$. For a map $r\colon\Omega\to\nset j\sqcup\{\ast\}$, $x\in V$ and
$h\in V^j$, $\optup xhr\in V^\Omega$ is the tuple whose entry at $\omega\in\Omega$ is $x$ if
$r(\omega)=\ast$ and $h_{r(\omega)}$ otherwise. The map $r$ is \emph{covering} if every
$i\in\nset j$ is a value of $r$.

\begin{lemma}\label{lem:quartic-top-form}
Let $p$ be a prime, $V$ an $\F_p$-vector space, $k\in\N$, $P\colon V\to\T$ and $T\colon V^k\to\F_p$
maps with $\cd hP(x)=\tcirc p\bigl(T(h)\bigr)$ for every $h\in V^k$ and every $x\in V$. Then $T$ is
a $k$-linear form over $\F_p$, and $T(h\circ\sigma)=T(h)$ for every permutation $\sigma$ of $\nset k$
and every $h\in V^k$.
\end{lemma}

\begin{proof}
Let $h\in V^k$, $i\in\nset k$ and $a,b\in V$. The hypothesis at the points $0$
and $b$ and the update rule of \cref{lem:differences}(c) at $x=0$ give
\[
\tcirc p\bigl(T(\upd hi{a+b})\bigr)=\cd{\upd hi{a+b}}P(0)=\cd{\upd hia}P(b)+\cd{\upd hib}P(0)
=\tcirc p\bigl(T(\upd hia)+T(\upd hib)\bigr),
\]
the last step by the additivity of $\tcirc p$. Injectivity of $\tcirc p$ gives
$T(\upd hi{a+b})=T(\upd hia)+T(\upd hib)$.

Let $c\in\F_p$ and $a\in V$. The map $v\mapsto T(\upd hiv)$ is additive, so it
commutes with multiplication by natural numbers, and $c\cdot a=\val(c)\cdot a$ in $V$. Hence
$T(\upd hi{ca})=\val(c)\cdot T(\upd hia)=c\,T(\upd hia)$. So $T$ is a $k$-linear form over $\F_p$.

For a permutation $\sigma$ of $\nset k$, the invariance of \cref{lem:differences}(c)
under a bijection of the index set gives $\tcirc p(T(h\circ\sigma))=\cd{h\circ\sigma}P(0)=\cd hP(0)=
\tcirc p(T(h))$, and injectivity gives $T(h\circ\sigma)=T(h)$.
\end{proof}

\begin{lemma}\label{lem:quartic-transfer}
Let $V$, $V'$, $G$ and $G'$ be abelian groups, $k,D\in\N$, $h\in V^k$ and $x\in V$.
\begin{enumerate}[label=(\alph*)]
\item For an additive map $L\colon V\to V'$ and a map $f\colon V'\to G$,
$\cd h(f\circ L)(x)=\cd{L\circ h}f(L(x))$.
\item Let $f\colon V'\to G$ with $\deg f\le D$, $L\colon V\to V'$ an additive map and $c\in V'$.
Then the map $y\mapsto f(L(y)+c)$ on $V$ has degree at most $D$, and $\deg(f\circ L)\le D$.
\item For an additive map $\varphi\colon G\to G'$ and a map $f\colon V\to G$,
$\cd h(\varphi\circ f)(x)=\varphi\bigl(\cd hf(x)\bigr)$.
\item For a commutative ring $\mathcal R$, $r\in \mathcal R$ and a map $f\colon V\to \mathcal R$,
$\cd h\bigl(y\mapsto r\,f(y)\bigr)(x)=r\,\cd hf(x)$.
\item For a finite set $I$ and maps $f_a\colon V\to G$ for $a\in I$,
$\cd h\bigl(y\mapsto\sum_{a\in I}f_a(y)\bigr)(x)=\sum_{a\in I}\cd h{f_a}(x)$.
\item For maps $f,g\colon V\to G$, $\cd h\bigl(y\mapsto f(y)-g(y)\bigr)(x)=\cd hf(x)-\cd hg(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the first identity of \cref{lem:differences}(a), $\cd hf(x)=\md h{\nset k}f(x)$ for every map $f$
on $V$, so each part is an identity of \cref{lem:differences}(b) for $A=\nset k$. (a) is the
identity for $y\mapsto f(L(y)+c)$ with $c=0$. (b) Let $h'\in V^{D+1}$ and $x'\in V$. The same
identity of \cref{lem:differences}(b), for $A=\nset{D+1}$, gives
$\cd{h'}\bigl(y\mapsto f(L(y)+c)\bigr)(x')=\cd{L\circ h'}f(L(x')+c)$, which is $0$ since $\deg f\le
D$; the second claim is the case $c=0$. (c), (e) and (f) are the identities for $\varphi\circ f$, for
$\sum_af_a$ and for $f-g$. (d) is (c) for the additive map $\varphi\colon \mathcal R\to \mathcal R$, $u\mapsto ru$.
\end{proof}

\begin{lemma}\label{lem:covering}
Let $\Omega$ be a set, $j\in\N$ and $r\colon\Omega\to\nset j\sqcup\{\ast\}$ a covering map. Then there
is an injective map $f\colon\nset j\to\Omega$ with $r(f(i))=i$ for every $i\in\nset j$.
\end{lemma}

\begin{proof}
For every $i\in\nset j$ choose $f(i)\in\Omega$ with $r(f(i))=i$. If $f(i)=f(i')$, then
$i=r(f(i))=r(f(i'))=i'$.
\end{proof}

\begin{proposition}\label{prop:diagonal-difference}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $D\in\N$ and $U\subseteq\nset D$. Then $\sum_{U\subseteq S\subseteq\nset D}(-1)^{D-\card S}$
is $1$ if $U=\nset D$ and $0$ otherwise.
\item Let $\mathcal R$ be a commutative ring, $V$ an $\mathcal R$-module, $\Omega$ a finite set, $M$ a multilinear form
on $V^\Omega$, $j\in\N$, $h\in V^j$ and $x\in V$. Then
\[
\cd h(\diag M)(x)=\sum_{r}M\bigl(\optup xhr\bigr),
\]
where $r$ runs over the covering maps $r\colon\Omega\to\nset j\sqcup\{\ast\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $C=\nset D\setminus U$. The map $S\mapsto S\setminus U$ is a bijection from the sets $S$
with $U\subseteq S\subseteq\nset D$ onto the subsets of $C$, with inverse $T\mapsto U\cup T$, and
$D-\card S=\card C-\card{(S\setminus U)}$. So the sum is $\sum_{T\subseteq C}(-1)^{\card C-\card T}$.
If $U=\nset D$, then $C=\emptyset$ and the sum is $1$. Otherwise $C\ne\emptyset$, and by
\cref{def:mixeddiff} the sum is $\md hC(y\mapsto1)(0)$ for the constant map $1$ on $\Z$ and the zero
tuple $h\in\Z^D$, which is $0$ by \cref{lem:differences}(b).

(b) For a map $r\colon\Omega\to\nset j\sqcup\{\ast\}$ let $U(r)\subseteq\nset j$ be the set of the
$i\in\nset j$ that are values of $r$; so $r$ is covering if and only if $U(r)=\nset j$.

Let $S\subseteq\nset j$. Then $x+\sum_{i\in S}h_i=\sum_{o\in S\sqcup\{\ast\}}e_o$, where $e_\ast=x$
and $e_i=h_i$ for $i\in S$. Expanding the multilinear form $M$ at the tuple with every entry equal
to this sum gives
\[
\diag M\Bigl(x+\sum_{i\in S}h_i\Bigr)=\sum_{r\colon\Omega\to S\sqcup\{\ast\}}M\bigl(\optup xhr\bigr),
\]
and the maps $r\colon\Omega\to S\sqcup\{\ast\}$ are the maps $r\colon\Omega\to\nset j\sqcup\{\ast\}$
with $U(r)\subseteq S$. Inserting this into \cref{def:cubediff} and exchanging the sums over $S$ and
over $r$,
\[
\cd h(\diag M)(x)=\sum_{r\colon\Omega\to\nset j\sqcup\{\ast\}}\Biggl(\ \sum_{U(r)\subseteq
S\subseteq\nset j}(-1)^{j-\card S}\Biggr)M\bigl(\optup xhr\bigr).
\]
By (a) the inner sum is $1$ if $U(r)=\nset j$ and $0$ otherwise, which
gives the claim.
\end{proof}

\begin{definition}\label{def:bilinear-multilinear}
Let $\mathcal R$ be a commutative ring, $V$ an $\mathcal R$-module and $B,B'$ bilinear forms on $V$. Then
$\hat B\colon V^2\to \mathcal R$ is the $2$-linear form $\hat B(y)=B(y_0,y_1)$, and $B\otimes B'\colon
V^4\to \mathcal R$ is the $4$-linear form $(B\otimes B')(y)=B(y_0,y_1)\,B'(y_2,y_3)$.
\end{definition}

Both maps are multilinear since $B$ and $B'$ are linear in each argument, and
$\diag\hat B(y)=B(y,y)$ and $\diag(B\otimes B')(y)=B(y,y)\,B'(y,y)$.

\begin{corollary}\label{cor:diagonal-degree}
Let $\mathcal R$ be a commutative ring, $V$ an $\mathcal R$-module, $G$ an abelian group and $\varphi\colon \mathcal R\to G$
an additive map.
\begin{enumerate}[label=(\alph*)]
\item For a finite set $\Omega$ and a multilinear form $M$ on $V^\Omega$, the map
$y\mapsto\varphi(\diag M(y))$ on $V$ has degree at most $\card\Omega$.
\item For a bilinear form $B$ on $V$, the map $y\mapsto\varphi(B(y,y))$ on $V$ has degree at most
$2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $h\in V^{\card\Omega+1}$ and $x\in V$. By \cref{lem:quartic-transfer}(c) and
\cref{prop:diagonal-difference}(b), $\cd h(\varphi\circ\diag M)(x)=\varphi\bigl(\sum_rM(\optup
xhr)\bigr)$ with $r$ running over the covering maps $\Omega\to\nset{\card\Omega+1}\sqcup\{\ast\}$.
A covering map would give, by \cref{lem:covering}, an injective map
$\nset{\card\Omega+1}\to\Omega$, which does not exist. So the sum is empty and
$\cd h(\varphi\circ\diag M)(x)=\varphi(0)=0$. (b) is (a) for the $2$-linear form $\hat B$ of
\cref{def:bilinear-multilinear}, with $\Omega=\nset2$ and $\diag\hat B(y)=B(y,y)$.
\end{proof}

\begin{corollary}\label{cor:diagonal-permutations}
Let $\mathcal R$ be a commutative ring and $V$ an $\mathcal R$-module.
\begin{enumerate}[label=(\alph*)]
\item For $k\in\N$, a $k$-linear form $M\colon V^k\to \mathcal R$, $h\in V^k$ and $x\in V$,
\[
\cd h(\diag M)(x)=\sum_{\sigma}M(h\circ\sigma),
\]
where $\sigma$ runs over the permutations of $\nset k$.
\item If $M\colon V^4\to \mathcal R$ is a symmetric $4$-linear form, then $\cd h(\diag M)(x)=24\cdot M(h)$
for every $h\in V^4$ and every $x\in V$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Apply \cref{prop:diagonal-difference}(b) with $\Omega=\nset k$ and $j=k$. For a permutation $\sigma$
of $\nset k$ let $r_\sigma\colon\nset k\to\nset k\sqcup\{\ast\}$ be the map $r_\sigma(\omega)=
\sigma(\omega)$. It is covering, since $i=\sigma(\sigma^{-1}(i))$, and $\optup xh{r_\sigma}=h\circ\sigma$.
The map $\sigma\mapsto r_\sigma$ is injective. It is surjective onto the covering maps: for a
covering $r$, \cref{lem:covering} gives an injective $f\colon\nset k\to\nset k$ with $r(f(i))=i$;
an injective map of a finite set to itself is bijective, so $f$ is a permutation, and for every
$\omega$, $r(\omega)=r(f(f^{-1}(\omega)))=f^{-1}(\omega)$, that is $r=r_{f^{-1}}$. Hence the sum of
\cref{prop:diagonal-difference}(b) is the sum over the permutations.

(b) By (a) and the symmetry of $M$, all terms equal $M(h)$, and there are $4!=24$ permutations of
$\nset4$.
\end{proof}

\begin{lemma}\label{lem:product-quadratics}
Let $\mathcal R$ be a commutative ring, $V$ an $\mathcal R$-module and $B,B'$ bilinear forms on $V$ with $B(x,y)=B(y,x)$
and $B'(x,y)=B'(y,x)$ for all $x,y\in V$. Then for every $h\in V^4$ and every $x\in V$,
\begin{multline*}
\cd h\bigl(y\mapsto B(y,y)\,B'(y,y)\bigr)(x)=4\cdot\bigl(B(h_0,h_1)B'(h_2,h_3)+B(h_2,h_3)B'(h_0,h_1)
+B(h_0,h_2)B'(h_1,h_3)\\
+B(h_1,h_3)B'(h_0,h_2)+B(h_0,h_3)B'(h_1,h_2)+B(h_1,h_2)B'(h_0,h_3)\bigr).
\end{multline*}
\end{lemma}

\begin{proof}
The map $y\mapsto B(y,y)B'(y,y)$ is $\diag(B\otimes B')$ (\cref{def:bilinear-multilinear}), so by
\cref{cor:diagonal-permutations}(a) the left side is
$\sum_\sigma B(h_{\sigma(0)},h_{\sigma(1)})\,B'(h_{\sigma(2)},h_{\sigma(3)})$ over the permutations
$\sigma$ of $\nset4$. A sum over the permutations of $\nset4$ equals the sum over the injective maps
$v\colon\nset4\to\nset4$ of the same terms, and a sum over all maps $v\colon\nset4\to\nset4$ is the
fourfold sum over their values $v(0),v(1),v(2),v(3)\in\nset4$. For an injective $v$, the set
$\{v(0),v(1)\}$ is one of the six subsets of $\nset4$ with two elements and $\{v(2),v(3)\}$ is its
complement; each of the six subsets arises from four injective maps, one for each order of
$(v(0),v(1))$ and of $(v(2),v(3))$, and the four terms are equal by the symmetry of $B$ and $B'$.
The subsets $\{0,1\}$, $\{2,3\}$, $\{0,2\}$, $\{1,3\}$, $\{0,3\}$, $\{1,2\}$ give the six terms of the
right side, in this order. No hypothesis on the characteristic of $\mathcal R$ is used.
\end{proof}

\subsection{Non-classical quartics in odd characteristic}\label{sec:quartics}

\begin{lemma}\label{lem:char-three-integral}
Let $V$ be an $\F_3$-vector space, $t\in\N$, $B_0,\dots,B_{t-1}$ bilinear forms on $V$ over $\F_3$
with $B_i(x,y)=B_i(y,x)$ for every $i\in\nset t$ and all $x,y\in V$, and $c=(c_{ij})_{i,j\in\nset t}$
a matrix with entries in $\F_3$ and $c_{ij}=c_{ji}$ for all $i,j$. Then for every $h\in V^4$ and
every $x\in V$,
\begin{multline*}
\cd h\Bigl(y\mapsto2\sum_{i\in\nset t}\sum_{j\in\nset t}c_{ij}\,B_i(y,y)\,B_j(y,y)\Bigr)(x)\\
=\sum_{i\in\nset t}\sum_{j\in\nset t}c_{ij}\bigl(B_i(h_0,h_1)B_j(h_2,h_3)+B_i(h_0,h_2)B_j(h_1,h_3)
+B_i(h_0,h_3)B_j(h_1,h_2)\bigr).
\end{multline*}
\end{lemma}

\begin{proof}
For $i,j\in\nset t$ let $\beta_{ij}$ be the bracket on the right side and
\[
\beta'_{ij}=B_i(h_2,h_3)B_j(h_0,h_1)+B_i(h_1,h_3)B_j(h_0,h_2)+B_i(h_1,h_2)B_j(h_0,h_3).
\]
By \cref{lem:quartic-transfer}(d) and (e) and \cref{lem:product-quadratics} for $B=B_i$ and
$B'=B_j$, the left side equals $\sum_{i,j}2c_{ij}\cdot4(\beta_{ij}+\beta'_{ij})=8\sum_{i,j}c_{ij}
\beta_{ij}+8\sum_{i,j}c_{ij}\beta'_{ij}$. Exchanging the names $i$ and $j$ in the second sum and
using $c_{ji}=c_{ij}$ turns $\beta'_{ij}$ into $\beta_{ij}$, so the left side is
$(8+8)\sum_{i,j}c_{ij}\beta_{ij}$, and $8+8=16=1$ in $\F_3$.
\end{proof}

\begin{lemma}\label{lem:projection-tuple}
Let $K$ be a field, $V$ a vector space over $K$, $k\in\N$ and $\ell=(\ell_0,\dots,\ell_{k-1})$ a
tuple of linear forms on $V$. Then there are a linear map $\pi\colon V\to V$ and vectors
$u_0,\dots,u_{k-1}\in V$ such that $\ell_s(\pi x)=0$ for every $s\in\nset k$ and every $x\in V$, and
\[
x=\pi x+\sum_{s\in\nset k}\ell_s(x)\,u_s\qquad\text{for every }x\in V.
\]
\end{lemma}

\begin{proof}
Let $\Lambda\colon V\to K^k$ be the linear map
$x\mapsto(\ell_s(x))_{s\in\nset k}$ and $U$ its range. The map $V\to U$, $x\mapsto\Lambda x$, is
surjective, so it has a linear right inverse $g\colon U\to V$, and $g$ extends to a linear map
$g'\colon K^k\to V$; both are facts of linear algebra. Then $\Lambda(g'(\Lambda x))=\Lambda x$ for every
$x\in V$, since $\Lambda x\in U$. Put $\pi=\mathrm{id}-g'\circ\Lambda$ and $u_s=g'(\delta_s)$, where
$\delta_s\in K^k$ is the $s$-th unit vector. The $s$-th coordinate of the identity above gives
$\ell_s(\pi x)=\ell_s(x)-\ell_s(g'(\Lambda x))=0$. Finally $\Lambda x=\sum_s\ell_s(x)\,\delta_s$, so
$g'(\Lambda x)=\sum_s\ell_s(x)\,u_s$ and $x=\pi x+g'(\Lambda x)$.
\end{proof}

\begin{lemma}\label{lem:function-of-factors}
Let $X$ be a nonempty set, $\Theta$ a finite set, $Y$ and $Z$ sets, $Q_\theta\colon X\to Y$ maps for
$\theta\in\Theta$ and $P\colon X\to Z$ a map such that $P(x)=P(x')$ for all $x,x'\in X$ with
$Q_\theta(x)=Q_\theta(x')$ for every $\theta\in\Theta$. Let $m=\card\Theta$. Then there are maps
$Q'_0,\dots,Q'_{m-1}\colon X\to Y$, each equal to $Q_\theta$ for some $\theta\in\Theta$, and a map
$F\colon Y^m\to Z$ such that
\[
P(x)=F\bigl(Q'_0(x),\dots,Q'_{m-1}(x)\bigr)\qquad\text{for every }x\in X.
\]
\end{lemma}

\begin{proof}
Let $e\colon\nset m\to\Theta$ be a bijection and $Q'_i=Q_{e(i)}$. For $v\in Y^m$ let $x_v\in X$ be an
element with $(Q'_i(x_v))_{i\in\nset m}=v$ if there is one, and a fixed element of $X$ otherwise,
and put $F(v)=P(x_v)$. Let $x\in X$ and $v=(Q'_i(x))_i$. Then $v$ has the preimage $x$, so
$Q'_i(x_v)=Q'_i(x)$ for every $i$, that is $Q_\theta(x_v)=Q_\theta(x)$ for every $\theta$, since $e$
is bijective. Hence $P(x)=P(x_v)=F(v)$.
\end{proof}

\begin{proposition}\label{prop:char-three}
Let $n,R\in\N$, $P\colon\F_3^n\to\T$ and $T\colon(\F_3^n)^4\to\F_3$ maps, and assume that
$\deg P\le4$, that $T$ has partition rank at most $R$, with $K=\F_3$ and $V=\F_3^n$ in
\cref{def:prank}, and that $\cd hP(x)=\tcirc3\bigl(T(h)\bigr)$ for every $h\in(\F_3^n)^4$ and every
$x\in\F_3^n$. Then there are $m\in\N$, maps $Q_0,\dots,Q_{m-1}\colon\F_3^n\to\T$ and a map
$F\colon\T^m\to\T$ such that $3m\le31R+3$, $\deg Q_i\le3$ for every $i\in\nset m$, and
$P(x)=F\bigl(Q_0(x),\dots,Q_{m-1}(x)\bigr)$ for every $x\in\F_3^n$.
\end{proposition}

\begin{proof}
Write $V=\F_3^n$.

Step 1. Take blocks $A_j$ and multilinear forms $a_j$, $b_j$, $j\in\nset R$, that witness
partition rank at most $R$ (\cref{def:prank}). By \cref{lem:quartic-top-form} with $k=4$, $T$ is a
$4$-linear form over $\F_3$ with $T(h\circ\sigma)=T(h)$ for every permutation $\sigma$ of $\nset4$
and every $h\in V^4$.

Step 2. Apply \cref{thm:quartic-forms} with $K=\F_3$, the vector space $V$, the form $T$,
$r=R$ and the witness of Step 1. With $l$ the number of $j$ with $\card{A_j}\ne2$ and $m_2$ the number
of $j$ with $\card{A_j}=2$, so that $l+m_2=R$, it gives $k,t\in\N$, linear forms
$\ell_0,\dots,\ell_{k-1}$, symmetric bilinear forms $B_0,\dots,B_{t-1}$ over $\F_3$ and a symmetric
matrix $c$ with $3k\le3l+10m_2$, $3t\le m_2$ and
\begin{equation}\label{eq:char-three-kernel}
T(h)=\sum_{i,j\in\nset t}c_{ij}\bigl(B_i(h_0,h_1)B_j(h_2,h_3)+B_i(h_0,h_2)B_j(h_1,h_3)
+B_i(h_0,h_3)B_j(h_1,h_2)\bigr)
\end{equation}
for every $h\in V^4$ with $\ell_s(h_j)=0$ for all $j\in\nset4$ and $s\in\nset k$. The condition
$\det c\ne0$ is not used.

Step 3. \Cref{lem:projection-tuple} gives a linear map $\pi\colon V\to V$ and $u_0,\dots,
u_{k-1}\in V$ with $\ell_s(\pi x)=0$ for all $s$ and $x$, and $x=\pi x+\sum_s\ell_s(x)u_s$. For
$i\in\nset{k+1}$ let $\rho_i\colon V\to V$ be the linear map $\rho_i(x)=\pi x+\sum_{j\in\nset
i}\ell_j(x)\,u_j$. Then $\rho_0=\pi$, $\rho_{j+1}(x)=\rho_j(x)+\ell_j(x)\,u_j$ for $j\in\nset k$,
and $\rho_k(x)=\pi x+\sum_{j\in\nset k}\ell_j(x)u_j=x$, since the partial sum over $\nset k$ is the
whole sum.

Step 4. Let $F_0\colon V\to\F_3$, $F_0(y)=2\sum_{i,j\in\nset t}c_{ij}\,B_i(y,y)\,B_j(y,y)$, and
$G\colon V\to\T$, $G(x)=P(\pi x)-\tcirc3(F_0(\pi x))$. We show $\deg G\le3$. Let $h\in V^4$ and $x\in
V$. By \cref{lem:quartic-transfer}(a) and the hypothesis, $\cd h(P\circ\pi)(x)=\cd{\pi\circ
h}P(\pi x)=\tcirc3(T(\pi\circ h))$. By \cref{lem:quartic-transfer}(c), with the additive map
$\tcirc3$, and (a),
\[
\cd h(\tcirc3\circ F_0\circ\pi)(x)=\tcirc3\bigl(\cd h(F_0\circ\pi)(x)\bigr)
=\tcirc3\bigl(\cd{\pi\circ h}F_0(\pi x)\bigr),
\]
and by \cref{lem:char-three-integral} $\cd{\pi\circ h}F_0(\pi x)$ is the right side of
\eqref{eq:char-three-kernel} at $\pi\circ h$, which equals $T(\pi\circ h)$ by
\eqref{eq:char-three-kernel}, since $\ell_s(\pi h_j)=0$ for all $j$ and $s$. By
\cref{lem:quartic-transfer}(f), $\cd hG(x)=\tcirc3(T(\pi\circ h))-\tcirc3(T(\pi\circ h))=0$.

Step 5. Let $\Theta=\{\ast\}\sqcup\nset t\sqcup\nset k\sqcup\nset k\sqcup\nset k$ and define
maps $Q_\theta\colon V\to\T$: $Q_\ast=G$; for $i\in\nset t$, $y\mapsto\tcirc3(B_i(\pi y,\pi y))$;
for $j$ in the first copy of $\nset k$, $y\mapsto\tcirc3(\ell_j(y))$; for $j$ in the second copy,
$y\mapsto\cd{u_j}P(\rho_j(y))$; and for $j$ in the third copy, $y\mapsto\cd{u_j}P(\rho_j(y)+u_j)$.
Each has degree at most $3$. For $G$ this is Step 4. The map $(z,w)\mapsto B_i(\pi z,\pi w)$ is a
bilinear form, so \cref{cor:diagonal-degree}(b) with $\varphi=\tcirc3$ gives degree at most $2$,
hence at most $3$ by \cref{lem:differences}(e). The multilinear form $y\mapsto\ell_j(y_0)$ on
$V^{\nset1}$ has the diagonal $\ell_j$, so \cref{cor:diagonal-degree}(a) gives degree at most $1$,
hence at most $3$. By \cref{lem:differences}(e), $\deg\cd{u_j}P\le4\tm1=3$, and
\cref{lem:quartic-transfer}(b) with the additive map $\rho_j$ and $c=0$, respectively $c=u_j$, gives
degree at most $3$ for the last two kinds.

Step 6. The maps $Q_\theta$ determine $P$. Let $x,x'\in V$ with $Q_\theta(x)=Q_\theta(x')$ for
every $\theta\in\Theta$. Injectivity of $\tcirc3$ gives $B_i(\pi x,\pi x)=B_i(\pi x',\pi x')$ for
every $i$ and $\ell_j(x)=\ell_j(x')$ for every $j$. Hence $F_0(\pi x)=F_0(\pi x')$, and $G(x)=G(x')$
gives $P(\pi x)=G(x)+\tcirc3(F_0(\pi x))=P(\pi x')$. We show $P(\rho_i x)=P(\rho_i x')$ for every
$i\in\nset{k+1}$, by induction on $i$. For $i=0$ this is $P(\pi x)=P(\pi x')$. Let $j\in\nset k$ and
assume $P(\rho_jx)=P(\rho_jx')$. Put $e=\ell_j(x)=\ell_j(x')$, $z=\rho_jx$, $z'=\rho_jx'$ and $u=u_j$,
so that $\rho_{j+1}x=z+eu$ and $\rho_{j+1}x'=z'+eu$, and note that $P(y+u)=P(y)+\cd uP(y)$ for
every $y\in V$. The element $e$ of $\F_3$ is $0$, $1$ or $2$. If $e=0$, the claim is the induction
hypothesis. If $e=1$, then $P(z+u)=P(z)+\cd uP(z)$ and $P(z'+u)=P(z')+\cd uP(z')$, and
$\cd uP(z)=\cd uP(z')$ is the equality of the factors in the second copy of $\nset k$ at $j$. If
$e=2$, then $z+2u=(z+u)+u$ gives $P(z+2u)=P(z)+\cd uP(z)+\cd uP(z+u)$, likewise for $z'$, and both
difference factors at $j$ agree. At $i=k$, $\rho_k=\mathrm{id}$ gives $P(x)=P(x')$.

Step 7. The set $V$ is nonempty, and \cref{lem:function-of-factors} gives
$m=\card\Theta=1+t+3k$, maps $Q'_0,\dots,Q'_{m-1}$, each one of the maps $Q_\theta$ and hence of degree
at most $3$, and $F\colon\T^m\to\T$ with $P(x)=F(Q'_0(x),\dots,Q'_{m-1}(x))$ for every $x$. Finally
\[
3m=3+3t+9k\le3+m_2+3(3l+10m_2)=3+9l+31m_2\le3+31(l+m_2)=31R+3.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:twenty-four}
Let $p$ be a prime with $p\ge5$. Then $24\ne0$ in $\F_p$.
\end{lemma}

\begin{proof}
If $24=0$ in $\F_p$, then $p$ divides $24=2\cdot2\cdot2\cdot3$, and since $p$ is prime it divides
$2$ or $3$, so $p\le3$, contrary to $p\ge5$.
\end{proof}

\begin{proposition}\label{prop:large-char}
Let $p$ be a prime with $p\ge5$, $n,R\in\N$, $P\colon\F_p^n\to\T$ and $T\colon(\F_p^n)^4\to\F_p$
maps, and assume that $T$ has partition rank at most $R$, with $K=\F_p$ and $V=\F_p^n$ in
\cref{def:prank}, and that $\cd hP(x)=\tcirc p\bigl(T(h)\bigr)$ for every $h\in(\F_p^n)^4$ and every
$x\in\F_p^n$. Then there are $m\in\N$, maps $Q_0,\dots,Q_{m-1}\colon\F_p^n\to\T$ and a map
$F\colon\T^m\to\T$ such that $3m\le31R+3$, $\deg Q_i\le3$ for every $i\in\nset m$, and
$P(x)=F\bigl(Q_0(x),\dots,Q_{m-1}(x)\bigr)$ for every $x\in\F_p^n$.
\end{proposition}

\begin{proof}
Write $V=\F_p^n$. Take blocks $A_j$ and multilinear forms $a_j$, $b_j$, $j\in\nset R$, that witness
partition rank at most $R$. By \cref{lem:quartic-top-form} with $k=4$, $T$ is a symmetric $4$-linear
form over $\F_p$.

By \cref{lem:twenty-four}, $24$ is invertible in $\F_p$. Let $F_0\colon V\to\F_p$,
$F_0(y)=24^{-1}\diag T(y)$. By \cref{lem:quartic-transfer}(d) and
\cref{cor:diagonal-permutations}(b), $\cd hF_0(x)=24^{-1}\cdot24\cdot T(h)=T(h)$ for every $h\in V^4$
and $x\in V$. Let $G=P-\tcirc p\circ F_0$. By \cref{lem:quartic-transfer}(f) and (c),
$\cd hG(x)=\tcirc p(T(h))-\tcirc p(\cd hF_0(x))=0$ for every $h\in V^4$ and $x\in V$, so
$\deg G\le3$.

Let $\Theta=\{\ast\}\sqcup\nset R\sqcup\nset R$, and let $Q_\ast=G$, $Q_j(y)=\tcirc p(\diag a_j(y))$
for $j$ in the first copy of $\nset R$ and $Q_j(y)=\tcirc p(\diag b_j(y))$ for $j$ in the second
copy. Since $\card{A_j}+\card{\nset4\setminus A_j}=4$ and both blocks are nonempty,
$\card{A_j}\le3$ and $\card{\nset4\setminus A_j}\le3$; so \cref{cor:diagonal-degree}(a) with
$\varphi=\tcirc p$ and \cref{lem:differences}(e) give degree at most $3$ for every $Q_\theta$.

At the tuple with all entries $y$, \cref{def:prank} gives $\diag T(y)=\sum_{j\in\nset R}\diag
a_j(y)\,\diag b_j(y)$, so
\[
P(y)=G(y)+\tcirc p\Bigl(24^{-1}\sum_{j\in\nset R}\diag a_j(y)\,\diag b_j(y)\Bigr)
\qquad\text{for every }y\in V.
\]
If $Q_\theta(x)=Q_\theta(x')$ for every $\theta$, then injectivity of $\tcirc p$ gives $\diag
a_j(x)=\diag a_j(x')$ and $\diag b_j(x)=\diag b_j(x')$ for every $j$, and with $G(x)=G(x')$ the
displayed identity gives $P(x)=P(x')$. \Cref{lem:function-of-factors} gives maps
$Q'_0,\dots,Q'_{m-1}$, each one of the $Q_\theta$ and hence of degree at most $3$, and $F$ with
$P=F(Q'_0,\dots,Q'_{m-1})$, where $m=\card\Theta=1+R+R$; and $3(1+R+R)\le31R+3$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:quartic-polynomial}}{Theorem 1.9}}\label{sec:proof-quartic-polynomial}

\begin{proof}[Proof of \cref{thm:quartic-polynomial}]
Let $p$, $n$, $R$, $P$ and $T$ satisfy the hypotheses of \cref{thm:quartic-polynomial}. If $p=3$,
hypotheses (i) to (iii) are those of \cref{prop:char-three}, which gives the conclusion with $q=m$. Otherwise
$p$ is a prime with $p\ne2$ and $p\ne3$, so $p\ge5$, and hypotheses (ii) and (iii) are those of
\cref{prop:large-char}, which gives the conclusion with $q=m$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Is there, for every $d\in\N$, a constant $C$ such that the conclusion of
\cref{thm:polynomial} holds with at most $C(1+R)$ non-classical polynomials of degree at most $d$,
for every prime $p$?
\item Is there, for every $d\in\N$, a constant $C$ such that the conclusion of
\cref{thm:symmetric} holds with at most $C(1+r)$ linear forms and at most $C(1+r)$ symmetric forms
$S_i$, for every field $K$?
\item Let $k\ge2$. Does \cref{thm:symmetric} hold, with a constant depending only on $d$ and $k$,
when the field $K$ is replaced by the ring $\Zm{p^k}$ for every prime $p$?
\item Does an analogue of \cref{thm:polynomial} hold for maps $(\Zm{p^k})^n\to\R/\Z$, with a
constant depending only on $d$ and $k$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions, the
declarations of the several facts that a printed statement combines, and declarations of auxiliary
facts stated in its printed proof, and the files that contain them. For \cref{thm:symmetric,thm:polynomial} they are declarations of batch
\texttt{B0055} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake
project \texttt{papers/P0013/lean} of \cite{li2026math}; for
\cref{thm:quartic-forms,thm:quartic-polynomial} they are declarations of batch \texttt{B0066} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revlin}{8}} and of the Lake project
\texttt{papers/P0013/lean-linear} of \cite{li2026math}; for \cref{lem:prank-mono} and
\cref{cor:codim,cor:symmetric-atmost,cor:polynomial-atmost} they are declarations of the Lake
project \texttt{papers/P0013/lean}, and likewise for
\cref{cor:small-orders,cor:classical-trivial,cor:few-products,cor:tidor-identity,cor:singletons-one};
for \cref{cor:quartic-forms,cor:large-char,cor:quartic-real,cor:quartic-forms-pairings} they are
declarations of the Lake project \texttt{papers/P0013/lean-linear}; for the numbered statements of \cref{sec:linear} they
are declarations of batch \texttt{B0066}; for all other numbered statements they are declarations
of batch \texttt{B0055}. A path such as
\texttt{B0055/Statements/Main.lean} denotes the file \texttt{batches/B0055/B0055/Statements/Main.lean}
of \cite{clarelab2026math} at commit \texttt{\rev}, the commit of the tag \texttt{B0055}, and the
names in it are relative to the namespace \texttt{B0055}. The paths \texttt{P0013/Theorems.lean},
\texttt{P0013/Corollaries.lean} and \texttt{P0013/Additions.lean} denote the files
\path{papers/P0013/lean/P0013/Theorems.lean}, \path{papers/P0013/lean/P0013/Corollaries.lean} and
\path{papers/P0013/lean/P0013/Additions.lean} of \cite{li2026math}, and the names in them are
relative to the namespace \texttt{P0013}. A path such as \texttt{B0066/Decomposition.lean} denotes
the file \texttt{batches/B0066/B0066/Decomposition.lean} of \cite{clarelab2026math} at commit
\texttt{\revlin}, the commit of the tag \texttt{B0066}, and the names in it are relative to the
namespace \texttt{B0066}. The paths \texttt{P0013Linear/Theorems.lean} and \texttt{P0013Linear/Additions.lean} denote the
files \path{papers/P0013/lean-linear/P0013Linear/Theorems.lean} and
\path{papers/P0013/lean-linear/P0013Linear/Additions.lean} of \cite{li2026math}, and the names in
them are relative to the namespace \texttt{P0013Linear}. Batch \texttt{B0066} contains, in
\texttt{batches/B0066/B0055}, copies of declarations of the files
\texttt{B0055/Statements/Main.lean} and \texttt{B0055/Difference.lean} with the same names,
statements and proofs; the definitions of partition rank, of $\tcirc p$, of iterated differences and of
non-classical polynomials in its statements are these. Where a Lean declaration quantifies over a
field, a vector space, an abelian group or a set with the type \texttt{Type}, as those of
\cref{thm:symmetric,cor:codim,cor:symmetric-atmost,thm:quartic-forms,cor:quartic-forms,cor:quartic-real,cor:quartic-forms-pairings,cor:small-orders,cor:few-products,cor:singletons-one}
do for $K$ and $V$ and as most declarations of the batches \texttt{B0055} and \texttt{B0066} do, that object ranges over \texttt{Type}, the
lowest universe \texttt{Type 0}.

\input{leanmap}

\end{document}